\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,bm,microtype,enumitem,graphicx,booktabs}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt

\hypersetup{
  pdftitle={Particles Account for Every State at Every Energy in High-Temperature 3D Ising Field Theory},
  pdfauthor={Dave Goel}
}
\setlist[enumerate,1]{label=(\roman*)}
\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}{0.7\baselineskip}{0.25\baselineskip}{\normalfont\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}{0.7\baselineskip}{-0.5em}{\normalfont\bfseries}}
\makeatother

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\cH}{\mathcal H}

\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Cov}{Cov}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Sym}{Sym}

\numberwithin{equation}{section}
\title[Particles account for every state at every energy]{Particles Account for Every State at Every Energy in High-Temperature 3D Ising Field Theory}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25599032}{December 24, 2026, 12:00 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/DZTBS.SMRJV}{mathpreprints.org/DZTBS.SMRJV}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove that the massive scaling limit of the three-dimensional Ising model, approached from high temperature
at zero field, is asymptotically complete. At every energy each state is a superposition of
scattering states of stable particles, incoming as well as outgoing. So the
scattering matrix is unitary on the Fock space of all particles of the theory. It is not the identity, because the lightest particles scatter. There is no small parameter and no
restriction on the number of particles. Besides the compactness of local states two facts replace the
missing expansion. Connected correlations of the Ising model decay exponentially also when
arbitrary spins are held fixed. This splits every state of bounded energy into a bounded number of
separated clusters, each of which is again a state of the theory. And in a relativistic theory
the centre of energy of a separated cluster moves on a straight line, although its parts interact. This gives a convex function of the positions of the clusters whose second
derivative along the motion is not negative, whatever the forces inside the clusters are.
For even states of invariant mass below four times the mass gap, and for all states of invariant mass below three times the gap, we also give a second proof, which counts states: for each smooth energy cutoff below four times the gap on a large torus, the weighted count of even states agrees with that of unordered pairs of odd states, up to an error of the order of the area.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/DZTBS.SMRJV}{mathpreprints.org/DZTBS.SMRJV} and \href{https://github.com/david44hello/paper_3d-ising-completeness-all-energies/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-24, 09:20 UTC} --- Theorem~\ref{one:thm:main} and its proof in Appendices~\ref{one:sec:local} to~\ref{one:sec:scatter}, first posted as \emph{Particles Account for Every State Below the Three-Particle Threshold in 3D Ising Field Theory}: \href{https://doi.org/10.5281/zenodo.25594797}{doi:10.5281/zenodo.25594797} \textperiodcentered{} \href{https://github.com/david44hello/paper_3d-ising-asymptotic-completeness/tree/v1}{GitHub}
\item \textbf{2026-12-24, 12:00 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25599032}{doi:10.5281/zenodo.25599032} (latest \href{https://doi.org/10.5281/zenodo.25599031}{25599031}) \textperiodcentered{} \href{https://github.com/david44hello/paper_3d-ising-completeness-all-energies/tree/v1}{GitHub v1}
\item \textbf{2026-12-24, 19:15 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25610864}{doi:10.5281/zenodo.25610864} \textperiodcentered{} \href{https://github.com/david44hello/paper_3d-ising-completeness-all-energies/tree/v2}{GitHub v2}
\item \textbf{2026-12-25, 20:25 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25639621}{doi:10.5281/zenodo.25639621} \textperiodcentered{} \href{https://github.com/david44hello/paper_3d-ising-completeness-all-energies/tree/v3}{GitHub v3} \textperiodcentered{} \href{https://hexagonmath.org/2612.08012}{Hexagon 2612.08012}
\item \textbf{2026-12-27, 07:45 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25678842}{doi:10.5281/zenodo.25678842} \textperiodcentered{} \href{https://github.com/david44hello/paper_3d-ising-completeness-all-energies/tree/v4}{GitHub v4}
\end{itemize}}
\footnotetext[2]{\scriptsize\raggedright\urlstyle{same}\mathchardef\UrlBigBreakPenalty=10000 Lean~4 source: \url{https://github.com/david44hello/paper_3d-ising-completeness-all-energies/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

We prove asymptotic completeness at every energy for an interacting local relativistic quantum field theory in three space-time dimensions, allowing every kind of bound state, including those embedded in a continuum or at thresholds. The proof rests on three ingredients: mixing with pinned spins, compactness of local states, and the fact that in a relativistic theory the centre of energy of an interacting cluster moves on a straight line under its own time evolution.

We consider the scaling limit \cite{Hot} of the nearest-neighbor Ising model on $\Z^3$ at zero field with $\beta\uparrow\beta_c$, in the formulation of
\cite{Goel211}. It is a scalar field theory in two space dimensions with unique vacuum $\Omega$, mass gap $m>0$, Hamiltonian $H$, momentum
$\mathbf P$ (also denoted by $P$) and mass operator $M=(H^2-|\mathbf P|^2)^{1/2}$ on the Hilbert space $\cH$. Let
$\cH_{\rm p}$ be the closed span of the eigenvectors of $M$ that are orthogonal to $\Omega$. Its elements are the \emph{particle states}. Let $\Gamma(\cH_{\rm p})$ be the symmetric Fock space over $\cH_{\rm p}$.

Spin reversal gives a unitary involution $\mathsf F$ splitting $\cH$ into an even sector ($\mathsf F=+1$, containing $\Omega$) and an odd sector ($\mathsf F=-1$). By~\cite{Goel211,Goel223}, the even sector has no states of mass in $(0,2m)$, the odd sector has finitely many discrete mass shells up to each mass below $3m$, and the lightest odd particles scatter nontrivially near $2m$.

\begin{figure}[t!]
\centering
\includegraphics[width=0.86\textwidth]{figures/fig1_spectrum.pdf}
\caption{Energy--momentum spectrum of the high-temperature 3D Ising scaling limit ($\beta\uparrow\beta_c$, $h=0$), split into odd ($\mathsf F=-1$, left) and even ($\mathsf F=+1$, right) sectors. (a)~Our earlier work~\cite{Goel211,Goel223} established the empty spectral gaps ($0<M<m$ odd, $0<M<2m$ even), discrete odd shells for $m\le M<3m$, and nontrivial $2\to2$ Haag--Ruelle scattering near $2m$, leaving completeness and the absence of singular continuous spectrum open for $M\ge 3m$ (odd) and $M\ge 2m$ (even). (b)~Theorem~\ref{thm:main} proves asymptotic completeness, unitarity of $S$, and absence of singular continuous spectrum at every energy; Theorem~\ref{one:thm:main} independently counts states below $4m$ (even) and $3m$ (all), and Theorem~\ref{same7:thm} proves $\Omega_\pm=\Omega^{\rm HR}_\pm$ on odd pairs below $4m$, giving $S\neq I$ (Corollary~\ref{same7:scatter}).}
\label{fig:spectrum}
\end{figure}

\begin{theorem}\label{thm:main}
There are isometries $\Omega_+,\Omega_-:\Gamma(\cH_{\rm p})\to\cH$ that intertwine the representations of the connected Poincar\'e group and are the identity on $\C\Omega\oplus\cH_{\rm p}$. On particles with
different velocities they are the limits, as $t\to+\infty$ and $t\to-\infty$, of products of localized states of the single particles. Both are onto:
\[
 \Omega_+\Gamma(\cH_{\rm p})=\Omega_-\Gamma(\cH_{\rm p})=\cH .
\]
So $S=\Omega_+^*\Omega_-$ is unitary on $\Gamma(\cH_{\rm p})$, and the mass operator has no singular continuous spectrum.
\end{theorem}

We also show that the masses of the particles, counted with multiplicity, accumulate only at sums of at least two masses of particles (Corollary~\ref{fix:discrete}). Here the multiplicity of a mass is the number of irreducible representations of the connected Poincar\'e group with this mass in $\cH$. (The eigenspaces of $M$ in $\cH$ have infinite dimension, because the momentum of a particle is arbitrary.) The theory is interacting: $S$ is not the identity on pairs of the lightest particle (Corollary~\ref{same7:scatter}). This was known for the scattering operator of Haag and Ruelle \cite[Theorem~1.1]{Goel223}. We show that the maps $\Omega_\pm$ agree with those of Haag and Ruelle on the pairs of particles that are odd under spin reversal and have a total mass below $4m$ (Theorem~\ref{same7:thm}). (The total mass of a pair is the value of the mass operator, and not the sum of the two masses.)

Figure~\ref{fig:spectrum} summarizes the spectral picture across both parity sectors, and Table~\ref{tab:comparison} compares our scope with earlier results in relativistic field theory.

\begin{table}[t!]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}llllp{6.75cm}@{}}
\toprule
Result & Dim. & Coupling & Locality & Completeness / scattering scope \\
\midrule
Spencer--Zirilli~\cite{SpencerZirilli} & $1+1$ & Weak ($\lambda\ll 1$) & Local & Even states of $\lambda P(\phi)_2$, mass $M<4(m-\epsilon)$ \\
Dimock--Eckmann~\cite{DimockEckmann} & $1+1$ & Weak ($\lambda\ll 1$) & Local & Low-energy $\lambda P(\phi)_2$ incl.\ bound states \\
Combescure--Dunlop~\cite{CombescureDunlop} & $1+1$ & Weak ($\lambda\ll 1$) & Local & Even $P(\phi)_2$, $3m+a(\lambda)<M<4m-b(\lambda)$ \\
Iagolnitzer--Magnen~\cite{IagolnitzerMagnen} & $1+1$ & Weak & Local & 2-particle massive Gross--Neveu \\
Bros--Iagolnitzer~\cite{BrosIagolnitzer88,BrosIagolnitzer} & $2+1$ & Weak & Local & 2-particle low-energy (Bethe--Salpeter) \\
Lechner~\cite{Lechner} & $1+1$ & Non-pert. & Local & Integrable factorizing $S$-matrix, all energies \\
Dybalski--G\'erard~\cite{DybalskiGerardB} & Any & General & Local & Detector criterion; concrete models open \\
Duell--Dybalski~\cite{DuellDybalski} & Any & Non-pert. & Wedge-local & BLS-deformed models, ordered all energies \\
Kruse~\cite{Kruse} & Any & General & Local & Single detector on $\cH_{\rm ac}(H,\mathbf{P})$, $M<3m$ \\
Our earlier work~\cite{Goel211,Goel223} & $2+1$ & Fixed (Ising) & Local & Odd shells $<3m$; $S^{\rm HR}\neq I$ near $2m$ \\
\midrule
\textbf{This paper} & $2+1$ & Fixed (Ising) & Local & All energies, all particle numbers (Thm.~\ref{thm:main}); independent torus count $<4m$ even / $<3m$ all \\
\bottomrule
\end{tabular}
\vspace{0.35em}
\caption{Comparison of asymptotic completeness and scattering results in relativistic quantum field theory.}
\label{tab:comparison}
\end{table}

\paragraph{What is special about the Ising model.}
A mass gap, locality and Lorentz invariance do not imply completeness. Two properties of the lattice model enter in addition, and every incomplete theory that we know lacks one of them.

The first property is Lemma~\ref{lem:pins}: spins in far regions are almost independent, uniformly in the values of all further spins that are held fixed. We use that the spins are bounded and that $\beta<\beta_c$. So a state with two separated groups of excitations is, up to a small error, a vector in the tensor product of two copies of the \emph{same} theory. The two groups may be entangled.
Below the critical temperature a far surface of minus spins changes the law everywhere inside, and the lemma is false. In two dimensions the theory is incomplete there: its states are pairs of kinks, and no single kink is a state. (In three dimensions completeness is proved in \cite{PartNine} for the pure phases below the critical temperature, and in \cite{PartEight} for all temperatures near the critical one in a magnetic field, with other estimates in place of this lemma; in the ordered planar Ising scaling limit, the companion paper \cite{PartN} applies this framework in a weak magnetic field to prove McCoy--Wu spectral breakup and the existence of arbitrarily many stable particles.) The lemma is also false for the even part of the
theory. For example let $b_{ij}=\sigma_i\sigma_j$ for neighbors $i,j$, and consider two parallel neighboring chains of sites. Hold all $b_{ij}$ inside the chains fixed at $+1$. Then the $b$ that joins the chains at one end equals the $b$ at the other end, at any distance. Two far odd particles are an even
state, but neither of them alone is one. So the even part has states that are not scattering states of its own particles. The spin field sees the single charges.

The second property is that the spins of one row describe every state, and that this description is locally compact. Every state is a limit of functions of the spins in bounded regions of the row, and the states of bounded energy that come from one such region form a compact set, up to a small error (Lemma~\ref{lim:compact}). Haag and Swieca proposed a compactness of this kind as a condition for a theory of particles \cite{HaagSwieca}. In a generalized free field with a continuous mass distribution the field at one time does not generate all states, not even those of a single quantum. This quantum has no definite mass, and it is not made of particles.

\paragraph{Route of the proof.}
Section~\ref{sec:clusters} works on a row of the lattice. A state of energy at most $y$ cannot be excited in more than $y/m$ regions that are far from each other. So among a fixed number of thin separated collars
one is empty, and we can cut the state there. The errors are exponentially small in a power of the width of the collars, uniformly in the lattice spacing. Separated parts of a state evolve independently, up to errors of the same kind. Section~\ref{sec:limit} passes to the limit theory,
where each separated part has its own energy $E$, momentum $P$ and boost generator $K$, and hence a centre of energy $K/E$ that moves with the constant velocity $P/E$. Section~\ref{sec:vel} contains a calculus for functions of the generators of the clusters, at the scale of the time $t$ (Figure~\ref{fig:proof}). The time evolution acts
exactly on the generators, and on this calculus up to negligible errors. It gives the asymptotic velocities and the maps $\Omega_\pm$, and it reduces completeness to one statement about \emph{slow} states, whose parts do not separate linearly in time. Section~\ref{sec:fix} proves this statement: slow states are sums of particle states. It uses the same calculus with
a fixed length in place of $t$, averages over long times, and lets the length tend to infinity last. Section~\ref{sec:pairs} is about pairs of particles with a mass below $4m$. For even states below $4m$ and for all states below $3m$ there is a second proof of completeness, which counts states. It is contained in Appendices~\ref{one:sec:local} to~\ref{one:sec:scatter} and does not depend on Sections~\ref{sec:clusters} to~\ref{sec:fix}. Section~\ref{same7:sec} compares the maps $\Omega_\pm$ with those of Haag and Ruelle.

\paragraph{Versions.} Sections~\ref{sec:intro} to~\ref{sec:fix} and Appendix~\ref{app:readings} keep the numbering of the first version of this paper. Section~\ref{count7:sec} and Appendices~\ref{one:sec:local} to~\ref{one:sec:scatter} contain the results of the earlier paper ``Particles Account for Every State Below the Three-Particle Threshold in 3D Ising Field Theory'' (posted December~24, 2026, 09:20~UTC), which this paper replaces. Section~\ref{same7:sec} compares the two scattering constructions, and Section~\ref{sec:discussion} collects open problems.

\paragraph{Prior work: quantum mechanics.}
Enss gave a geometric proof of completeness for two particles \cite{Enss}. For any number of nonrelativistic particles with short-range forces it is a theorem
of Sigal and Soffer \cite{SigalSoffer}. Graf found a proof with a convex function of the positions divided by the time \cite{Graf}, and
Derezi\'nski included long-range forces \cite{Derezinski}. These proofs use that the centre of mass of a cluster moves
freely, whatever the forces inside the cluster are. For other kinetic energies this is not so. For a class of them G\'erard proved the Mourre estimate, and
completeness at energies where only two clusters exist \cite{Gerard}. Zielinski treated one quantum
particle in the field of several moving ones \cite{Zielinski}. For three particles in three space
dimensions, relativistic energies included, Soffer and Wu prove completeness under a list of spectral assumptions on the pairs \cite{SofferWu}. In particular their
thresholds are finite in number and carry no eigenvalues and no resonances. Kruse calls the case of three or more
particles with a general kinetic energy open \cite{Kruse}.

\paragraph{Prior work: field theory.}
Haag and Ruelle \cite{Haag,Ruelle} constructed scattering states for particles with isolated mass shells. For embedded masses the
construction is known under a regularity condition of Herbst \cite{Herbst,Dybalski} or under a strengthened Reeh--Schlieder property \cite{Duell}. A class of two-dimensional models that are constructed from a factorizing scattering matrix is complete at all energies \cite{Lechner}. The other earlier results for local theories need a small coupling and stay below a fixed number of particles (see the next paragraph). For general local theories with a lower and an upper mass gap Dybalski and G\'erard show that products of particle detectors
with disjoint velocity supports converge on all states of bounded energy, and they derive a criterion for completeness \cite{DybalskiGerardB}. They remark
that Graf's method does not apply to three or more particles with relativistic energies.

\paragraph{Prior work: weak coupling.}
Spencer and Zirilli \cite{SpencerZirilli} proved that the scattering matrix of the even
$\lambda\mathcal P(\varphi)_2$ models at weak coupling is unitary on even states of mass below
$4(m-\epsilon)$, where $\epsilon\to0$ with the coupling. Dimock and Eckmann \cite{DimockEckmann}
include bound states and their scattering at low energy. Combescure and Dunlop
\cite{CombescureDunlop} reach three particles, for masses between $3m$ and $4m$ up to small
margins at both ends. Iagolnitzer and Magnen \cite{IagolnitzerMagnen} treat two particles in
the massive Gross--Neveu model. The two-particle results start from the Bethe--Salpeter
equation, and weak coupling controls its kernel. This control is also available for the
weakly coupled models in three space-time dimensions \cite{BrosIagolnitzer88,BrosIagolnitzer}. Without a small
parameter, completeness is known for the two-dimensional models of
\cite{Lechner}, and for a class of deformed models in
higher dimensions whose fields are localized only in wedges \cite{DuellDybalski}. Before the first versions of the present work we knew of no
proof for a local theory outside the integrable models that does not need weak
coupling. Theorem~\ref{thm:main} has no bound on the energy. Already the count of states (Theorem~\ref{one:thm:main}) covers the analogous range for even states, for a different model and in one more space dimension, without the margin
$\epsilon$ of \cite{SpencerZirilli} and at a coupling that is fixed by the model.

\paragraph{What is different here.}
We do use a convex function in the spirit of Graf. Dybalski and G\'erard explain the obstacle for three or more particles \cite{DybalskiGerardB}: the convex function would have to vanish near all collision planes, and so on their convex hull. In our words, the centre of mass of colliding relativistic particles need not move freely. A cluster of a
relativistic field theory has more structure than a cluster in a model with pair potentials: it is a state of the same
theory, so it has its own boost generator. Its centre of \emph{energy} moves on a straight line, with the interaction
inside the cluster included. Therefore we weight the positions with the energies and not with the
masses. The weights change in a collision, but only where the colliding clusters are close to each other, and there the function does not see
them separately. The treatment of the states without relative velocities (Section~\ref{sec:fix}) needs no Mourre estimate and no assumption on the
thresholds. The scattering states of embedded particles come out of the same estimates, without a regularity condition. What replaces the potential, and what is special to the Ising
model, is the splitting of a state into clusters in Section~\ref{sec:clusters}.

\section{The lattice row and three tools}\label{sec:local}
Let $R=\lfloor\xi_\beta+\frac12\rfloor$, where $\xi_\beta$ is the second-moment correlation length at $\beta<\beta_c$. For every large integer $R$ we fix one $\beta$ with this $R$, and all bounds are uniform in this choice. Lengths and times are in units of $R$ lattice steps, times are multiples of $1/R$. As in Appendix~\ref{one:sec:local}, which extends the frame of \cite[Sec.~4]{Goel211} from periodic rows to the infinite row, $\pi$ is the law of the infinite spatial row in the bulk at scale $R$, and $H_R$ is the generator of the reversible
row chain on $L^2(\pi)$, so that $e^{-tH_R}$ is the transfer operator over the time $t$. For a set $A$ of sites of the row let $E_A$ be the conditional expectation in $L^2(\pi)$ given the spins on $A$. A \emph{patch} is a set of sites in a cube of radius $1$. Distances are in the maximum norm.
Constants do not depend on $R$. For every $\gamma<m$ and large $R$ the positive energies are at least $\gamma$. For periodic rows of large width this is \cite[Lemma~4.4]{Goel211}. For the infinite row it follows from Lemma~\ref{lem:pins} below: let $f$ have mean zero and depend on finitely many spins, and let $\gamma<\nu<m$. Then $|\langle f,e^{-tH_R}f\rangle|\le C_fe^{-\nu t}$ for $t\ge d_0$. So the spectral measure of $f$ has no mass in $[0,\nu)$, and these functions are dense in the functions with mean zero.

The first tool is mixing with pinned spins. It is the only property of the Ising model that enters the geometry.

\begin{lemma}[proved as Lemma~\ref{one:lem:pins}]\label{lem:pins}
Let $0<\nu<m$. There are $C,R_0,d_0$ such that for $R\ge R_0$ and $d\ge d_0$ the following holds for the space-time spins in the bulk. Let $U,V,N$ be pairwise disjoint finite sets, where $U$ is covered by $p$ patches and
$V$ has distance at least $d$ from $U$. For all assignments $u,v,n$ on $U,V,N$,
\[
 \left|\log\frac{\Pp(u,v\mid n)}{\Pp(u\mid n)\,\Pp(v\mid n)}\right|\le C\,p\,e^{-\nu d}.
\]
If $V$ or $N$ is infinite, the same bound holds for almost every $n$ and the density of the conditional law of the spins on $U\cup V$ with respect to the product of its marginals.
\end{lemma}

\begin{lemma}[proved as Lemma~\ref{one:lem:condexp}]\label{lem:condexp}
Let $a,b,c$ be disjoint sets in the row, $a$ covered by $p$ patches and at distance at least $d\ge d_0$ from $c$, with $Cpe^{-\nu d}\le\frac12$, and $R\ge R_0$. If $C$ is large enough, then
$\|E_{a\cup b}E_{b\cup c}-E_b\|\le Cpe^{-\nu d}$ on $L^2(\pi)$.
\end{lemma}

The second tool replaces functions of the energy by polynomials in the transfer operator. For $0<a<b$ and $A\ge1$ let $\mathcal G_A[a,b]$ be the set of smooth functions $F$ with support in $[a,b]$ and $|F^{(k)}|\le A^{k+1}(k!)^2$ for all $k$. A \emph{cutoff}, or Gevrey cutoff, is an element of one of
these classes, and $A$ is its \emph{Gevrey constant}. The cutoffs that we denote by $\varphi$, with any index, take values in $[0,1]$.

\begin{lemma}[proved as Lemma~\ref{one:lem:filter}]\label{lem:filter}
Given $A,a,b$ there are $C,c$ such that for every $F\in\mathcal G_A[a,b]$ and all integers $l,N\ge1$ there is a polynomial $q(x)=\sum_{k=l}^{l+N}c_kx^k$ with
\[
 |q(e^{-E})-F(E)|\le C^{\,l}e^{-c\sqrt N}e^{-lE}\quad(E\ge0),\qquad \sum_k|c_k|\le C^{\,l+N}.
\]
\end{lemma}
(In Appendix~\ref{one:sec:count} $F$ is real. For complex $F$ take the real and the imaginary part.) We also need the dependence on $A$. The polynomial is a truncated expansion in Chebyshev polynomials, and its $n$th coefficient is at most $C^{\,l}A(CA)^k(k!)^2n^{-k}$ for every $k$, by $k$ integrations by parts. Take $k$ to be a small multiple of $(n/A)^{1/2}$. So for $A\ge1$ the error is at most
$C^{\,l}A^3e^{-c\sqrt{N/A}}e^{-lE}$, and $\sum_k|c_k|\le AC^{\,l+N}$, where $C$ and $c$ depend on $a$ and $b$ only.

The third tool says that a bounded part of the row influences distant spins only through finitely many smeared field variables. The fields are $X_R(f)=S_R^{-1}\sum_{i\in\Z^3}f(i/R)\sigma_i$, where $S_R=(R^3\chi)^{1/2}$ as in \cite{Goel211} and $\chi$ is the susceptibility. The \emph{step field} of $X_R$ equals $R^3S_R^{-1}\sigma_i$ on the cube of side $1/R$ about $i/R$.

\paragraph{Readings.}
A \emph{geometry} consists of a finite union $\mathfrak B\subset\R^3$ of closed boxes, which may overlap, of a compact set $\mathcal N$ in its interior, of a compact neighborhood $\mathcal C$ of $\partial\mathfrak B$ disjoint from $\mathcal N$, and of a neighborhood $\mathcal C'$ of $\partial\mathfrak B$ in the interior of $\mathcal C$ that is a finite union of closed boxes. We call $\mathcal C'$ the \emph{collar}. Let $\xi$ be white noise on the collar, independent of the spins. For $\mathsf t>0$ and a box $b\subset\mathcal C'$ let
$Y(b)$ be the integral of the step field over $b$ plus $\mathsf t^{-1/2}\xi(b)$. A \emph{reading} of precision $\mathsf t$ is a random variable $W$ of the following kind. Choose boxes $b_1,\dots,b_q\subset\mathcal C'$ with disjoint interiors and a finite partition of the line into intervals. Then $W$ tells for every $i$ in which interval $Y(b_i)$ lies. So $W$ has finitely many values, and a reading of a collar with several parts, each box in one part, is a tuple of readings of the parts.

We also use $n$ independent copies of the field, each with its own geometry. Then $Y$ consists of the data of all copies, with independent noises, and the collar is the disjoint union of the $n$ collars. For example, let the collar of a geometry consist of two parts at a distance from each other. The data of one field on this collar, and the data of two independent copies, each on one part, are different random variables with values in the same space, and the law of the noise is the same.

\begin{lemma}\label{lem:readings}
Consider finitely many fields or systems of independent copies, with geometries that have the same collar. Let $\epsilon>0$. For every sufficiently large $\mathsf t$ there are a reading $W$ of precision $\mathsf t$ and a number $R_0$ such that for each of these systems and all $R\ge R_0$
\begin{equation}\label{eq:readings}
 \big|\E\big[(f-\E[f\mid W])\,g\big]\big|\le\epsilon\,\E|f|\,\E|g|
\end{equation}
for all integrable $f$ that depend on the spins in $\mathcal N$ and all integrable $g$ that depend on the spins outside $\mathfrak B\cup\mathcal C$. If the collar has several parts, every box of the reading may be taken in one of them.
\end{lemma}
For one field and one box Lemma~\ref{one:lem:readings} is a weaker form, without a prescribed precision. The proof of the present lemma follows the same lines, and we give it in Appendix~\ref{app:readings}.

\section{Clusters on the lattice row}\label{sec:clusters}

A state of bounded energy contains only a bounded number of excitations. We need this in one form. Take many thin sets in the
plane, such that no more than two of them come close to each other at any place. Then a state of bounded energy is a sum of pieces, and
each piece leaves one of the sets empty (Proposition~\ref{cor:collars}). So the plane can be cut along this set. The parts on the two sides behave
like independent systems (Proposition~\ref{prop:products}). All bounds are uniform in the scale $R$ and hold on the infinite row.

\paragraph{Setting.}
We use the notation of Section~\ref{sec:local} for the bulk. So $\pi$ is the law of the infinite row
at scale $R$, $H=H_R$ is the generator on $L^2(\pi)$, and $E_A$ is the conditional
expectation given the spins on $A$. Fix $\gamma,\nu$ with $0<\nu,\gamma<m$. Let $R\ge R_0$, so that all positive energies are at least
$\gamma$ and Lemma~\ref{lem:pins} holds with this $\nu$. Cut the row into cubes of
side one, the \emph{tiles}. All sets below are unions of tiles, and distances
are in the maximum norm. We write $A\setminus j$ for the set $A$ without the
tile $j$, and $A^s$ for the closed $s$-neighbourhood of $A$, rounded to a union of tiles if $s$ is not an integer. (This changes constants only.) Constants do not depend on $R$.

In Lemma~\ref{lem:pins} the number $p$ counts the patches of \emph{one} of the two sets. The other
set and the pinned set are arbitrary. So the proof of Lemma~\ref{lem:condexp} gives, for disjoint $a,b,c$
with $a$ covered by $p$ patches and at distance at least $d\ge d_0$ from $c$,
\begin{equation}\label{eq:ce}
 \|E_{a\cup b}E_{b\cup c}-E_b\|\le Cp\,e^{-\nu d}.
\end{equation}

\begin{lemma}[Locality]\label{lem:ql}
Let $A$ consist of $p$ tiles. For all $t\ge0$ and $s\ge d_0$, and every set $X$,
\[
 \|(1-E_{A^s})e^{-tH}E_A\|\le Cpe^{-\nu s},\qquad \|(1-E_{A^s})E_XE_A\|\le Cpe^{-\nu s}.
\]
For a cutoff $F$ one has $\|(1-E_{A^s})F(H)E_A\|\le C_Fpe^{-c\sqrt s}$. If $F\in\mathcal G_B[a,b]$ with $B\ge1$, the bound is $CpB^3e^{-c\sqrt{s/B}}$ with $C,c$ that depend on $a,b$ only.
\end{lemma}
\begin{proof}
Let $f$ depend on $A$. The function $(1-E_{A^s})e^{-tH}f$ is the difference of the conditional means of
$f(\sigma_t)$ given the whole row at time $0$ and given its part in $A^s$. The spins on $A$ at time
$t$ have distance at least $s$ from the rest of the row at time $0$. By Lemma~\ref{lem:pins}, with
the part in $A^s$ pinned, the difference is at most $Cpe^{-\nu s}\,\E[|f(\sigma_t)|\mid A^s]$, if the exponent is
at most one. Otherwise the claim is trivial. For the second bound note that $(1-E_{A^s})E_{X\cap A^s}=0$. So $(1-E_{A^s})E_XE_A=(1-E_{A^s})(E_X-E_{X\cap A^s})E_A$, and the same argument, with $X$ and $X\cap A^s$ in place of the row and of its part in $A^s$, gives the bound. For $F(H)$ use
Lemma~\ref{lem:filter} with $l=1$ and $N=\lceil\epsilon s\rceil$.
\end{proof}

\subsection{Several separated excitations}

\begin{lemma}\label{lem:nex}
Given $n$ there are $C,K_0$ such that the following holds for $r\ge 2$, $l=2\lceil K_0\log r\rceil$, $T\ge l$ and $\eta=e^{-\gamma(T-l)}$.
Let $a_1,\dots,a_n$ be sets of at most $p$ tiles with mutual distances at least $d\ge d_0$, let $b$ be any set of other tiles, and suppose that
$S=b\cup a_1\cup\dots\cup a_n$ lies in a cube of side $r$. For every function $h$ on $S$
\[
 \langle h,e^{-TH}h\rangle\le C\big(\eta^n+p\,e^{-\nu d}\big)\|h\|^2+C\sum_{i=1}^n\|E_{S\setminus a_i}h\|^2 .
\]
\end{lemma}
\begin{proof}
We may assume $\eta\le\frac14$ and $p\,e^{-\nu d}\le c$. For $A\subset S$ let $g_A(\xi,\xi')$ be the joint density of the spins on $A$ at
the times $0$ and $T$ relative to the product of the two laws. Let $\alpha_\xi$ be the density of the whole
row at time $l/2$ given $\xi$ on $A$ at time $0$. By the Markov property and reversibility
\[
 g_A(\xi,\xi')-1=\langle\alpha_\xi-1,e^{-(T-l)H}(\alpha_{\xi'}-1)\rangle .
\]
The value of the left side for $T=l$ and $\xi=\xi'$ is $\|\alpha_\xi-1\|^2$. By Lemma~\ref{lem:pins} it is at most
$1$ if $K_0$ is large, since $A$ has at most $Cr^2$ patches. As $\alpha_\xi-1$ has mean zero, $|g_A-1|\le\eta$ for all $A\subset S$.

By Lemma~\ref{lem:pins} for the two copies of $a_i$ and the two copies of the other $a_j$, with both copies of $b$ pinned, and
induction on $n$,
\[
 g_S=(1+\delta)\,g_b^{\,1-n}\prod_{i=1}^ng_{b\cup a_i},\qquad|\delta|\le Cp\,e^{-\nu d}.
\]
Put $x_i=g_{b\cup a_i}-1$, $z=g_b-1$ and $v_i=(x_i-z)/(1+z)$. Then
\[
 g_b^{\,1-n}\prod_ig_{b\cup a_i}=(1+z)\prod_i(1+v_i)=(1+z)\sum_{I\subset\{1,\dots,n\}}\ \prod_{i\in I}v_i .
\]
Now integrate $\overline{h(\xi)}h(\xi')$ against $g_S$. If $I$ does not contain $i$, the term of $I$ does not depend on
the spins in $a_i$ in either row. It is bounded, so it contributes at most $C\|E_{S\setminus a_i}h\|^2$. The term with
all $n$ factors is at most $C\eta^n$, and the contribution of $\delta$ is at most $Cp\,e^{-\nu d}\|h\|^2$.
\end{proof}

\begin{proposition}[An empty collar]\label{cor:collars}
Let $y>0$, let $n_0$ be an integer with $(n_0+1)\gamma>y$, let $q>2n_0$ and $N\ge1$. There are $C$ and $\varrho_0$ such that the following holds for $\varrho\ge\varrho_0$ and $R\ge R_0$.
Let $\mathcal C_1,\dots,\mathcal C_q$ be sets of tiles such that every ball of radius $\varrho^{1/2}$ meets at most two of them, let $Q_i$ be the conditional expectation given the spins outside $\mathcal C_i$, and let $B$ be a ball of radius at most $e^{\varrho^{1/4}}$. For all $f$ with mean zero and energies at most $y$
\[
 \big\|(1-Q_q)\cdots(1-Q_1)f\big\|\le C\,\|(1-E_B)f\|+e^{-N\varrho^{1/4}}\|f\| .
\]
\end{proposition}
The idea is simple. A vector that survives all factors $1-Q_i$ is excited in every $\mathcal C_i$. Among $q$ points, one in each $\mathcal C_i$, at least $n_0+1$ are far from each other. But $n_0+1$ separated excitations have an energy of at least $(n_0+1)\gamma$, up to small errors, and this is more than $y$.
\begin{proof}
Let $\|f\|=1$. We may assume that $B$ has the radius $r=e^{\varrho^{1/4}}$. Powers of $r$ are much smaller than $e^{c\varrho^{1/2}}$ for every $c>0$. We call a number \emph{tiny} if it is at most $r^Ce^{-c\varrho^{1/2}}$, where $C,c>0$ depend on $y,\gamma,\nu,q$ only.

\emph{1. A finite sum.} We may assume $y\ge\gamma$, since otherwise $f=0$. Choose $y'>y$ with $(n_0+1)\gamma>y'$, and a cutoff $F$ that is one on $[\gamma,y]$ and zero above $y'$. Let $f_1=F(H)E_Bf$. Since $f=F(H)f$, we have $\|f-f_1\|\le\|(1-E_B)f\|$. So it suffices to consider $f_1$. It has mean zero and energies at most $y'$, and by Lemma~\ref{lem:ql} $f_1-E_{2B}f_1$ is at most $Cr^2e^{-c\sqrt r}$, which is tiny.

Let $s$ be the integer part of $\varrho^{1/2}/16q$, and let $B_i$ be the ball of radius $2r+is$ with the same centre. By \eqref{eq:ce} $Q_iE_{B_{i-1}}$ differs from $E_{B_i\setminus\mathcal C_i}E_{B_{i-1}}$ by a tiny number. So up to a tiny error $(1-Q_q)\cdots(1-Q_1)f_1$ is $A_q\cdots A_1f_1$ with
\[
 A_i=E_{B_i}-E_{B_i\setminus\mathcal C_i}=\sum_{j}D_{i,j},\qquad D_{i,j}=E_{S_{i,j}}-E_{S_{i,j}\setminus j} .
\]
Here $j$ runs over the tiles of $\mathcal C_i\cap B_i$ in some order, and $S_{i,j}$ consists of $B_i\setminus\mathcal C_i$ and of these tiles up to $j$. So $A_q\cdots A_1$ is a sum of at most $(Cr^2)^q$ operators $D_{q,j_q}\cdots D_{1,j_1}$ with $j_i\in\mathcal C_i$. We show that for all such tiles, all $N'$ and all unit vectors $h$
\begin{equation}\label{eq:oneterm}
 |\langle v,f_1\rangle|\le e^{-N'\varrho^{1/4}},\qquad v=D_{1,j_1}\cdots D_{q,j_q}h ,
\end{equation}
if $\varrho$ is large, depending on $N'$. This proves the proposition: the number of terms is at most $(Cr^2)^q\le e^{3q\varrho^{1/4}}$, so $N'=N+3q+1$ is enough.

\emph{2. The vector $v$ has $n_0+1$ separated excitations.} Choose one of the $j_i$, leave out all others within distance $\varrho^{1/2}-1$ from it, choose the next one, and so on. The tiles that are left out in one step meet the ball of radius $\varrho^{1/2}$ about the centre of the chosen tile. Hence, by assumption, each step uses up at most two of the $q>2n_0$ indices. So there are $n_0+1$ indices $i_1,\dots,i_{n_0+1}$ such that the $j_{i_k}$ have mutual distances greater than $\varrho^{1/2}-1$. Let $S=B_q$, and let $a_k$ be the set of the tiles of $S$ at distance at most $\frac14\varrho^{1/2}$ from $j_{i_k}$. We claim that $\|E_{S\setminus a_k}v\|$ is tiny.

Let $i=i_k$, and let $u$ be a function on $X=S\setminus a_k$, $\|u\|=1$. Then
\[
 \langle v,u\rangle=\langle h,\,D_{q,j_q}\cdots D_{i,j_i}\,D_{i-1,j_{i-1}}\cdots D_{1,j_1}u\rangle .
\]
By the second bound of Lemma~\ref{lem:ql}, used $i-1$ times, $D_{i-1,j_{i-1}}\cdots D_{1,j_1}u$ is a function on $X^{(i-1)s}$ up to a tiny error. This set has distance at least $\frac18\varrho^{1/2}$ from the tile $j_i$. So by \eqref{eq:ce}, with $a=j_i$, the operator $D_{i,j_i}=E_{S_{i,j_i}}-E_{S_{i,j_i}\setminus j_i}$ is tiny on such functions. This proves the claim. It does not matter whether other $j_{i'}$ are close to $j_i$.

\emph{3. Energy.} The sets $a_k$ consist of at most $C\varrho$ tiles and have mutual distances at least $\frac14\varrho^{1/2}$, and $S$ lies in a cube of side $8r$. Let $T$ be the integer part of $K_1\varrho^{1/4}$ with a large constant $K_1$. The number $l$ of Lemma~\ref{lem:nex} is at most $C\varrho^{1/4}$, so $2T\ge l$, and the lemma for the time $2T$ gives
\[
 \|e^{-TH}v\|^2\le C\,r^{C}e^{-2(n_0+1)\gamma T}+(\text{tiny}),
\]
where $C$ does not depend on $K_1$. As $f_1$ has energies at most $y'$,
\[
 |\langle v,f_1\rangle|=|\langle e^{-TH}v,e^{TH}f_1\rangle|\le C\,r^{C}e^{-((n_0+1)\gamma-y')T}+e^{y'T}(\text{tiny}) .
\]
Here $r^C=e^{C\varrho^{1/4}}$. Choose first $K_1$ and then $\varrho_0$ large. This proves \eqref{eq:oneterm}.
\end{proof}

\subsection{Products and independent dynamics}\label{sec:products}
Let $\nu<\nu'<m$, and let Lemma~\ref{lem:pins} hold for $\nu$ and for $\nu'$ with the same $d_0$. Let $A_1,\dots,A_n$ be sets of at most $p$ tiles with mutual distances at least $D\ge3d_0$. Put $\epsilon_D=Cpe^{-\nu D/3}$ and assume
$n\epsilon_D\le\frac12$. The number $n\ge1$ is arbitrary otherwise, and all constants below are independent of $n$. The sets $A_i^{D/3}$ have at most $CpD^2$ tiles and distances at least $D/3$. Since $pD^2e^{-\nu'D/3}\le C\epsilon_D$, Lemma~\ref{lem:pins} with $\nu'$ gives the bounds below for these larger sets as well. Let $\pi_i$ be the law of the spins on $A_i$. We regard a function $f$ of the spins on
$A=\bigcup A_i$ as an element $\iota f$ of $\bigotimes_iL^2(\pi_i)\subset L^2(\pi)^{\otimes n}$, and let $H_i$ be the operator $H$ in the $i$th factor.

\begin{proposition}\label{prop:products}
\begin{enumerate}
\item $\big|\langle f,g\rangle-\langle\iota f,\iota g\rangle\big|\le n\epsilon_D\|f\|\|g\|$ for functions $f,g$ on $A$.
\item Let $J_D$ be the map $\iota^{-1}$ for the sets $A_i^{D/3}$, and $E=\bigotimes_iE_{A_i^{D/3}}$. Then $\|J_DE\|\le2$. For all $t\ge0$ and functions $f$ on $A$
      \[
       \big\|e^{-tH}f-J_D\,E\,e^{-t(H_1+\dots+H_n)}\iota f\big\|\le Cn\epsilon_D\|f\| .
      \]
\item For a cutoff $F$, $\big\|F(H)f-J_D\,E\,F(H_1+\dots+H_n)\iota f\big\|\le C_Fn\,p\,e^{-c\sqrt D}\|f\|$. If $F\in\mathcal G_B[a,b]$ with $B\ge1$, the bound is $Cn\,p\,B^3e^{-c\sqrt{D/B}}\|f\|$ with $C,c$ that depend on $a,b$ only.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Add the sets one after the other. Lemma~\ref{lem:pins} counts the patches of one of the two sets only. So the logarithm of the density of the spins on $A_i$ and on $\bigcup_{j<i}A_j$, relative to the product of the two laws, is at most $\frac12\epsilon_D$ in absolute value, whatever $i$ is. The density of $\pi$ on $A$ relative to $\bigotimes\pi_i$ is the
product of these $n$ densities. So its logarithm is at most $\frac12n\epsilon_D$, and it lies between $1-n\epsilon_D$ and $1+n\epsilon_D$. The same holds for the sets $A_i^{D/3}$.

(ii) Given the whole row at time $0$, the joint law of the spins on the sets $A_i$ at time $t$ has density $1+O(n\epsilon_D)$ relative to the product of its
marginals. This is the argument of (i) with the row pinned, for every $t$. The $i$th marginal, as a function of the row, may be replaced by its conditional mean given the row in
$A_i^{D/3}$, with a factor $1+O(\epsilon_D)$ in the density. The $n$ replacements together give a factor $1+O(n\epsilon_D)$. So $e^{-tH}f$ and the second function differ pointwise by at most $Cn\epsilon_D$ times the conditional mean of
$|f(\sigma_t)|$ given the row at time $0$. The norm of this mean is at most $\|f\|$.

(iii) Insert the polynomial of Lemma~\ref{lem:filter} with $l=1$ and $N=\lceil cD\rceil$, both for $H$ and for $H_1+\dots+H_n$. It is a sum $\sum_{k=1}^{N+1}c_ke^{-kE}$ with $\sum|c_k|\le C^N$, so (ii) gives an error $C^Nn\epsilon_D\|f\|$, which is small enough if $c$ is small. The remainder is at most $Ce^{-c\sqrt N}$ in the supremum norm on $[0,\infty)$, for every $n$, and $\|J_DE\|\le2$.
\end{proof}

All results of this section also hold for functions with values in a Hilbert space, with the same proofs.

\section{The limit theory and the boosts of a cluster}\label{sec:limit}

Conditional expectations on rows exist on the lattice only, and boosts exist in the limit theory only. We need both.
Balls and distances are taken in the maximum norm, as before. The Euclidean norm changes the constants only. A region $B$ of the plane stands for the lattice points $i/R$ in $B$.
We embed the limit theory in a larger space on which the lattice operators still act.

\subsection{A space for both}
Write $\mathcal K_R=L^2(\pi_R)$ for the bulk row law $\pi_R$ at scale $R$, with generator $H_R$. Fix a nonprincipal
ultrafilter on the integers $R$ and write $\lim_R$ for limits along it. Let $\mathcal K$ be the space of bounded sequences
$f=(f_R)$, $f_R\in\mathcal K_R$, modulo sequences with $\lim\|f_R\|=0$, with the scalar product $\lim\langle f_R,g_R\rangle$.
It is a Hilbert space. A bounded sequence of operators on the $\mathcal K_R$ acts on it. In particular:
\begin{itemize}
\item the conditional expectations give projections $E_B$ for every region $B$ of the plane, and the relations of Section~\ref{sec:local} hold for them,
\item the operators $e^{-tH_R}$, with $t$ rounded to the mesh, give a symmetric contraction semigroup $e^{-tH}$, $t\ge0$.
\end{itemize}
Since $\|(e^{-hH}-1)e^{-sH}\|\le h/(es)$, this semigroup is strongly continuous on $\mathcal K_0=\overline{\bigcup_{s>0}e^{-sH}\mathcal K}$, and there
$H$ is a self-adjoint operator. For $F\in C_0([0,\infty))$ the operators $F(H_R)$ give $F(H)$ on $\mathcal K_0$ and zero on its orthogonal complement. We write $F(H)$ for this operator on $\mathcal K$. A vector of bounded energy is an element of the range of such an $F(H)$ with compact support of $F$. It lies in $\mathcal K_0$.

A \emph{local functional} over a region $G$ is a bounded continuous function $\mathsf A$ of finitely many smears of the field with smooth compactly supported tests over $G$ at positive times.
Let $\mathsf A_R=\E[\mathsf A(X_R)\mid\text{row }0]$. By reflection positivity and \cite[Theorem~2.1]{Goel211}
\[
 \lim\langle\mathsf A_R,e^{-tH_R}\mathsf A'_R\rangle=\langle\mathsf A\Omega,e^{-tH}\mathsf A'\Omega\rangle .
\]
So $\mathsf A\Omega\mapsto(\mathsf A_R)$ embeds the Hilbert space $\cH$ of the limit theory isometrically in $\mathcal K_0$. Its image is invariant under
$e^{-tH}$, and $H$ restricts to the Hamiltonian of the limit theory. The same construction with $\pi_R^{\otimes n}$ gives a space $\mathcal K^{(n)}$ that contains $\cH^{\otimes n}$. It is larger than $\mathcal K^{\otimes n}$. A tensor product of lattice operators acts on $\mathcal K^{(n)}$ through the operators on
$L^2(\pi_R^{\otimes n})$, for example $E_{B_1}\otimes\dots\otimes E_{B_n}$. The boosts act on $\cH^{\otimes n}$ only. For $b\in\R^2$ choose lattice vectors that tend to $b$. The translations of the rows by these vectors give a unitary operator $U(b)$ on $\mathcal K$. On $\cH$ it is the translation of the limit theory, and for every $\eta>0$ it maps functions of the spins on $B$ to functions of the spins on the $\eta$-neighborhood of $B+b$.

The norm bounds of Section~\ref{sec:clusters} and of this section also hold in one factor of a product space, with the other factors as spectators. The proofs are the same, for functions with values in the $L^2$ space of the other factors. Where the values have to lie in $\cH$, the spectators are vectors of $\cH$ or are localized too, and then Lemma~\ref{lim:compact} is applied to all factors at once. Compactness is claimed only if every factor is localized. We use this without further mention.

\begin{lemma}[Localized states are states of the limit theory]\label{lim:compact}
Let $B$ be bounded and $s>0$. Then $e^{-sH}E_B$ is a Hilbert--Schmidt operator from $\mathcal K$ into $\cH$. For $f\in E_B\mathcal K$ there are
local functionals $\mathsf A_1,\mathsf A_2,\dots$ over the $\frac{s'}4$-neighborhood of $B$, $s'=\min(s,1)$, with tests at times in $(\frac s2,\frac{3s}2)$, such that
\[
 \|e^{-sH}f-\mathsf A_k\Omega\|\to0,\qquad \big(\E|\mathsf A_k|^2\big)^{1/2}\le\|f\| .
\]
The same holds for $(e^{-sH}E_{B_1})\otimes\dots\otimes(e^{-sH}E_{B_n})$ on $\mathcal K^{(n)}$, with values in $\cH^{\otimes n}$.
\end{lemma}
\begin{proof}
Let $f=(f_R)$ with functions $f_R$ of the spins on $B$. By stationarity $(e^{-sH_R}f_R)(i)$ is the conditional mean of $f_R(\text{row at time }s)$, given the row $i$ at time
$0$. Let $\mathcal N$ be the closed $\delta$-neighborhood of $B\times\{s\}$ for a small $\delta>0$. For large $R$ it contains the spins on $B$ at the time $s$ rounded to the mesh. Let $\mathfrak B$ be a finite union of small boxes that contains $\mathcal N$ in its interior and lies in the $\frac{s'}8$-neighborhood of $B\times\{s\}$, and complete $\mathfrak B$ and $\mathcal N$ to a geometry with $\mathcal C$ in the $\frac{s'}4$-neighborhood. Let $W$ be the reading of Lemma~\ref{lem:readings} for the tolerance
$\epsilon$. Let $\mathsf m_R=\E[f_R\mid W]$. By \eqref{eq:readings}, for all functions $g$ of the row at time $0$,
\[
 |\E[(f_R-\mathsf m_R)g]|\le\epsilon\,\E|f_R|\,\E|g|,\qquad\text{so}\qquad \|e^{-sH_R}f_R-\E[\mathsf m_R\mid\text{row }0]\|_\infty\le\epsilon\,\E|f_R| .
\]
So the difference of the two operators has a kernel, relative to $\pi_R$ and the law of the spins on $B$, that is bounded by $\epsilon$. These are probability measures. Hence its Hilbert--Schmidt norm is at most $\epsilon$. This passes to $\mathcal K$: finitely many orthonormal vectors of $\mathcal K$ have representatives that are orthonormal for almost all $R$ with respect to the ultrafilter. The operator
$f_R\mapsto\E[\mathsf m_R\mid\text{row }0]$ has finite rank, since $\mathsf m_R=\sum_xc_{R,x}\one\{W=x\}$ with $c_{R,x}=\E[f_R\mid W=x]$, $|c_{R,x}|\le\|f_R\|\,\Pp(W=x)^{-1/2}$. We delete values $x$ of probability zero. Every other value $x$ is a cell with positive Gaussian measure in the space of finitely many
box integrals plus noise. The box integrals have bounded second moments, so they lie in a fixed compact set with probability at least $\frac12$, and there the noise reaches the cell with probability at least $c_x>0$. So $\Pp(W=x)\ge c_x/2$ for all $R$. Integrate over the noise. This gives the function
$\mathsf A_R=\sum_xc_{R,x}\Pp(W=x\mid X_R)$, bounded and continuous in box integrals of the field, with $\E|\mathsf A_R|^2\le\|f_R\|^2$ by Jensen's inequality. Along the ultrafilter the
coefficients converge. The functions $\Pp(W=x\mid\cdot)$ are Lipschitz in the box integrals, and
replacing the indicator of a box by a smooth test changes the integral in $L^2$ by at most a constant times the $L^2$ distance of the tests, uniformly in $R$, by the bound for the row sums of the covariance in \cite[Section~2.1]{Goel211}. The integral of the step field against a smooth test differs from the smear $X_R$ by $O(1/R)$ in $L^2$ (see the proof of Proposition~\ref{one:prop:localtrace}). So we may use smooth tests, with an error that tends to zero in $L^2$, and multiply by a factor that tends to one to keep the bound of the second moment. This gives $\mathsf A_k$ for $\epsilon=1/k$, and shows that the range is in $\cH$ and the operator is a limit of finite rank operators in the
Hilbert--Schmidt norm. For several factors use Lemma~\ref{lem:readings} for independent copies. The functionals are now bounded continuous functions of smears of $n$ independent copies of the field. Such functions are limits in $L^2$ of sums of products, so their vectors lie in $\cH^{\otimes n}$.
\end{proof}

\subsection{A cluster is where its energy is}
Let $u$ be a unit vector in the plane and $K_u$ the generator of the boosts in the direction $u$, normalized by $i[H,K_u]=P_u$. For a point $z$ of the plane the self-adjoint operator $e^{-iz\cdot\mathbf P}K_ue^{iz\cdot\mathbf P}$ generates the boosts that fix $z$. On the smooth vectors of the representation of the Poincar\'e group it is equal to $K_u-z_uH$, and it is the closure of this restriction, because every element of the Lie algebra is essentially self-adjoint there. We denote it by $K_u-z_uH$.

\begin{proposition}[Boosts of localized vectors]\label{lim:centre}
There is $c>0$ with the following properties. For every ball $B$ of radius $r\ge1$ about $z$, every $0<s\le r$, every direction $u$ and all real $\alpha$ with $|\alpha|\le cs/r$
\[
 \big\|e^{\alpha(K_u-z_uH)}\,e^{-sH}E_B\big\|\le1 .
\]
For $n$ factors, balls $B_i$ of radius $r_i\ge1$ about $z_i$, $0<s\le\min r_i$ and angles $|\alpha_i|\le cs/r_i$ the vector $\exp\big(\sum_i\alpha_i(K_{i,u}-z_{i,u}H_i)\big)\,(e^{-sH}E_{B_1}\otimes\dots\otimes e^{-sH}E_{B_n})g$ has norm at most $\|g\|$, for every $g\in\mathcal K^{(n)}$. Here $K_{i,u},H_i$ act in the $i$th factor of $\cH^{\otimes n}$, and the exponential is defined by the joint functional calculus of the commuting self-adjoint operators $K_{i,u}-z_{i,u}H_i$.
The vectors stay localized: if $A\subset B$ is a union of tiles, $s\le1$ and $\varsigma\ge2$, then for the same real $\alpha$
\begin{equation}\label{eq:rotlocal}
 \big\|(1-E_{A^{\varsigma}})\,e^{\alpha(K_u-z_uH)}\,e^{-sH}E_A\big\|\le Cr^2e^{-\nu\varsigma/2} ,
\end{equation}
and the same holds in each of several factors.
\end{proposition}
\begin{proof}
Let $R_\alpha$ be the rotation of space-time about the point $z$ at time $0$ by the angle $\alpha$ in the plane spanned by the time direction and $u$. For a local functional $\mathsf A$ with tests over the ball of radius $r+1$ about $z$ and at times in
$(\frac s2,\frac{3s}2)$ and for $|\alpha|\le cs/r$ the rotated functional $R_\alpha\mathsf A$ still lives at times in $(\frac s4,2s)$. Let $\theta$ be the reflection of the Euclidean time, so that $\langle\mathsf A\Omega,\mathsf A'\Omega\rangle=\E[\overline{\theta\mathsf A}\,\mathsf A']$. The vector of $R_\alpha\mathsf A$ satisfies
\begin{equation}\label{eq:rotbound}
 \|(R_\alpha\mathsf A)\Omega\|^2=\E\big[\overline{\theta R_\alpha\mathsf A}\;R_\alpha\mathsf A\big]\le\E|\mathsf A|^2 ,
\end{equation}
since the Euclidean law is invariant under rotations and reflections. By the same invariance and $\theta R_\alpha=R_{-\alpha}\theta$,
\[
 \langle(R_\alpha\mathsf A)\Omega,\mathsf A'\Omega\rangle=\langle\mathsf A\Omega,(R_\alpha\mathsf A')\Omega\rangle ,
\]
as long as both sides are defined. It suffices to consider $\alpha\ge0$, since the reflection of the direction $u$ changes the sign of $K_u$. Put $\alpha_0=\frac\pi8$ and let $c<\alpha_0$. So $|\alpha|\le cs/r<\alpha_0$. For $0\le\alpha\le\alpha_0$ let $\mathcal D_\alpha$ be the span of the $\mathsf A\Omega$ for which all $R_{\alpha'}\mathsf A$, $0\le\alpha'\le\alpha$, live at positive times. The map $\mathsf A\Omega\mapsto(R_\alpha\mathsf A)\Omega$ is well defined on $\mathcal D_\alpha$:
if $\mathsf A\Omega=0$, then $(R_\alpha\mathsf A)\Omega$ is orthogonal to $\mathcal D_\alpha$, and $\mathcal D_\alpha$ is dense. Indeed it contains the vectors of all functionals
with tests in the open cone $\{\tau>|x-z|\}$. Let $\psi$ be orthogonal to these, and let $\mathsf A$ be any local functional. Its tests have compact support, so for large $t$ their translates by the time $t$ lie in the cone, and $\langle\psi,e^{-tH}\mathsf A\Omega\rangle=0$. This function of $t$ is analytic for $t>0$ and continuous at $0$. So $\langle\psi,\mathsf A\Omega\rangle=0$ for all $\mathsf A$, and $\psi=0$. So we have dense domains $\mathcal D_\alpha$, decreasing in $\alpha$, and symmetric operators $S_\alpha$ on $\mathcal D_\alpha$ with $S_0=1$, $S_\beta\mathcal D_\alpha\subset\mathcal D_{\alpha-\beta}$ and $S_{\alpha-\beta}S_\beta=S_\alpha$ on $\mathcal D_\alpha$ for $\beta\le\alpha$. The functions $\alpha\mapsto S_\alpha\psi$ are continuous, because the law of the field is invariant and
rotations are continuous on tests. This is a symmetric local semigroup in the sense of \cite{KleinLandau}. So there is a unique self-adjoint operator $K$ with $\mathcal D_\alpha\subset\mathcal D(e^{\alpha K})$ and $S_\alpha=e^{\alpha K}$ on $\mathcal D_\alpha$. For $z=0$ this gives $K=K_u$, if the orientation of the rotation $R_\alpha$ in the plane of $t$ and $u$ is chosen to match $i[H,K_u]=P_u$. Indeed let $\mathsf P$ be a product of smears with smooth tests of compact support at ordered positive times. By the reconstruction theorem \cite[Section~5.1]{Goel211} and the proof of Lemma~\ref{one:lem:span} the vectors $\mathsf P\Omega$ span a dense subspace, they are in the domain of $K_u$, and $K_u\mathsf P\Omega$ is the derivative of $(R_\alpha\mathsf P)\Omega$ at $\alpha=0$. For small $\alpha\ge0$, depending on $\mathsf P$, the times of $R_\alpha\mathsf P$ are still positive and ordered. So $\psi(\alpha)=(R_\alpha\mathsf P)\Omega$ solves $\psi'=K_u\psi$, and $\psi(\alpha)=e^{\alpha K_u}\mathsf P\Omega$. On the other hand all moments of the smears are finite, so $\mathsf P$ is the limit in $L^2$ of bounded continuous functions $\mathsf P_n$ of the same smears. By \eqref{eq:rotbound} $e^{\alpha K}\mathsf P_n\Omega=(R_\alpha\mathsf P_n)\Omega\to\psi(\alpha)$, and $e^{\alpha K}$ is closed. So $e^{\alpha K}\mathsf P\Omega=e^{\alpha K_u}\mathsf P\Omega$ for small $\alpha\ge0$. Both sides are analytic in a strip $0<\operatorname{Re}\alpha<\alpha_{\mathsf P}$ and continuous on its closure. Hence $e^{i\beta K}\mathsf P\Omega=e^{i\beta K_u}\mathsf P\Omega$ for all $\beta\in\R$, and $K=K_u$. A translation of the plane conjugates the rotations about $(0,0)$ to those about $(0,z)$. So for other $z$ we get the conjugate operator $K_u-z_uH$. We write $K_u$ for $K_u-z_uH$ in the rest of the proof. Hence $\mathsf A\Omega$ is in the domain of $e^{\alpha K_u}$, with $\|e^{\alpha K_u}\mathsf A\Omega\|^2\le\E|\mathsf A|^2$.
For $f\in E_B\mathcal K$ take the functionals $\mathsf A_k$ of Lemma~\ref{lim:compact}. The vectors $\mathsf A_k\Omega$ converge to $e^{-sH}f$, and the $e^{\alpha K_u}\mathsf A_k\Omega$ are bounded by $\|f\|$. A subsequence of them converges weakly. The graph of the closed operator
$e^{\alpha K_u}$ is weakly closed, so $e^{-sH}f$ is in its domain, and the bound follows.

For $n$ factors take functionals of $n$ independent copies of the field and rotate each copy by its own angle. The joint law is invariant, so \eqref{eq:rotbound} holds. For sums of products the rotated vector is the image under $\exp(\sum_i\alpha_iK_{i,u})$. This operator is self-adjoint, hence closed, so the same is true for limits in $L^2$. The rest is unchanged.

For \eqref{eq:rotlocal} let $f\in E_A\mathcal K$. If $\varsigma\le d_0+1$, the bound holds for large $C$ by the first claim. Let $\varsigma>d_0+1$. The tests of $\mathsf A_k$ lie over $A^{1/4}$ at times below $2$. The rotation by $\alpha$ about $z$ moves these points by at most $C\,|\alpha|\,(r+1)\le\frac12$ if $c$ is small. So $R_\alpha\mathsf A_k$ has its tests over $A^1$ at positive times. By Lemma~\ref{lem:pins}, with the spins in $A^\varsigma$ at time $0$ as pins, $\|(1-E_{A^\varsigma})(R_\alpha\mathsf A_k)\Omega\|\le Cr^2e^{-\nu(\varsigma-1)}\|f\|$. The vectors
$(R_\alpha\mathsf A_k)\Omega=e^{\alpha K_u}\mathsf A_k\Omega$ converge weakly to $e^{\alpha K_u}e^{-sH}f$ along a subsequence, and the bound passes to the weak limit.
\end{proof}

By the spectral theorem the proposition says that $K_u-z_uH$ has exponential tails on the scale $r/s$ in these states, for every direction $u$. We never use a position operator. All that follows is expressed by $H$, $P$ and $K$, which are additive.

\subsection{Products}
Let $B,B'$ be regions of diameter at most $r$, $r\ge1$, at distance $d\ge d_1=3d_0+12$ with $\epsilon=Cr^2e^{-\nu d/4}\le\frac12$, and let $B_+,B'_+$ be their $\frac d3$-neighborhoods. They have at most $C(r+d)^2$ patches and distance at least $d/3$. By Lemma~\ref{lem:pins} the joint law of the spins on $B_+$ and on $B'_+$ has a density between $1-\epsilon$ and
$1+\epsilon$ with respect to the product of the two laws. So a function of the spins on $B_+\cup B'_+$ may be read as a function on the product space. This defines a bounded linear map
\[
 \mathcal J:\;\mathcal K^{(2)}\to\mathcal K,\qquad \mathcal J=\mathcal J\,(E_{B_+}\otimes E_{B'_+}),
\]
which is on the range of $E_{B_+}\otimes E_{B'_+}$ a bijection onto the functions of the spins on $B_+\cup B'_+$ and satisfies there $(1-\epsilon)\|g\|^2\le\|\mathcal Jg\|^2\le(1+\epsilon)\|g\|^2$.

\begin{proposition}[Boosts act on clusters separately]\label{lim:additive}
There are $C,c>0$ with the following property. Let $0<s\le1$, $d\ge d_1$, and let both regions lie in the ball of radius $\varrho\ge1$ about $z$. Put $K=K_u-z_uH$ and $a=cs/\varrho$, and let $K_\otimes$ be the closure of $K\otimes1+1\otimes K$ on $\cH\otimes\cH$. For complex $\zeta$ with $|\operatorname{Re}\zeta|\le a$, $|\operatorname{Im}\zeta|\le a$ and all $g=(E_B\otimes E_{B'})g\in\mathcal K^{(2)}$
\[
 \big\|e^{\zeta K}e^{-sH}\mathcal Jg-\mathcal J\,e^{\zeta K_\otimes}\big(e^{-sH}\otimes e^{-sH}\big)g\big\|\le C\,\epsilon^{c}\,\|g\| .
\]
\end{proposition}
\begin{proof}
\emph{Real $\zeta=\alpha$.} By Lemma~\ref{lim:compact}, applied to both factors at once, $(e^{-sH}\otimes e^{-sH})g$ is a limit of vectors $\mathsf A\,(\Omega\otimes\Omega)$, where $\mathsf A(X,X')$ is a bounded continuous function of smears of two independent copies of the field, over the $\frac s4$-neighborhoods of $B$ and $B'$, at times in
$(\frac s2,\frac{3s}2)$, and $\E|\mathsf A|^2\le\|g\|^2$. Let $\mathsf A^{\rm d}(X)=\mathsf A(X,X)$, and let $R_\alpha$ rotate both arguments about the point $z$ at time $0$. Then $R_\alpha(\mathsf A^{\rm d})=(R_\alpha\mathsf A)^{\rm d}$. We claim for all $|\alpha|\le a$
\begin{equation}\label{eq:diag}
 \big\|(R_\alpha\mathsf A)^{\rm d}\Omega-\mathcal J\,(R_\alpha\mathsf A)(\Omega\otimes\Omega)\big\|\le C\epsilon\,\|g\| .
\end{equation}
Both vectors are functions of a row $i$ at time $0$. The first one is the conditional mean of $\mathsf A(R_\alpha X,R_\alpha X)$ given the row $i$. The second one is the mean of $\mathsf A$ over two independent copies, the first one conditioned on the row in $B_+$ and the second one on the row in $B'_+$, both
rows taken from $i$. The rotated smears live over the neighborhoods of $B$ and $B'$ of width one, at positive times. By Lemma~\ref{lem:pins}, with the whole row at time $0$ pinned, the smears near $B$ and near $B'$ are independent up to a density $1+O(\epsilon)$. The law of those near $B$, given the row, has a density
$1+O(\epsilon)$ with respect to their law given the row in $B_+$, and the same for $B'$. These are three applications of Lemma~\ref{lem:pins}. In the first one $U$ and $V$ are the neighborhoods of width one of $B$ and $B'$ at positive times and the row is pinned. In the other two $U$ is one of these neighborhoods, $V$ is the row outside $B_+$ or $B'_+$, and the row inside is pinned. There are at most $Cr^2$ patches, and the distances are at least $d/3-2$. So the two functions differ at $i$ by at most $C\epsilon$ times the conditional mean of $|\mathsf A(R_\alpha X,R_\alpha X)|$. The square of its norm is at most $\E|\mathsf A^{\rm d}|^2\le(1+\epsilon)\E|\mathsf A|^2$. This proves
\eqref{eq:diag}.

It remains to replace $\mathsf A^{\rm d}\Omega$ by $e^{-sH}\mathcal Jg$. Closeness of the vectors is not enough, because $e^{\alpha K}$ is unbounded. We compare functionals. Use Lemma~\ref{lim:compact} also for the function $\mathcal Jg$ on the region $B\cup B'$, with a union of boxes that has one part
near $B$ and one part near $B'$. This is a geometry for one field, and its two parts are geometries for two independent copies, with the same collar. By Lemma~\ref{lem:readings} there is, for every tolerance, a reading that can be used for $\mathcal Jg$ under one field and also for $g$ under two independent copies, and it is a pair $(W,W')$ of readings of the two parts. The coefficients are the means of $\mathcal Jg$ given $(W,W')=(x,x')$ under one field, and those of $g$ under two independent copies. By Lemma~\ref{lem:pins} the joint law $\mathbb P$ of the spins on $B\cup B'$ and of the
readings under one field has a density $\mathsf w=1+O(\epsilon)$ with respect to the law $\mathbb Q$ under two copies. So the two coefficients differ by
\[
 \big|\E_{\mathbb P}[g\mid W,W']-\E_{\mathbb Q}[g\mid W,W']\big|\le C\epsilon\,\E_{\mathbb Q}[|g|\mid W,W'],
\]
also at values of small probability. By Jensen's inequality the two functionals $\mathsf A_1$ and $\mathsf A^{\rm d}$ satisfy $\E|\mathsf A_1-\mathsf A^{\rm d}|^2\le C\epsilon^2\|g\|^2$, uniformly in the partition. By \eqref{eq:rotbound} the same bound holds for the vectors after the rotation. Now $\mathsf A_1\Omega$ converges to $e^{-sH}\mathcal Jg$ when the
tolerance tends to zero, and $\mathsf A(\Omega\otimes\Omega)$ to $(e^{-sH}\otimes e^{-sH})g$. The claim for real $\alpha$ follows as in Proposition~\ref{lim:centre}, since the graphs of $e^{\alpha K}$ and $e^{\alpha K_\otimes}$ are weakly closed and $\mathcal J$ is bounded.

\emph{The strip.} Both sides are analytic for $|\operatorname{Re}\zeta|<a$, by Proposition~\ref{lim:centre} for one factor and for two factors with equal angles, by the spectral theorem for $K$ and $K_\otimes$, and since $\mathcal J$ is bounded. Indeed $(e^{-sH}\otimes e^{-sH})g$ lies in $\cH\otimes\cH$ by Lemma~\ref{lim:compact}. The difference is bounded by $C\|g\|$ in the strip and by $C\epsilon\|g\|$ on the real segment. By the two constants theorem it is at most
$C\epsilon^c\|g\|$ for $|\operatorname{Im}\zeta|\le a$ and $|\operatorname{Re}\zeta|\le a/2$. Change $a$ by a factor two.
\end{proof}

Cauchy's formula on a disc of radius $a/2$ now also bounds derivatives: $\|(K^ke^{-sH}\mathcal J-\mathcal JK_\otimes^k(e^{-sH}\otimes e^{-sH}))g\|\le C_k(\varrho/s)^k\epsilon^c\|g\|$. For $n$ regions with mutual distances at least $d$ the same statements hold with the same proof, with $n$ parts instead of two. Lemma~\ref{lem:pins} is then applied at most $Cn$ times, and each application changes the logarithm of a density by at most $C\epsilon$. So for $n\epsilon\le1$ the densities are $1+O(n\epsilon)$, and $\epsilon$ is replaced by $n\epsilon$ in all bounds.
For the momentum use $\|e^{b\cdot P}e^{-sH}\|\le1$ for real $b$ of Euclidean length at most $s$, which follows from $|P|\le H$. Real translations by at most $d/6$ act on functionals geometrically and keep the supports at distance at least $\frac d6-\frac14$ from the complements of $B_+$ and $B'_+$. (We may assume that this is at least $d_0$. Otherwise the claim is trivial.) So the same argument, applied in the two coordinates one after the other, gives the bound for $e^{i\zeta\cdot P}$ with $|\operatorname{Re}\zeta|\le d/12$, and $\operatorname{Im}\zeta$ of Euclidean length at most $s/2$. For the angular momentum we need only real rotations. They act geometrically, so they factorize with an error $C\epsilon^c$ as
long as the rotated regions stay in the $\frac d{12}$-neighborhoods of $B$ and $B'$, for example for angles up to $c\,d/\varrho$ about a point of the ball. In this sense $H$, $P$ and $K$ are sums over the clusters, up to errors that are exponentially small in the distance $d$ and polynomial in $\varrho$ and $1/s$.

\subsection{Localization at all times}
\begin{proposition}[Localization at all times]\label{lim:loc}
There are $C,c>0$ such that for all $s>0$, $\rho\ge1$, $r\ge\rho+C\log(1+\rho)+C$, $t\in\R$, all points $z$ and all $f\in E_{B(z,\rho)}\mathcal K$
\[
 \big\|(1-E_{B(z,r)})\,e^{-itH}e^{-sH}f\big\|\le \exp\Big(-c\,\frac{s\,(r-\rho)}{s+|t|}\Big)\,\|f\| .
\]
In particular, for fixed $s$, $|t|\ge1$ and $r-\rho\ge\frac12|t|^{1+\delta}$ the left side is at most $e^{-c'|t|^\delta}\|f\|$ if $|t|^{1+\delta}\ge C'\log(1+\rho)$.
\end{proposition}
\begin{proof}
Let $z=0$, $\|f\|=1$, $t\ge0$ and $h(\zeta)=(1-E_{B(0,r)})e^{-(\zeta+s/2)H}f$ for $\operatorname{Re}\zeta\ge0$. It is analytic in the open half plane, continuous up to the boundary and bounded by one. For real $\zeta\ge0$ the vector is the difference of two
conditional means of a function of the spins on $B(0,\rho)$ at time $\zeta+s/2$: given the whole row at time $0$, and given its part in $B(0,r)$. The distance to the rest of the row is at least $r-\rho$ for every $\zeta$. By Lemma~\ref{lem:pins}, with the spins in $B(0,r)$ as pins, and Jensen's inequality for the conditional mean, $\|h(\zeta)\|\le C\rho^2e^{-\nu(r-\rho)}\le e^{-\nu(r-\rho)/2}$, if $C$ in the
condition on $r$ is large. So the subharmonic function $\log\|h\|$ is at most $-\frac\nu2(r-\rho)$ on the positive real axis and at most $0$ on the positive imaginary axis. Seen from $\zeta=\frac s2+it$ in the quarter plane between them, the positive real axis has harmonic measure
$\frac2\pi\arctan\frac s{2t}\ge\frac{cs}{s+t}$. This is the claim. For $t<0$ use the other quarter plane.
\end{proof}

\section{Asymptotic velocities and completeness}\label{sec:vel}

A state of bounded energy looks at a late time $t$ like a few clusters in a region of size $t$. We
build a calculus for functions of the energies, momenta and centres of energy of these clusters.
Two observations keep it short. First, the time evolution acts linearly on the Lie algebra of the
Poincar\'e group, so the derivative along the flow has no error term. Second, we only use functions that do not
distinguish between two close clusters and their union. Then different ways to cut the plane into
pieces give the same operator, and no cutoff is ever differentiated.

\subsection{Conventions}\label{vel:conv}
We work in the space $\mathcal K\supset\cH$ of Section~\ref{sec:limit}, and in $\mathcal K^{(k)}\supset\cH^{\otimes k}$. Fix an energy bound $y\ge m$ (for $y<m$ there is only the vacuum) and
$\delta\in(0,\frac1{1000}]$, small enough depending on $y/m$. We need the results up to Lemma~\ref{vel:op}(ii) also for $4\delta$ in place of $\delta$, and $\delta$ is so small that they hold for both. Constants $C,c>0$ depend on $y$ and $\delta$ and may change from line to line, a finite number of times. The time $t$ is a large integer, and $B_t$ is the ball of radius $t^{1+\delta}$ about $0$. A
number is \emph{exponentially small} if it is at most $Ce^{-ct^{1/20}}$, and \emph{negligible} if it is at most $C_Nt^{-N}$ for every $N$.
A region is a union of unit cubes of the plane inside $10B_t$, and $A^s$ is the $s$-neighborhood of $A$.
All vectors below are orthogonal to the vacuum unless we say otherwise, and all operators may act on vectors with values in a further Hilbert space.

A \emph{state on $A$} is a vector $v\in\cH$, $\|v\|\le1$, with energies at most $6y$, such that $(1-E_A)v$ is exponentially small. We call $v$ a state on $A$ of \emph{size} $q>0$ if $v/q$ is a state on $A$. So the size is at least the norm, and the tails are small compared with the size. A small part of a vector may have a size that is much larger than its norm. All maps below are linear. So every estimate for states holds for states of size $q$ too,
if the error terms are multiplied by $q$. States on a product of regions are defined in the same way, with the projection $E_{A_1}\otimes\dots\otimes E_{A_k}$ and the total energy. So they are orthogonal to $\Omega\otimes\dots\otimes\Omega$, but a single factor may be in the vacuum.

\emph{Occupied factors.} We call a vector of $\cH^{\otimes k}$ \emph{occupied} if it is orthogonal to the vacuum in \emph{every} factor. The projection to the vacuum of one factor commutes with conditional expectations, with the energies and with the Poincar\'e group in each factor. So a state $x$ on a product is the orthogonal sum of its \emph{parts} $x_S$, where $S$ is the set of the factors that are not in the vacuum: $x_S$ is $\Omega$ in the factors outside of $S$ and occupied in the factors of $S$. Each of these has an energy of at least $m$, so $|S|\le n_0=\lfloor6y/m\rfloor$.
If $x$ has the size $q$, its parts are states of sizes $q_S$ with $\sum_Sq_S^2\le2q^2$. Indeed let $\bar E=E_{A_1}\otimes\dots\otimes E_{A_k}$ and $\|(1-\bar E)x\|\le\varepsilon'q$ with an exponentially small $\varepsilon'$. Then $\sum_S\|(1-\bar E)x_S\|^2\le\varepsilon'^2q^2$, and we take $q_S^2=\|x_S\|^2+\varepsilon'^{-1}\|(1-\bar E)x_S\|^2$. So if a map acts on each part separately with orthogonal images, the errors are squared and summed, and their number does not matter.

The maps that we construct take states to states on slightly larger regions, of a size that is larger by a constant factor at most (Lemma~\ref{vel:motion} and Proposition~\ref{vel:calc}(iv)). Their tails are again exponentially small. A negligible vector need not have such tails. If a state is replaced by another vector and the difference is negligible, we apply only bounded operators to the difference, and never \eqref{vel:smooth} below.

We need some room in the energy. Fix a small $c_0>0$. For $m\le E\le6y$ let $\varphi_E$ be a Gevrey cutoff with support in $(0,(1+c_0)E)$ that is one on $[m,E]$, with constants that do not depend on $E$. A small motion (defined below) maps energies at most $E$ to energies at most $(1+Ct^{2\delta-1})E$, and
we cut vectors in the plane by operators $\varphi_E(H)Q$, where $Q$ is a conditional expectation. This raises the bound $E$ by the factor $1+c_0$. We start with energies at most $\frac{19}4y$. In each statement below the number of these steps is bounded by an absolute constant, apart from compositions of small motions of total size $Ct^{2\delta-1}$. So for small $c_0$ all states to which we apply the lemmas and propositions of this section have energies at most $4.9\,y$, and the states that occur in the proofs have energies at most $5y$. This hypothesis belongs to every statement below about a given state, and we do not mention it again. Let $\varphi$ be a Gevrey cutoff with support in $(0,8y)$ that is one on $[m,6y]$.
For an integer $1\le s\le t^{1/60}$ write
\begin{equation}\label{vel:smooth}
 v=e^{-sH}w,\qquad w=\varphi(H)e^{sH}v,\qquad\|w\|\le e^{Cs}.
\end{equation}
We have $w=(\varphi(H)e^H)^sv$. Apply Lemma~\ref{lem:ql} $s$ times to the function $\varphi(E)e^E$, each time with the distance $d/s$. So the part of $w$ outside $A^{d}$ is at most $t^Ce^{Cs}(e^{-ct^{1/20}}+e^{-c\sqrt{d/s}})$. For $d\ge t^{1/5}$ this is again exponentially small, and we may take $w=E_{A^d}w$.

We use the results of Sections~\ref{sec:clusters} and~\ref{sec:limit} in a slightly larger range. First, the number $k$ of regions with mutual distances $d$ may be as large as a power of $t$, for example the number of tiles of a grid. Propositions~\ref{prop:products} and~\ref{lim:additive} hold for every $k$, with errors that grow at most like a power of $k$, and this does
not matter, since $d$ is at least a positive power of $t$. Second, we apply the results in one factor of $\mathcal K^{(k)}$, with the other factors as spectators. The proofs are the same, for functions with values in the product of the other factors. If a cutoff $\varphi_E(H)$ in the active factor occurs, we apply it to the part in which this factor is not in the vacuum. The other part does not change.

The raw product map $\mathcal J^0$ of Section~\ref{sec:limit} takes values in $\mathcal K$. In this section we write $\mathcal J=\varphi_E(H)\mathcal J^0$, where $E$ is a bound for the total energy of the vectors to which it is applied. On localized vectors its values lie in $\cH$ by Lemma~\ref{lim:compact}, since $\varphi_E(H)=\varphi_E(H)e^{H/2}e^{-H/2}$, and they have energies at most $(1+c_0)E$. We apply $\mathcal J$ only to vectors $x$ on separated regions whose total energy is at most $E$, up to an exponentially small error. For these
$\mathcal Jx=\mathcal J^0\varphi_E(H_\otimes)x=\mathcal J^0x$ up to such errors, by Proposition~\ref{prop:products}(iii), where $H_\otimes$ is the sum of the energies of the factors. So $\mathcal J$ is almost isometric on them, and it does not matter which bound $E$ we take. As operators on the whole space the maps $\mathcal J$ have norm at most two.

\emph{Associativity.} Raw product maps begin with projections, so they are not associative on the whole space. But let $x$ be a function of the spins in regions $A_{ij}$ on which all these projections act as one. We may first read $x$ for every $i$ as a function of the spins in $\bigcup_jA_{ij}$, and then read the result as a function of the spins in the union of all regions, or do this in one step. The result is the \emph{same} function. Now let $x$ be a state on the product of the $A_{ij}$, with distances as above. In both ways the projections and the energy cutoffs change only exponentially small parts relative to the size,
by Proposition~\ref{prop:products}(iii), and all maps have norm at most two. So \emph{on states} our product maps are associative up to exponentially small errors. On a vector that is negligibly close to a state they are associative up to negligible errors. Here a factor in the vacuum is a constant function, and we leave it out. So we regroup each part $x_S$ by itself, and a group all of whose factors are in the vacuum does not occur in the first step. (The map $\mathcal J$ of such a group would give zero and not the vacuum, since $\varphi_E(0)=0$.)

The group $\mathcal G$ is the Poincar\'e group in $2+1$ dimensions, $U$ its representation on $\cH$, with generators $H$, $P$, $K$ and the angular momentum $\mathsf L$. We use the rescaled generators
\[
 \Lambda=(H,P,K/t,\mathsf L/t),\qquad i[H,K]=P,\qquad i[H,P]=0 .
\]
Their brackets are $1/t$ times the brackets of $(H,P,K,\mathsf L)$. For $\xi\in\R^6$ let $\exp_t\xi\in\mathcal G$ be the element with $U(\exp_t\xi)=e^{i\xi\cdot\Lambda}$. For $|\xi|\le t^{2\delta}$ we call it a
\emph{small motion}. It moves the points of $10B_t$ by at most $Ct^{4\delta}$.

\subsection{Small motions of clusters}

\begin{lemma}\label{vel:motion}
Let $v$ be a state on $A$ with energies at most $E\le5y$ and $g$ a small motion.
\begin{enumerate}
\item $U(g)v$ is a state on $A^{t^{1/4}}$ with energies at most $(1+Ct^{2\delta-1})E$.
\item Let $A=A_1\cup\dots\cup A_k$ with mutual distances at least $t^{1/3}$, and let $\mathcal J$ be the product map for these regions. There is a state $x\in\cH^{\otimes k}$ on $A_1\times\dots\times A_k$, in general not an occupied one, with total energies at most $(1+c_0)E$ such that $v-\mathcal J^0x$ and $v-\mathcal Jx$ are exponentially small. Up to an exponentially small error it is the only state on these regions with total energies at most $6y$ for which $v-\mathcal J^0x$ is exponentially small. (For $\mathcal J$ this would be false, because $\varphi_E(H)$ vanishes on high energies.) Moreover
$U(g)v-\mathcal JU(g)^{\otimes k}x$ is exponentially small. We write $x=\iota v$.
\end{enumerate}
\end{lemma}
\begin{proof}
A small motion is the product of a translation in space and time, a rotation of the plane, and a boost of rapidity $\beta\le Ct^{2\delta-1}$. It suffices to treat each factor. In this proof $\mathcal J$ stands for the raw product map. At the end apply $\varphi_{E'}(H)$, where $E'$ is a bound for the energies of $v$ and $U(g)v$. This does not change these two vectors.

\emph{Translations in space and rotations.} They act on local functionals geometrically. Write $v=e^{-H}w$ as in \eqref{vel:smooth} and use Lemma~\ref{lim:compact}. A functional over $A^{d+1}$ is mapped to one over the moved
region, and by Lemma~\ref{lem:pins}, with the row at time $0$ pinned, its vector lies in the range of $E_{A^{2d+Ct^{4\delta}}}$ up to an exponentially small error. The same functional gives (ii), as in the proof of \eqref{eq:diag}.

\emph{Translations in time, $|\tau|\le t^{4\delta}$.} Let $d=\frac18t^{1/4}$ and $w=E_{A^d}w$. The functions
\[
 \zeta\mapsto(1-E_{A^{4d}})e^{-\zeta H}w,\qquad \zeta\mapsto e^{-\zeta H}\mathcal Jx'-\mathcal Je^{-\zeta(H_1+\dots+H_k)}x'
\]
with $x'=E_{A_1^d}\otimes\dots\otimes E_{A_k^d}x'$ are bounded and analytic for $\operatorname{Re}\zeta>0$. For real $\zeta\in[0,d]$ they are at most $Ct^Ce^{-cd}$, by Lemma~\ref{lem:ql} and Proposition~\ref{prop:products}(ii). Seen from $\zeta=1+i\tau$ the segment $[0,d]$ has
harmonic measure at least $c/(1+|\tau|)$. (For $\tau<0$ use the lower quarter plane.) So the functions are at most $Ce^{-cdt^{-4\delta}}$ there.

\emph{Boosts.} Let $a=c\,t^{-1-\delta}$ be the angle of Propositions~\ref{lim:centre} and \ref{lim:additive} for $s=1$ and the ball $10B_t$ about $0$. We compose at most $n=Ct^{3\delta}$ boosts of rapidity $a$ in the direction $u$. Put $d=t^{1/4-4\delta}$ and $v_j=e^{ijaK_u}v$, and suppose
$\|(1-E_{A_j})v_j\|\le\eta_j$. By \eqref{vel:smooth} with $s=1$ we have $v_j=e^{-H}w_j$ with $\|w_j-E_{A_j^d}w_j\|\le C\eta_j+Ce^{-c\sqrt d}$. Let $w'=E_{A_j^d}w_j$. The function $h(\zeta)=(1-E_{A_j^{3d}})e^{\zeta K_u}e^{-H}w'$ is analytic for $|\operatorname{Re}\zeta|<a$, and it is
bounded by $\|w'\|$ by Proposition~\ref{lim:centre}. For real $\zeta$ the vector $e^{\zeta K_u}e^{-H}w'$ is the vector of a functional over $A_j^{d+2}$ at positive times, with second moment at most $\|w'\|^2$. So by Lemma~\ref{lem:pins} $\|h\|\le Ct^Ce^{-cd}$ on the real segment. By the two constants theorem $\|h(ia)\|\le Ct^{C}e^{-cd}$. Hence with
$A_{j+1}=A_j^{3d}$
\[
 \eta_{j+1}\le C\eta_j+Ce^{-c\sqrt d}.
\]
After $n$ steps the error is at most $C^{n}(\eta_0+Ce^{-c\sqrt d})$. Since $\eta_0\le Ce^{-ct^{1/20}}$, $\sqrt d\ge t^{1/10}$ and $n\le Ct^{3\delta}$ with $3\delta<\frac1{20}$, it is exponentially small. This proves (i), since $3nd\le t^{1/4}$. For (ii) let $x_j=e^{ija(K_u\otimes1+\dots)}x$. By (i), applied in each factor, $x_j$ is a
state on slightly larger regions. Write $x_j=e^{-(H_1+\dots+H_k)}x_j'$ with $x'_j$ on slightly larger regions. If $v_j-\mathcal Jx_j$ has norm $\eta'_j$, then Proposition~\ref{lim:additive} at $\zeta=0$ and at $\zeta=ia$ gives $\eta'_{j+1}\le\eta_j'+(\text{exponentially small})$, because $e^{iaK_u}$ is unitary.

\emph{The vector $x$.} Write $v=e^{-H}w$ with $w=E_{A^d}w$ as above. The function $w$ of the spins on the $A_i^d$ is $\mathcal Jw_\otimes$ for a vector $w_\otimes$ on the product. Put $x=\varphi_E(H_\otimes)e^{-H_\otimes}w_\otimes$, where $H_\otimes=H_1+\dots+H_k$. By Lemma~\ref{lim:compact} $e^{-H_\otimes}w_\otimes$
is in $\cH^{\otimes k}$, and so is $x$. By Proposition~\ref{prop:products}(ii) and (iii) $\mathcal J^0x=\varphi_E(H)\mathcal J^0e^{-H_\otimes}w_\otimes=\varphi_E(H)e^{-H}w=v$ up to exponentially small errors, and the same holds for $\mathcal Jx=\varphi_E(H)\mathcal J^0x$. Expand $\varphi_E(H_\otimes)e^{-H_\otimes}$ by Lemma~\ref{lem:filter} into powers of $e^{-H_\otimes}=e^{-H_1}\otimes\dots\otimes e^{-H_k}$ and apply Lemma~\ref{lem:ql} in each factor. So $x$ lives on the $A_i^{2d}$. It lives on the $A_i$ themselves: by Lemma~\ref{lem:pins} $E_A\mathcal J^0x=\mathcal J^0(E_{A_1}\otimes\dots\otimes E_{A_k})x$ up to an exponentially small error, $(1-E_A)v$ is exponentially small, and $\mathcal J^0$ is almost isometric on states on slightly larger regions. So $\|x\|\le1$ after a division by a fixed number that does not depend on $v$ and is exponentially close to one. The uniqueness holds for the same reason. Let $\psi$ be a cutoff that is one on $[m,E]$ and zero above $(1+c)E$. Then $\mathcal J^0\psi(H_\otimes)x=\psi(H)\mathcal J^0x=\mathcal J^0x$ up to exponentially small errors. So $(1-\psi(H_\otimes))x$ is exponentially small, for every fixed $c>0$, and $x$ belongs to the class on which we use $\mathcal J$.
\end{proof}

\begin{lemma}[A cluster is where its energy is]\label{vel:centre}
There is $C_1$ such that for every state $v$ on a region $A$ in the ball of radius $\varrho$ about $z$, $t^{2/5}\le\varrho\le10t^{1+\delta}$, and every direction $u$ the vector $\one\{|K_u-z_uH|\ge C_1\varrho\}v$ is negligible.
\end{lemma}
\begin{proof}
Let $s$ be the integer part of $t^{1/60}$ in \eqref{vel:smooth}. Up to an exponentially small error $v$ is $v'=e^{-sH}w$, where $w=E_{B'}w$ for the ball $B'$ of radius $2\varrho$ about $z$, and $\|w\|\le e^{Cs}$. By Proposition~\ref{lim:centre}
$\|e^{\pm\alpha(K_u-z_uH)}v'\|\le e^{Cs}$ for $\alpha=cs/\varrho$. So $\|\one\{|K_u-z_uH|\ge C_1\varrho\}v'\|\le2e^{-cC_1s+Cs}\le2e^{-s}$, if $C_1$ is large. The spectral projection is bounded, so the error $v-v'$ contributes an exponentially small amount.
\end{proof}

\subsection{Grids}\label{vel:grids}
Let $t^{2/5}\le\ell\le t$. A \emph{grid} $G$ of side $\ell$ cuts the plane into squares of side $\ell$. Its \emph{tiles} are the finitely many squares that meet $7B_t$. They lie in $10B_t$, and all states that we cut with grids live in $6B_t$. So the other squares do not occur, and all products over tiles are finite. The collar $\operatorname{Col}(G)$ is the set of points at distance at most $t^{7/20}$ from its lines, and $Q_G$ is the conditional expectation on the spins outside the
collar. A state $v$ is \emph{good} for $G$ if it is a state on the set of the points of the tiles that have a distance of more than $\frac12t^{7/20}$ from the lines of $G$. Then $v=\mathcal J_Gx$ up to an exponentially small error, where $x=\iota_Gv$ is a state on the product of the tiles. We let $\mathcal J_G$ begin with the projections to the spins in the \emph{cores} of the tiles, the points of the tiles at distance more than $\frac14t^{7/20}$ from the lines. We call $x$ an \emph{inner state} of $G$ if it is a state on the product of the sets $T^\circ$ of the points of the tiles $T$ at distance more than $\frac38t^{7/20}$ from the lines. For example, $\iota_Gv$ is an inner state if $v$ is good. The set $T^\circ$ lies in the core of $T$. So the projections to the cores change an inner state only by an exponentially small part. (For a state on the whole tiles this is false.) For a smaller collar the numbers $\frac12,\frac38,\frac14$ refer to its width. For \emph{every} vector $x$ the vector $\mathcal J_Gx$ is $\varphi_E(H)$ applied to a function of the spins in the cores, and it is good for $G$ with a smaller collar. Decompose $x$ into its parts $x_S$, where
$S$ is the set of the tiles that are not in the vacuum, $|S|\le n_0$. The vacuum of a tile is the constant function, so raw product maps are exactly compatible with vacua. If a vector is orthogonal to the vacuum in one of the factors, the mean of its image under a raw product map is exponentially small, by Lemma~\ref{lem:pins}. Our product maps contain $\varphi_E(H)$, and $\varphi_E(0)=0$, so the image is orthogonal to the vacuum. Hence, up to
exponentially small errors, a union of tiles is not in the vacuum if and only if one of its tiles is not. There are at most $t^C$ sets $S$. So the decompositions for two grids are compatible up to exponentially small errors. On the part of $S$ we use the product map of the factors $T\in S$ only.

Fix $\ell$ and $\mathsf m>2n_0+2$ grids $G_1,\dots,G_{\mathsf m}$ of side $\ell$, such that all vertical lines of different grids have distances at least $c\ell$, and the same for the horizontal lines. So a point is near at most two collars.

\begin{lemma}\label{vel:good}
Let $v$ be a state on $5B_t$ with energies at most $E$, and $v_j=\varphi_E(H)Q_{G_j}(1-Q_{G_{j-1}})\cdots(1-Q_{G_1})E_{5B_t}v$. Then $v=\sum_jv_j$ up to an exponentially small error, and $v_j$ is good for $G_j$, with energies at most $(1+c_0)E$. If $v$ is good for a further grid $G$, so is every $v_j$ (for a collar that is smaller by $Ct^{1/4}$).
\end{lemma}
\begin{proof}
The sum of the $v_j$ differs from $\varphi_E(H)E_{5B_t}v$, which is $v$ up to an exponentially small error, by $\varphi_E(H)(1-Q_{G_{\mathsf m}})\cdots(1-Q_{G_1})E_{5B_t}v$. We may replace $E_{5B_t}v$ by $v$ here. Then Proposition~\ref{cor:collars} with $\varrho=t^{1/2}$ and a ball $B$ that contains $5B_t$ shows that this is exponentially small. Indeed a ball of radius $t^{1/4}$ meets at most two of the collars, and we may choose $\gamma$ so close to $m$ that $(n_0+1)\gamma>6y$.
Again by Lemma~\ref{lem:ql} the operators $\varphi_E(H)$ and $Q_{G_i}$ map functions on a region $X$ to functions on $X^{t^{1/5}}$ up to exponentially small errors. This gives the other claims.
\end{proof}

\begin{lemma}\label{vel:two}
If $v$ is good for $G$ and for $G'$, then it is a state on the set of the points of the tiles outside of both collars (with half their width). So $v$ is a product state on the pieces $T\cap T'$, $T\in G$, $T'\in G'$, without their collars. These sets have mutual distances at least $\frac12t^{7/20}$.
\end{lemma}
\begin{proof}
Let $d$ and $d'$ be the widths for which $v$ is a function $v_1$ of the spins at distance more than $d$ from the lines of $G$, and a function $v_2$ of those at distance more than $d'$ from the lines of $G'$, up to exponentially small errors. The two widths may differ. Let $W$ be the spins at distance more than $d-t^{1/4}$ from the lines of $G$ and more than $d'-t^{1/4}$ from those of $G'$. Given $W$,
$v_1$ depends on spins at distance at most $d'-t^{1/4}$ from a line of $G'$ and more than $d$ from all lines of $G$, and $v_2$ on spins with the roles exchanged. These two sets have a distance of at least $t^{1/4}$. By Lemma~\ref{lem:pins}
$\E\Cov(\bar v_1,v_2\mid W)$ is exponentially small. Since $\|v_1-v_2\|$ is exponentially small, so is $\E\operatorname{Var}(v\mid W)$.
\end{proof}

\subsection{Smooth vectors}

\begin{lemma}\label{vel:first}
For a state $v$ on $5B_t$ and $|\xi|\le1$ one has $\|(U(\exp_t\xi)-1)v\|\le C\big(|\xi|t^{\delta}+|\xi|^{1/2}t^{-1/10}\big)\|v\|$, up to a negligible error. If $v$ is a state on a ball of radius $C't$ about $0$, the factor $t^\delta$ may be omitted, with $C$ depending on $C'$.
\end{lemma}
\begin{proof}
Factorize the motion. For translations the bound is clear, since $H,|P|\le6y$. For boosts, $\|(e^{i\beta K_u}-1)v\|\le C\beta t^{1+\delta}\|v\|$ up to a negligible error, by Lemma~\ref{vel:centre}, and $\beta\le C|\xi|/t$. Let $g$ be the rotation by the angle $\theta\le C|\xi|/t$ about $0$.
Use Lemma~\ref{vel:good} for grids of side $\ell=t^{2/5}$. It suffices to consider a state that is good for one of these grids. By Lemma~\ref{vel:motion}(ii) $g$ acts on each tile $T$ separately. With $z$ the centre of $T$, it acts there as a translation by at most $C\theta t^{1+\delta}$ after the rotation by $\theta$ about $z$.
The latter is a product of three boosts that fix the point $(0,z)$, of rapidity at most $C\sqrt\theta\le Ct^{-1/2}$, less than the inverse of the side of $T$. Indeed the product of two orthogonal boosts of rapidity $\beta$ is a boost times a rotation by an angle $\frac12\beta^2+O(\beta^4)$. In the factor of the tile $T$ these boosts move the points of $T$ by $O(1)$ only, and the proof of
Lemma~\ref{vel:motion}(i), with $z$ and $t^{2/5}$ in place of $0$ and $t^{1+\delta}$, shows that they map states on $T$ to states on slightly larger regions. By Lemma~\ref{vel:centre} with $\varrho=t^{2/5}$ each of them changes the state
by at most $C\sqrt\theta\,t^{2/5}\le C|\xi|^{1/2}t^{-1/10}$ relative to its norm, up to a negligible error. At most $n_0$ tiles are not in the vacuum, and for a product of unitary operators the differences add up.
\end{proof}

\begin{lemma}\label{vel:sv}
Let $v$ be a state on $4B_t$ and $N\ge1$. There is $\tilde v\in\cH$, a state on $5B_t$, with
\[
 \|v-\tilde v\|\le C_Nt^{-N},\qquad \|\Lambda_{i_1}\cdots\Lambda_{i_n}\tilde v\|\le C_{n,N}\,t^{6\delta n}\quad(n=1,2,\dots).
\]
If $v$ is a state on a ball of radius $C't$ about $0$, then also $\|\Lambda_i\tilde v\|\le C\|v\|$ up to a negligible error. The same holds for states on products of regions in $\cH^{\otimes k}$ and the generators of all factors.
\end{lemma}
\begin{proof}
Let $\upsilon$ be a smooth probability density on $\{|\xi|\le t^{-6\delta}\}$ with derivatives of the natural size, and $\mathsf S=\int\upsilon(\xi)U(\exp_t\xi)\,d\xi$. By Lemma~\ref{vel:first} $\|(1-\mathsf S)v\|\le Ct^{-\delta}\|v\|$ up to a negligible error, and $(1-\mathsf S)v$ is again a state
on a slightly larger region, by Lemma~\ref{vel:motion}. So $\|(1-\mathsf S)^nv\|\le C_nt^{-\delta n}$ up to a negligible error. Take $n\ge N/\delta$ and $\tilde v=v-(1-\mathsf S)^nv$. So $\tilde v=\mathsf Sv'$ with $v'=\sum_{j<n}(1-\mathsf S)^jv$. This is a state on a slightly larger region, and for large $t$ its norm is at most $(1+C_Nt^{-\delta})\|v\|\le2\|v\|$ up to a negligible error. The generators act on $\mathsf S$ as derivatives of $\upsilon$ with bounded coefficients. For one generator we may subtract $v'$ in $\int\partial\upsilon(\xi)\,U(\exp_t\xi)v'\,d\xi$, up to a term $O(\|v'\|)$. By the second part of Lemma~\ref{vel:first} this gives at most $Ct^{6\delta}(t^{-6\delta}+t^{-3\delta-1/10})\|v'\|\le C\|v'\|$.
\end{proof}

\subsection{Quantization}
We quantize functions of the variables $\lambda=(E,p,k)\in\R^5$, which stand for $(H,P,K/t)$. Let $F$ be a smooth function of $n\le n_0$ such points $\lambda_1,\dots,\lambda_n$, with support in the ball of radius $Ct^{C\delta}$ and with derivatives $|\partial^\alpha F|\le C_\alpha t^{\delta|\alpha|}$. Put on $\cH^{\otimes n}$
\[
 \operatorname{Op}(F)=\int\hat F(\xi_1,\dots,\xi_n)\,U(\exp_t\xi_1)\otimes\dots\otimes U(\exp_t\xi_n)\,d\xi ,
\]
where $\hat F$ is the Fourier transform, normalized by $F(\lambda)=\int\hat F(\xi)e^{i\xi\cdot\lambda}d\xi$, and the $\xi_i\in\R^5$ have no component in the direction of $\mathsf L/t$. Since $|\hat F(\xi)|\le C_Nt^{C\delta}(1+t^{-\delta}|\xi|)^{-N}$ for all $N$, the integral of $|\hat F|$ is at most $Ct^{C\delta}$ and its part $|\xi|\ge t^{2\delta}$ is negligible, also with a power of $|\xi|$ as a weight. So only small motions matter. Let $\operatorname{Op}^\circ(F)$ be the integral over $|\xi|\le t^{2\delta}$ only. The norm of $\operatorname{Op}(F)-\operatorname{Op}^\circ(F)$ is negligible. But the part that we leave out is not small in the domain of $H$, since boosts increase the energy exponentially. For example $\chi(K_u/t)v$ is in general not in the domain of $H$. So we apply unbounded generators only to vectors $\operatorname{Op}^\circ(F)\tilde v$ with a smooth vector $\tilde v$, see Lemmas~\ref{vel:sv} and~\ref{vel:local}. We add constants: $\operatorname{Op}(c+F)=c+\operatorname{Op}(F)$. We also use finite sums of functions $F$ that are constant in the directions of a linear subspace and have the properties above on its orthogonal complement. For example $F$ is a function of one linear form, of sums of some of the points, or of all energies and momenta. The Fourier transforms of such functions, and of finite sums and products of them, are finite measures with the same two properties. Lemma~\ref{vel:op}(i), (ii) and (iv) hold for them with the same proof, since only the mass of $\hat F$ enters. Clearly $\operatorname{Op}(F)^*=\operatorname{Op}(\bar F)$, and
$\operatorname{Op}(\chi(\eta\cdot\lambda_1))=\chi(\eta\cdot\Lambda)$ in the first factor, for a function of one linear form.

\begin{lemma}[Products of quantized functions]\label{vel:expand}
Let $F,F'$ be functions as above. Their values may be bounded operators between auxiliary Hilbert spaces, such that $FF'$ is defined. Then absolute values are operator norms. Let $q>0$, and let $\tilde v$ satisfy $\|\Lambda^\gamma\tilde v\|\le C_\gamma t^{6\delta|\gamma|}q$ for every word $\Lambda^\gamma$ of $|\gamma|\ge0$ generators of the factors, $\mathsf L/t$ included. Then for every $N$
\begin{equation}\label{vel:sum}
 \operatorname{Op}(F)\operatorname{Op}(F')\tilde v=\operatorname{Op}(FF')\tilde v+\sum c\,t^{-j}\operatorname{Op}\big(\partial^\alpha F\,\partial^\beta F'\big)\Lambda^\gamma\tilde v+O(t^{-N/2}q),
\end{equation}
a finite sum with numbers $c$, $j\ge1$, $\alpha,\beta\ne0$, $|\alpha|+|\beta|\le2j$, $|\gamma|\le j$. Each term is at most $Ct^{-j/2}q$. The list of the terms depends on $N$ and $n_0$ only, and the constants depend only on $N$, $n_0$, $\delta$, the $C_\gamma$ and the constants in the bounds for the support and the derivatives of $F$ and $F'$. The same holds if the generators of each factor are formed with a base point $z_i$ of its own, that is, with $K-z_iH$ and $\mathsf L_{z_i}$ in place of $K$ and $\mathsf L$.
\end{lemma}
\begin{proof}
A translation maps $H,P,K,\mathsf L$ to $H,P,K-zH,\mathsf L_z$. So the brackets of the generators are $t^{-1}$ times fixed linear combinations of them, whatever the $z_i$ are, and only this is used. We restrict both integrals to $|\xi|,|\xi'|\le t^{2\delta}$. This costs a negligible error in norm. In every factor the Baker--Campbell--Hausdorff formula gives
\[
 \exp_t\xi\,\exp_t\xi'=\exp_t(\xi+\xi')\,\exp_t r,\qquad r=\sum_{j\ge1}t^{-j}r_j(\xi,\xi'),
\]
where $r_j$ is a polynomial of degree $j+1$, all of whose monomials contain both $\xi$ and $\xi'$, and $|r_j|\le C^jt^{2\delta(j+1)}$. So the series converges, and $|r|\le Ct^{4\delta-1}$. The operator $X=r\cdot\Lambda$, summed over the factors, is self-adjoint, and
\[
 \Big\|\Big(e^{iX}-\sum_{l<N}\frac{(iX)^l}{l!}\Big)\tilde v\Big\|\le\frac{\|X^N\tilde v\|}{N!}\le C_N|r|^Nt^{6\delta N}q\le C_Nt^{-3N/4}q ,
\]
if $10\delta\le\frac14$. The integrals of $|\hat F|$ and $|\hat F'|$ multiply this by at most $Ct^{C\delta}$, so the error is at most $C_Nt^{-N/2}q$, first for large $N$ and then for all $N$. Write $X^l$, $l<N$, as a sum of words, with the generators in the order in which they occur, insert the series for $r$, and drop the terms with $t^{-j}$, $j\ge2N$, which are at most $C_Nt^{-N}q$ altogether. What remains is $U(\exp_t(\xi+\xi'))$, applied to a finite sum of terms $c\,t^{-j}\xi^\alpha\xi'^\beta\Lambda^\gamma\tilde v$. A word with $l$ letters comes from $l$ factors $r_{j_1},\dots,r_{j_l}$ with $\sum j_i=j\ge l$, so $|\alpha|+|\beta|=j+l\le2j$. The integral of $\xi^\alpha\xi'^\beta\hat F(\xi)\hat F'(\xi')\,U(\exp_t(\xi+\xi'))$ is a number times $\operatorname{Op}(\partial^\alpha F\,\partial^\beta F')$, after we add the negligible part with large $\xi$ or $\xi'$ again. Its norm is at most $\int|\xi^\alpha\hat F|\int|\xi'^\beta\hat F'|\le Ct^{C\delta}t^{4\delta j}$. So the term is at most $Ct^{-j+C\delta+10\delta j}q\le Ct^{-j/2}q$ for small $\delta$. This fixes how small $\delta$ is.
\end{proof}

\emph{A little room for the energies and momenta.} For $0\le r\le\frac16$ let $\mathcal E_r$ be the set of all families $(E_c,p_c)$ of at most $n_0$ points with $E_c\ge(1-r)m$, $|p_c|\le(1+r)E_c$ and $\sum_cE_c\le(1+r)6y$. If we replace two points of a family by their sum, it stays in $\mathcal E_r$. For an occupied state on a product the joint spectrum of the energies and momenta of the factors is contained in $\mathcal E_0$. Fix smooth functions $\chi_{\rm sp}$ and $\chi_{\rm sp}'$ of such families, symmetric in the points and with values in $[0,1]$: $\chi_{\rm sp}$ is one on $\mathcal E_{1/8}$ and zero outside of $\mathcal E_{1/7}$, and $\chi_{\rm sp}'$ is one on $\mathcal E_{1/16}$ and zero outside of $\mathcal E_{1/8}$.

\begin{lemma}\label{vel:op}
Let $v$ be a state on a product of regions in $4B_t$.
\begin{enumerate}
\item (Exact covariance) $e^{i\tau H}\operatorname{Op}(F)e^{-i\tau H}=\operatorname{Op}(F_\tau)$ for $\tau\in\R$, $H$ the sum over the factors, $F_\tau(E,p,k)=F(E,p,k+\tau p/t)$ in all points.
\item $\operatorname{Op}(F)\operatorname{Op}(F')v=\operatorname{Op}(FF')v+O(t^{-1/2})$. If $\partial^\alpha F\,\partial^\beta F'=0$ for all $\alpha,\beta$, then $\operatorname{Op}(F)\operatorname{Op}(F')v$ is negligible. The same holds for a product of several factors, if every product of their derivatives vanishes.
\item If $F\ge0$, then $\langle v,\operatorname{Op}(F)v\rangle\ge-Ct^{-\delta/2}$. Moreover $\|\operatorname{Op}(F)v\|\le\sup|F|\,\|v\|+Ct^{-\delta/4}$.
\item Let $v$ be occupied, and let the $i$th region be contained in the ball of radius $\varrho$ about $z_i$, $ct\le\varrho\le10t^{1+\delta}$. If $F$ vanishes on the set where $(E_i,p_i)_i\in\mathcal E_{1/16}$ and $|k_i-z_iE_i/t|\le4C_1\varrho/t$ for all $i$, then $\operatorname{Op}(F)v$ is negligible.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Conjugation by $e^{i\tau H}$ is a linear map on the Lie algebra, $K/t\mapsto K/t+\tau P/t$, $H\mapsto H$, $P\mapsto P$. It commutes with the exponential function.

(ii) By Lemma~\ref{vel:sv} we may replace $v$ by $\tilde v$, and Lemma~\ref{vel:expand} gives the first two claims. For several factors use this lemma from the right to the left. Every term in \eqref{vel:sum} is again the quantization of a function of the same kind, applied to a vector $\Lambda^\gamma\tilde v$ that satisfies the hypothesis with $t^{6\delta|\gamma|}q$ in place of $q$. The remainders are multiplied by bounded operators.

(iii) Let $F_1=F+t^{-\delta/2}$. Its square root is $t^{-\delta/4}$ plus a function of compact support. Its derivatives of order $j\ge1$ are sums of products of $F_1^{\frac12-i}$ and $i\le j$ derivatives of $F$ with the total order $j$. So they are at most $Ct^{\delta j}t^{-\frac\delta2(\frac12-i)}\le Ct^{2\delta j}$. We use (ii) for $2\delta$ in place of $\delta$, and a state for the exponent $\delta$ is one for $2\delta$ too. This gives $\langle v,\operatorname{Op}(F_1)v\rangle=\|\operatorname{Op}(F_1^{1/2})v\|^2+O(t^{-1/2})$. For the second claim apply this to $\sup|F|^2-|F|^2$, whose derivatives have the same bounds. (In the same way (iii) holds for functions with $|\partial^\alpha F|\le C_\alpha t^{2\delta|\alpha|}$. Then the square root needs $4\delta$.)

(iv) Let $\chi$ be smooth, one on $[-1,1]$ and zero outside $[-2,2]$, and let $\chi_{i,u}=\chi((k_i-z_iE_i/t)_u\,t/(C_1\varrho))$ for the two coordinate directions $u$. By Lemma~\ref{vel:centre} $v$ is the product of the operators $\operatorname{Op}(\chi_{i,u})$ applied to $v$, up to negligible errors, since each of them maps $v$ to $v$ up to such an
error. Let $\chi'$ be a smooth function of $(E_i,p_i)_i$ that is one on $\mathcal E_0$ and zero outside of $\mathcal E_{1/16}$. Then $\operatorname{Op}(\chi')$ is the function $\chi'$ of the energies and momenta of the factors, and $\operatorname{Op}(\chi')v=v$. All products of derivatives of $F$ and of these functions vanish. So (ii) applies.
\end{proof}

\subsection{Configurations and merge-invariant symbols}\label{vel:symbols}
A \emph{configuration} is a finite set $\lambda$ of points $\lambda_c=(E_c,p_c,k_c)$ with $(E_c,p_c)_c\in\mathcal E_{1/6}$. So $E_c\ge\frac56m$, $|p_c|\le2E_c$, $\sum E_c\le7y$, and there are at most $n_0$ points. The points may coincide, so $\lambda$ is a multiset. Put $\mathsf x_c=k_c/E_c$. For a set $C$ of points let $\lambda_C=\sum_{c\in C}\lambda_c$ and $\mathsf x_C=k_C/E_C$.
A \emph{symbol} is a function $f$ of configurations that is a smooth function $f_n$ of its $n$ points for each $n$, with $|\partial^\alpha f_n|\le C_\alpha t^{\delta|\alpha|}$ for all $\alpha$, that is constant for $|k|\ge C'$. So it is the sum of a constant and of a function with compact support in $k$. The functions $\chi_{\rm sp}f_n$ and $\chi_{\rm sp}'f_n$, continued by zero, are smooth on $\R^{5n}$, and we quantize only such products. A symbol is \emph{merge-invariant} at the scale $\epsilon_0$ if
\begin{equation}\label{vel:merge}
 f(\lambda',\lambda'',\lambda_3,\dots)=f(\lambda'+\lambda'',\lambda_3,\dots)\qquad\text{whenever }|\mathsf x'-\mathsf x''|\le\epsilon_0 .
\end{equation}
Then points that are pairwise closer than $\epsilon_0$ may be merged one after the other, because the centre of the merged points stays in their convex hull.

Fix $\epsilon_1\le c\,\epsilon_0$ and the grids $G_1,\dots,G_{\mathsf m}$ of side $\epsilon_1t$. Other grids $G$ may have any side between $\epsilon_1t$ and $2\epsilon_1t$, and we use collars that shrink in a bounded number of steps, in each step by a factor between $1$ and $\frac13$. For a tile $T$ with centre $z_T$ let $\chi_T$ be a smooth function of $\lambda$ with compact support that is one if $\frac m2\le E\le9n_0y$, $|p|\le9n_0y$ and $|k-z_TE/t|\le8n_0C_1\epsilon_1$, and zero unless $E\ge\frac m4$ and $|k-z_TE/t|\le16n_0C_1\epsilon_1$. (The factor $n_0$ is there because $\lambda$ may be the sum of the points of several parts of $T$.) For a grid $G$ and a state $v$ that is good for $G$ let $f_G$ act on $x=\iota_Gv$: on the part $x_S$ it is $\operatorname{Op}(F_S)$ in the factors $T\in S$, with
\[
 F_S(\lambda)=\chi_{\rm sp}(\lambda)\,f_{|S|}(\lambda)\prod_{T\in S}\chi_T(\lambda_T) ,
\]
where $\chi_{\rm sp}(\lambda)$ depends on the energies and momenta only.
This makes sense, because the operators $U(g)$ preserve the vacuum and its orthogonal complement. So $f_G$ maps the part $x_S$ to a vector of the same kind, and the errors for the different $S$ are squared and summed. The function $F_S$ has the bounds that are required in Lemma~\ref{vel:op}: for tiles far from $0$ the derivatives of $\chi_T$ in $E$ are of the order $t^\delta$, since $|z_T|\le Ct^{1+\delta}$. By Lemma~\ref{vel:op}(iii) $\|f_Gx\|\le C$ for a state $x$ of size one. By Lemma~\ref{vel:op}(iv) the cutoffs $\chi_T$ change $f_Gx$ by a negligible vector only. We keep them for the following reason. Where $F_S\ne0$ the $\lambda_T$ form a configuration, and each $\mathsf x_T$ is close to $T/t$. If $f$ vanishes unless all $\mathsf x_c$ lie in a region $D$, then $F_S$ is \emph{identically} zero as soon as one tile of $S$ has a distance of more than $C\epsilon_1t$ from $tD$. The same is true for each component of a symbol with values in a Hilbert space.

The vector $f_Gx$ itself is only negligibly close to a state, because large $\xi$ occur in $\operatorname{Op}(F_S)$. With $\operatorname{Op}^\circ(F_S)$ in place of $\operatorname{Op}(F_S)$ we get a state $x'$ of size $C$. If $v$ is good, it is an inner state, because the motions with $|\xi|\le t^{2\delta}$ move the points of a tile by much less than $\frac18t^{7/20}$. This stays true after a bounded number of such operators. By the uniqueness in Lemma~\ref{vel:motion}(ii) $\iota_G\mathcal J_Gx'=x'$ up to an exponentially small error. So $\iota_G\mathcal J_Gf_Gx=f_Gx$ up to a negligible error, and several operators may be applied one after the other in the same grid.

For a state $v$ on $4B_t$ put, with $v_j$ from Lemma~\ref{vel:good} for a bound $E$ of its energies,
\[
 \operatorname{Op}_t(f)v=\sum_j\mathcal J_{G_j}\,f_{G_j}\,\iota_{G_j}v_j .
\]
Up to negligible errors this does not depend on $E$, see the proof of the following proposition. It does not depend on the choice of $\epsilon_1\le c\,\epsilon_0$ either: grids of side $\epsilon_1t$ are allowed in Proposition~\ref{vel:calc}(i) for $\epsilon_1$ and for $\epsilon_1/2$, and by Lemma~\ref{vel:op}(iv) the cutoffs $\chi_T$ do not matter. So we may decrease $\epsilon_1$ when this is convenient. If we first replace $v$ by $\varphi_E(H)E_{\frac{10}3B_t}v$, a state of size $\|v\|$ on $\frac72B_t$, then $\operatorname{Op}_t(f)$ is a bounded operator on $\cH$.

\begin{proposition}\label{vel:calc}
Let $f,f'$ be merge-invariant symbols at the scale $\epsilon_0$, bounded uniformly in $t$, and $v$ a state on $\frac72B_t$. Up to negligible errors the following holds.
\begin{enumerate}
\item If $v$ is good for a grid $G$ of side between $\epsilon_1t$ and $2\epsilon_1t$, then $\operatorname{Op}_t(f)v=\mathcal J_Gf_G\iota_Gv$.
\item $\operatorname{Op}_{t}(f)e^{-iH}v=e^{-iH}\operatorname{Op}_t(f_1)v$, where $f_1(E,p,k)=f(E,p,k+p/t)$ in all points. Also $\operatorname{Op}_{t+1}(f)=\operatorname{Op}_t(f')$ with $f'(E,p,k)=f(E,p,\frac{t}{t+1}k)$. Here $f_1$ and $f'$ are merge-invariant for a slightly smaller $\epsilon_0$. This is enough, since $\epsilon_1$ may be decreased.
\item $\operatorname{Op}_t(1)v=v$, and $\langle v',\operatorname{Op}_t(f)v\rangle=\langle\operatorname{Op}_t(\bar f)v',v\rangle$ for every further state $v'$ on $\frac72B_t$. Up to $O(t^{-1/2})$ also $\operatorname{Op}_t(f)\operatorname{Op}_t(f')v=\operatorname{Op}_t(ff')v$. Moreover $\|\operatorname{Op}_t(f)v\|\le\sup|f|\,\|v\|+Ct^{-\delta/4}$, and if $f\ge0$, then $\langle v,\operatorname{Op}_t(f)v\rangle\ge-Ct^{-\delta/2}$.
\item If $v$ is a state on $tD$ for a region $D$ of the plane, and $f(\lambda)=0$ for all configurations with all $\mathsf x_c\in D^{C\epsilon_1}$, then $\operatorname{Op}_t(f)v=0$. If $f(\lambda)=0$ whenever some $\mathsf x_c\notin D$, then $\operatorname{Op}_t(f)v$ is a state on $tD^{C\epsilon_1}$ of size $C$, for every state $v$ on $\frac72B_t$. Its tails are exponentially small and not only negligible.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Let first $v$ be good for two grids $G,G'$. By Lemma~\ref{vel:two} it is a product state on the pieces $T\cap T'$ without their collars. By Lemma~\ref{vel:motion}(ii) a small motion of the tile $T$ acts on this state as the product of the same small motions of its pieces. So $\mathcal J_Gf_G\iota_Gv$ is computed on the pieces by the symbol
\[
 (\lambda_p)_{p\in S'}\mapsto (\chi_{\rm sp}f)\Big(\sum_{p\subset T}\lambda_p\,;\ T\Big)\prod_T\chi_T\Big(\sum_{p\subset T}\lambda_p\Big),
\]
where $S'$ is the set of nonvacuum pieces and $T$ runs over the tiles of $G$ that contain one of them. If the energies and momenta of the pieces are in $\mathcal E_{1/16}$, so are those of the tiles, and $\chi_{\rm sp}$ is one for both. Then $f$ has the same value for the tiles and for the pieces, if the $\mathsf x_p$ of the pieces of one tile are pairwise closer than $\epsilon_0$. A piece $p\subset T$ lies in a ball of radius $2\epsilon_1t$ about the centre $z_T$ of $T$.
On the set where $|k_p-z_TE_p/t|\le8C_1\epsilon_1$ for all $p$ the cutoffs $\chi_T$ are one, and we have $|\mathsf x_p-z_T/t|\le16C_1\epsilon_1/m$. This is less than $\epsilon_0/2$, so there the function above equals $\chi_{\rm sp}f$ at $(\lambda_p)_{p\in S'}$. By Lemma~\ref{vel:op}(iv) the quantizations of these two functions differ by a negligible vector on $v$. The same is true for $G'$. This proves $\mathcal J_Gf_G\iota_Gv=\mathcal J_{G'}f_{G'}\iota_{G'}v$.
For general $v$ that is good for $G$, all $v_j$ are good for $G$ by Lemma~\ref{vel:good}. Apply the result to $v_j$ and the grids $G$ and $G_j$, and sum over $j$. This also shows that the bound $E$ does not matter. For a bound $E'\ge(1+c_0)E$ apply (i) to the vectors $v_j$ that belong to $E$: they are good for $G_j$, so the definition with $E'$ gives $\sum_j\mathcal J_{G_j}f_{G_j}\iota_{G_j}v_j$ too. Two arbitrary bounds are compared with a third one.

(ii) By Lemma~\ref{vel:motion}(i) $e^{-iH}v_j$ is good for $G_j$ with a slightly smaller collar. By (i) and Lemma~\ref{vel:motion}(ii)
\[
 \operatorname{Op}_t(f)e^{-iH}v_j=\mathcal Jf_{G_j}e^{-iH_\otimes}\iota v_j=\mathcal Je^{-iH_\otimes}(f_1)_{G_j}\iota v_j=e^{-iH}\operatorname{Op}_t(f_1)v_j,
\]
where $H_\otimes$ is the sum of the energies of the tiles, by Lemma~\ref{vel:op}(i). For the second identity note that the grids in the definition of $\operatorname{Op}_{t+1}$ have side $\epsilon_1(t+1)$. By (i) both sides may be computed in these grids, and there it is clear, as $K/(t+1)=\frac t{t+1}K/t$.

(iii) \emph{Products.} By (i) $\operatorname{Op}_t(f')v_j$ is good for $G_j$ and is computed there, and so is $\operatorname{Op}_t(f)\operatorname{Op}_t(f')v_j$. Use Lemma~\ref{vel:op}(ii) on each part $x_S$ of $\iota_{G_j}v_j$, sum the squares of the errors over $S$, and then sum over the $\mathsf m$ grids. The first claim is Lemma~\ref{vel:good}.

\emph{Adjoint.} It suffices to compare $\langle v',\operatorname{Op}_t(f)v\rangle$ and $\langle\operatorname{Op}_t(\bar f)v',v\rangle$ for states $v$ good for $G$ and $v'$ good for $G'$, where $G,G'$ are among the $G_j$. Let $E$ be a bound for the energies of $v$ and of $v'$, and let $\bar Q=\varphi_E(H)Q_G$ and $\bar Q'=\varphi_E(H)Q_{G'}$, with slightly smaller collars. If a vector $r$ is good for $G$, so is $\varphi_E(H)r$. Hence, up to negligible errors,
$\langle\bar Qv',r\rangle=\langle v',Q_G\varphi_E(H)r\rangle=\langle v',\varphi_E(H)r\rangle=\langle v',r\rangle$, whatever the energies of $r$ are. The same holds for $v$, $\bar Q'$ and $G'$. By Lemma~\ref{vel:good} $\bar Qv'$ and
$\bar Q'v$ are good for both grids. If $r,r'$ are good for the same grid, the claim holds for them, since $\operatorname{Op}(F)^*=\operatorname{Op}(\bar F)$ and since product maps are almost isometric. So, up to negligible errors,
\[
 \langle v',\operatorname{Op}_t(f)v\rangle=\langle\bar Qv',\operatorname{Op}_t(f)v\rangle=\langle\operatorname{Op}_t(\bar f)\bar Qv',v\rangle .
\]
It remains to see that $\langle\operatorname{Op}_t(\bar f)(v'-\bar Qv'),v\rangle$ is negligible. The vector $z=v'-\bar Qv'$ is good for $G'$, so this number is $\langle\operatorname{Op}_t(\bar f)z,\bar Q'v\rangle=\langle z,\operatorname{Op}_t(f)\bar Q'v\rangle$. The vector $r=\operatorname{Op}_t(f)\bar Q'v$ is good for $G$, by (i) for the grid $G$. Hence $\langle z,r\rangle=\langle v'-\bar Qv',r\rangle$ is negligible.

\emph{Positivity.} Let $f\ge0$ and let $g$ be the square root of $f+t^{-\delta/2}$. It is merge-invariant, and by the proof of Lemma~\ref{vel:op}(iii) it is a symbol for the exponent $2\delta$. All we have shown so far holds for $2\delta$ too. So $\langle v,\operatorname{Op}_t(f)v\rangle+t^{-\delta/2}\|v\|^2=\|\operatorname{Op}_t(g)v\|^2+O(t^{-1/2})$ by the first two parts. For the norm use this for $\sup|f|^2-|f|^2$.

(iv) In the grid $G_j$ only tiles $T$ that meet $tD$ are not in the vacuum. Use Lemma~\ref{vel:op}(iv). For the second claim recall that $F_S=0$ if $S$ contains a tile at distance more than $C\epsilon_1t$ from $tD$. So $f_{G_j}\iota_{G_j}v_j$ has only parts whose tiles are near $tD$. Its norm is at most $C$. The raw product map begins with the projections to the cores. So it gives a function of the spins in the cores of these tiles, of norm at most $C$, whatever the localization of $f_{G_j}\iota_{G_j}v_j$ is. The operator $\varphi_E(H)$ maps it to a state of size $C$, by Lemma~\ref{lem:ql}.
\end{proof}

\paragraph{The derivative along the flow.} For a symbol $f$ put
\[
 \mathsf Df=\sum_c(p_c-k_c)\cdot\nabla_{k_c}f .
\]
This is merge-invariant if $f$ is, for a slightly smaller $\epsilon_0$. Let $f_t$ be symbols of compact support in $k$, with uniform bounds. By (ii), for $v_t=e^{-itH}v$
\begin{equation}\label{vel:flow}
 e^{i(t+1)H}\operatorname{Op}_{t+1}(f_{t+1})v_{t+1}-e^{itH}\operatorname{Op}_t(f_t)v_t=e^{itH}\Big[\operatorname{Op}_t\Big(\frac{\mathsf Df_{t+1}}{t+1}+f_{t+1}-f_t\Big)v_t+O(t^{-3/2})\Big].
\end{equation}
Indeed the composition of the two substitutions is $k\mapsto k+\frac{p-k}{t+1}$, and second derivatives are at most $Ct^{2\delta}$. For most symbols below $f_{t+1}=f_t$. All this holds as well on $\cH^{\otimes k}$ with the sum of the energies as Hamiltonian.

\paragraph{Controlled vectors.} An error that is small but does not decay in time must not enter a sum over $dt/t$. We say that $v\in\cH$, $\|v\|\le C_0$, with energies at most $4y$, is \emph{controlled from $t_1$ on} if for every $t\ge t_1$ the vector $v_t=e^{-itH}v$ differs by at most $C_0e^{-t^{\delta/5}}$ from a state of size $C_0$ on $3B_t$. Here $C_0$ is a fixed constant.
All constants below are the same for all controlled vectors. Let $\varphi_1$ be a cutoff with support in $(0,4y)$ that is one on $[m,3y]$. A \emph{seed} at the time $t_1$ is a vector $v$ with $e^{-it_1H}v=\varphi_1(H)e^{-H}E_{2B_{t_1}}g$, $\|g\|\le C$, where $C$ is the constant in Lemma~\ref{vel:seed}(ii), and $C_0$ is larger. Let $\mathcal D$ be the set of the vectors $\varphi_0(H)e^{-H}E_Bg$ of norm at most one, with a bounded region $B$, any $g\in\mathcal K$, and a fixed cutoff $\varphi_0$ with support in $(0,2y)$ that is one on $[m,y]$. For $k$ factors let $\mathcal D^{(k)}$ be the set of the vectors $\varphi_0(H_\otimes)e^{-H_\otimes}(E_{B_1}\otimes\dots\otimes E_{B_k})g$ of norm at most one, with \emph{one} cutoff in the total energy $H_\otimes=H_1+\dots+H_k$ and $g\in\mathcal K^{(k)}$ orthogonal to the constants in every factor. These vectors are occupied. The next lemma holds for $\mathcal D^{(k)}$ with the same proof, with occupied vectors in (ii) and (iii).

\begin{lemma}\label{vel:seed}
\begin{enumerate}
\item A seed at $t_1$ is controlled from $t_1$ on. A vector $u\in\mathcal D$ is controlled from some time on, and for large $t$ the vector $e^{-itH}u$ is a state on $\frac32B_t$ up to $e^{-t^{\delta/5}}$.
\item Every state on $\frac74B_{t_1}$ with energies at most $3y$ is $e^{-it_1H}v+e$, where $v$ is a seed at $t_1$ and $e$ is exponentially small.
\item The closure of $\mathcal D$ contains all vectors of $\cH\ominus\C\Omega$ of norm at most one with energies at most $y$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $N$ be the integer part of $t^{\delta/2}$. By Lemma~\ref{lem:filter} $\varphi_1(H)=\sum_{k=1}^{N+1}c_ke^{-kH}$ up to $Ce^{-c\sqrt N}$ in norm, with $\sum|c_k|\le C^N$. For each $k$ apply Proposition~\ref{lim:loc} to $e^{-i(t-t_1)H}e^{-(k+1)H}E_{2B_{t_1}}g$, with $s=k+1$ and the ball $\frac52B_t$. Its radius exceeds the one of $2B_{t_1}$ by at least $\frac12t^{1+\delta}$, so the part outside $\frac52B_t$ is at most $Ce^{-ct^\delta}$. The sum over $k$ is at most $C^Ne^{-ct^\delta}+Ce^{-ct^{\delta/4}}$. Cut to $\frac52B_t$ and then in the energy. The second cutoff moves the support by $t^{1/5}$ only, so we get a state on $3B_t$. The proof for $u\in\mathcal D$ is the same. The norm of $g$ affects only the time from which $u$ is controlled.

(ii) Let $v'$ be a state on $\frac74B_{t_1}$ with energies at most $3y$. Then $v'=\varphi_1(H)e^{-H}g'$ with $g'=\varphi(H)e^Hv'$. By Lemma~\ref{lem:ql} $g'-E_{2B_{t_1}}g'$ is exponentially small.

(iii) Let $v$ be such a vector, $\|v\|<1$, and $g=e^Hv\in\cH$. For a local functional $\mathsf A$ Lemma~\ref{lem:pins} gives $(1-E_{B(0,\rho)})\mathsf A\Omega\to0$ as $\rho\to\infty$, and these vectors are dense in $\cH$. So $E_{B(0,\rho)}g\to g$, and $\varphi_0(H)e^{-H}E_{B(0,\rho)}g\to\varphi_0(H)e^{-H}g=v$. (In $\mathcal K$ this would be false.)
\end{proof}

The next three lemmas are used only for the boosts of the wave operators.

\begin{lemma}\label{vel:tails}
Let $v\in\mathcal D$ and $0<b\le\frac12$. There are $C,c>0$, depending on $v$ and $b$, such that $\|(1-E_{B(0,s)})e^{ib'K_u}v\|\le Ce^{-c\sqrt s}$ for all $s\ge1$, $0\le b'\le b$ and all directions $u$. For large $t$ the vectors $e^{-itH}e^{ib'K_u}v$ are states on $2B_t$ up to $e^{-t^{\delta/5}}$, uniformly in $b'$, with energies at most $4y$. The same holds for $v\in\mathcal D^{(k)}$ and $e^{ib'K_\otimes}$, where $K_\otimes$ is the closure of the sum of the $K_u$ of the factors, with balls about $0$ in every factor and $4y$ as a bound for the total energy.
\end{lemma}
\begin{proof}
Let $v=\varphi_0(H)e^{-H}w$ with $w\in E_B\mathcal K$, $B$ a ball of radius $\varrho\ge1$ about $0$. For an integer $k\ge0$ let
\[
 h_k(\zeta)=(1-E_{B^s})\,e^{\zeta K_u}e^{-(k+1)H}w,\qquad|\operatorname{Re}\zeta|<a=c_1/\varrho .
\]
By the proof of Proposition~\ref{lim:centre} $h_k$ is analytic and bounded by $\|w\|$. For real $\zeta$ the vector $e^{\zeta K_u}e^{-(k+1)H}w$ belongs to functionals at positive times, over points at distance at most $1+2a(k+1)$ from $B$, because $e^{-(k+1)H}w$ belongs to functionals over $B^1$ at times between $k+\frac12$ and $k+\frac32$. If $k+1\le c_2s$ with a small $c_2$, this distance is at most $1+s/4$, and Lemma~\ref{lem:pins} gives $\|h_k(\zeta)\|\le Ce^{-cs}\|w\|$ there. A point $ib'$ with $0\le b'\le b$
lies in the half strip $|\operatorname{Re}\zeta|<a$, $\operatorname{Im}\zeta>0$, or on its base. Seen from there the base has harmonic measure at least $c(a,b)>0$. So $\|h_k(ib')\|\le Ce^{-c's}\|w\|$ with $c'=c'(a,b)$, uniformly in $b'$ and in $k+1\le c_2s$. By Lemma~\ref{lem:filter} $\varphi_0(H)=\sum_{k\le N}c_ke^{-kH}+O(e^{-c\sqrt N})$ with $\sum|c_k|\le C^N$. Take $N=c_3s$ with small $c_3$. This proves the first claim.

For the second one let $\varphi$ be a cutoff that is one on the energies of $v'=e^{ib'K_u}v$, and write $v'=\varphi(H)e^{-H}g$ with $g=\varphi(H)e^Hv'$. By Lemma~\ref{lem:ql} $g$ has tails of the same kind as $v'$. Its part outside the ball of radius $t^\delta$ is at most $Ce^{-ct^{\delta/2}}$. For the rest argue as in the proof of Lemma~\ref{vel:seed}(i), with the ball of radius $t^\delta$ in place of $2B_{t_1}$. For $k$ factors replace $1-E_{B^s}$ by the same operator in one of the factors, $K_u$ by $K_\otimes$ and $H$ by $H_\otimes$. Proposition~\ref{lim:centre} for several factors with equal angles gives the bound in the strip. The total energy is at most $2e^{1/2}y<4y$.
\end{proof}

\begin{lemma}\label{vel:local}
Let $F,F'$ be as in Lemma~\ref{vel:op}(ii) with $\partial^\alpha F\,\partial^\beta F'=0$ for all $\alpha,\beta$, and let $\tilde v$ be the smooth approximation of a state on a product of regions in $4B_t$. For every product $\Lambda^\gamma$ of generators of the factors, $\mathsf L/t$ included, $\operatorname{Op}(F)\Lambda^\gamma\operatorname{Op}^\circ(F')\tilde v$ is negligible, and $\|\Lambda^\gamma\operatorname{Op}^\circ(F')\tilde v\|\le C_\gamma t^{C\delta(|\gamma|+1)}$.
\end{lemma}
\begin{proof}
For one generator $U(\exp_t\xi)^{-1}\Lambda_jU(\exp_t\xi)=\Lambda_j+\sum_{n\ge1}t^{-n}p_n(\xi)\cdot\Lambda$, where $p_n$ is a vector of homogeneous polynomials of degree $n$ with $|p_n(\xi)|\le C^n|\xi|^n/n!$, because the brackets of the $\Lambda_i$ carry a factor $1/t$. For $|\xi|\le t^{2\delta}$ the terms with $n\ge N$ are at most $C_Nt^{-N/2}t^{C\delta(|\gamma'|+1)}$ on the vectors $\Lambda^{\gamma'}\tilde v$. Multiply by $\hat F'(\xi)$, integrate over $|\xi|\le t^{2\delta}$, and iterate over the generators in $\Lambda^\gamma$. So $\Lambda^\gamma\operatorname{Op}^\circ(F')\tilde v$ is, up to an error that is smaller than any given power of $t$, a finite sum of terms
\[
 t^{-n}\int_{|\xi|\le t^{2\delta}}\mathsf p(\xi)\,\hat F'(\xi)\,U(\exp_t\xi)\,\Lambda^{\gamma'}\tilde v\,d\xi,\qquad|\gamma'|\le|\gamma|,
\]
with polynomials $\mathsf p$ of degree $n$. Now all generators act on the smooth vector $\tilde v$ first, and only unitary operators follow. So we may add the part $|\xi|\ge t^{2\delta}$ of the integral, which is negligible. Polynomials in $\xi$ become derivatives of $F'$, and we get terms $t^{-n}\operatorname{Op}(\partial^\beta F')\Lambda^{\gamma'}\tilde v$ with $|\beta|=n$. This proves the bound. Apply $\operatorname{Op}(F)$ and use Lemma~\ref{vel:expand} for the vectors $\Lambda^{\gamma'}\tilde v$.
\end{proof}

\begin{lemma}\label{vel:conj}
Let $f,h$ be merge-invariant symbols of compact support in $k$ that do not depend on $t$, and let $h$ be one in a neighborhood of the support of $\nabla f$. Let $u$ be a direction and $A=K_u/t-P_u$. For every state $v$ on $2B_t$
\[
 \big\|[\operatorname{Op}_t(f),e^{iA}]\,v\big\|\le\frac Ct\,\|\operatorname{Op}_t(h)v\|+O(t^{-3/2}).
\]
The same holds on $\cH^{\otimes k}$ with the sum of the operators $A$ of the factors.
\end{lemma}
\begin{proof}
The operator $e^{iA}$ is a small motion. Let first $v$ be good for a grid. We compute in the tiles, where $e^{iA}$ acts as the product of the $e^{iA_T}$ by Lemma~\ref{vel:motion}(ii). For $\xi\in\R^5$ we have $U(\exp_t\xi)e^{iA_T}=e^{iA_T}U(\exp_t\xi')$ with $\xi'\in\R^6$, $\xi'=\xi+t^{-1}\mathsf B\xi+O(t^{-2}|\xi|)$, where $\mathsf B$ is a
fixed linear map. The new sixth component belongs to $\mathsf L/t$. So $\exp_t\xi'=\exp_t\xi\,\exp_tr$ with $r=t^{-1}\mathsf B\xi+O(t^{-2}(|\xi|+|\xi|^3))$. For $\xi=0$ we have $\xi'=0$ and $r=0$. So every term in the expansion of $r$ in powers of $1/t$ is a polynomial in $\xi$ without a constant term. As in the proof of Lemma~\ref{vel:expand}, replace a state by its smooth approximation and expand in $r\cdot\Lambda$. All operators on the left side are bounded, so the replacement costs a negligible error.
We obtain
\[
 [\operatorname{Op}(F),e^{iA_\otimes}]\tilde v=\frac1t\,e^{iA_\otimes}\sum_{T,i,j}c_{ij}\operatorname{Op}(\partial_{T,i}F)\Lambda_{T,j}\tilde v+O(t^{-3/2}),
\]
where $F=\chi_{\rm sp}f_{|S|}$. (By Lemma~\ref{vel:op}(iv) we may leave out the cutoffs $\chi_T$ here, up to a negligible error. The part $|\xi|\ge t^{2\delta}$ of $\operatorname{Op}(F)$ is discarded before we expand.) Now put $F'=\chi_{\rm sp}'(1-h_{|S|})$. By Lemma~\ref{vel:op}(iv) $\operatorname{Op}(F')v$ is, in the tiles, $v-\operatorname{Op}_t(h)v$ up to a negligible error. The operators in the commutator are bounded, so we may replace $\operatorname{Op}(F')v$ by $\operatorname{Op}^\circ(F')\tilde v$. This vector is smooth by Lemma~\ref{vel:local}, and we apply the same expansion to it. To every order it consists of terms $t^{-n}e^{iA_\otimes}\operatorname{Op}(\partial^\alpha F)\Lambda^\gamma\operatorname{Op}^\circ(F')\tilde v$ with $|\alpha|\ge1$, because $r$ has no constant term. Where $F'$ or one of its derivatives is not zero, $\chi_{\rm sp}$ is one and the derivatives of $f$ vanish. So these terms are negligible by Lemma~\ref{vel:local}, and the commutator is negligible on $v-\operatorname{Op}_t(h)v$. By Lemma~\ref{vel:good} this holds for every state $v$ on $2B_t$.

It remains to estimate the commutator on $v'=\operatorname{Op}_t(h)v$. By Proposition~\ref{vel:calc}(iv) this is a state on a ball of radius $Ct$. Decompose $v'=\sum_jv'_j$ as in Lemma~\ref{vel:good}, with $\|v'_j\|\le C\|v'\|$. By Lemma~\ref{vel:sv}, applied to the generators of the tiles, the smooth approximation of $v'_j$ satisfies
$\|\Lambda_{T,i}\tilde v'_j\|\le C\|v'\|$ up to a negligible error. The operators $\operatorname{Op}(\partial F)$ are bounded uniformly in $t$, because $F$ does not depend on $t$ and so $\int|\xi||\hat F|\le C$. The claim follows from the formula above.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/fig2_proof.pdf}
\caption{Geometric mechanism of the all-energy proof. (a)~On a spatial lattice row, Proposition~\ref{cor:collars} decomposes a mean-zero localized state of energy at most $y$ into a sum of $q>2n_0$ terms (up to localization error), each leaving one thin collar $\mathcal{C}_j$ empty; for $n\epsilon_D\le\frac12$, pinned-spin mixing (Lemma~\ref{lem:pins}) then decouples separated clusters $A_1,A_2$ up to $O(np\,e^{-\nu D/3})$ (Proposition~\ref{prop:products}). (b)~In the scaling limit, internal forces bend constituent paths inside a separated cluster $C_1$, yet cluster boost covariance keeps its centre of energy $x_C(t)=K_C/E_C+t\,P_C/E_C$ on a straight line (Proposition~\ref{lim:additive} and Lemma~\ref{vel:op}(i)); in rescaled coordinates $\mathsf{x}_c=x_c/t$, the energy-weighted convex function $R_\sigma$ ($\sigma\le\sigma_0(m,y)$) merges clusters within $|x_c-x_{c'}|\le c\epsilon t$ so weights stay smooth at collisions and $\frac{d^2}{dt^2}[t\,R_\sigma(x(t)/t)]\ge 0$ along straight-line motion (Section~\ref{vel:graf} and Proposition~\ref{vel:propest}).}
\label{fig:proof}
\end{figure}

\subsection{A convex function that merges close clusters}\label{vel:graf}
Fix $\epsilon\in(0,1)$. For a partition $a$ of the points of a configuration into clusters let $\#a$ be the number of clusters and
\[
 u_a(\lambda)=\sum_{C\in a}\frac{|k_C|^2}{E_C}-\epsilon^2\,\#a .
\]
Let $\vartheta$ be a smooth even probability density on $[-1,1]$, positive on $(-1,1)$, and for $\sigma>0$
\begin{equation}\label{vel:R}
 R_\sigma(\lambda)=\int\max_a\big(u_a(\lambda)+\sigma\epsilon^2h_a\big)\prod_a\vartheta(h_a)\,dh .
\end{equation}
A partition is \emph{$\sigma$-relevant} at $\lambda$ if $u_a\ge\max_bu_b-2\sigma\epsilon^2$. Only relevant partitions contribute to $R_\sigma$ near $\lambda$.

\begin{lemma}\label{vel:kmeans}
There are $\sigma_0,c,C>0$, depending on $m,y$ only, such that for $\sigma\le\sigma_0$ and every $\sigma$-relevant partition $a$ of a configuration $\lambda$:
\begin{enumerate}
\item points in different clusters of $a$ satisfy $|\mathsf x_c-\mathsf x_{c'}|\ge c\epsilon$, and points in the same cluster satisfy $|\mathsf x_c-\mathsf x_{c'}|\le C\epsilon$,
\item $R_\sigma$ is merge-invariant at the scale $c\epsilon$, and at fixed $E$ it is a convex function of $k$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\Phi(E,k)=|k|^2/E$. It is convex and homogeneous of degree one, and
\begin{equation}\label{vel:Phi}
 \Phi(E,k)+\Phi(E',k')-\Phi(E+E',k+k')=\frac{EE'}{E+E'}|\mathsf x-\mathsf x'|^2 ,\quad
 \frac{d^2}{ds^2}\Phi(E+s,k+s\mathsf x_0)=\frac{2E^2|\mathsf x-\mathsf x_0|^2}{(E+s)^3},
\end{equation}
where $\mathsf x=k/E$, $\mathsf x'=k'/E'$.

(i) In this proof $C$ and $C'$ are clusters, and $C_2$ is a constant that may change from line to line. If a cluster $C$ of a relevant partition contains two points at distance $D$, break it into its points. By \eqref{vel:Phi} the gain is at least $cD^2-n_0\epsilon^2$. So $D\le C_2\epsilon$.

Let $c\in C$, $c'\in C'$ be in different clusters of $a$, and $|\mathsf x_c-\mathsf x_{c'}|\le\epsilon'=c_2\epsilon$. If $|\mathsf x_C-\mathsf x_{C'}|\le\epsilon/\sqrt{8y}$, then merging $C$ and $C'$ costs at most $2y|\mathsf x_C-\mathsf x_{C'}|^2\le\epsilon^2/4$, since $\frac{EE'}{E+E'}\le\frac{E+E'}4\le2y$. It saves $\epsilon^2$. So $a$ is not relevant if $\sigma_0\le\frac14$. Let $|\mathsf x_C-\mathsf x_{C'}|\ge\epsilon/\sqrt{8y}$. Suppose first that $\mathsf x_c=\mathsf x_{c'}=\mathsf x_0$.
Move the mass at $\mathsf x_0$ between the two clusters: let $e=E_c+E_{c'}$, and let $(E_1,k_1)$, $(E_2,k_2)$ be the data of $C\setminus c$ and $C'\setminus c'$. (If $C\setminus c$ is empty, then $(E_1,k_1)=(0,0)$. We put $\Phi(0,0)=0$, and $\Phi(s,s\mathsf x_0)=s|\mathsf x_0|^2$ is linear and continuous at $s=0$.) The function
\[
 h(s)=\Phi(E_1+s,k_1+s\mathsf x_0)+\Phi(E_2+e-s,k_2+(e-s)\mathsf x_0),\qquad0\le s\le e,
\]
is convex, and $a$ corresponds to $s_0=E_c\in[\frac m2,e-\frac m2]$. By \eqref{vel:Phi} and since $|\mathsf x_0-\mathsf x_C|+|\mathsf x_0-\mathsf x_{C'}|\ge|\mathsf x_C-\mathsf x_{C'}|$, $h''\ge c_3|\mathsf x_C-\mathsf x_{C'}|^2$ for $|s-s_0|\le m/2$, with a constant $c_3>0$. So $h$ is at one of the end points larger than at $s_0$ by at least $c_4|\mathsf x_C-\mathsf x_{C'}|^2$, $c_4>0$. At the end points $c$ and $c'$ are in the same cluster, and the number of clusters is
not larger, since an empty cluster contributes zero to $h$ and is not counted. In general replace $k_{c'}$ by $E_{c'}\mathsf x_c$. The derivative of the difference of the values of the two partitions in $k_{c'}$ is twice the difference of the centres of the clusters that contain $c'$. It is at most $C_2|\mathsf x_C-\mathsf x_{C'}|$, since $C$ and $C'$ have diameter at most $C_2\epsilon\le C_2|\mathsf x_C-\mathsf x_{C'}|$. So the replacement changes the difference by at most $C_2\epsilon'|\mathsf x_C-\mathsf x_{C'}|$. For small $c_2$ this is less than half of the gain. So $a$ is worse than another partition by at least $c_5\epsilon^2$, $c_5>0$, and it is not relevant if $\sigma_0$ is small.

(ii) Let $|\mathsf x'-\mathsf x''|\le c\epsilon$ for two points of $\lambda$. Relevant partitions have both in one cluster. They correspond to the partitions of the merged configuration, with the same values $u_a$. The other partitions do not contribute. The functions $u_a$ are convex in $k$ and the maximum is convex and monotone in the $u_a$.
\end{proof}

For a vector $\eta=(\eta_c)$ with $\eta_c\in\R^2$ let $\eta_C=\sum_{c\in C}\eta_c$, and for a set $\mathcal A$ of partitions $|\eta|_{\mathcal A}^2=\sum_{a\in\mathcal A}\sum_{C\in a}|\eta_C|^2$. Let $\mathcal A_\sigma(\lambda)$ be the set of $\sigma$-relevant partitions. Derivatives in $k$ in the direction $\eta$ are denoted by $\partial_\eta$.

\begin{lemma}\label{vel:strict}
Let $2\sigma\le\sigma_0$. For $|k|\le C'$ and with constants that depend on $C',\epsilon,\sigma$
\[
 \partial_\eta^2R_{2\sigma}\ge c\,|\eta|^2_{\mathcal A_\sigma(\lambda)},\qquad |\partial_\eta^jR_\sigma|\le C|\eta|^j_{\mathcal A_\sigma(\lambda)}\quad(j\ge1).
\]
\end{lemma}
\begin{proof}
Let $\mathsf w_a=\partial R_{2\sigma}/\partial u_a$, the probability that $a$ wins in \eqref{vel:R}. If $a\in\mathcal A_\sigma$, it wins if $h_a$ is close to $1$ and all other $h_b$ are close to $-1$. So $\mathsf w_a\ge c$. By convexity of the maximum $\partial^2_\eta R_{2\sigma}\ge\sum_a\mathsf w_a\partial_\eta^2u_a$, and $\partial_\eta^2u_a=2\sum_C|\eta_C|^2/E_C$. The
second bound is the chain rule, since $R_\sigma$ is a smooth function of the $u_a$ with $a\in\mathcal A_\sigma$, and $\partial_\eta u_a=2\sum_C\mathsf x_C\cdot\eta_C$.
\end{proof}

We use this for finitely many values $\epsilon^{(1)}>\dots>\epsilon^{(I)}$ of $\epsilon$ at the same time and write $R_\sigma$, $|\eta|_{\mathcal A_\sigma}^2$ for the sums over them. The class $\mathcal S_{\rm loc}$ consists of the merge-invariant functions $f$ of configurations that are smooth, uniformly in $t$, on every set $|k|\le C'$, and satisfy there $|\partial^j_\eta f|\le C_j|\eta|^j_{\mathcal A_\sigma(\lambda)}$, $j\ge1$, for a fixed $\sigma\le\sigma_0/8$. The constants may depend on $C'$. It is an algebra, and it contains $R_\sigma$. Let
$\mathsf w^{(i)}_a=\partial R_\sigma/\partial u_a$ at $\epsilon=\epsilon^{(i)}$. For all smooth symmetric functions $h_n$ of $n$ points, $\sum_a\mathsf w_a^{(i)}(\lambda)\,h_{\#a}\big((\lambda_C)_{C\in a}\big)$ belongs to $\mathcal S_{\rm loc}$. This follows as in the last proof. The class $\mathcal S$ consists of the elements of $\mathcal S_{\rm loc}$ that are constant for large $|k|$. They are symbols. We call a merge-invariant function of configurations a \emph{local symbol} if it has the bounds of a symbol on every set $|k|\le C'$, with constants that may depend on $C'$. Its product with a symbol of compact support in $k$ is a symbol. If $f\in\mathcal S$ has compact support in $k$ and
$f'\in\mathcal S_{\rm loc}$, then $ff'\in\mathcal S$. For example $\chi(R_\sigma/\ell)\in\mathcal S$ for smooth $\chi$ that vanishes on $[2,\infty)$, since $R_\sigma\ge\sum_c|k_c|^2/E_c-C$.

\subsection{Propagation estimates}\label{vel:prop}
Write $\langle f\rangle_t=\langle v_t,\operatorname{Op}_t(f)v_t\rangle$ with $v_t=e^{-itH}v$, and let $v$ be controlled from $t_1$ on. In all sums over $t\ge t_1$ we may then replace $v_t$ by a state on $3B_t$. The bounds below hold uniformly in $v$ and $t_1$, in the space $\cH$ and in $\cH^{\otimes k}$, where a configuration is the union of the configurations of the factors.

\begin{lemma}[Large velocities]\label{vel:max}
Let $\chi$ be smooth and nonincreasing, $\chi=1$ on $(-\infty,1]$ and $\chi=0$ on $[2,\infty)$. There is $\ell_1$ such that for $\ell\ge\ell_1$ and $\chi_\ell=\chi(R_\sigma/\ell)$
\[
 \sum_{t\ge t_1}\frac1t\big\langle|\chi'(R_\sigma/\ell)|\big\rangle_t\le C .
\]
If $v\in\mathcal D$, then $\|(1-\operatorname{Op}_t(\chi_\ell))v_t\|\to0$.
\end{lemma}
\begin{proof}
We have $\mathsf Du_a=2\sum_C\mathsf x_C\cdot(p_C-k_C)\le2\sum_CE_C(2|\mathsf x_C|-|\mathsf x_C|^2)$, because $|p_C|\le2E_C$. This is at most $C-\sum_CE_C|\mathsf x_C|^2\le C-u_a$. Since $\mathsf DR_\sigma=\sum_a\mathsf w_a\mathsf Du_a$ and $\sum_a\mathsf w_a=1$, we get $\mathsf DR_\sigma\le C-R_\sigma\le-\frac12R_\sigma$ where $R_\sigma\ge\ell_1$. So $\mathsf D\chi_\ell=\chi'(R_\sigma/\ell)\mathsf DR_\sigma/\ell\ge\frac12|\chi'(R_\sigma/\ell)|$.
Sum \eqref{vel:flow} for $f=\chi_\ell$ over $t$, and use that $\langle\chi_\ell\rangle_t$ is bounded. Proposition~\ref{vel:calc}(iii) gives the claim, as $\sum t^{-1-\delta/2}<\infty$.

For the second claim let $a_\ell(t)=\langle1-\chi_\ell\rangle_t$. Up to a summable error it does not increase, so it has a limit. For $\ell'>\ell$ the function $\chi_{\ell'}-\chi_\ell$ is an average of functions $|\chi'(R_\sigma/\ell'')|$ with $\ell\le\ell''\le\ell'$, up to a factor. So $\sum_tt^{-1}(a_\ell(t)-a_{\ell'}(t))<\infty$, and the limits of $a_\ell$ and
$a_{\ell'}$ agree. Let $a(\varrho)$ be the supremum over $t\ge1$ of the norm of the part of $v_t$ outside the ball of radius $\varrho t$. By Lemma~\ref{lem:filter} $v$ is, for each $\varepsilon'>0$, a finite sum of vectors $c_ke^{-(k+1)H}E_Bg$ up to $\varepsilon'$. So Proposition~\ref{lim:loc} gives $a(\varrho)\le\varepsilon'+C_{\varepsilon'}e^{-c\varrho}$ for large $\varrho$, and $a(\varrho)\to0$. If $\ell'\ge C\varrho^2$, then $1-\chi_{\ell'}$ vanishes on the configurations with all $|\mathsf x_c|\le2\varrho$. By Proposition~\ref{vel:calc}(iv) the limit of $a_{\ell'}$ is at most $Ca(\varrho)$. Now let $\varrho\to\infty$.
\end{proof}

Fix $\ell\ge\ell_1$ and write $\chi_\ell$ for this cutoff. Let $\eta=(p_c-k_c)_c$, $q_1=\partial_\eta^2R_{2\sigma}$ and $q_2=\partial_\eta^2R_{4\sigma}$, where the derivatives act on $R$ only. These are local symbols, and by Lemma~\ref{vel:strict} $q_1\ge c|\eta|^2_{\mathcal A_\sigma}$ and $q_2\ge c|\eta|^2_{\mathcal A_{2\sigma}}$ where $\chi_\ell\ne0$.

Let $s=(q_1+t^{-\delta/4})^{1/2}$, a local symbol, and let $\chi$ be the fourth power of a smooth function. We check that the functions made from $s$ that we quantize are symbols. On the support of $\chi_\ell$ the function $q_1$ is smooth with bounded derivatives. So the derivatives of $s$ of order $j\ge1$ are at most $Ct^{(\delta/4)(j-1/2)}$.
Since $s\ge t^{-\delta/8}$, the derivatives of $(\chi_\ell s)^{1/2}$ and of $1/s$ of order $j\ge1$ are at most $C_jt^{\delta(j+1)/4}\le C_jt^{\delta j/2}$. The function $1/s$ is not bounded, and we use it only in the quotient $b=\mathsf Df/s$ below, which is bounded, with derivatives of order $j\ge1$ at most $C_jt^{\delta(j+1)/4}$. So $\chi_\ell s$, $(\chi_\ell s)^{1/2}$ and $b$ are symbols. All of them are merge-invariant, for a slightly smaller $\epsilon_0$. The difference of $s$ at the times $t+1$ and $t$ is $O(t^{-1-\delta/8})$.

\begin{proposition}\label{vel:propest}
We have
\[
 \sum_{t\ge t_1}\frac1t\langle\chi_\ell\,(q_1+q_2)\rangle_t\le C,\qquad \sum_{t\ge t_1}\frac1t\langle\chi_\ell\,s\rangle_t\le C .
\]
\end{proposition}
\begin{proof}
Note $\mathsf Dk=\eta$, $\mathsf Dp=0$ and $\mathsf D\eta=-\eta$. In this proof $R$ stands for the function $R_{2\sigma}$ and not for the scale of the lattice. Let $g=\mathsf DR+R=\partial_\eta R+R$. Then
\[
 \mathsf Dg=\partial_\eta^2R-\partial_\eta R+\partial_\eta R=q_1 .
\]
So $\mathsf D(\chi_\ell g)\ge\chi_\ell q_1-C|\chi'(R_\sigma/\ell)|$, and $\chi_\ell g$ is bounded. Sum \eqref{vel:flow} for $\chi_\ell g$ and use Lemma~\ref{vel:max}. The same works for $R_{4\sigma}$.

For the second estimate we compute $\mathsf Dq_1=\partial_\eta^3R-2q_1$. We claim
\begin{equation}\label{vel:third}
 |\partial_\eta^3R|\le C\,q_1^{1/2}\,|\eta|^2_{\mathcal A_{2\sigma}}\qquad\text{where }\chi_\ell\ne0 .
\end{equation}
Let $\hat R$ be defined as $R$, but with the partitions $a\in\mathcal A_{2\sigma}(\lambda)$ only. It agrees with $R$ near $\lambda$ and is convex. Let $h(\tau)=\partial_\eta^2\hat R(k+\tau\eta)\ge0$. For $|\tau|\le1/|\eta|_{\mathcal A_{2\sigma}}$ we have $|h''(\tau)|\le C|\eta|^4_{\mathcal A_{2\sigma}}$, since only the $\eta_C$ with $C\in a\in\mathcal A_{2\sigma}$ enter.
A nonnegative function with $|h''|\le B$ on $[-\tau_0,\tau_0]$ satisfies $|h'(0)|\le\sqrt{2Bh(0)}+2h(0)/\tau_0$. As $h(0)=q_1\le C|\eta|^2_{\mathcal A_{2\sigma}}$, this proves \eqref{vel:third}. Hence
\[
 \mathsf Ds=\frac{\mathsf Dq_1}{2s}\le-\frac{q_1}s+C|\eta|^2_{\mathcal A_{2\sigma}}\le-s+t^{-\delta/8}+Cq_2 .
\]
The dependence of $s$ on $t$ gives a further term $O(t^{-1-\delta/8})$ in \eqref{vel:flow}. So $\mathsf D(\chi_\ell s)\le-\chi_\ell s+C\chi_\ell q_2+C|\chi'(R_\sigma/\ell)|+Ct^{-\delta/8}$. Sum over $t$.
\end{proof}

\subsection{Limits}
For every $t$ the maps $\iota_G$, $\mathcal J$ and $\operatorname{Op}_t(f)$ are given by explicit formulas, for example $\iota_Gv=\varphi_E(H_\otimes)e^{-H_\otimes}w_\otimes$, where $w=E_{A^d}\varphi(H)e^Hv$ is read on the product. So $\operatorname{Op}_t(f)$ is a bounded linear operator on the space of the vectors with energies at most $4y$: first apply $E_{\frac{10}3B_t}$ and a cutoff in the energy, which gives a state on $\frac72B_t$. By Proposition~\ref{vel:calc}(iii) its norm is bounded uniformly in $t$. Let
$\cH_{\le y}$ be the space of the vectors in $\cH\ominus\C\Omega$ with energies at most $y$, and $\cH^{\otimes k}_{\le y}$ the space of the vectors in $\cH^{\otimes k}$ that are orthogonal to $\Omega\otimes\dots\otimes\Omega$ and have total energies at most $y$. The following limits are taken on these spaces, for the \emph{fixed} $y$ of this section. (Configurations and symbols depend on $y$.) The maps $\Omega_\pm$ below do not depend on $y$, and they are defined on the whole space.

\begin{theorem}\label{vel:limits}
Let $f\in\mathcal S$ have compact support in $k$ and not depend on $t$.
\begin{enumerate}
\item The strong limit $f_\infty=\lim_{t\to\infty}e^{itH}\operatorname{Op}_t(f)e^{-itH}$ exists on $\cH_{\le y}$. It commutes with $H$, $P$, and $(ff')_\infty=f_\infty f'_\infty$, $f_\infty^*=\bar f_\infty$. If $f=1$ where $\chi_\ell\ne0$ for some $\ell\ge\ell_1$, then $f_\infty=1$.
\item Let $D_1,\dots,D_k$ be bounded open sets in the plane, for example discs, with positive mutual distances, and let $f(\lambda)\neq0$ only if all $\mathsf x_c$ lie in $D_1\cup\dots\cup D_k$ and each $D_i$ contains at least one of them. Let $\epsilon_1$ be small compared with the distances. Let $\mathcal J_D$ be the product map for the regions $tD_i^{C\epsilon_1}$, $\iota_D$ its inverse, and $H_D=H_1+\dots+H_k$ on $\cH^{\otimes k}$. Then the strong limits
\begin{align*}
 W_f&=\lim_{t\to\infty}e^{itH_D}\,\iota_D\operatorname{Op}_t(f)\,e^{-itH}:\ \cH_{\le y}\to\cH^{\otimes k}_{\le y},\\
 W_f^*&=\lim_{t\to\infty}e^{itH}\,\mathcal J_D\operatorname{Op}_t(\bar f)\,e^{-itH_D}:\ \cH^{\otimes k}_{\le y}\to\cH_{\le y}
\end{align*}
exist. In the second one $f$ is regarded as a symbol for $\cH^{\otimes k}$, which vanishes unless the points of the $i$th factor lie in $D_i$. In particular $\operatorname{Op}_t(\bar f)$ vanishes on the vectors with a factor in the vacuum. They are adjoint to each other, $W_f$ intertwines $H$ with $H_D$ and the total momenta, its values are occupied, and $W_{f'}^*W_f=(\bar f'f)_\infty$.
\end{enumerate}
\end{theorem}
\begin{proof}
It suffices to prove the convergence in (ii). For (i) replace $\cH^{\otimes k}$ by $\cH$ and $\iota_D$ by $1$. By Proposition~\ref{vel:calc}(iv) $\operatorname{Op}_t(f)v_t$ is a state on the union of the $tD_i^{C\epsilon_1}$, so $\iota_D$ may be applied. We claim that for every symbol $f'$ with support as in (ii)
\begin{equation}\label{vel:across}
 \iota_D\operatorname{Op}_t(f')v_t=\operatorname{Op}_t(f')\,\iota_D\operatorname{Op}_t(\tilde f)v_t+O(t^{-1/2}),
\end{equation}
where $\tilde f=1$ on the support of $f'$ and $\tilde f$ has its support as in (ii), with slightly larger sets. The same holds with a product of two symbols in place of $f'$, one of them on each side of $\iota_D$. Indeed, both sides are computed in a grid, where the tiles near $tD_i$ belong to the $i$th factor, and there the symbols are the same function of the same points.

Let $u\in\mathcal D$ and $X_t=e^{itH_D}\iota_D\operatorname{Op}_t(f)e^{-itH}$. As in \eqref{vel:flow}, by Lemma~\ref{vel:motion}(ii),
\begin{equation}\label{vel:step}
 (X_{t+1}-X_t)u=\frac1{t+1}e^{itH_D}\iota_D\operatorname{Op}_t(\mathsf Df)u_t+O(t^{-3/2}) .
\end{equation}
Since $f\in\mathcal S$ we have $|\mathsf Df|\le C|\eta|_{\mathcal A_\sigma}\le Cs$, and we may choose $\ell$ with $\chi_\ell=1$ on the support of $f$. Let $b=\mathsf Df/s$. This is a bounded symbol with the support of $f$, and $\mathsf Df=(\chi_\ell s)^{1/2}\,b\,(\chi_\ell s)^{1/2}$. Let $w\in\cH^{\otimes k}$ be controlled from $t_1$ on, for the evolution $H_D$, and $w_t=e^{-itH_D}w$. By \eqref{vel:across} and Proposition~\ref{vel:calc}(iii)
\[
 \langle w_t,\iota_D\operatorname{Op}_t(\mathsf Df)u_t\rangle=\big\langle\operatorname{Op}_t\big((\chi_\ell s)^{1/2}\big)w_t,\ \iota_D\operatorname{Op}_t(b)\operatorname{Op}_t\big((\chi_\ell s)^{1/2}\big)u_t\big\rangle+O(t^{-1/4}).
\]
By the Cauchy--Schwarz inequality for the sum over $t$,
\begin{equation}\label{vel:cook}
 \sum_{t\ge t_1}|\langle w,(X_{t+1}-X_t)u\rangle|\le C\Big(\sum_{t\ge t_1}\frac1t\langle\chi_\ell s\rangle_{w,t}+Ct_1^{-\delta/2}\Big)^{1/2}\Big(\sum_{t\ge t_1}\frac1t\langle\chi_\ell s\rangle_{u,t}+Ct_1^{-\delta/2}\Big)^{1/2}+Ct_1^{-1/4}.
\end{equation}
By Proposition~\ref{vel:propest}, for $\cH^{\otimes k}$ and for $\cH$, the first factor is bounded uniformly in $w$ and $t_1$, and the second one tends to zero as $t_1\to\infty$.

We use this for $w$ close to $X_{t_1}u$. The vector $e^{-it_1H_D}X_{t_1}u=\iota_D\operatorname{Op}_t(f)u_{t_1}$, $t=t_1$, is up to a negligible error a state of size $C$ on $\frac74B_{t_1}$ with energies at most $3y$. It is occupied, because $f$ vanishes unless each $D_i$ contains one of the $\mathsf x_c$. By Lemma~\ref{vel:seed} for $\cH^{\otimes k}$, after division by a constant that depends on $f$ only, $X_{t_1}u=w+e$ with a seed $w$ at $t_1$ and $\|e\|\to0$ as $t_1\to\infty$. The error $e$ does not enter the sum: since the $X_t$ are uniformly bounded, $|\langle e,(X_t-X_{t_1})u\rangle|\le C\|e\|$
for all $t$. So
\[
 \lim_{t_1\to\infty}\ \sup_{t\ge t_1}\big|\langle X_{t_1}u,X_tu\rangle-\|X_{t_1}u\|^2\big|=0 .
\]
Next, $\|X_tu\|^2=\langle|f|^2\rangle_{u,t}+O(t^{-1/2})$ converges, by the same estimate for the symbol $|f|^2\in\mathcal S$ in $\cH$, with $w=u$. Hence $\|X_tu-X_{t_1}u\|^2\to0$ as $t\ge t_1\to\infty$. This proves the existence of $W_f$ on a dense set of vectors with energies at most $y$, and the $X_t$ are uniformly bounded. The proof for the other limit is the same. The two families are adjoint to each other up to negligible errors. The intertwining relation holds for integer
times by construction and for all times and translations by Proposition~\ref{vel:calc}(ii), since a small motion by $O(1)$ changes the symbols by $O(1/t)$. Products follow from Proposition~\ref{vel:calc}(iii), and the last claim of (i) from Lemma~\ref{vel:max}.
\end{proof}

\subsection{Particles and scattering states}
Let $\cH_{\rm p}$ be the closed span of the eigenvectors of the mass operator $M$ in $\cH\ominus\C\Omega$. We call its elements \emph{particle states}. Let $\mathsf f_\epsilon=\mathsf w_a$ for the partition $a$ with one cluster, at the scale $\epsilon$. A vector $u\in\cH_{\le y}$ is \emph{slow} if
$\langle\chi_\ell(1-\mathsf f_\epsilon)\rangle_{u,t}\to0$ for every $\epsilon>0$ and every $\ell\ge\ell_1$, where $\epsilon$ is one of the scales in $R_\sigma$. The other scales do not matter: for two lists of scales use the calculus for their union, in which both cutoffs $\chi_\ell$ have the limit one. Since $(\chi_\ell)_\infty=1$ this says that $e^{-itH}u=\operatorname{Op}_t(\chi_\ell\mathsf f_\epsilon)e^{-itH}u+o(1)$: at late times all excitations are within distance $C\epsilon t$ of each other.

\begin{lemma}\label{vel:particle}
Particle states are slow. Let $f$ be a smooth merge-invariant symbol of compact support in $k$ that does not depend on $t$, and let $x\in\cH_{\rm p}$ have energies at most $y$. Then $e^{itH}\operatorname{Op}_t(f)e^{-itH}x\to f_{\rm one}(H,P,P)x$, where $f_{\rm one}$ is the value of $f$ at one point. That is, the configuration consists of one point with $k=p$. For $f\in\mathcal S$ the limit is $f_\infty x$. The same holds for $x\in\cH_{\rm p}^{\otimes k}$, with one point for each factor.
\end{lemma}
\begin{proof}
Let $\operatorname{Op}(f_{\rm one})$ be the quantization of $\chi_{\rm sp}f_{\rm one}$ with the representation $U$ on the whole space.

\emph{One tile.} Let $v$ be a state on a ball of radius $t^{1/2}$ about a point $b$, $|b|\le Ct$. Choose a grid of side $\epsilon_1t$ with $b$ in the centre of a tile. Then $v$ is good for this grid, and only this tile is not in the vacuum. By Proposition~\ref{vel:calc}(i) and Lemma~\ref{vel:motion}(ii) $\operatorname{Op}_t(f)v=\operatorname{Op}(f_{\rm one})v$ up to a negligible error, uniformly in $b$ and $v$.

\emph{Eigenvectors.} Let $Mx=\mu x$, and let $x$ have energies at most $y$ and norm less than one. Then $e^{-itH}x=A_tx$ with $A_t=e^{-it\sqrt{\mu^2+P^2}}$. Given $\varepsilon'>0$ choose $x'\in\mathcal D$ with $\|x-x'\|\le\varepsilon'$. (The vector $A_tx'$ is not the time evolution of $x'$, and this does not matter.) On the momenta of $x'$ the function $A_t$ is a
superposition $\int\hat a_t(b)U(b)\,db$ of translations, where $\int|\hat a_t|\le Ct^2$ and the part $|b|\ge Ct$ is negligible. By Lemma~\ref{lem:ql} $x'$ is a state on the ball of radius $t^{1/2}$ about $0$ for large $t$. Translations act geometrically, so $U(b)x'$ is a state on the ball about $b$. Apply the first step to each $U(b)x'$ and integrate: $\operatorname{Op}_t(f)A_tx'=\operatorname{Op}(f_{\rm one})A_tx'$ up to $t^2$ times a
negligible error. Both operators are bounded uniformly in $t$, so $\limsup_t\|(\operatorname{Op}_t(f)-\operatorname{Op}(f_{\rm one}))e^{-itH}x\|\le C\varepsilon'$ for every $\varepsilon'$.

\emph{The limit.} By Lemma~\ref{vel:op}(i) $e^{itH}\operatorname{Op}(f_{\rm one})e^{-itH}$ is the quantization of $f_{\rm one}(E,p,k+p)$. The generators $\xi\cdot(H,P,K/t+P)$ converge to $\xi\cdot(H,P,P)$ on smooth vectors, so their unitary groups converge strongly. By dominated convergence the quantization converges strongly to $f_{\rm one}(H,P,P)$. Finite sums of eigenvectors and limits follow. For
$f=\chi_\ell(1-\mathsf f_\epsilon)$ we have $f_{\rm one}=0$, so particle states are slow. For $x\in\cH_{\rm p}^{\otimes k}$ argue in the same way, with one ball and one translation for each factor.
\end{proof}

Let $D=(D_1,\dots,D_k)$, $k\ge1$, be bounded open sets with positive mutual distances. We say that $x\in\cH_{\rm p}^{\otimes k}$ is \emph{adapted} to $D$ if it has bounded energy (we then choose $y$ so large that the total energy of the vectors in question is at most $y$) and the velocity $P_i/H_i$ of the $i$th factor has its spectral support in a compact subset of $D_i$, for every $i$. Let $x_t=e^{-itH_D}x$, and let $\mathcal J_D$ be the product map for the regions $tD_i$, with any bound for the energy that is large enough for $x$. For $k=1$ let $\mathcal J_D=\varphi(H)E_{tD_1}$ with a cutoff $\varphi$ that is one on the energies of $x$.

\begin{lemma}[Every localized approximation gives the same limit]\label{vel:approx}
Let $x$ be adapted to $D$.
\begin{enumerate}
\item The limit $\Omega_+x=\lim_{t\to\infty}e^{itH}\mathcal J_Dx_t$ exists, and $\|\Omega_+x\|=\|x\|$. It does not depend on $D$ and on the bound for the energy.
\item If $\|b_t-x_t\|\to0$, then $e^{itH}\mathcal J_Db_t\to\Omega_+x$.
\item Let $f\in\mathcal S$ have its support as in Theorem~\ref{vel:limits}(ii), for sets $D_i'$ whose closure is contained in $D_i$, and let $f$ be one near the configurations with one point $k_i=p_i$ for each factor that occur in $x$. Then $\Omega_+x=W_f^*x$.
\item Let $x=x_1\otimes\dots\otimes x_k$, and let $f_i\in\mathcal S$ vanish unless all $\mathsf x_c$ are in $D_i'$, with $D_i'$ as in (iii), and be one near the configurations with one point $k=p$ that occur in $x_i$. Then $\Omega_+x$ is the limit of
$e^{itH}\mathcal J_D\big(\operatorname{Op}_t(f_1)e^{-itH}x_1\otimes\dots\otimes\operatorname{Op}_t(f_k)e^{-itH}x_k\big)$, that is, of products of localized states of the single particles.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $f$ be as in (iii). There are such functions, for example $\sum_a\mathsf w_a\,h(\lambda_C;C\in a)$ at a small scale $\epsilon$, where $h$ is one if there is exactly one point near each of the compact sets of velocities, and zero if this is not so with slightly larger sets. By Lemma~\ref{vel:particle} the vectors $b_t^0=\operatorname{Op}_t(\bar f)x_t$ satisfy $b_t^0-x_t\to0$, since $\bar f=1$ where $f=1$. For small $\epsilon_1$ they are states of size $C\|x\|$ on the product of the regions $tD_i'^{\,C\epsilon_1}\subset tD_i$, by Proposition~\ref{vel:calc}(iv).
The map $\mathcal J_D$ and the product map in Theorem~\ref{vel:limits}(ii) for the sets $D_i'$ read $b_t^0$ as the same function of the spins, up to exponentially small errors, and the cutoffs in the energy act as one. So $e^{itH}\mathcal J_Db_t^0\to W_f^*x$. The operators $\mathcal J_D$ have norm at most two. Hence $e^{itH}\mathcal J_Db_t\to W_f^*x$ for all $b_t$ with $b_t-x_t\to0$. For $b_t=x_t$ this is the existence of the limit in (i), and it proves (ii) and (iii).
Since $\mathcal J_D$ is almost isometric on states,
\begin{equation}\label{vel:norm}
 \|\Omega_+x\|=\lim_{t\to\infty}\|\mathcal J_Db_t^0\|=\lim_{t\to\infty}\|b_t^0\|=\|x\| .
\end{equation}
Let $x$ be adapted to $\tilde D$ too, with the same order of the factors. Then it is adapted to the sets $D_i\cap\tilde D_i$. Choose $D_i'$ with closure in $D_i\cap\tilde D_i$ and $f$ for these. By (iii), for $D$ and for $\tilde D$, both limits are $W_f^*x$. Finally (iv) is (ii), since $\operatorname{Op}_t(f_i)e^{-itH}x_i-e^{-itH}x_i\to0$ by Lemma~\ref{vel:particle} for one factor. The limits exist along real times too: for the times $t+\tau$, $0\le\tau\le1$, apply the result to the vectors $e^{-i\tau H_D}x$, which form a compact set, and note that $e^{-i\tau H}$ commutes with the product maps on states up to negligible errors, by Lemma~\ref{vel:motion}.
\end{proof}

\begin{proposition}\label{vel:HR}
$\Omega_+$ extends, with $\Omega_+\Omega=\Omega$ and $\Omega_+x=x$ for $x\in\cH_{\rm p}$, to an isometry of the symmetric Fock space over $\cH_{\rm p}$ into $\cH$ that intertwines the representations of the connected Poincar\'e group.
\end{proposition}
\begin{proof}
\emph{Scalar products.} Let $x=x_1\otimes\dots\otimes x_k$ be adapted to some $D$. The vector of the Fock space that belongs to $x$ is $a^*(x_1)\cdots a^*(x_k)\Omega$, that is, $(k!)^{1/2}$ times the projection of $x$ to the symmetric tensors. It does not depend on the order of the factors, and it has the norm of $x$, because the $x_i$ are orthogonal to each other. We denote it by $[x]$. For two such vectors $x$, $x'$ with $k$ and $k'$ factors $\langle[x],[x']\rangle=\sum_\pi\langle x,\pi x'\rangle$ if $k=k'$, with the sum over the permutations of the factors, and it is zero if $k\ne k'$. We show that
\begin{equation}\label{vel:fock}
 \langle\Omega_+x,\Omega_+x'\rangle=\langle[x],[x']\rangle .
\end{equation}
Then $[x]\mapsto\Omega_+x$ extends to a linear isometry of the span of the vectors $[x]$, because the norm of a finite linear combination is a sum of such scalar products. These vectors span a dense subspace of the $k$-particle space, because the set of momenta with two equal velocities has measure zero in the realization $\cH\ominus\C\Omega=L^2(\R^2,dP)\otimes\mathfrak h$ of Section~\ref{sec:fibers2}, which does not depend on the present section.

Both sides of \eqref{vel:fock} are sesquilinear in the $x_i$ and $x_i'$, and continuous. Take a fine grid of closed squares in the plane of the velocities, and shrink each square a little about its centre. The velocities outside of the shrunken squares have small weight in all $x_i$ and $x_i'$, because the lines of the grid have weight zero. So we may assume that each factor has its velocities in one of finitely many squares $Z_1,Z_2,\dots$ with positive mutual distances. If the grid is fine, the factors of $x$ belong to different squares, and so do those of $x'$. By Lemma~\ref{vel:approx}(i) we may use small disjoint neighborhoods of
these squares in place of $D$ and $D'$, and by (ii) and (iii) occupied states $b_t=\operatorname{Op}_t(f)x_t$ and $b_t'=\operatorname{Op}_t(f')x_t'$ on them.

If a square $Z$ occurs for $x$ and not for $x'$, the function $\mathcal J_Db_t$ has mean zero with respect to the spins over the neighborhood of $tZ$, given all other spins that occur, up to a small error by Lemma~\ref{lem:pins}, and the other function does not depend on these spins. So the limit of the scalar products is zero. The right side of \eqref{vel:fock} is zero too. If the same squares occur, then $k=k'$, and there is one permutation $\pi$ of the factors that matches the squares. The two product maps differ by $\pi$, and since they are almost isometric, the limit is $\langle x,\pi x'\rangle$. All other permutations contribute zero to \eqref{vel:fock}. For $k=1$ the lemma gives $\Omega_+x=x$, and $\Omega_+\Omega=\Omega$ is the case $k=0$.

\emph{Covariance.} For translations see Theorem~\ref{vel:limits}(ii). A rotation of the plane acts on local functionals geometrically. It maps $\operatorname{Op}_t(f)$ to the operator of the rotated symbol, computed in a rotated grid, and Proposition~\ref{vel:calc}(i) holds for rotated grids as well. (The rotated tiles are rounded to unions of unit squares. This moves their boundaries by a bounded distance, which is small compared with the width of the collars. The rotation maps $\mathcal J_D$ to the product map of the rotated sets, up to an exponentially small error on states, by Lemma~\ref{lim:compact} and Proposition~\ref{lim:additive}.) Now consider the boosts. The generators are unbounded, so we move in
steps of size $1/t$. Let $K_D$ and $P_D$ be the sums of the operators $K_u$ and $P_u$ of the factors. Let $x$ be a product of particle states of bounded energy with velocities in disjoint compact sets. These $x$ span a dense subspace. We may choose the discs $D_i$ and a small $b>0$, depending on $x$, such that the velocities of the $i$th factor of $x_{b'}=e^{ib'K_D}x$ lie in a compact subset of the interior of $D_i$ for all $0\le b'\le b$. (Decompose the velocities if necessary.) Let $f$ be real, and one near all configurations with one point $k_i=p_i$ in each factor that occur for these $b'$, with its support as in Lemma~\ref{vel:approx}(iii). So $\Omega_+x_{b'}=W_f^*x_{b'}$ for all these $b'$.
Given $\varepsilon'>0$ choose $x''$ with $\|x-x''\|\le\varepsilon'$ in $\mathcal D^{(k)}$, and put $x''_{b'}=e^{ib'K_D}x''$. By Lemma~\ref{vel:tails} $w_{b'}=e^{-itH_D}x''_{b'}$ is a state on $2B_t$ up to $e^{-t^{\delta/5}}$, for large $t$ and uniformly in $b'$. Put
\[
 \Psi_t(b')=e^{itH}\mathcal J_D\operatorname{Op}_t(f)\,w_{b'} .
\]
Let $A=K_u/t-P_u$ and $A_D=K_D/t-P_D$. Since $e^{-itH}K_ue^{itH}=K_u-tP_u$, we have $e^{iK_u/t}e^{itH}=e^{itH}e^{iA}$ and $e^{-itH_D}e^{iK_D/t}=e^{iA_D}e^{-itH_D}$. The vector $\operatorname{Op}_t(f)w_{b'}$ is a state on the product of the regions $tD_i^{C\epsilon_1}$. So by Lemma~\ref{vel:motion}(ii), up to a negligible error,
\begin{equation}\label{vel:boost}
 \Psi_t(b'+\tfrac1t)-e^{iK_u/t}\Psi_t(b')=e^{itH}\mathcal J_D\big[\operatorname{Op}_t(f),e^{iA_D}\big]w_{b'} .
\end{equation}
Let $h$ be a merge-invariant symbol of compact support in $k$ that is one near the support of $\nabla f$ and zero near the configurations with one point $k_i=p_i$ in each factor that occur in the $x_{b'}$, $0\le b'\le b$. These form a compact set, on a neighborhood of which $f$ is one. (For example $h=\chi_\ell\,(1-f_2)$ with large $\ell$, where $f_2$ is formed like $f$ at a smaller scale $\epsilon$ and for smaller sets, so that $f=1$ near the support of $f_2$.) By Lemma~\ref{vel:particle} $\operatorname{Op}_t(h)e^{-itH_D}x_{b'}\to0$, uniformly in $b'\in[0,b]$, because the $x_{b'}$ form a compact set. So $\|\operatorname{Op}_t(h)w_{b'}\|\le C\varepsilon'$ for large $t$. By
Lemma~\ref{vel:conj} the norm of \eqref{vel:boost} is at most $C\varepsilon'/t$ for large $t$. Add up the at most $bt+1$ steps, where the last one may be shorter. Since the operators $e^{iK_u/t}$ are unitary,
\[
 \limsup_{t\to\infty}\|\Psi_t(b)-e^{ibK_u}\Psi_t(0)\|\le C\varepsilon' .
\]
Up to $C\varepsilon'$ the vectors $\Psi_t(b)$ and $\Psi_t(0)$ converge to $\Omega_+x_b$ and $\Omega_+x$. As $\varepsilon'$ is arbitrary, $\Omega_+x_b=e^{ibK_u}\Omega_+x$. The same holds with $x_{b'}$ in place of $x$, since the velocities of $x_{b'}$ lie in disjoint compact sets too. So the set of all $b\ge0$ such that $\Omega_+x_{b'}=e^{ib'K_u}\Omega_+x$ for $0\le b'\le b$ is open and closed in $[0,\infty)$.
\end{proof}

For massive particles on isolated shells the Haag--Ruelle theory gives maps with these properties. We do not need that the shells are isolated. For pairs of odd particles with a mass below $4m$ the two constructions agree (Theorem~\ref{same7:thm}).

\begin{lemma}[Chain rule]\label{vel:chain}
Let $\mathcal R=\operatorname{Ran}\Omega_+$. For $f$ as in Theorem~\ref{vel:limits}(ii) $W_f^*$ maps the vectors of $(\mathcal R\ominus\C\Omega)^{\otimes k}$ with total energies at most $y$ into $\mathcal R$.
\end{lemma}
\begin{proof}
Let $x_i=\Omega_+x_i'$, where $x_i'$ is a product of $n_i$ particle states with velocities in very small disjoint discs and with energies in very small intervals, such that the total energy of $x_1\otimes\dots\otimes x_k$ is at most $y$. These products span a dense subspace of the space in question, because the total energy has no eigenvalues on it. Then $e^{-itH_D}(x_1\otimes\dots\otimes x_k)$ is, up to an error that tends to zero, the product of the vectors $\mathcal J\operatorname{Op}_t(f_i)e^{-itH_{D^{(i)}}}x_i'$. These are localized states, on the small discs scaled by $t$, by Lemma~\ref{vel:approx} and Proposition~\ref{vel:calc}(iv). Write $f_\times$ for the symbol $\bar f$ on $\cH^{\otimes k}$, which vanishes unless the points of the $i$th factor lie in $D_i$.

First apply $\operatorname{Op}_t(f_\times)$ on $\cH^{\otimes k}$. If a small disc of $x'_i$ has a positive distance from $D_i$, the result is negligible by Lemma~\ref{vel:op}(iv), since $\epsilon_1$ is small compared with this distance. We may decompose the $x'_i$ such that every small disc has a positive distance from $D_i$ or lies in a slightly larger open set $D_i^+$, where the $D_i^+$ still have positive distances. In the remaining terms all small discs of $x'_i$ lie in $D_i^+$. So the small discs of different factors are disjoint, the product map
$\mathcal J'$ of all $\sum n_i$ regions exists, and on states on these regions $\mathcal J_D\circ(\mathcal J^{(1)}\otimes\dots\otimes\mathcal J^{(k)})=\mathcal J'$ up to an exponentially small error (Section~\ref{vel:conv}). In a grid each tile near one of the small discs belongs to one factor of each kind. So by Proposition~\ref{vel:calc}(i), for $\cH^{\otimes k}$ and for the tensor product of all $\sum n_i$ factors, the result is
$\mathcal J'\operatorname{Op}_t(f_\times\prod f_i)e^{-itH'}(x_1'\otimes\dots\otimes x_k')$ up to $O(t^{-1/2})$. By Lemma~\ref{vel:particle} the operators $e^{itH'}\operatorname{Op}_t(f_\times\prod f_i)e^{-itH'}$ converge on this vector to $g(x_1'\otimes\dots\otimes x_k')$, where $g$ is a bounded function of the energies and momenta of the $\sum n_i$ particles. So
by Lemma~\ref{vel:approx}(ii) the limit is $\Omega_+g(x_1'\otimes\dots\otimes x_k')$, a vector of $\mathcal R$.
\end{proof}

\paragraph{Time reflection.} Let $\Theta$ be the complex conjugation of functions of the row. It acts on $\mathcal K$ and maps the vector of a local functional to the one of the conjugate functional, so it is an antiunitary operator on $\cH$. The transfer operator, the translations and the operators $e^{\alpha K_u}$ with real $\alpha$ map real functions to real functions. So $\Theta$ commutes with $H$, $K_u$ and $M$, it changes the sign of $\mathbf P$, and it commutes
with the product maps. Put $\Omega_-=\Theta\Omega_+\Theta$, with $\Theta$ acting in each factor of the Fock space. Since $\Theta e^{itH}\Theta=e^{-itH}$, this is given by the limits $t\to-\infty$ in place of $t\to\infty$, and it has the properties of Proposition~\ref{vel:HR}.

\begin{theorem}\label{vel:complete}
Suppose that for every $y$ every slow vector is a particle state (Theorem~\ref{thm:slow}). Then $\cH=\operatorname{Ran}\Omega_+=\operatorname{Ran}\Omega_-$.
\end{theorem}
\begin{proof}
Since $\operatorname{Ran}\Omega_-=\Theta\operatorname{Ran}\Omega_+$, it suffices to consider $\Omega_+$. We show by induction on $n$ that $\mathcal R=\operatorname{Ran}\Omega_+$ contains all vectors with energies below $nm$. For $n=1$ there is only the vacuum. Assume the claim for $n$, let $u\perp\mathcal R$ have energies in $(0,y]$ with $y<(n+1)m$. We show that $u$ is slow. Then $u\in\cH_{\rm p}\subset\mathcal R$, so $u=0$.

\emph{Partition into discs.} Choose $I=n_0+1$ scales $1>\epsilon^{(1)}>\dots>\epsilon^{(I)}$, where each quotient $\epsilon^{(i+1)}/\epsilon^{(i)}$ is small, and let $\mathsf w^{(i)}_a$ be the weights at the scale $\epsilon^{(i)}$. Let $a_i$ be relevant at the scale $\epsilon^{(i)}$. By Lemma~\ref{vel:kmeans} the clusters of $a_{i+1}$ have diameter at most $C\epsilon^{(i+1)}$, less than the distances
$c\epsilon^{(i)}$ between the clusters of $a_i$. So each cluster of $a_{i+1}$ lies in one of $a_i$, and $\#a_i\le\#a_{i+1}$. Since $\#a_i\le n_0$, there is $i$ with $\#a_i=\#a_{i+1}$, and then $a_i=a_{i+1}$. Take for each $a_i$ a partition with the largest weight, which is bounded below by a constant. Therefore
\[
 \theta=\sum_{i=1}^{I-1}\sum_a\mathsf w_a^{(i)}\mathsf w_a^{(i+1)}
\]
is bounded below by a positive constant. If the term $(i,a)$ is not zero, the clusters of $a$ have diameter at most $C\epsilon^{(i+1)}$ and distances at least $c\epsilon^{(i)}$. Let $\sum_j\varpi_j=1$ be a smooth partition of unity on the plane into functions with support in discs of radius $\epsilon^{(i+1)}$. Multiply the term $(i,a)$ by $\prod_{C\in a}\sum_j\varpi_j(\mathsf x_C)$ and expand, collecting the
terms with the same set $\{j_1,\dots,j_k\}$, $k=\#a$. This gives a decomposition $\chi_\ell=\sum_bf_b$ into finitely many functions in $\mathcal S$. (We have $\theta\in\mathcal S_{\rm loc}$, and $\theta$ is bounded below. So $1/\theta\in\mathcal S_{\rm loc}$ and $\chi_\ell/\theta\in\mathcal S$.) Here $f_b(\lambda)\ne0$ implies that all $\mathsf x_c$ lie in discs $D_1,\dots,D_k$ of radius $C\epsilon^{(i+1)}$ with distances at least $\frac c2\epsilon^{(i)}$, and that each disc contains at least one of them.
For $k\ge2$ let $\tilde f_b=\sum_a\mathsf w_a^{(i+1)}h(\lambda_C;C\in a)$, where the smooth function $h$ is one if all $\mathsf x_C$ are in the $D_j$ and each $D_j$ contains one of them, and zero if some $\mathsf x_C$ is outside of the discs with twice the radius or one of these contains no $\mathsf x_C$. Then $\tilde f_b\in\mathcal S$, $\tilde f_b=1$ on the support of $f_b$, and Theorem~\ref{vel:limits}(ii) applies to $f_b$ and $\tilde f_b$.

\emph{Several velocities.} Let $k\ge2$ and $w=W_{\tilde f_b}u\in(\cH\ominus\C\Omega)^{\otimes k}$. The energies of the factors add up to at most $y$, and each is at least $m$. So each factor has energies at most $y-m<nm$. By the induction hypothesis $w\in(\mathcal R\ominus\C\Omega)^{\otimes k}$. For every $x$ in this space with total energies at most $y$ $\langle x,w\rangle=\langle W_{\tilde f_b}^*x,u\rangle=0$ by Lemma~\ref{vel:chain}. Hence $w=0$, and
$(f_b)_\infty u=W_{\bar f_b}^*W_{\tilde f_b}u=0$.

\emph{One velocity.} By Theorem~\ref{vel:limits}(i) $u=(\chi_\ell)_\infty u$. So $u=\sum_{b:k=1}(f_b)_\infty u$. The functions $f_b$ with $k=1$ vanish unless all $\mathsf x_c$ lie in one disc of radius $C\epsilon^{(2)}$. For given $\epsilon$ take $\epsilon^{(1)}=\epsilon$ and $\epsilon^{(2)}\le c\,\epsilon$. Then $(1-\mathsf f_\epsilon)f_b=0$ for these $b$, so $(\chi_\ell(1-\mathsf f_\epsilon))_\infty u=0$. Hence $u$ is slow.
\end{proof}

\begin{corollary}\label{vel:spectrum}
On the orthogonal complement of $\C\Omega\oplus\cH_{\rm p}$ the mass operator $M$ has absolutely continuous spectrum. So $M$ has no singular continuous spectrum.
\end{corollary}
\begin{proof}
By Theorem~\ref{vel:complete} and Proposition~\ref{vel:HR} it suffices to consider the spaces of $k\ge2$ particles with fixed masses $\mu_1,\dots,\mu_k$. There are countably many, because $\cH$ is separable. On such a space $M^2$ is multiplication by the function
$\big(\sum_i(\mu_i^2+|p_i|^2)^{1/2}\big)^2-\big|\sum_ip_i\big|^2$ of the momenta $(p_1,\dots,p_k)\in\R^{2k}$. It is real analytic and not constant, so its gradient vanishes on a null set only. Hence the image of Lebesgue measure under this function is absolutely continuous.
\end{proof}

\section{Slow states are particles}\label{sec:fix}

A state is slow if its clusters do not separate linearly in time. We show that a slow state is a sum of eigenvectors of
the mass operator $M$, that is, a sum of particles. Before the proof we explain its three steps in words.

\paragraph{Slow clusters are at relative rest.} Take two clusters at distance $r$ with relative velocity $v$. If nothing disturbs them, $r^2$ grows like $v^2t^2$. So if $r$ stays much smaller than $t$, then $v=0$. For several clusters we use the sum of $e_i|x_i-\bar x|^2$, the mean square distance from the centre, weighted with the energies.
Its first time derivative is at most a constant times the size $r$. Its second time derivative is $2\sum_ie_i|v_i-\bar v|^2$. In a slow state $r\le\varepsilon t_*$ during most of the time interval $[0,t_*]$. Hence the mean of the second derivative over this interval is at most $C\varepsilon t_*/t_*=C\varepsilon$, and on average all relative velocities vanish.

This uses that $x_i$ moves with the constant velocity $v_i=p_i/e_i$. In a relativistic theory this is exact for the centre of energy of a cluster, whatever the forces inside the cluster are. It fails only when two clusters meet and act on each other. Then only their common centre moves on a straight line. Therefore we replace the sum of squares by a convex function that cannot
tell two clusters at a distance below $cL$ from their union. The number $L$ is the resolution with which we look at the state.

\paragraph{Why the resolution is fixed.} If $L$ grew with $t_*$, a cluster at the resolution $L$ could itself be large and consist of parts that drift apart slowly, and we would have to start again inside each cluster. So we keep $L$ fixed, let first $t_*$ and then $L$ tend to infinity. This has a price. The clusters of a slow state have distances up to $o(t_*)$, and the first derivative
above grows with the distance. The errors of the calculus at the scale $L$ are small for large $L$, but they do not become smaller if $t_*\to\infty$. We therefore write the first derivative as a sum of bounded functions, one for each scale $2^kL$, and use for each one the calculus at its own scale. Then the errors form a convergent series.

\paragraph{Clusters of bounded size are particles.} The number of clusters at the resolution $L$ is at most $n_0$, and it can only decrease if $L$ grows. So from some resolution $L_*$ on it does not change any more. The clusters that we see with any larger resolution have then the size $CL_*$, on average over the time. The states of a cluster of bounded size and bounded energy
form a compact set, and on average over a long time its inner state is stationary. So it is a sum of eigenvectors of $M$. All clusters have the same velocity, so the mass of the whole state is the sum of their masses. The eigenvalues of $M$ form a countable set, and so do their finite sums. A slow state with continuous mass spectrum cannot exist.

\subsection{Fibers of a localized cluster}\label{sec:fibers2}
A cluster that stays in a bounded region has only finitely many internal degrees of freedom, up to a small error. We state this for every total momentum separately.

Fix an energy bound $y_0$. For a bounded union $A$ of tiles and $q,c_0>0$ let $\mathfrak L_A(q,c_0)$ be the set of all $v\in\cH$ with energies at most $y_0$, orthogonal to the vacuum, such that $\|v\|\le q$ and $\|(1-E_{A^s})v\|\le q\,e^{-c_0\sqrt s}$ for all $s\ge0$. (This rate $c_0$ has nothing to do with the room $c_0$ in the energy.)

\begin{lemma}[Generators act on localized vectors]\label{lem:Klocal}
Let $X$ be one of the generators $H$, $P_u$, $K_u$, or the angular momentum $\mathsf L$. For all $A$ and $c_0$ there are $C,c_0'>0$ such that $\mathfrak L_A(q,c_0)$ is contained in the domain of $X$, and $X\,\mathfrak L_A(q,c_0)\subset\mathfrak L_A(Cq,c_0')$ for all $q$.
\end{lemma}
\begin{proof}
\emph{The boosts.} First let $w\in E_{B'}\mathcal K$, where $B'$ is a union of tiles in the ball of radius $\varrho'\ge1$ about $0$, and $h(\zeta)=e^{\zeta K_u}e^{-H}w$. By Proposition~\ref{lim:centre} it is analytic with $\|h(\zeta)\|\le\|w\|$ in the strip $|\operatorname{Re}\zeta|<a=c/\varrho'$. So $\|K_ue^{-H}w\|=\|h'(0)\|\le C\varrho'\|w\|$. For real $\zeta$, $|\zeta|\le a/2$, the vector stays localized: $\|(1-E_{B'^s})h(\zeta)\|\le C\varrho'^2e^{-\nu s/2}\|w\|$ by \eqref{eq:rotlocal}. By the two constants theorem $(1-E_{B'^s})h(\zeta)$ is at most $C\varrho'^2e^{-cs}\|w\|$ in the disc $|\zeta|\le a/4$, and by
Cauchy's formula $\|(1-E_{B'^s})K_ue^{-H}w\|\le C\varrho'^3e^{-cs}\|w\|$.

Now let $v\in\mathfrak L_A(q,c_0)$, and let $\psi$ be a cutoff that is one on the energies of $v$. Then $v=e^{-H}\tilde\psi(H)v$ with $\tilde\psi(E)=e^E\psi(E)$. Put $v_k=(E_{A^k}-E_{A^{k-1}})v$ for $k\ge1$ and $v_0=E_Av$. So $\|v_k\|\le2qe^{-c_0\sqrt{k-1}}$ for $k\ge1$. By Lemma~\ref{lem:ql} $\tilde\psi(H)v_k=\sum_{j\ge0}w_{kj}$, where $w_{kj}$ depends on the spins in $A^{k+j}$ and
$\|w_{kj}\|\le C(1+k)^2e^{-c\sqrt j}\|v_k\|$, with $C$ depending on $A$. So $v=\sum_{k,j}e^{-H}w_{kj}$. By the first part, with $\varrho'\le C(1+k+j)$, the sum of the $K_ue^{-H}w_{kj}$ converges, and so do the sums of their tails, with the bounds claimed. Since $K_u$ is closed, $v$ is in its domain. Finally $K_uv$ is orthogonal to the vacuum and has energies at most $y_0$. Indeed $e^{i\beta K_u}$ maps the spectral subspace of $(H,\mathbf P)$ for a set to the one for the boosted set, so $(e^{i\beta K_u}-1)v/\beta$ has energies at most $e^{|\beta|}y_0$. Let $\beta\to0$.

\emph{The other generators.} On vectors of bounded energy $H$ is $\psi_1(H)$ with the cutoff $\psi_1(E)=E\psi(E)$, and the claim follows from Lemma~\ref{lem:ql} as above. 

Now let $X$ be $P_u$ or $\mathsf L$. On the smooth vectors of the representation $X=i\,(X_1X_2-X_2X_1)$, where $X_1,X_2$ are $H$ and $K_u$, or the two boosts $K_1$ and $K_2$, in a suitable order. We have shown that $X_1$ and $X_2$ may be applied to $\mathfrak L_A(q,c_0)$, also one after the other. So the vector $v'=i\,(X_1X_2v-X_2X_1v)$ exists and lies in a set
$\mathfrak L_A(Cq,c_0')$. For every smooth vector $\phi$ we get $\langle X\phi,v\rangle=\langle\phi,v'\rangle$, since $X_1$ and $X_2$ are symmetric. The smooth vectors are a core of the self-adjoint operator $X$. Hence $v$ is in the domain of $X$ and $Xv=v'$.
\end{proof}

On $\cH\ominus\C\Omega$ we have $M\ge m$. The joint spectral measure of $(H,\mathbf P)/M$ lives on the hyperboloid $u_0^2-|u|^2=1$, $u_0>0$. It commutes with $M$, and together with the Lorentz group, which acts transitively on the hyperboloid with stabilizer $SO(2)$, it is a system of imprimitivity. By Mackey's theorem
\[
 \cH\ominus\C\Omega=L^2(\R^2,dP)\otimes\mathfrak h ,
\]
where $M$ and a representation of $SO(2)$ with generator $\mathsf S$ act on $\mathfrak h$ and commute with each other. Here the space at the momentum $P$ is identified with the space $\mathfrak h$ at rest by the standard boost, which maps $(M,0)$ to $(H,\mathbf P)$. This is Wigner's realization. (The spectral theorem for $\mathbf P$ alone gives such a decomposition only up to a unitary operator on $\mathfrak h$ that depends on $P$.) Fix a Gevrey cutoff $\varphi_*$ with support in $(0,4y)$ that is one on $[m,\frac72y]$. The vectors to which we apply the following operators have energies in this interval. For $\rho\ge1$ let
\[
 \mathcal T_\rho=\int_{\R^2}U(x)\,\varphi_*(H)E_{B(0,\rho)}\varphi_*(H)\,U(x)^*\,dx ,
\]
with the translations $U(x)$. This is the operator of the quadratic form
\[
 v\mapsto\int\|E_{B(0,\rho)}\varphi_*(H)U(x)^*v\|^2\,dx ,
\]
which is bounded, see the end of the next proof.
\begin{lemma}\label{lem:fibers}
$\mathcal T_\rho$ is a bounded operator, and $\mathcal T_\rho=\int^\oplus\mathcal T_\rho(P)\,dP$, where the operators $\mathcal T_\rho(P)$ on $\mathfrak h$ are compact, bounded uniformly in $P$, and continuous in $P$ in the operator norm.
\end{lemma}
\begin{proof}
Let $\mathsf A=\varphi_*(H)E_{B(0,\rho)}$. By Lemmas~\ref{lem:ql} and \ref{lim:compact} $\mathsf A$ maps $\mathcal K$ into $\cH$, and the image of the unit ball is contained in a set $\mathfrak L_A(C_\rho,c_0)$ with $y_0=4y$, where $A$ is a union of tiles that contains $B(0,\rho)$. (The constants are mapped to zero, since $\varphi_*(0)=0$.) We show that $\mathsf Af$ has two derivatives in $P$, with bounds $C\|f\|$.

Let $\mathcal D_0$ be the set of the smooth functions of $P$ of compact support with values in the range of a bounded spectral projection of $M$ and in finitely many eigenspaces of $\mathsf S$. These are smooth vectors, $\mathcal D_0$ is dense, and all generators, bounded smooth functions of $(M,\mathbf P)$ and $\partial_{P_u}$ map it into itself. On $\mathcal D_0$, up to signs,
\[
 K_u=i\,\omega\,\partial_{P_u}+\frac{iP_u}{2\omega}+\sum_v\frac{\varepsilon_{uv}P_v}{\omega+M}\,\mathsf S,\qquad M\mathsf S=H\mathsf L-(K_1P_2-K_2P_1),\qquad\omega=(M^2+P^2)^{1/2},
\]
where $\varepsilon_{12}=-\varepsilon_{21}=1$ and $\varepsilon_{11}=\varepsilon_{22}=0$.
Let $v$ be in a set $\mathfrak L_A(q,c)$. By Lemma~\ref{lem:Klocal} the vector $v_2=(H\mathsf L-P_2K_1+P_1K_2)v$ is in $\mathfrak L_A(Cq,c')$. For $\phi\in\mathcal D_0$ the second formula, applied to $M^{-1}\phi$, gives $\langle\mathsf S\phi,v\rangle=\langle M^{-1}\phi,v_2\rangle$. Since $\mathsf S$ is essentially self-adjoint on $\mathcal D_0$, $v$ is in its domain and $\mathsf Sv=M^{-1}v_2$. The first formula, applied to
$\omega^{-1}\phi$, now shows that $|\langle\partial_{P_u}\phi,v\rangle|\le Cq\|\phi\|$. So $v$ has a weak derivative in $L^2(\R^2,dP)\otimes\mathfrak h$, and
\[
 \partial_{P_u}v=b\,K_uv+b'\,v+b''\,v_2 ,
\]
where $b,b',b''$ are smooth functions of $(M,\mathbf P)$ that are bounded with their derivatives, because $M\ge m$. The vectors $K_uv$, $v$ and $v_2$ are again in sets $\mathfrak L_A(Cq,c')$. So $v$ has second derivatives too, and all their norms are at most $Cq$. We apply this to $v=\mathsf Af$ with $q=C_\rho\|f\|$. By Sobolev's inequality in two dimensions, for functions with values in $\mathfrak h$, the
vectors $(\mathsf Af)(P)$ are defined for every $P$, and
\[
 \|(\mathsf Af)(P)\|\le C\|f\|,\qquad\|(\mathsf Af)(P)-(\mathsf Af)(P')\|\le C|P-P'|^{1/2}\|f\| .
\]
So $f\mapsto(\mathsf Af)(P)$ is a bounded operator $\mathsf A(P):\mathcal K\to\mathfrak h$, and it is continuous in $P$ in the operator norm. By Lemma~\ref{lim:compact} $\mathsf A$ is a Hilbert--Schmidt operator, so $\mathsf A(P)$ is a Hilbert--Schmidt operator for almost every $P$. Norm limits of compact operators are compact. Hence $\mathsf A(P)$ is compact for \emph{every} $P$.

Finally let $f_1,f_2,\dots$ be an orthonormal basis of the orthogonal complement of the kernel of $\mathsf A$. It is countable, because $\mathsf A$ is compact. On the fiber at $P$ the translation $U(x)$ is multiplication by $e^{\pm ix\cdot P}$. So by Plancherel's theorem, for $v\in\cH\ominus\C\Omega$,
\[
 \int\|\mathsf A^*U(x)^*v\|^2dx=\sum_n\int|\langle U(x)\mathsf Af_n,v\rangle|^2dx=(2\pi)^2\int\|\mathsf A(P)^*v(P)\|^2dP\le C\|v\|^2 .
\]
This is the claim, with $\mathcal T_\rho(P)=(2\pi)^2\mathsf A(P)\mathsf A(P)^*$.
\end{proof}
Hence for every $\kappa'>0$ the operator $\mathcal T_\rho(\mathcal T_\rho+\kappa')^{-1}$ has compact fibers that are norm continuous in $P$. We need this for every $P$ and not only for almost every $P$, because the measures in the last step of the proof of Theorem~\ref{fix:thm} may be singular.

\subsection{The calculus at the scale $L$}\label{fix:scale}
Fix $\kappa=\frac1{100}$. Let $L\ge L_0$. We use the definitions and results of Sections~\ref{vel:conv} to~\ref{vel:symbols} with $L$ in place of $t$ and the following changes.

\emph{Regions.} A \emph{cell} is a ball of radius at most $e^{2L^\kappa}$ in the plane, with any centre. We work in $\cH^{\otimes k}$, $k\le n_0$, and each factor has its cell. The tiles of a grid are the squares that meet the cell or have a distance of at most $C''L$ from it, with a large constant $C''$. A state on the cells is a vector with the properties of Section~\ref{vel:conv}, for regions in the cells. In this section all states in $\cH^{\otimes k}$ are \emph{occupied}, that is, orthogonal to the vacuum in every factor. A number is exponentially small if it is at most
$Ce^{-cL^{1/20}}$, and negligible if it is at most $C_NL^{-N}$ for every $N$. Proposition~\ref{cor:collars} with $\varrho=L^{1/2}$ allows balls of radius $e^{L^{1/8}}$. There are at most $e^{CL^\kappa}$ sets of $n_0$ tiles, and $\kappa<\frac1{20}$. So sums of exponentially small errors over all sets of tiles are exponentially small.

\emph{Families.} The size of a state is defined in Section~\ref{vel:conv}. Many vectors below carry an index $z$ in a countable set, for example a position, and the cells $B_z$ may depend on it. We say that $v=(v_z)$ is a state on the cells $B_z$ of size $q$ if $v_z$ is a state on $B_z$ of size $q_z$ and $\sum_zq_z^2\le q^2$. For this it suffices that $\sum_z\|v_z\|^2\le q'^2$ and that
$\sum_z\|(1-E_{B_z})v_z\|^2\le\varepsilon'^2q'^2$ with an exponentially small $\varepsilon'$, where $q=(1+\varepsilon')q'$: take $q_z^2=\|v_z\|^2+\varepsilon'^{-1}\|(1-E_{B_z})v_z\|^2$. So the estimates for each index can be squared and summed over $z$, and all that follows holds for families. The parts $v_S$ of a state $v$ that is good for a grid, where $S$ is the set of the tiles that are not in the vacuum, are a family with the index $S$, of the same size up to a factor close to one. Indeed the projections onto these parts are orthogonal to each other and commute with the conditional expectations. So also negligible errors can be squared and summed over the sets $S$, although there may be $e^{CL^\kappa}$ of them. If nothing else is said, the vectors in this section have size one.

\emph{The first step of every map.} The maps $\operatorname{Op}_L(f)$, $S_L$ and $S_L^+$ below belong to given cells $B_z$. We let them begin with $\Pi\varphi_{E_1}(H)E_{B_z}$, $E_1=\frac{14}3y$, for every index, where $\Pi$ is the projection onto the vectors that are orthogonal to the vacuum. In $\cH^{\otimes k}$ we take the product of the projections $E$, then the cutoff in the total energy, and for $\Pi$ the projection onto the occupied vectors.
The vacuum is the constant function, so it is an eigenvector of $H$ and of every $E_B$, and $\Pi$ commutes with the two other operators. Now the maps are defined on all vectors. For an arbitrary family $w$ the first step gives a state on slightly larger cells, of size $\|w\|$ and with energies at most $(1+1/\log L)E_1$. On states on the cells with energies at most $E_1$ it changes only an exponentially small part.

We state the estimates below for states with energies at most $\frac92y$. A map raises such a bound by a factor of at most $(1+1/\log L)^C$. So for large $L_0$ the images have energies at most $E_1$, and the first step of a second map, applied to them, changes only an exponentially small part. The estimates hold as well for energies at most $\frac{47}{10}y$, if all maps begin with $\varphi_{E_1'}$, $E_1'=\frac{19}4y$, in place of $\varphi_{E_1}$.
We need this for the norms: for large $L_0$ the first step $\Pi\varphi_{E_1}(H)E_{B_z}$ of a map gives energies at most $(1+1/\log L)E_1\le\frac{47}{10}y$. So a bound for the image of all states of size one with energies at most $\frac{47}{10}y$ is a bound for the norm of the operator. If several maps follow each other, the cells grow by at most $CL$ in each step, and we do not mention this.

\emph{Base points.} In a tile $T$ with centre $z_T$ we use the generators $\Lambda_T=(H,\mathbf P,(K-z_TH)/L,\mathsf L_{z_T}/L)$, where $\mathsf L_{z_T}$ is the angular momentum about $z_T$. Their brackets carry the factor $1/L$. On states on $T$ the spectral parts of the rescaled boosts beyond a fixed constant are negligible, by Lemma~\ref{vel:centre}. Where norms of generators or of their products are needed, we use the smooth approximations of Lemma~\ref{vel:sv}, formed with the points $z_T$. A small motion about $z_T$ moves the points near $T$ by at most $CL^{4\delta}$. The time evolution $e^{-i\tau H}$, $|\tau|\le1$, is a small motion for
every base point.

\emph{Energies.} The cutoffs $\varphi_E$ at the scale $L$ have the width $c_0=1/\log L$. Their Gevrey constants are at most $C\log L$, which does no harm by Lemma~\ref{lem:filter}. We shall use a sequence of scales $\rho_1>\rho_2>\dots$ with $\rho_{i+1}\le(\log\rho_i)^{C}$. (Where two towers are compared we allow $\rho_{i+1}\le\rho_i^{1/2}$ with a bounded number of exceptions. What follows holds for these sequences too.) The product of the factors $(1+1/\log\rho_i)^C$ is close to one if the last $\rho_i$ is large. The vectors in the towers below have energies at most $3y$ at the beginning. We go down a tower with the maps $S_{\rho_i}$ and back up with their adjoints. Both ways together multiply the bound for the energy by at most the product of the factors $(1+1/\log\rho_i)^C$. So these energies stay below $\frac72y$, and there the cutoff $\varphi_*$ of Section~\ref{sec:fibers2} is one. It vanishes above $4y$. The larger bounds $E_1$ and $E_1'$ are there for the norms of the maps, and for the vectors $\varphi_*(H)E_Bg$ in Lemma~\ref{fix:adj}.

\emph{Symbols.} The points of a configuration are now $(e_c,p_c,x_c)$, with the position $x_c$ in place of $k_c$ and with $(e_c,p_c)_c\in\mathcal E_{1/6}$ as before. The sum of two points is the point with the sums of $e$, $p$ and $ex$. A \emph{symbol at the scale $L$ of amplitude $A$} is a smooth function $f$ of configurations with
\begin{equation}\label{fix:symbol}
 |\partial_x^\alpha\partial_{e,p}^\beta f|\le C_{\alpha\beta}\,A\,L^{-|\alpha|},
\end{equation}
which is merge-invariant: two points with $|x'-x''|\le\epsilon_0L$ may be replaced by their sum. Here $\epsilon_0$ is fixed once and for all: with the constants $c<1<C$ of Lemma~\ref{fix:geom}(i), which depend on $m,y$ only, let $C_4=2C/c$ and $\epsilon_0=c/(4C_4)$. For $\cH^{\otimes k}$ a configuration is the union of the configurations of the factors. A symbol may also depend on the numbers of the factors to which the points belong. Then the merging condition concerns points of the same factor only. The values of $f$ may lie in a Hilbert space $\ell^2$. Then the operators map to
$\ell^2\otimes\cH^{\otimes k}$, and absolute values are norms. We also use the rows $\sum_z\operatorname{Op}(\bar f_z)\,b_z$, which map back to $\cH^{\otimes k}$. They are quantized functions with values in the dual space of $\ell^2$. The product of a row and a column has the symbol $\sum_z\bar f_zg_z$. For a set $S$ of tiles put
\[
 F_S(e,p,k)=\chi_{\rm sp}(e,p)\,f\big((e_T,p_T,z_T+Lk_T/e_T)_{T\in S}\big)\prod_{T\in S}\chi(e_T,p_T,k_T),
\]
where $\chi_{\rm sp}$ is the function of the energies and momenta that we fixed before Lemma~\ref{vel:op}, and $\chi$ is the cutoff $\chi_T$ of Section~\ref{vel:symbols}, written in the variables of the tile. So $\chi$ has compact support, is one if $\frac m2\le e_T\le9n_0y$, $|p_T|\le9n_0y$ and $|k_T|\le8n_0C_1\epsilon_1$, and is zero unless $e_T\ge\frac m4$ and $|k_T|\le16n_0C_1\epsilon_1$. On its support the point $x_T=z_T+Lk_T/e_T$ has a distance of at most $C\epsilon_1L$ from \emph{every} point of $T$.
We fix $\epsilon_1$ so small that here $C\epsilon_1\le\frac14\epsilon_0$. This is less than $\frac14c$. So if two such points $x_T$ and $x_{T'}$ have a distance of at least $cL$, the tiles $T$ and $T'$ have a distance of at least $\frac12cL$. \emph{The bounds of $F_S$ do not depend on $S$, in particular not on the distances of the tiles.} Let $f_G$ act on the part of $S$ as $\operatorname{Op}(F_S)$, formed with the $\Lambda_T$, and define $\operatorname{Op}_L(f)$ as in Section~\ref{vel:symbols}, with grids of side $\epsilon_1L$. By Lemma~\ref{vel:op}(iv) the cutoffs $\chi$ change the result by a negligible vector only. We keep them, as in Section~\ref{vel:symbols}: if $f$, or one component of $f$, vanishes unless all $x_c$ lie in a region $D$, then its $F_S$ is identically zero as soon as one tile of $S$ has a distance of more than $CL$ from $D$.

A symbol at a scale $L'\ge L$ is also a symbol at the scale $L$, of the same amplitude.

\begin{lemma}[Uniform quantization]\label{fix:uniform}
Let $f$ be a symbol at the scale $L$ of amplitude one, with values in $\C$, in $\ell^2$ (a column), or in its dual space (a row). For the operators $\operatorname{Op}(F_S)$, formed with the $\Lambda_T$, on parts of states that are good for a grid with sides between $\epsilon_1L$ and $2\epsilon_1L$, or of families of such states, Lemma~\ref{vel:expand} and Lemma~\ref{vel:op}(ii) to (iv) hold with $L$ in place of $t$. The constants depend only on $m$, $y$, $\delta$, $N$ and the constants in \eqref{fix:symbol}. They do not depend on $S$, the base points, the cells, and the number of the indices.
\end{lemma}
\begin{proof}
On the support of $\chi$ the variables $(e_T,p_T,k_T)$ lie in a fixed ball, and $x_T=z_T+Lk_T/e_T$. So by \eqref{fix:symbol} all derivatives of $F_S$ in these variables are bounded by constants, in the norm of the space of the values. Hence the norm of $\hat F_S(\xi)$ is at most $C_N(1+|\xi|)^{-N}$, for rows and columns too, and $\|\operatorname{Op}(F_S)\|\le C$. The part $v_S$ is a state on a product of at most $n_0$ tiles. Its energies and momenta are bounded, and by Lemma~\ref{vel:centre} the spectral parts of the rescaled boosts beyond a fixed constant are negligible on it. Lemma~\ref{vel:sv}, whose proof uses the motions about the points $z_T$ now, gives a smooth vector $\tilde v_S$ and the bounds for products of generators, the angular momenta included, that Lemma~\ref{vel:expand} needs. For a family the squares are summed over the index. So the hypotheses of Lemma~\ref{vel:expand} hold with these constants, and it gives (ii). In (iii) $|F_S|^2=F_S^*F_S$ is a function with values in $\C$ for a column. For a row $\operatorname{Op}(F_S)^*$ is a column. In (iv) only products of $F_S$ with scalar functions occur. The energy cutoffs $\varphi_E$ are not part of $F_S$. They act before and after $\operatorname{Op}(F_S)$, and we use only Lemma~\ref{lem:ql} for them.
\end{proof}

\begin{proposition}\label{fix:calc}
Let $v$ be a state on cells, of size one and with energies at most $\frac92y$, and let $f$, $g$ be symbols at the scale $L$ of amplitudes $A$, $B$.
\begin{enumerate}
\item $\operatorname{Op}_L(f)v=\mathcal J_Gf_G\iota_Gv$ up to $A$ times a negligible error, for every grid $G$ with sides between $\epsilon_1L$ and $2\epsilon_1L$ for which $v$ is good.
\item If $L\le L'\le\exp(L^{1/20})$ and $f$ is a symbol at the scale $L'$, then $\operatorname{Op}_{L'}(f)v=\operatorname{Op}_L(f)v$ up to $A$ times a negligible error (at the scale $L$).
\item $\operatorname{Op}_L(f)e^{-i\tau H}v=e^{-i\tau H}\operatorname{Op}_L(f_\tau)v$ up to $A$ times a negligible error, for $|\tau|\le1$, where $f_\tau$ is $f$ at the positions $x_c+\tau p_c/e_c$. Here we assume that $f$ is merge-invariant up to the distance $2\epsilon_0L$. Then $f_\tau$ is a symbol, since $L_0$ is large and the speeds are bounded.
\item $\operatorname{Op}_L(1)v=v$ up to a negligible error, and $\langle v',\operatorname{Op}_L(f)v\rangle=\langle\operatorname{Op}_L(\bar f)v',v\rangle$ up to $A$ times a negligible error, for every state $v'$ with the properties of $v$. (These are statements about states. As operators the two sides differ, because of the first step.) Moreover $\operatorname{Op}_L(f)\operatorname{Op}_L(g)v=\operatorname{Op}_L(fg)v+O(ABL^{-1/2})$. If $f\ge0$, then $\langle v,\operatorname{Op}_L(f)v\rangle\ge-CAL^{-\delta/2}$. Moreover $\|\operatorname{Op}_L(f)v\|\le\sup|f|+CAL^{-\delta/4}$. If $f$ is a function of $\sum e_c,\sum p_c$ only, then $\operatorname{Op}_L(f)v=f(H,\mathbf P)v$ up to a negligible error. In $\cH^{\otimes k}$ the function may depend on these sums for each factor.
\item If $v$ is a state on a region $D$, then $\operatorname{Op}_L(f)v$ is a state on $D^{CL}$ of size $CA$, and up to $A$ times a negligible error only the values of $f$ on configurations in $D^{CL}$ matter. Let $f=(f_z)$ have values in $\ell^2$, and let $f_z$ vanish unless all $x_c$ lie in a region $D_z$. Then for every state $v$ the family $\operatorname{Op}_L(f)v$ is a state on the regions $D_z^{CL}$, of size $CA$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i), (iii), (iv) and (v) are proved as Proposition~\ref{vel:calc}, with Lemma~\ref{fix:uniform} in place of Lemma~\ref{vel:op}. For the first claim in (v) note that small motions leave the vacuum of a tile invariant, and the tiles far from $D$ are in the vacuum up to an exponentially small part of $v$. For the last claim, the component $z$ contains only sets $S$ of tiles near $D_z$. So it is $\varphi_E(H)$ applied to a function $h_z$ of the spins near $D_z$, where $\sum_z\|h_z\|^2\le CA^2$. By Lemma~\ref{lem:ql} its tail is exponentially small relative to $\|h_z\|$, and the squares can be summed. In (i) two tiles have different base points. This does no harm: for a piece $p$ of $T$ the generator $K-z_TH$ is $(K-z_pH)+(z_p-z_T)H$ with $|z_p-z_T|\le CL$, and the quantization is covariant under linear changes of the variables. In (iii) use that $e^{i\tau H}(K-zH)e^{-i\tau H}=K-zH+\tau\mathbf P$. The operators on parts with different $S$ have orthogonal ranges in the product space, so the
bounds hold for the sum over $S$ without a factor. (Lemma~\ref{fix:column} below contains this for $k=1$, with a proof that does not use the present proposition.)

(ii) First let $v$ be good for a grid $G$ of the scale $L$ and a grid $G'$ of the scale $L'$. Lemma~\ref{vel:two} holds for grids of different sides. So $v$ is a product state on the pieces $T\cap T'$, and $\mathcal J_{G'}f_{G'}\iota_{G'}v$ is computed on the pieces by the function $f(\sum_{p\subset T'}\lambda_p;T')$. Points in one tile $T'$ have distances at most $C\epsilon_1L'\le\epsilon_0L'$ on the relevant set. Since $f$ is merge-invariant at the
scale $L'$, this function agrees with $f((\lambda_p)_p)$ near the relevant set, and the same holds for $G$. On a piece $p$ of $T'$
\[
 \frac{K-z_{T'}H}{L'}=\frac L{L'}\cdot\frac{K-z_pH}L+\frac{z_p-z_{T'}}{L'}\,H,\qquad|z_p-z_{T'}|\le CL' .
\]
So a motion $\exp(i\xi\cdot\Lambda_{T'})$ of a coarse tile acts on its pieces as a motion of the scale $L$ with a parameter of size at most $C|\xi|$. The derivatives of $F_S$ are bounded by constants. So the part $|\xi|\ge L^{2\delta}$ of its Fourier transform is negligible at the scale $L$, and for the rest the results of Section~\ref{sec:vel} hold at the scale $L$.

In general write $v=\sum_jv_j$ with grids of the scale $L$ and decompose each $v_j$ with grids of the scale $L'$. The cutoffs in the energy of the second step have Gevrey constants of at most $C\log L'\le CL^{1/20}$. By Lemma~\ref{lem:ql} they move supports by less than $L^{1/4}$, up to an error $e^{CL^\kappa}e^{-cL^{1/10}}$, which is exponentially small at the scale $L$. So all parts are good for both grids.
\end{proof}

\subsection{Clusters at the resolution $L$, and splitting maps}\label{fix:clusters}
For a partition $a$ of a configuration into clusters $C\in a$ let $e_C,p_C$ be the sums, $x_C$ the centre, $v_C=p_C/e_C$, let $\bar x,\bar v$ belong to the whole configuration, and
\[
 I_a=\sum_{C\in a}e_C|x_C-\bar x|^2,\qquad F_L=\int\max_a\Big(I_a-L^2\,\#a+\sigma L^2\sum_{C\in a}h_C\Big)\prod_C\vartheta(h_C)\,dh .
\]
Here, unlike in Section~\ref{vel:graf}, the noise $h_C$ belongs to the subsets $C$ of the set of points and not to the partitions. Let $p_a=p_a^L$ be the probability, with respect to $\prod\vartheta(h_C)dh_C$, that $a$ gives the maximum. So $\sum_ap_a=1$. With $k=ex/L$ the function in the maximum is, up to the form of the noise, $L^2$ times the function $u_a+\sigma h_a$ of Section~\ref{vel:graf} for $\epsilon=1$, minus $e|\bar x|^2$, which does not depend on $a$.
The proof of Lemma~\ref{vel:kmeans} uses only that the noise is bounded by a small multiple of $L^2$, and that the noise of the clusters that do not separate the two close points has the same law as that of the clusters of the merged configuration. So this lemma applies. Let $\sigma$ be a small fixed number. Put
\begin{equation}\label{fix:q}
 \phi_L=\sum_cv_c\cdot\partial_{x_c}F_L,\qquad q_L=\sum_ap_a\sum_{C\in a}e_C|v_C-\bar v|^2 .
\end{equation}

\begin{lemma}\label{fix:geom}
There are $c,C>0$ that depend on $m,y$ only. (As an index, and in $C\in a$, the letter $C$ stands for a cluster, in all bounds for a constant.)
\begin{enumerate}
\item If $p_a\ne0$, the clusters of $a$ have diameters at most $CL$, and points in different clusters have distances at least $cL$. If all distances are at most $cL$, then $F_L$ is constant.
\item The $p_a$ are symbols at the scale $L$ of amplitude one. The merging condition holds in the sense that $p_a=0$ if $a$ separates two points at distance at most $cL$, and otherwise $p_a$ is the weight of the corresponding partition of the merged configuration.
\item For $L\le L'\le4L$ the function $F_L-F_{L'}$ is a symbol at the scale $L$ of amplitude $CL^2$.
\item $\sum_{c,c'}v_c\cdot\partial_{x_c}\partial_{x_{c'}}F_L\cdot v_{c'}\ge2q_L$. The left side is a symbol at the scale $L$ of amplitude $C$.
\item If $L'\ge CL$, $p^L_a\ne0$ and $p^{L'}_{a'}\ne0$, then $a$ is finer than $a'$ or equal to it.
\item If the points of $\lambda$ form groups with mutual distances at least $CL$, then $p_a(\lambda)$ is the product over the groups $\Gamma$ of the weights $p_{a|\Gamma}$ of the configurations in $\Gamma$, if $a$ does not join points of different groups, and zero otherwise.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) and the merging property are Lemma~\ref{vel:kmeans}. Let $f$ be the finest partition. Then $I_f-I_a=\sum_{C\in a}\sum_{c\in C}e_c|x_c-x_C|^2$. For partitions that matter this is at most $CL^2$, its derivatives in $x$ of order one and two are at most $CL$ and $C$, higher ones vanish, and derivatives in $e$ (at fixed $x$) are at most $CL^2$. Put $W_C=\sum_{c\in C}e_c|x_c-x_C|^2$. The function in the maximum is $I_f-\sum_{C\in a}(L^2+W_C-\sigma L^2h_C)$. It is a sum over the clusters, so a shift of the noise $h_C$ absorbs the number $W_C$ of the \emph{same} cluster: $L^{-2}(F_L-I_f)$ and the $p_a$ are integrals of fixed
functions of variables $h'_C$ against $\prod_C\vartheta(h'_C+W_C/\sigma L^2)\,dh'$. Clusters with $W_C\ge C_6L^2$ never occur in the maximum, and for them we may replace $W_C$ by a constant, in a smooth way. Hence $L^{-2}(F_L-I_f)$ and the $p_a$ are smooth functions of quantities with the bounds \eqref{fix:symbol}, uniformly
in the distances of the clusters. This gives (ii) and (iii), since $I_f$ cancels in the difference. (Neither $F_L$ nor $I_f$ is a symbol, but $F_L-F_{L'}$ is, and it is merge-invariant because $F_L$ and $F_{L'}$ are.) (iv) follows as in Lemma~\ref{vel:strict}, because $\sum v\cdot\partial\partial I_a\cdot v=2\sum_Ce_C|v_C-\bar v|^2$. (v) By (i) points in one cluster of $a$ have distances at most $CL$, less than $cL'$, so they are in one cluster of $a'$. (vi) By (i) only partitions matter that do not join different groups. For them $I_a-I_f$, $\#a$ and the noise are sums over the groups. So the maximum is attained in each group separately, and the noise variables of different groups are independent.
\end{proof}

Let $\varpi_z$, $z\in L\Z^2$, be smooth functions on the plane with support in $|x-z|\le2L$, $\sum_z\varpi_z^2=1$ and $|\partial^\alpha\varpi_z|\le C_\alpha L^{-|\alpha|}$, and let
\[
 j_a=p_a\Big(\sum_bp_b^2\Big)^{-1/2},\qquad\text{so}\qquad\sum_aj_a^2=1,\qquad c\,p_a^2\le j_a^2\le C\,p_a .
\]

\paragraph{The splitting map.} Let $\mathbf S=(S_1,\dots,S_k)$ be a numbered partition of a set $S$ of tiles into nonempty sets, and $z=(z_1,\dots,z_k)$. Put
\begin{equation}\label{fix:FS}
 F_{\mathbf S,z}=(k!)^{-1/2}\,j_a\prod_i\varpi_{z_i}(x_{S_i})\,\chi_{\rm sp}(e,p)\prod_{T\in S}\chi(e_T,p_T,k_T),
\end{equation}
where $a$ is the partition of the points into the classes given by the $S_i$. This function is real. By Lemma~\ref{fix:geom}(i) and the choice of $\epsilon_1$ it is \emph{identically} zero unless tiles of different $S_i$ have distances of at least $\frac12cL$. It is also identically zero unless every tile of $S_i$ is within $CL$ of $z_i$. So for given $S$ at most $C$ pairs $(\mathbf S,z)$ matter.

For a state $v$ on a cell let $S_Lv$ be the vector with components $(S_Lv)_{k,z}\in\cH^{\otimes k}$, $1\le k\le n_0$, defined as follows. In the construction of $\operatorname{Op}_L$ take the part of a set $S$ of tiles, and a numbered partition $\mathbf S$ of $S$. Apply the operator $\operatorname{Op}(F_{\mathbf S,z})$, and
map the result to $\cH^{\otimes k}$ with the product maps of $S_1,\dots,S_k$. Sum over all $S$ and all numbered partitions. On $\cH^{\otimes k'}$ apply this in each factor, and let the numbers of new factors that come from each old factor belong to the index. So after several steps the index of a component contains the whole history of the cuts, and components with different histories are orthogonal. The symbols have values in $\ell^2$, with this index and $z$, and are of amplitude one.

\paragraph{One space for all parts.} A cell contains up to $e^{CL^\kappa}$ sets $S$ of tiles, and errors must not be added over them one by one. The following lemma puts all parts of all components into one space.

Let $G$ be a grid. Let $\mathcal P$ be the product of one copy of $\cH$ for each tile of $G$, and consider $\mathcal P^{\otimes k}$, with $k$ copies of every tile. So $\iota_Gv\in\mathcal P$ is the orthogonal sum of its parts $v_S$. For a numbered partition $\mathbf S=(S_1,\dots,S_k)$ of $S$ let $\mathsf e_{\mathbf S}$ map the vectors that are occupied exactly in the tiles of $S$ into $\mathcal P^{\otimes k}$: the factor of a tile $T\in S_i$ is put into the $i$th copy of $T$, and all other copies of tiles are in the vacuum. Let $\mathcal J_k$ be the product map from
$\mathcal P^{\otimes k}$ to $\cH^{\otimes k}$ that reads the tiles of the $i$th copy in the $i$th factor. It begins with the projections to the cores and ends with $\varphi_E(H_\otimes)$. In this notation the splitting map is, for $v$ good for $G$,
\begin{equation}\label{fix:SL}
 (S_Lv)_{k,z}=\mathcal J_k\sum_{\mathbf S}\mathsf e_{\mathbf S}\operatorname{Op}(F_{\mathbf S,z})\,v_S ,
\end{equation}
where $\mathbf S$ runs over the numbered partitions into $k$ sets of \emph{all} sets $S$ of tiles. We use the same notation if $G$ is replaced by the common pieces of the tiles of two grids (Lemma~\ref{vel:two}). Then the core of a piece $T\cap T'$ is the intersection of the cores of $T$ and $T'$, and $(T\cap T')^\circ=T^\circ\cap T'^\circ$. The scales of the grids may be different and smaller than $L$. If $L_1$ is the smallest of them, then small errors are meant at the scale $L_1$, and the cells are cells for the scale $L_1$. If $v$ has several factors $1,\dots,K$, then $S=(S_1,\dots,S_K)$,
where $S_i$ is the set of the occupied tiles in the $i$th factor, and $\mathbf S$ consists of a numbered partition of each $S_i$. Everything below holds in the same way.

\begin{lemma}[All parts at once]\label{fix:column}
\begin{enumerate}
\item The maps $\mathsf e_{\mathbf S}$ are isometries and commute with the motions of the tiles. For fixed $k$ the images of $\mathsf e_{\mathbf S}$ and $\mathsf e_{\mathbf S'}$ are orthogonal if $\mathbf S\ne\mathbf S'$.
\item One has $\|\mathcal J_kx\|\le2\|x\|$ for all $x\in\mathcal P^{\otimes k}$. Let $x$ and $x'$ be \emph{inner} states of size one on the product of the $k$ copies of all the tiles, that is, states on the product of the sets $T^\circ$ of Section~\ref{vel:grids}, and let their total energies be at most $E$. Then $\langle\mathcal J_kx,\mathcal J_kx'\rangle=\langle x,x'\rangle$ and $\iota_G\mathcal J_kx=x$ up to an exponentially small error, a single one for the whole vectors.
\item Let $v$ be a state of size $q$ that is good for $G$, with parts $v_S$ of sizes $q_S$. For all $\mathbf S$ and all $\zeta$ in a countable set let $B_{\mathbf S,\zeta}$ be a linear map on the vectors that are occupied exactly in $S$. Suppose that $\sum_{(\mathbf S,\zeta)}\|B_{\mathbf S,\zeta}v_S\|^2\le\eta^2q_S^2$ for \emph{every single} $S$, with the sum over the numbered partitions of this $S$ and over $\zeta$. Then
\[
 \Big(\sum_{k,\zeta}\Big\|\mathcal J_k\sum_{\mathbf S}\mathsf e_{\mathbf S}B_{\mathbf S,\zeta}v_S\Big\|^2\Big)^{1/2}\le3\eta\,q .
\]
\end{enumerate}
The constants do not depend on the cell and on the number of the sets $S$. For families the squares are summed over the index of the family too.
\end{lemma}
\begin{proof}
(i) If $\mathbf S\ne\mathbf S'$, there is a copy of a tile that is occupied in one of the two images and in the vacuum in the other one.

(ii) The projections to the cores change an inner state only by an exponentially small part. The $k$ rows are independent of each other. So all copies of the cores together are at most $n=Ce^{CL_1^\kappa}$ regions, and two of them lie in different rows or have a distance of at least $cL_1^{7/20}$. Proposition~\ref{prop:products}(i) for these $n$ regions holds with the error $n\epsilon_D$, which is exponentially small. This gives the bound and, with Proposition~\ref{prop:products}(iii) for the cutoff, the first equation. The second one is the uniqueness in Lemma~\ref{vel:motion}(ii), used for the whole vector.

(iii) By (ii) and (i) the square of the left side is at most
\[
 4\sum_{k,\zeta}\Big\|\sum_{\mathbf S}\mathsf e_{\mathbf S}B_{\mathbf S,\zeta}v_S\Big\|^2=4\sum_S\sum_{(\mathbf S,\zeta)}\|B_{\mathbf S,\zeta}v_S\|^2\le4\eta^2\sum_Sq_S^2 ,
\]
and $\sum_Sq_S^2\le2q^2$ by Section~\ref{vel:conv}.
\end{proof}

In most uses of (iii) at most $C$ pairs $(\mathbf S,\zeta)$ occur for given $S$, and then a bound for each single pair is enough. The maps will be operators $B_{\mathbf S,\zeta}=\operatorname{Op}(F)$. If we replace them by $\operatorname{Op}^\circ(F)$, the column changes by a negligible vector, by (iii). Let $v$ be good for $G$. Then $\iota_Gv$ is an inner state, and $\sum_{\mathbf S}\mathsf e_{\mathbf S}\operatorname{Op}^\circ(F)v_S$ is a family of inner states of size $Cq$: the motions in $\operatorname{Op}^\circ$ move the points by at most $CL_1^{4\delta}$, and the projections to the sets $T^\circ$ commute with the projections to the parts and with $\mathsf e_{\mathbf S}$. The same holds after a bounded number of such operators, for the parts of a vector $b$ that is good for $G$ in every factor, and for the sums $\sum\operatorname{Op}^\circ(F_{\mathbf S,z})\mathsf e_{\mathbf S}^{-1}b_{k,z,\mathbf S}$ over $k,z,\mathbf S$ in the map $S_L^+$ below, because at most $C$ of their terms have the same set $S$. We use (ii) for vectors of these three kinds only. The energies stay below the bound $E$ of the product map, as explained in Section~\ref{fix:scale}. So by (ii) also $\iota_G\mathcal J_k$ changes a vector $\sum_{\mathbf S}\mathsf e_{\mathbf S}\operatorname{Op}(F)v_S$ by a negligible vector only, and several operators may be applied one after the other in the same grid.

\begin{lemma}\label{fix:split}
Let $v$ be a state on cells, of size one and with energies at most $\frac92y$.
\begin{enumerate}
\item Proposition~\ref{fix:calc}(i) and (ii) hold for $S_L$: up to a negligible error it may be computed in any grid for which $v$ is good, also in grids of a smaller scale $L_1$ with $L\le\exp(L_1^{1/20})$, if $v$ is a state on cells for the scale $L_1$.
\item Let $L_1\le L\le\exp(L_1^{1/20})$, let $v$ be a state on cells for the scale $L_1$, and let $g$ be a symbol at the scale $L_1$ of amplitude $A$ for the image of $S_L$. Then
\[
 \langle S_Lv,\operatorname{Op}_{L_1}(g)S_Lv\rangle=\langle v,\operatorname{Op}_{L_1}(g^S)v\rangle+O(AL_1^{-1/2}),\qquad g^S(\lambda)=\sum_aj_a(\lambda)^2g(a,\lambda),
\]
where $g(a,\lambda)$ is the mean, over the numberings of $a$, of $g$ at the configuration $\lambda$ with the points of the $i$th cluster in the $i$th factor. In particular $\|S_Lv\|^2=\|v\|^2+O(L^{-1/2})$. If $g$ does not depend on the factors, then $g^S=g$.
\item $\|S_Le^{-i\tau H}v-e^{-i\tau H_\otimes}S_Lv\|\le CL^{-1}$ for $|\tau|\le1$, and $\|S_Lf(H,\mathbf P)v-f(H_\otimes,\mathbf P_\otimes)S_Lv\|\le C_fL^{-1/2}$ for smooth $f$ of compact support.
\item $S_Lv$ is a state on the products of the balls of radius $CL$ about $z_1,\dots,z_k$, of size $1+CL^{-1/2}$. In the product space only configurations matter in which points of different new factors have distances at least $cL$.
\item (Indices that fit together.) Let $v=(v_{z'})$ be a state on the balls $B(z',r')$, $r'\ge L$. The components of $S_Lv$ whose indices $(z',z)$ satisfy $|z_i-z'|>r'+CL$ for some $i$ have \emph{together} an exponentially small norm. If $v$ has several factors, this holds in each of them.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $v$ be good for two grids $G$ and $G'$. We use Lemma~\ref{fix:column} for the common pieces of their tiles. So now $S$ is a set of pieces, and $v_S$ are the parts of $v$ in the product over the pieces. A motion of a tile of $G$ moves its pieces in the same way, by Lemma~\ref{vel:motion}(ii), also if the scale of the tile is larger than the one of the pieces (see the proof of Proposition~\ref{fix:calc}(ii)). Product maps are associative on states. So up to a negligible error the vector $S_Lv$, computed in $G$, has the components
\[
 \mathcal J_k\sum_{\mathbf S}\mathsf e_{\mathbf S}\operatorname{Op}(F^G_{\mathbf S,z})\,v_S ,
\]
where $\mathbf S$ runs over the numbered partitions of the sets of \emph{pieces}. Here $F^G_{\mathbf S,z}=0$ if some tile of $G$ has pieces in two of the sets $S_i$. Otherwise $F^G_{\mathbf S,z}$ is the function \eqref{fix:FS} for the tiles, and $\lambda_T$ is the sum of the $\lambda_p$ of the pieces $p\in S$ of $T$. (The error is negligible relative to the size of the part for each set of tiles and each pair $(\mathbf S,z)$, and Lemma~\ref{fix:column}(iii) for the tiles of $G$ sums these errors.) The same holds for $G'$.

For given $S$ at most $C$ pairs $(\mathbf S,z)$ occur for $G$ or $G'$. Consider the set of the $(\lambda_p)$ in Lemma~\ref{vel:op}(iv). There the points of two pieces of the same tile have a distance of less than $cL$, so they may be merged in $j_a$. If a tile of $G$ or of $G'$ has pieces in two of the sets $S_i$, then $j_a=0$ there, and $F^G_{\mathbf S,z}$ and $F^{G'}_{\mathbf S,z}$ both vanish. Otherwise neither $j_a$ nor the centres $x_{S_i}$ change if the points of a tile are merged, the cutoffs are one, and the two functions agree.
By Lemma~\ref{vel:op}(iv) the maps $B_{\mathbf S,z}=\operatorname{Op}(F^G_{\mathbf S,z})-\operatorname{Op}(F^{G'}_{\mathbf S,z})$ satisfy $\|B_{\mathbf S,z}v_S\|\le\eta q_S$ with a negligible $\eta$. By Lemma~\ref{fix:column}(iii) the two \emph{columns} differ by at most $C\eta$. The number of the sets $S$ does not enter. For general $v$ decompose $v=\sum_jv_j$ as in the proof of Proposition~\ref{fix:calc}(i) and (ii).

(ii) We show more, an equation for vectors. With the adjoint map $S_L^+$ that is defined below,
\begin{equation}\label{fix:SpS}
 S_L^+\operatorname{Op}_{L_1}(g)S_Lv=\operatorname{Op}_{L_1}(g^S)v+O(AL_1^{-1/2}) .
\end{equation}
The scalar product with $v$ and the first two statements of Lemma~\ref{fix:plus}(i) give the claim. (Their proofs do not use the present part of the lemma. The energies of $\operatorname{Op}_{L_1}(g)S_Lv$ are below $\frac{47}{10}y$, and there these statements hold too.) For \eqref{fix:SpS} we may assume that $v$ is good for a grid $G$ of the scale $L_1$, and we compute all three maps in $G$. For a numbered partition $\mathbf S$ let $g_{\mathbf S}$ be the function of $g$ in this grid, with the points of the tiles of $S_i$ in the $i$th factor. By the remark after Lemma~\ref{fix:column} the left side is
\[
 \mathcal J_1\sum_S\ \sum_{(\mathbf S,z)}\operatorname{Op}(F_{\mathbf S,z})\operatorname{Op}(g_{\mathbf S})\operatorname{Op}(F_{\mathbf S,z})\,v_S ,
\]
where the inner sum has at most $C$ terms for every $S$. By the product rule it is $\operatorname{Op}\big(\sum_{(\mathbf S,z)}F_{\mathbf S,z}^2g_{\mathbf S}\big)v_S$ up to $CAL_1^{-1/2}q_S$, and Lemma~\ref{fix:column}(iii) for $k=1$ sums these errors. Since $\sum_z\varpi_z^2=1$ and each partition into $k$ clusters has $k!$ numberings, this function is $g^S$ on the set in Lemma~\ref{vel:op}(iv). 

(iii) By Lemma~\ref{fix:geom}(ii) $j_a$ is merge-invariant up to the distance $cL\ge2\epsilon_0L$. By Proposition~\ref{fix:calc}(iii) the difference is given by the
symbols $(j_a\prod\varpi_{z_i})_\tau-j_a\prod\varpi_{z_i}$. As a function with values in $\ell^2$ this is a symbol of amplitude $CL^{-1}$. The second claim is the product rule. (iv) The symbol of the component $(k,z)$ vanishes unless the points of the $i$th cluster lie in the ball of radius $CL$ about $z_i$. So Proposition~\ref{fix:calc}(v) gives the regions, with exponentially small tails, and (ii) gives the size.

(v) The component $(z',z)$ contains only sets $S=S_1\cup\dots\cup S_k$ such that all tiles of $S_i$ are within $CL$ of $z_i$. If $|z_i-z'|>r'+CL$ with a larger constant, then $S_i$ contains a tile outside of $B(z',r'+L)$. The parts of $v_{z'}$ with such sets $S$ are orthogonal to each other, and their sum is exponentially small relative to the size $q_{z'}$ of $v_{z'}$. The map from these parts to the components with all indices $z$ is bounded in norm by a constant. Indeed $\|\operatorname{Op}(F_{\mathbf S,z})x\|\le C\|x\|$ for all vectors $x$, because the integrals of the $|\hat F_{\mathbf S,z}|$ are bounded, at most $C$ pairs $(\mathbf S,z)$ matter for each $S$, and the images for different $\mathbf S$ are orthogonal, as in the proof of Lemma~\ref{fix:column}(iii). (Here we need norms and not sizes.) So the square of the norm in question is at most an exponentially small number times $\sum_{z'}q_{z'}^2\le1$. No sum over positions is estimated.
\end{proof}

\paragraph{The adjoint.} Let $b=(b_{k,z})$ be a family with $b_{k,z}\in\cH^{\otimes k}$, that is a state on the products of the balls of radius $C'L$ about $z_1,\dots,z_k$, all inside one cell. Components with other positions $z$ are mapped to zero. Here $C'$ is a constant, as large as we need it below. (For an arbitrary family the first step of the map produces such a state.) The balls may overlap, and then there is no product map for $b_{k,z}$ itself. So we define $S_L^+b$ in the grids. A vector in $\cH^{\otimes k}$ is good for a grid if it is so in every factor. Lemma~\ref{vel:good} holds for these vectors, with the product of the conditional expectations of the factors, because Proposition~\ref{cor:collars} holds for $k$ independent rows with the same proof.

Let first $b$ be good for a grid $G$. For $\mathbf S=(S_1,\dots,S_k)$ take the part of $b_{k,z}$ in which $S_i$ is the set of the tiles that are not in the vacuum in the $i$th factor. No $S_i$ is empty, since $b$ is occupied. If tiles of different $S_i$ have distances of at least $\frac12cL$, then $\mathbf S$ is a numbered partition of $S=S_1\cup\dots\cup S_k$, and all these tiles together have a product map with values in $\cH$. Apply $\operatorname{Op}(F_{\mathbf S,z})$ and then this map. The other parts are mapped to zero, since \eqref{fix:FS} is identically zero for them. Let $S_L^+b$ be the sum over $k$, $z$ and $\mathbf S$. In the notation of Lemma~\ref{fix:column}
\[
 S_L^+b=\mathcal J_1\sum_{k,z}\sum_{\mathbf S}\operatorname{Op}(F_{\mathbf S,z})\,\mathsf e_{\mathbf S}^{-1}\,b_{k,z,\mathbf S} ,
\]
where $b_{k,z,\mathbf S}$ is the part of $\iota_Gb_{k,z}$ that is occupied exactly in the $i$th copies of the tiles of $S_i$, $i\le k$.
For general $b$ put $S_L^+b=\sum_jS_L^+b_j$, where $b_j$ is the part of $b$ that is good for $G_j$.

If $S_L$ starts from a family, or from $\cH^{\otimes k'}$, the index of a component contains the history of the cuts before this step. We fix this history, use the definition in each of the old factors, and sum over the \emph{new} indices only. So $S_L^+$ maps the components with a given old history to one component of the image.

\begin{lemma}\label{fix:plus}
Let $v$ be a state on a cell and $b$ as above, both of size one and with energies at most $\frac92y$.
\begin{enumerate}
\item Up to negligible errors $S_L^+b$ may be computed in every grid for which $b$ is good, also in grids of a smaller scale, and $\langle b,S_Lv\rangle=\langle S_L^+b,v\rangle$. The norm of $S_L^+$, as an operator on all families, is at most $1+CL^{-1/2}$. If $b$ and $v$ are states on cells for a smaller scale $L_1$, $L\le\exp(L_1^{1/20})$, the first two statements hold with errors that are negligible at the scale $L_1$.
\item $\|S_L^+S_Lv-v\|\le CL^{-1/2}$.
\item Let $b'$ be \emph{any} family of norm at most one, not necessarily of states. Then $|\langle b',S_Lv\rangle-\langle S_L^+b',v\rangle|\le C_NL^{-N}$ for every $N$, with constants that do not depend on the history before the step.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) We fix the history before the step.

\emph{The grid.} Let $b$ be good for $G$ and for $G'$. As in the proof of Proposition~\ref{vel:calc}(i) we compute in both grids on the common pieces of the tiles, in every factor. Take the part of $b_{k,z}$ with given sets of pieces in the $k$ factors. If its symbol is identically zero in both grids, there is nothing to prove. Otherwise the tiles of different factors have distances of at least $\frac12cL$ in one of the grids, and so have the pieces. Hence all pieces together have a product map, and by associativity we may use it for both grids.
The two symbols agree near the relevant set, because $j_a$ and the centres do not change if we merge the points of one factor that lie in the same tile. So their difference maps the part to a negligible vector, by Lemma~\ref{vel:op}(iv). For a given set $S$ of pieces in the plane at most $C$ parts, that is, choices of $z$ and of the sets for the $k$ factors, are not mapped to zero. The images of all parts lie in one space, and those for different $S$ are orthogonal there. So by the Cauchy--Schwarz inequality for the at most $C$ terms with the same $S$, and by Lemma~\ref{fix:column}(ii) for $k=1$, the square of the norm of the whole difference is at most $C$ times the sum of the squares of the errors of the parts. The number of the positions does not enter.

\emph{The adjoint.} Let first $b$ and $v$ be good for the same grid. The map $S_L$ takes the part of $v$ with the set $S$ to the parts $(\mathbf S,z)$ by the operators $\operatorname{Op}(F_{\mathbf S,z})$, and $S_L^+$ applies the same operators to these parts and adds up the results. The operators are self-adjoint, since the symbols are real, and the $\mathcal J_k$ are almost isometric on the whole vectors, by Lemma~\ref{fix:column}(ii). So the claim holds in this case, for the column $S_L$ and the row $S_L^+$ as a whole. For different grids repeat the proof for the adjoint in Proposition~\ref{vel:calc}(iii), with $b$ in place of $v'$ and with the conditional expectations in every factor.
All errors in that proof are relative to the size of the family $b$.

\emph{The norm.} Let $S_L'$ and $S_L'^+$ be the maps that begin with $\varphi_{E_1'}$ in place of $\varphi_{E_1}$. What we have shown holds for them and energies up to $\frac{47}{10}y$. Apply the first step of $S_L^+$ to a family of norm one. The result $b$ is a state of size one with energies at most $(1+1/\log L)E_1$, and $S_L^+$ maps the family to $b'=S_L'^+b$, up to an exponentially small error. For given $S$ at most $C$ pairs $(\mathbf S,z)$ matter, and the norms of the $\operatorname{Op}(F_{\mathbf S,z})$ are at most $C$.
So $b'$ is a cutoff $\varphi_E(H)$ applied to a function of norm at most $C$ of the spins in a slightly larger cell. Hence it is a state there, of size $C$, and its energies are at most $(1+1/\log L)^CE_1\le\frac{47}{10}y$. The identity for the adjoint, for $b$ and $v=b'$, and Lemma~\ref{fix:split}(ii) give
\[
 \|b'\|^2\le\|S_L'b'\|+C_NL^{-N}\le\big(\|b'\|^2+CL^{-1/2}\big)^{1/2}+C_NL^{-N} .
\]
So $\|b'\|\le1+CL^{-1/2}$.

\emph{Histories.} These bounds are the same for every history before the step, and the images for different histories are different components. So the squares add up, and the bounds hold for the whole family, however many histories there are.

(ii) This is \eqref{fix:SpS} for $g=1$ and $L_1=L$, since then $g^S=\sum_aj_a^2=1$. It is an identity for vectors and not only for quadratic forms. The energies of $S_Lv$ are at most $E_1$, so the first step of $S_L^+$ changes only an exponentially small part.

(iii) Let $\mathsf Q=\Pi\varphi_{E_1}(H)E_{B_z}$, for every index, be the first step of $S_L^+$, and $b=\mathsf Qb'$. This is a state of size one with energies at most $(1+1/\log L)E_1$. The operator $\varphi_{E_1}(H)$ need not act on $b$ as the identity, but $\varphi_{E_1'}(H)$ does. So $S_L^+b'=S_L'^+b$ up to an exponentially small error, as in the proof of the norm. The vector $S_Lv$ is a state on the cells with energies at most $E_1$. So $\mathsf Q^*S_Lv=E_{B_z}\varphi_{E_1}(H)\Pi S_Lv=S_Lv$ and $S_L'v=S_Lv$ up to exponentially small errors. With (i) for $S_L'$ and $S_L'^+$, up to negligible errors,
\[
 \langle b',S_Lv\rangle=\langle\mathsf Qb',S_Lv\rangle=\langle b,S_L'v\rangle=\langle S_L'^+b,v\rangle=\langle S_L^+b',v\rangle .\qedhere
\]
\end{proof}

\subsection{A tower of scales}
Let $L\ge L_0$ and $L_k=2^kL$. Let $t_*$ be large. We consider vectors $v$ of norm at most one with energies at most $3y$ that differ by at most $e^{-t_*^{\delta/6}}$ from a state $v'$ of size one, for the scale $t_*$, on the ball $B_*$ of radius $4t_*^{1+\delta}$ about $0$. So the part of $v'$ outside of $B_*$ is at most $Ce^{-ct_*^{1/20}}$, and $v'$ is a state on $B_*$ for every scale between $L_0$ and $Ct_*$. (All maps below are bounded operators, and the amplitudes are at most $Ct_*$, so the difference $v-v'$ does no harm.) Let $C_3$ be a constant such that Lemma~\ref{fix:split}(iv) gives balls of radius $C_3\rho$ for the image of $S_\rho$. Choose $k_1$ minimal with $e^{L_{k_1}^\kappa}\ge4t_*^{1+\delta}$ and put $\lambda_1=L_{k_1}$, $\rho_1=\lambda_1^3$. If $k_i>0$ is chosen, let
$k_{i+1}\ge0$ be minimal with $e^{L_{k_{i+1}}^\kappa}\ge C_3\rho_i$, and put $\lambda_{i+1}=L_{k_{i+1}}$ and $\rho_{i+1}=\lambda_{i+1}^3$ if $k_{i+1}>0$. For large $L_0$ the $k_i$ decrease. Let $I$ be the index with $k_{I+1}=0$. Put
\[
 V_0=1,\qquad V_i=S_{\rho_i}V_{i-1}\quad(1\le i\le I),\quad V^{(k)}=V_i\ \text{ for }k_{i+1}\le k<k_i,\quad V^{(k)}=V_0\ \text{ for }k\ge k_1 .
\]
By Lemma~\ref{fix:split}(iv) $V_iv$ is a state on balls of radius $C_3\rho_i$. Its size is at most the product of the numbers $1+C\rho_j^{-1/2}$, $j\le i$, which is at most two. These balls are cells for the scales $L_k\ge\frac12\lambda_{i+1}$. For a symbol $f$ at the scale $L_k$ that does not depend on the factors let
\[
 [f]_k(v)=\langle V^{(k)}v,\operatorname{Op}_{L_k}(f)\,V^{(k)}v\rangle .
\]

\begin{lemma}\label{fix:tower}
Let $f$ be a symbol of amplitude $A$ at the scale $L_k\le Ct_*$.
\begin{enumerate}
\item[(a)] $|[f]_k(v)|\le CA$, $|[1]_k(v)-\|v\|^2|\le CL_k^{-1}$. If $f\ge0$, then $[f]_k(v)\ge-CAL_k^{-\delta/2}$.
\item[(b)] If $f$ is merge-invariant up to the distance $2\epsilon_0L_k$, then $|[f]_k(e^{-iH}v)-[f]_k^{(1)}(v)|\le CAL_k^{-3}$, where $[f]^{(1)}_k=[f_1]_k$ with $f_1$ as in Proposition~\ref{fix:calc}(iii).
\item[(c)] Let $f$ be a symbol of amplitude $A$ at the scale $L_{k+1}\le Ct_*$. Then $|[f]_{k+1}(v)-[f]_k(v)|\le CA\theta_k$, where $\theta_k=L_k^{-2}$ if $V^{(k+1)}=V^{(k)}$, and $\theta_k=L_k^{-1/2}$ otherwise. Here $\sum_{k\ge0}\theta_k\le CL^{-1/2}$.
\end{enumerate}
\end{lemma}
\begin{proof}
For $k_{i+1}\le k<k_i$ we have $L_k<\lambda_i$, so $\rho_i>L_k^3$. The $\rho_j$, $j\le i$, decrease faster than any power, so $\sum_{j\le i}\rho_j^{-1}\le2\rho_i^{-1}\le2L_k^{-3}$. (a) By Lemma~\ref{fix:split}(ii) $\|V_iv\|^2=\|v\|^2+O(\sum_{j\le i}\rho_j^{-1/2})$. The rest is Proposition~\ref{fix:calc}(iv). (b) By Lemma~\ref{fix:split}(iii) and induction on $i$ the norm of $V_ie^{-iH}v-e^{-iH_\otimes}V_iv$ is at most $C\sum_{j\le i}\rho_j^{-1}$. Use Proposition~\ref{fix:calc}(iii) for $V_iv$.
(c) If $V^{(k)}=V^{(k+1)}$, this is Proposition~\ref{fix:calc}(ii). Otherwise $k+1=k_i$, $V^{(k+1)}=V_{i-1}$, $V^{(k)}=V_i=S_{\rho_i}V_{i-1}$. By Lemma~\ref{fix:split}(ii) with $L=\rho_i$, $L_1=L_k$ and $g=f$
\[
 [f]_k(v)=\langle V_{i-1}v,\operatorname{Op}_{L_k}(f)V_{i-1}v\rangle+O(AL_k^{-1/2}),
\]
and Proposition~\ref{fix:calc}(ii) replaces $L_k$ by $L_{k+1}$. The second kind of $\theta_k$ occurs at the scales $\frac12\lambda_i>\frac12L$ only, which form a sequence that decreases faster than any geometric one.
\end{proof}

\paragraph{Other towers.} Let $x$ be a state of size one on balls of radius $r_0$, with energies at most $3y$. We call a sequence $\rho_1>\dots>\rho_I$ \emph{admissible} for $x$ and $L$ if
\[
 e^{\frac32\rho_1^\kappa}\ge C_3r_0,\qquad e^{\frac32\rho_{i+1}^\kappa}\ge C_3\rho_i,\quad\rho_{i+1}\le\rho_i/C_5\quad(1\le i<I),\qquad e^{\frac32L^\kappa}\ge C_3\rho_I,\quad\rho_I\ge C_5L ,
\]
with a large constant $C_5$, and if $\rho_{i+1}\le\rho_i^{1/2}$ for all but at most three $i$. The last condition keeps the energies bounded in a long sequence: the sum of the $1/\log\rho_i$ is at most $C/\log L$, and the sum of the $\rho_i^{-c}$ is at most $C_cL^{-c}$. The empty sequence is admissible if $e^{\frac32L^\kappa}\ge C_3r_0$. Let $D=S_{\rho_I}\cdots S_{\rho_1}$. The numbers $\rho_1,\dots,\rho_I$ of $V_I$ are admissible for the vectors $v$ above. If a sequence is admissible and we add a number that is larger than $C_5L$, less than $r_0$ and has a ratio of at least $C_5$ to all the others, the new sequence is admissible too, as long as there are at most three exceptions in the last condition.

\paragraph{Symbols on the image of a splitting map.} Let $S_\rho$ act on components in $\cH^{\otimes K}$. A component of the image has new factors $1,\dots,K'$, and its index contains the map $\beta:\{1,\dots,K'\}\to\{1,\dots,K\}$ that tells from which old factor a new factor comes. Let $J$ be a symbol at the scale $\rho$ for $\cH^{\otimes K}$, with values in $\ell^2$, that may depend on the factors.
Let $J^\beta$ be the following symbol for $\cH^{\otimes K'}$: its value at a configuration is the value of $J$ if all points of the new factors in $\beta^{-1}(i)$ are put into the old factor $i$, for every $i$. Two points of one new factor belong to the same old factor. So $J^\beta$ is merge-invariant, and it has the bounds \eqref{fix:symbol} with the constants of $J$. Let $\operatorname{Op}_\rho(J^{\rm out})$ be the operator that acts as $\operatorname{Op}_\rho(J^\beta)$ on the components with the map $\beta$.

\begin{lemma}\label{fix:pull}
Let $x$ be a family of states on cells in $\cH^{\otimes K}$, of size $q$ and with energies at most $\frac92y$, and let $J$ have amplitude one. Then
\[
 \big\|S_\rho\operatorname{Op}_\rho(J)\,x-\operatorname{Op}_\rho(J^{\rm out})\,S_\rho x\big\|\le C\rho^{-1/2}q .
\]
The norm contains the sum over all old and new indices and over those of $J$. The constant depends on the constants in \eqref{fix:symbol} for $J$ only, and not on the number of the indices. The symbol $J$ may be a different one for each old index, if these constants are the same.
\end{lemma}
\begin{proof}
Both sides leave the old index as it is. So we may square and sum over it, and it suffices to consider one component $v$, a state of size one. We may also assume that $v$ is good for one grid $G$ of the scale $\rho$, and compute both sides in $G$, with the notation of Lemma~\ref{fix:column} for the $K$ old factors. Let $\mathbf S$ consist of a numbered partition of each $S_i$. Each tile $T\in S_i$ belongs to one new factor $w$, with $\beta(w)=i$, and $\mathsf e_{\mathbf S}$ puts it into the $w$th copy.

By \eqref{fix:SL} $S_\rho$ maps $v_S$ to the vectors $\mathsf e_{\mathbf S}\operatorname{Op}(F_{\mathbf S,z})v_S$, where $F_{\mathbf S,z}$ is the product of the functions \eqref{fix:FS} of the old factors. \emph{One} product map $\mathcal J_{K'}$ follows, the same for all parts, and by the remark after Lemma~\ref{fix:column} the next operator may be applied before it. The operator $\operatorname{Op}_\rho(J)$ is $\operatorname{Op}(J_S)$ on $v_S$. Here $J_S$ is $J$ times the cutoffs, and the point of $T\in S_i$ lies in the factor $i$. The operator $\operatorname{Op}_\rho(J^\beta)$ acts on the image of $\mathsf e_{\mathbf S}$ with the \emph{same} function $J_S$ of the points of the tiles: this is the definition of $J^\beta$. So up to negligible errors the two sides are the images under this product map of
\[
 \sum_{S,\mathbf S}\mathsf e_{\mathbf S}\operatorname{Op}(F_{\mathbf S,z})\operatorname{Op}(J_S)\,v_S\qquad\text{and}\qquad
 \sum_{S,\mathbf S}\mathsf e_{\mathbf S}\operatorname{Op}(J_S)\operatorname{Op}(F_{\mathbf S,z})\,v_S .
\]
For fixed $S$ let $F_S$ be the column of the $F_{\mathbf S,z}$, with the index $(\mathbf S,z)$. By the product rule both $\operatorname{Op}(F_S)\operatorname{Op}(J_S)v_S$ and $\operatorname{Op}(J_S)\operatorname{Op}(F_S)v_S$ are $\operatorname{Op}(F_S\otimes J_S)v_S+O(\rho^{-1/2})q_S$, where $q_S$ is the size of $v_S$. In this rule only the vectors $\hat F_S(\xi)\otimes\hat J_S(\xi')$ enter, and their norm is the product of the norms in $\ell^2$. So the number of the indices does not matter. The images for different $S$ are orthogonal by Lemma~\ref{fix:column}(i), and $\sum_Sq_S^2\le2$. Hence the two sums differ by at most $C\rho^{-1/2}$, and $\|\mathcal J_{K'}\|\le2$.
\end{proof}

\begin{lemma}\label{fix:ind}
Let $f$ be a symbol at the scale $L$ of amplitude $A$ that does not depend on the factors. Let two admissible sequences with the maps $D$, $D'$ be connected by a chain of at most ten admissible sequences, each of which arises from the one before by adding or leaving out one number. Then
\[
 \langle Dx,\operatorname{Op}_L(f)Dx\rangle=\langle D'x,\operatorname{Op}_L(f)D'x\rangle+O(AL^{-1/2}) .
\]
\end{lemma}
\begin{proof}
\emph{One additional cut.} Let the second sequence arise from the first one by leaving out $\rho=\rho_i$, and let $\rho'=\rho_{i+1}$ (or $\rho'=L$ if $i=I$). Let $x_1$ be the image of $x$ under the steps before $\rho$. It is a state on cells for the scale $\rho'$. Compute $S_{\rho'}S_\rho x_1$ at the scale $\rho'$. The map $S_\rho$ applies symbols $j^\rho_a\prod\varpi_{z_i}$ and reads the result in several factors, whose points have distances at least $c\rho\ge C\rho'$. By
Lemma~\ref{fix:geom}(vi) the weights of $S_{\rho'}$, applied in each of these factors, are the weights $j_b^{\rho'}$ of the whole configuration, for the partitions $b$ that are finer than $a$. By Lemma~\ref{fix:geom}(v) these are all partitions $b$ that matter. So the product of the amplitudes $j^{\rho'}$ in the factors is $j_b^{\rho'}$, where $b$ consists of the parts of all clusters of $a$.

\emph{The numbering.} It suffices to consider one factor of $x_1$, since both sides are formed in each factor separately. We write down the components of $S_{\rho'}S_\rho x_1$. The first cut gives numbered clusters $C_1,\dots,C_k$ with positions $z=(z_1,\dots,z_k)$, the second one divides $C_i$ into numbered parts $C_{i1},\dots,C_{in_i}$ with positions $z'_{il}$.
Let $K=\sum_in_i$, and take the factors $(i,l)$ of $\cH^{\otimes K}$ in lexicographic order. By the product rule the component belongs, up to the error $C\rho'^{-1/2}$ for the whole vector, to the symbol
\begin{equation}\label{fix:twocuts}
 \Big(k!\prod_in_i!\Big)^{-1/2}\,j_a^\rho\,j_b^{\rho'}\,\prod_i\varpi^\rho_{z_i}(x_{C_i})\prod_{i,l}\varpi^{\rho'}_{z'_{il}}(x_{C_{il}}) .
\end{equation}
On the other side let $S_{\rho'}$ cut into $K$ numbered clusters, and let $J$ be the symbol on $\cH^{\otimes K}$ whose components have as index a surjective map $\alpha:\{1,\dots,K\}\to\{1,\dots,k\}$, $k\le K$, and $z=(z_1,\dots,z_k)$:
\[
 J_{\alpha,z}=(k!)^{-1/2}\,j_a^\rho\prod_i\varpi^\rho_{z_i}(x_{C_i}),\qquad C_i=\text{the points in the factors }\alpha^{-1}(i),\qquad a=\{C_1,\dots,C_k\} .
\]
So $J$ is a symbol at the scale $\rho$, of amplitude one, that depends on the factors. There are only finitely many $\alpha$, and at every point at most $C$ of the $\varpi_z$ are not zero. By the product rule the component $(\alpha,z)$ of $\operatorname{Op}_{\rho'}(J)S_{\rho'}x_1$ belongs to the symbol \eqref{fix:twocuts}, with $n_i=|\alpha^{-1}(i)|$ and with $(k!\,K!)^{-1/2}$ in place of the first factor, if we order the factors by $\alpha$: first those in $\alpha^{-1}(1)$, then those in $\alpha^{-1}(2)$, and so on.
Let $\tau_\alpha$ be the permutation of the factors, together with their positions $z'$, that produces this order, and put
\[
 (\mathcal Uh)_{\alpha,z}=\Big(\frac{\prod_in_i!}{K!}\Big)^{1/2}\,\tau_\alpha^{-1}\,h_{k,n,z},\qquad n_i=|\alpha^{-1}(i)| .
\]
For given $n=(n_1,\dots,n_k)$ there are $K!/\prod_in_i!$ maps $\alpha$. So $\mathcal U$ is an isometry. Its coefficients are numbers and do not depend on the configuration. It commutes with $\operatorname{Op}(f)$ if $f$ does not depend on the factors. For the later steps let $\tau_\alpha^{-1}$ move each factor together with all factors that come from it, their cells and their indices. A splitting map does the same in every factor. So $\mathcal U$ also commutes with the maps of the later steps. We have shown that, up to $C\rho'^{-1/2}$,
\[
 \mathcal U\,S_{\rho'}S_\rho x_1=\operatorname{Op}_{\rho'}(J)\,S_{\rho'}x_1 .
\]
By Lemma~\ref{fix:split}(iv) the points of one factor of $S_{\rho'}x_1$ lie in a ball of radius $C\rho'$ about its index, and $C\rho'\le c\rho$ for large $C_5$. On such configurations no partition with $j_a^\rho\ne0$ separates points of one factor. So $|J|^2=\sum_a(j_a^\rho)^2=1$ there, and by
Proposition~\ref{fix:calc}(v) only these configurations matter. (On other configurations $|J|$ may be smaller.) The following maps divide the factors further. After each of them we take $J^{\rm out}$ in place of $J$ and write $J$ for it again. So at every later step the points of a factor count for that factor of $S_{\rho'}x_1$ from which it comes. By Lemma~\ref{fix:split}(v), used at each step, all these points lie in a ball of radius $C\rho'$ about the index of that factor, up to an exponentially small part of the whole vector. Here $C$ does not depend on the number of the steps, since the sum of the later $\rho_s$ is at most $C\rho'$. So $|J|=1$ on the relevant configurations at all later steps too.

We carry $J$ down step by step. Let $\rho_{s-1}>\rho_s$ be two successive numbers with $\rho_{s-1}\le\rho'$, and let $x_{s-1}=S_{\rho_{s-1}}\cdots S_{\rho'}x_1$. This is a state of size at most two. Proposition~\ref{fix:calc}(ii) and Lemma~\ref{fix:pull} give
\[
 S_{\rho_s}\operatorname{Op}_{\rho_{s-1}}(J)\,x_{s-1}=S_{\rho_s}\operatorname{Op}_{\rho_s}(J)\,x_{s-1}+O(\rho_s^{-1/2})=\operatorname{Op}_{\rho_s}(J)\,x_s+O(\rho_s^{-1/2}),\qquad x_s=S_{\rho_s}x_{s-1} .
\]
The remaining maps are bounded operators, and the product of their norms is bounded. So the errors of all steps add up to at most $C\sum_s\rho_s^{-1/2}\le CL^{-1/2}$. After the last map Proposition~\ref{fix:calc}(ii) replaces the last scale by $L$. So $\mathcal UDx=\operatorname{Op}_L(J)D'x$ up to $CL^{-1/2}$, and since $\mathcal U$ is an isometry that commutes with $\operatorname{Op}_L(f)$,
\[
 \langle Dx,\operatorname{Op}_L(f)Dx\rangle=\langle D'x,\operatorname{Op}_L(|J|^2f)D'x\rangle+O(AL^{-1/2}) .
\]
If $i=I$, then $Dx=S_\rho x_1$ and $D'x=x_1$, and the claim is Lemma~\ref{fix:split}(ii).

\emph{Several steps.} The errors add up. Each step costs $CAL^{-1/2}$, also if the number that is added is very large, because the maps $S_{\rho_s}$ at the small scales have to be commuted with $\operatorname{Op}(J)$. So the number of steps must be bounded. The number of scales in a tower is not bounded for $t_*\to\infty$.
\end{proof}

\paragraph{Localized vectors.} The part of a tower in which no step splits only multiplies a localized vector by numbers. Let $Y$ be this part of $S_{\sigma_n}\cdots S_{\sigma_1}$, on the states on a fixed ball of radius $r_0$. So its components have the indices $\zeta=(z^{(1)},\dots,z^{(n)})$, $z^{(i)}\in\sigma_i\Z^2$. Let $Y^+$ be the part of $S_{\sigma_1}^+\cdots S_{\sigma_n}^+$ that acts on these components.

\begin{lemma}\label{fix:adj}
Let $C'$ and $C_7$ be constants, $L_*\ge L_0$, $\sigma_n\ge L_*^3$, $\sigma_{i+1}\le\sigma_i^{1/2}$, $e^{\sigma_1^\kappa}\ge r_0$ and $e^{\sigma_{i+1}^\kappa}\ge\sigma_i$. For $z\in L_*\Z^2$ let
\[
 b_{z,\zeta}=\varphi_*(H)E_{B(z,C'L_*)}\,g_{z,\zeta},\qquad\sum_{z,\zeta}\|g_{z,\zeta}\|^2\le1,\qquad g_{z,\zeta}=0\ \text{ if }|z-z^{(i)}|>C_7\sigma_i\text{ for some }i .
\]
Suppose that only $z$ at distance at most $C_7r_0$ from the centre of the ball on which $Y$ is defined occur. Then
\[
 Y^+\sum_zb_z=\sum_z\varphi_*(H)E_{B(z,C'L_*)}\,g_z'+O(L_*^{-1}),\qquad g_z'=\sum_\zeta\prod_i\varpi_{z^{(i)}}(z)\,g_{z,\zeta},\qquad\sum_z\|g_z'\|^2\le1 .
\]
The constant in the error does not depend on $n$ and the $\sigma_i$.
\end{lemma}
\begin{proof}
The unsplit part of $S_{\sigma_i}$ is $\operatorname{Op}_{\sigma_i}(f_i)$, $f_i=(j_{\rm one}\varpi_{z'})_{z'\in\sigma_i\Z^2}$, where $j_{\rm one}$ belongs to the partition with one cluster and $\varpi_{z'}$ is taken at the centre of all points. So $Y^+=Z_1^+\cdots Z_n^+$ with the rows $Z_i^+b=\sum_{z'}\operatorname{Op}_{\sigma_i}(j_{\rm one}\varpi_{z'})\,b_{z'}$. Let $g^{(n)}=g$ and
\[
 g^{(i-1)}_{z,(z^{(1)},\dots,z^{(i-1)})}=\sum_{z^{(i)}}\varpi_{z^{(i)}}(z)\,g^{(i)}_{z,(z^{(1)},\dots,z^{(i)})},\qquad b^{(i)}_z=\varphi_*(H)E_{B(z,C'L_*)}\,g^{(i)}_z .
\]
Then $g^{(0)}=g'$. By the Cauchy--Schwarz inequality and $\sum_{z'}\varpi_{z'}(z)^2=1$ the norms do not increase. We claim
\begin{equation}\label{fix:onestep}
 \Big\|Z_i^+\sum_zb_z^{(i)}-\sum_zb_z^{(i-1)}\Big\|\le C\sigma_i^{-1/5}L_*^{-1} .
\end{equation}
By Lemma~\ref{fix:plus}(i) $\|Z_i^+\|\le1+C\sigma_i^{-1/2}$ on \emph{all} families, and the product of these numbers is bounded. (We need all families here, because the error of the step $i$ is localized at the scale $\lambda$ below, and the next step has a much larger scale.) So the errors of all steps add up to at most $CL_*^{-1}\sum_i\sigma_i^{-1/5}$, which proves the lemma.

For \eqref{fix:onestep} fix the indices $z^{(1)},\dots,z^{(i-1)}$. Then only the $z$ in a ball of radius $C_7\sigma_{i-1}$ occur (of radius $C_7r_0$ if $i=1$). Their number is at most $Ce^{2\sigma_i^\kappa}$. Put $\lambda=\sigma_i^{2/5}$, so $\lambda\ge L_*^{6/5}$. By Lemma~\ref{lem:ql} $b_z^{(i)}$ is a state on $B(z,\lambda)$ for the scale $\lambda$, with errors relative to $\|g_z^{(i)}\|$.
For given $z$ only the at most $C$ values $z'$ of $z^{(i)}$ with $|z-z'|\le C_7\sigma_i$ occur, and we write $b_{z,z'}$ for the components of $b_z^{(i)}$.

\emph{The main part of the error.} Let $\chi_z$ be a merge-invariant symbol at the scale $\lambda$ that is one if all $|x_c-z|\le C_8\lambda$, and zero unless all $|x_c-z|\le C\lambda$. For example, take $\sum_ap_a^\lambda\prod_{\mathsf c\in a}\mathsf b((x_{\mathsf c}-z)/\lambda)$ with a smooth function $\mathsf b$ of compact support, where $\mathsf c$ runs over the clusters of $a$. Where $\chi_z\ne0$ we have $j_{\rm one}=1$ at the resolution $\sigma_i$, because $\lambda$ is much smaller than $\sigma_i$. So $h_{z'}=\chi_z\cdot(\varpi_{z'}-\varpi_{z'}(z))$, with $\varpi_{z'}$ at the centre of all points, is a symbol at the scale $\lambda$ of amplitude $C\lambda/\sigma_i=C\sigma_i^{-3/5}$. Put
\[
 r_z'=\sum_{z'}\operatorname{Op}_\lambda(h_{z'})\,b_{z,z'},\qquad r_z''=Z_i^+b_z^{(i)}-b_z^{(i-1)}-r_z' .
\]
By Proposition~\ref{fix:calc}(v) $r_z'$ is a state on $B(z,C\lambda)$, for the scale $\lambda$, of size $C\sigma_i^{-3/5}\|g_z^{(i)}\|$. So this is also a bound for its norm.

\emph{The remainder is small and localized.} The vector $r_z''$ is a combination of three states for the scale $\lambda$. First, $Z_i^+b_z^{(i)}=\sum_{z'}\operatorname{Op}_{\sigma_i}(j_{\rm one}\varpi_{z'})b_{z,z'}$ is a state on $B(z,C\sigma_i)$ of size $C\|g_z^{(i)}\|$, by Proposition~\ref{fix:calc}(v) at the scale $\sigma_i$. Its tails are even smaller than we need. The other two are $b_z^{(i-1)}$ and $r_z'$. So $r_z''$ is itself a state on $B(z,C\sigma_i)$ of size $C\|g_z^{(i)}\|$: its part outside of this ball is at most $Ce^{-c\lambda^{1/20}}\|g_z^{(i)}\|$. This comes from the construction of the three vectors and not from the fact that $r_z''$ is small.
On the other hand its norm is negligible,
\[
 \|r_z''\|\le C_N\lambda^{-N}\|g_z^{(i)}\| .
\]
Indeed, up to such errors we may replace $\operatorname{Op}_{\sigma_i}(j_{\rm one}\varpi_{z'})$ by $\operatorname{Op}_\lambda(j_{\rm one}\varpi_{z'})$, by Proposition~\ref{fix:calc}(ii), and $b_{z,z'}$ by $\operatorname{Op}_\lambda(1)b_{z,z'}$ in $b_z^{(i-1)}=\sum_{z'}\varpi_{z'}(z)b_{z,z'}$. Then $r_z''$ belongs to the symbols $j_{\rm one}\varpi_{z'}-\varpi_{z'}(z)-h_{z'}$. They vanish if all $|x_c-z|\le C_8\lambda$, and by Proposition~\ref{fix:calc}(v) only these configurations matter for $b_{z,z'}$, if $C_8$ is large. The constants do not depend on $z$ and on the old indices, because all generators are taken about the centres of the tiles.

\emph{Sum over the positions.} The tails of all these vectors are at most $Ce^{-c\lambda^{1/20}}\|g_z^{(i)}\|=Ce^{-c\sigma_i^{1/50}}\|g_z^{(i)}\|$, and since $\kappa<\frac1{50}$ their sum over the $z$ is small enough.
All these vectors are orthogonal to the vacuum. Divide the $z\in L_*\Z^2$ into $C(\lambda/L_*)^2$ classes, such that the balls $B(z,C\lambda)$ of one class have distances of at least $\lambda$. The $r_z'$ of one class are almost orthogonal by Proposition~\ref{prop:products}(i). Hence
\[
 \Big\|\sum_zr_z'\Big\|\le C\frac\lambda{L_*}\Big(\sum_z\|r_z'\|^2\Big)^{1/2}+\dots\le C\sigma_i^{-1/5}L_*^{-1}\Big(\sum_z\|g_z^{(i)}\|^2\Big)^{1/2} ,
\]
where the dots are the exponentially small errors. In the same way the sum of the $r_z''$ is at most $C_N\sigma_i\lambda^{-N}(\sum_z\|g_z^{(i)}\|^2)^{1/2}$. Square and sum over the indices $z^{(1)},\dots,z^{(i-1)}$.
\end{proof}

\subsection{The virial estimate}
For $r>0$ let $\eta_r=1-p_{\rm one}^{r}$, where $p^r_{\rm one}$ is the weight of the partition with one cluster at the resolution $r$. This is a symbol at the scale $r$ of amplitude one. It is zero if all distances are at most $cr$, and one if some distance is at least $Cr$.

\begin{proposition}\label{fix:virial}
There is $c'>0$ such that for all $L\ge L_0$, $\varepsilon\in(0,1)$, and $u\in\mathcal D$, with $u_t=e^{-itH}u$ and $r=\varepsilon t_*$,
\[
 \frac1{t_*}\int_0^{t_*}[q_L]_0(u_t)\,dt\ \le\ C\Big(\varepsilon+L^{-c'}+\frac1{t_*}\int_0^{t_*}[\eta_{cr}]_{k_1}(u_t)\,dt\Big)\qquad\text{for }t_*\ge t_0(L,\varepsilon,u).
\]
\end{proposition}
\begin{proof}
By Proposition~\ref{lim:loc} the $u_t$, $0\le t\le t_*+1$, are states on $B_*$ as required, for large $t_*$. Let $\chi_r=1-\eta_r$ and $\phi_k=\phi_{L_k}$, with \eqref{fix:q}. If $L_k\ge C_4r$, then $\phi_k\chi_r=0$ by Lemma~\ref{fix:geom}(i), and the same holds for the function with shifted positions. Let $k_r$ be the smallest such $k$. Put
\[
 \psi_k=(\phi_k-\phi_{k+1})\chi_r,\qquad A(v)=\sum_{0\le k<k_r}[\psi_k]_k(v),\qquad\text{so that}\quad\sum_{0\le k<k_r}\psi_k=\phi_L\chi_r .
\]
By Lemma~\ref{fix:geom}(iii) $\psi_k$ is a symbol at the scale $L_k$ of amplitude $CL_k$. (For $k<k_r$ we have $L_k<C_4r$. So the derivatives of $\chi_r$ have the bounds \eqref{fix:symbol} for the scale $L_k$, and $\chi_r$ is merge-invariant up to the distance $cr\ge4\epsilon_0L_k$. The same holds for $\phi_k$ and $\phi_{k+1}$, up to the distance $cL_k$. So Proposition~\ref{fix:calc}(iii) applies to $\psi_k$, and the functions $\delta_k$ below are symbols.) Therefore $|A(v)|\le C\sum_{k<k_r}L_k\le Cr$.

\emph{One step in time.} Let $\delta_k$ be $\phi_k\chi_r$ at the positions $x_c+v_c$ minus $\phi_k\chi_r$. Then
\[
 \delta_k=\int_0^1\big(\dot\phi_k\chi_r+\phi_k\dot\chi_r\big)_s\,ds,\qquad\dot f=\sum_cv_c\cdot\partial_{x_c}f .
\]
Here $\dot\phi_k$ is bounded by Lemma~\ref{fix:geom}(iv). Where $\dot\chi_r\ne0$ the distances are at most $Cr$, so $|\phi_k|\le Cr$, while $|\dot\chi_r|\le C/r$. So $\delta_k$ is a symbol at the scale $L_k$ of amplitude $C$, although $\phi_k$ is not bounded. By Lemma~\ref{fix:tower}(b)
\[
 A(e^{-iH}v)-A(v)=\sum_{0\le k<k_r}[\delta_k-\delta_{k+1}]_k(v)+O\Big(\sum_kL_k\cdot L_k^{-3}\Big) .
\]
Sum by parts, with $\delta_{k_r}=0$, and use Lemma~\ref{fix:tower}(c):
\[
 \sum_{0\le k<k_r}[\delta_k-\delta_{k+1}]_k(v)=[\delta_0]_0(v)+\sum_{1\le k<k_r}\big([\delta_k]_k(v)-[\delta_k]_{k-1}(v)\big)=[\delta_0]_0(v)+O(L^{-1/2}) .
\]
\emph{The sign.} By Lemma~\ref{fix:geom}(iv) $\dot\phi_0\ge2q_L$. A shift of the positions by at most $|v_c|\le2$ changes $q_L$ by $O(1/L)$. Where $\chi_r\ne1$ or $\dot\chi_r\ne0$ at a shifted configuration, $\eta_{c_5r}=1$ for a small constant $c_5$. So $\delta_0\ge2q_L-C\eta_{c_5r}-C/L$, and by Lemma~\ref{fix:tower}(a)
\[
 A(e^{-iH}v)-A(v)\ge2[q_L]_0(v)-C[\eta_{c_5r}]_0(v)-CL^{-\delta/2} .
\]
By Lemma~\ref{fix:tower}(c) $[\eta_{c_5r}]_0(v)\le[\eta_{c_5r}]_{k_1}(v)+CL^{-1/2}$. Take $v=u_t$, integrate over $0\le t\le t_*$ and divide by $t_*$. The integral of $A(u_{t+1})-A(u_t)$ is at most $2\sup|A|\le C\varepsilon t_*$.
\end{proof}

\subsection{The limit $L\to\infty$}
Let $u$ be slow in the sense of Section~\ref{sec:vel}, $\|u\|=1$, with energies at most $y$, and let $u^{(j)}\in\mathcal D$ converge to $u$. All limits below are taken along ultrafilters, first $t_*\to\infty$, then $j\to\infty$, and last $L\to\infty$ along the sequence of scales. We write $\langle f\rangle_L$ for the limit of $\frac1{t_*}\int_0^{t_*}[f]_0(u^{(j)}_t)\,dt$, with the tower that begins with $L$.

\emph{Slow vectors.} We claim that $\langle\eta_{\varepsilon t_*}\rangle$, formed with $[\,\cdot\,]_{k_1}$, vanishes for every $\varepsilon>0$. (Slowness is defined with integers $t$. For real times $t+\tau$, $0\le\tau\le1$, apply the definition to the vectors $e^{-i\tau H}u$. They are slow and form a compact set, and the operators are bounded, so the convergence is uniform in $\tau$.) For $t\ge\varepsilon't_*$ the vector $u_t^{(j)}$ is a state on $3B_t$, and $[\eta_{\varepsilon t_*}]_{k_1}$ may be computed at the scale $c\varepsilon t$ by Proposition~\ref{fix:calc}(ii). With $\mathsf x_c=x_c/t$ the function $\eta_{\varepsilon t_*}$ is not zero only if two of the $\mathsf x_c$ have a distance of at least $c\varepsilon$. There $\mathsf f_{\epsilon}=0$ for
small $\epsilon\le c'\varepsilon$. So $\eta_{\varepsilon t_*}\le\chi_\ell(1-\mathsf f_\epsilon)+(1-\chi_\ell)$. The weights of both terms tend to zero for $u$, and the forms for $u$ and $u^{(j)}$ differ by at most $C\|u-u^{(j)}\|$. The times $t\le\varepsilon't_*$ contribute at most $C\varepsilon'$. This proves the claim. With Proposition~\ref{fix:virial}, for every $\varepsilon$, we get
\begin{equation}\label{fix:V}
 \langle q_L\rangle_L\le CL^{-c'}.
\end{equation}

\emph{Functionals.} For the tower that begins with $L$ put $w_t=S_LV_Iu_t^{(j)}$, and let $w_{t,k}$ be its part in $\ell^2\otimes\cH^{\otimes k}$. For a bounded operator $B$ on $\cH^{\otimes k}$ let
\[
 \omega^L_k(B)=\lim_j\lim_{t_*}\frac1{t_*}\int_0^{t_*}\langle w_{t,k},(1\otimes B)w_{t,k}\rangle\,dt,\qquad\omega_k(B)=\lim_{L\to\infty}\omega_k^L(B),
\]
where $L$ runs through the numbers $C^nL_0$, $n=1,2,\dots$, with $C$ a large power of two. These are positive functionals. The \emph{mean} of a function of $t$ is its average over $[0,t_*]$, followed by the limits in $t_*$ and $j$, as here.

\begin{lemma}\label{fix:omega}
\begin{enumerate}
\item $\sum_k\omega_k(g(M_\otimes))=\langle u,g(M)u\rangle$ for all continuous $g$ of compact support in $(0,\infty)$, where $M_\otimes^2=H_\otimes^2-|\mathbf P_\otimes|^2$. In particular $\sum_k\omega_k(1)=1$.
\item $\omega_k(e^{isH_\otimes}Be^{-isH_\otimes})=\omega_k(B)$ for all $s\in\R$ and all bounded $B$.
\item $\omega_k(|V_i-V_{i'}|^2)=0$ for all $i,i'\le k$, where $V_i=\mathbf P_i/H_i$.
\item For every $\varepsilon>0$ there are $\rho$ and $\kappa'>0$ such that $\omega_k(\mathcal Q_i^2)\le\varepsilon$ for $i\le k$, where $\mathcal Q=\kappa'(\mathcal T_\rho+\kappa')^{-1}$, $\mathcal Q_i$ is $\mathcal Q$ in the $i$th factor, and $\mathcal T_\rho$ is the operator of Section~\ref{sec:fibers2}.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) On bounded energies $g(M)$ is a function of $(H,\mathbf P)$, and we may assume that it is smooth. By Lemma~\ref{fix:split}(ii), (iii) $S_LV_I$ is isometric and intertwines this function, up to errors $C\sum_{i}\rho_i^{-1/2}+CL^{-1/2}\le C'L^{-1/2}$.

(ii) For $|s|\le1$ the vectors $e^{-isH_\otimes}w_t$ and $w_{t+s}$ differ by at most $CL^{-1}$, by Lemma~\ref{fix:split}(iii). So $\omega_k^L$ changes by at most $CL^{-1}\|B\|$. Let $L\to\infty$ and iterate.

(iii) Let $g$ be the function $\sum_ie_i|v_i-\bar v|^2$ of the total energies and momenta of the factors. It is a symbol, and by Proposition~\ref{fix:calc}(iv) $\operatorname{Op}_L(g)$ is $\sum_iH_i|V_i-\bar V|^2$, $\bar V=\mathbf P_\otimes/H_\otimes$, on states. By Lemma~\ref{fix:split}(ii) its value on $w_t$ is $[g^S]_0(u_t^{(j)})+O(L^{-1/2})$, where $g^S=\sum_aj_a^2\sum_{C\in a}e_C|v_C-\bar v|^2\le Cq_L$. (The factors of $V_I$ have distances at least $c\rho_I$, more than $CL$. So by Lemma~\ref{fix:geom}(vi) it does not matter that $S_L$ acts in each factor separately.) Now use \eqref{fix:V}.

(iv) \emph{The number of factors.} Let $N_L=\sum_a(j_a^L)^2\,\#a$ and $\nu_L=\langle N_L\rangle_L$. By Lemma~\ref{fix:split}(ii) $\nu_L$ is, up to $CL^{-1/2}$, the mean of $\sum_kk\,\|w_{t,k}\|^2$, the number of factors of $w_t=S_LV_Iu_t^{(j)}$.

Let $L_*<L'$ be two numbers of our sequence with $L'\ge CL_*$, and let $w_t$ belong to $L'$. The factors of $w_t$ live in balls of radius $CL'$.

\emph{Two towers that agree above $L'$.} Let $\rho_1>\dots>\rho_{I'}$ be the tower that begins with $L_*$, $\rho_i=\lambda_i^3$. Since $L'/L_*$ is a power of two, the numbers $\lambda_i$ for $L_*$ and for $L'$ are the minima of the same sets as long as they are larger than $L'$. So the tower that begins with $L'$ is $\rho_1>\dots>\rho_I$ with the \emph{same} numbers, where $I$ is the largest index with $\lambda_I>L'$. We have $\rho_I\ge8L'^3$ and $e^{L'^\kappa}\ge C_3\rho_I$. Let $D'$ belong to the sequence
$\rho_{I+1}>\dots>\rho_{I'}$ if $\rho_{I+1}\le L'/C_5$, and to $\rho_{I+2}>\dots>\rho_{I'}$ otherwise. It is admissible for balls of radius $CL'$ and the number $L_*$. In the first case this follows from $e^{\lambda_{I+1}^\kappa}\ge C_3\rho_I$. In the second case we have $e^{\lambda_{I+2}^\kappa}\ge C_3\rho_{I+1}\ge C_3L'/C_5$, and $\rho_{I+2}\le(\log L')^{C}$. (If there is no such number, $D'=1$, and the same inequalities hold with $L_*$ in place of $\lambda_{I+1}$ or $\lambda_{I+2}$.) Let $W=S_{L_*} D'$, applied in each factor of $w_t$. The numbers of $V_I$, then $L'$, and then those of $D'$ form an admissible sequence for $u_t^{(j)}$ and $L_*$.
In the first case it arises from the tower $\rho_1,\dots,\rho_{I'}$ by adding $L'$. In the second case $\rho_{I+1}$ is replaced by $L'$. If $\rho_{I+1}\ge C_5L'$, add $L'$ and then leave out $\rho_{I+1}$. Otherwise add first $\tau=C_5^2\max(L',\rho_{I+1})$, leave out $\rho_{I+1}$, add $L'$ and leave out $\tau$. All sequences in between are admissible for large $L_*$. So Lemma~\ref{fix:ind} compares the two towers with at most four steps.

\emph{Counting.} The number of factors of $Ww_t$ is the sum of the numbers $N_{L_*}$ of the factors of $D'w_t$. By Lemma~\ref{fix:geom}(vi) this is $N_{L_*}$ of the whole configuration. So by Lemma~\ref{fix:ind} the mean number of factors of $Ww_t$ is $\nu_{L_*}+O(L_*^{-1/2})$. Each step can only increase the number of factors. Let $W_1$ be the part of
$W$ in which no factor of $w_t$ is split in any step, and $W_2$ the rest. The two parts have orthogonal ranges, and $\|Ww_t\|^2=\|w_t\|^2(1+O(L_*^{-1/2}))$. Hence
\begin{equation}\label{fix:d}
 \text{the mean of }\|W_2w_t\|^2\text{ is at most }\ \nu_{L_*}-\nu_{L'}+CL_*^{-1/2}.
\end{equation}
In particular $\nu_{L'}\le\nu_{L_*}+CL_*^{-1/2}$. The numbers $\nu_L$ are bounded, so they converge as $L\to\infty$ along our sequence. For given $\varepsilon_1>0$ there is $L_*$ with $L_*^{-1/2}\le\varepsilon_1$ such that \eqref{fix:d} is at most $C\varepsilon_1$ for \emph{all} $L'\ge CL_*$ of the sequence.

\emph{Clusters of a fixed size.} Fix such $L_*$ and $L'$. Let $W^+$ be the product of the maps $S^+$ of the steps of $W$, in the opposite order. By Lemma~\ref{fix:plus}, used for one step after the other, $W^+Ww_t=w_t+O(L_*^{-1/2})$, because the sum of the $\rho_s^{-1/2}$ is at most $CL_*^{-1/2}$ and the product of the norms of the maps $S^+$, as operators on all families, is bounded. The map $W^+$ is a sum over the histories. So
$W^+W=W_1^+W_1+W_2^+W_2$, where $W_1^+$ and $W_2^+$ act on the components without and with a split. Hence by \eqref{fix:d}
\[
 w_t=W_1^+d_t+e_t,\qquad d_t=W_1w_t,\qquad\text{where the mean of }\|e_t\|^2\text{ is at most }C\varepsilon_1 .
\]

\emph{The adjoint on localized vectors.} $W_1$ acts in each factor of $w_t$ separately. We consider one factor. In the other ones the adjoints are bounded operators, and they do not touch the indices of this factor. Let first $D'\ne1$, and let $\sigma_1>\dots>\sigma_n$ be the numbers of $D'$. So $\sigma_n\ge8L_*^3$, and the conditions of Lemma~\ref{fix:adj} hold for the ball of radius $r_0=CL'$ in which the factor lives.
The components $d_{z,\zeta}$ of $d_t$ have the index $z\in L_*\Z^2$ of the last step $S_{L_*}$ and the indices $\zeta=(z^{(1)},\dots,z^{(n)})$ of $D'$. By Lemma~\ref{fix:split}(iv) and (v) the components for which two successive indices satisfy $|z^{(s+1)}-z^{(s)}|>C\sigma_s$, or $|z-z^{(n)}|>C\sigma_n$, have together a norm that is exponentially small at the scale of the later one of the two steps, and the steps after it are bounded operators. In the same way $z^{(1)}$ is within $CL'$ of the centre of the ball in which the factor lives.
These errors have a convergent sum over $s$. So we may drop the components with $|z-z^{(i)}|>C_7\sigma_i$ for some $i$, with an error of at most $CL_*^{-1}$. The adjoint of the last step, for fixed $z$, maps $d_{z,\zeta}$ to a state on a ball of radius $CL_*$ about $z$. Up to an exponentially small error this state is $\varphi_*(H)E_{B(z,C'L_*)}g_{z,\zeta}$ with $\sum\|g_{z,\zeta}\|^2\le C\|d_t\|^2$. So Lemma~\ref{fix:adj} gives
\begin{equation}\label{fix:Theta}
 W_1^+d_t=\Xi h+O(L_*^{-1}),\qquad\Xi h=\sum_{z\in L_*\Z^2}\varphi_*(H)E_{B(z,C'L_*)}h_z,\qquad\Big(\sum_z\|h_z\|^2\Big)^{1/2}\le C ,
\end{equation}
with $\Xi$ in the chosen factor. If $D'=1$, then $W_1^+$ is the adjoint of the step $S_{L_*}$ alone. There is no index $\zeta$, and what we said about the last step is \eqref{fix:Theta} with $h_z=g_z$. Lemma~\ref{fix:adj} is not needed.

\emph{Conclusion.} We have $\Xi\Xi^*=\sum_z\varphi_*(H)E_{B(z,C'L_*)}\varphi_*(H)\le C\mathcal T_\rho$ for $\rho=C'L_*+2$, because $E_{B(z,\rho-2)}\le U(x)E_{B(0,\rho)}U(x)^*$ for $|x-z|\le1$. So $\|\mathcal Q\Xi\|^2=\|\mathcal Q\Xi\Xi^*\mathcal Q\|\le C\kappa'$. The mean of $\|\mathcal Q_iw_t\|^2$ is therefore at most $C(\kappa'+\varepsilon_1+L_*^{-1})$. This bound does not depend on $L'$. Choose $\varepsilon_1$, then $L_*$, and then $\kappa'$.
\end{proof}

\subsection{End of the proof}
\begin{theorem}\label{fix:thm}\label{thm:slow}
Every slow vector is a sum of eigenvectors of $M$.
\end{theorem}
\begin{proof}
Slow vectors form a closed subspace that is invariant under bounded functions of $(H,\mathbf P)$. So let $u$ be as above. We have $\cH\ominus\C\Omega=L^2(\R^2,dP)\otimes\mathfrak h$ by boosts, and $H_\otimes$ has the fibers $h(P)=\sum_i(M_i^2+P_i^2)^{1/2}$ on $\mathfrak h^{\otimes k}$, $P=(P_1,\dots,P_k)$. Consider $\omega_k$ on the operators $B=\int^\oplus B(P)\,dP$ with compact fibers that are norm continuous in $P$ and vanish at infinity. There it is given by a finite measure
$dm_k(P)$ and positive trace class operators $\varrho_k(P)$,
\[
 \omega_k(B)=\int\operatorname{Tr}\big(\varrho_k(P)B(P)\big)\,dm_k(P).
\]
By Lemma~\ref{lem:fibers} the operators $1-\mathcal Q$ have compact, norm continuous fibers. So the product $\mathsf K=\prod_{i\le k}(1-\mathcal Q_i)$ has compact, norm continuous fibers on $\mathfrak h^{\otimes k}$, and on bounded energies the momenta are bounded. The $\mathcal Q_i$ commute and lie between $0$ and $1$. So $1-\mathsf K\le\sum_i\mathcal Q_i$, and by the Cauchy--Schwarz inequality and Lemma~\ref{fix:omega}(iv)
$\omega_k(1-\mathsf K)\le\sum_i\omega_k(\mathcal Q_i^2)^{1/2}\le k\varepsilon^{1/2}$. Hence the measure has the full mass $\omega_k(1)$. If $B$ is bounded with fibers that are strongly continuous together with those of $B^*$, then $\mathsf KB\mathsf K$ has norm continuous compact fibers, so the formula holds for $B$ too. By Lemma~\ref{fix:omega}(ii) $\varrho_k(P)$ commutes with $h(P)$ for almost every $P$ with respect to $m_k$. So it is a sum of multiples of projections on eigenvectors of $h(P)$, and by
Lemma~\ref{fix:omega}(iii) these eigenvectors lie in the spectral subspace of $(M_1,\dots,M_k)$ where all velocities $P_i/(m_i^2+P_i^2)^{1/2}$ agree.

Let $\psi$ be such an eigenvector, with eigenvalue $\mu$. If one $P_i$ is zero, all are, and $\sum M_i\psi=\mu\psi$. If none is zero, the common speed $v$ satisfies $\sum_i|P_i|/v=\mu$. So $v$ and all $m_i$ are determined, and $\psi$ is a joint eigenvector. In both cases $\sum_im_i$ is a sum of $k$ eigenvalues of $M$, because a sum of commuting operators in different factors has only sums of eigenvalues as eigenvalues. At equal velocities $M_\otimes=\sum_iM_i$. So $g\mapsto\omega_k(g(M_\otimes))$ is given by a measure that is carried by the set
of the sums of $k\ge1$ eigenvalues of $M$. This set is countable, since $\cH$ is separable. By Lemma~\ref{fix:omega}(i) the spectral measure of $M$ in the state $u$ is carried by a countable set. So $u$ is a sum of eigenvectors.
\end{proof}

The case $k=1$ is included: then $\varrho_1(P)$ commutes with $(M^2+P^2)^{1/2}$. The proof uses no property of the thresholds.

\begin{corollary}\label{fix:discrete}
The eigenvalues of $M$ on $\mathfrak h$, counted with multiplicity, accumulate only at sums of at least two eigenvalues of $M$. In particular an eigenvalue that is not such a sum has finite multiplicity.
\end{corollary}
\begin{proof}
Let $\phi_n\in\mathfrak h$ be orthonormal with $M\phi_n=m_n\phi_n$ and $m_n\to m_*$. Let $u_n=f\otimes\phi_n$ with a smooth function $f$ of $P$ of compact support, $\|f\|=1$. We have to show that $m_*$ is a sum of at least two eigenvalues. (For the last claim take all $m_n$ equal.)

\emph{The limit.} The energies of the $u_n$ are bounded, and we take $y$ larger than all of them. By Lemma~\ref{vel:particle} every $u_n$ is slow. Choose $u_n'\in\mathcal D$ with $\|u_n-u_n'\|\le1/n$, and then $t_n$ so large that for $u_n'$ and the first $n$ numbers $L$ of our sequence everything holds that we have used for large $t_*$: the vectors $e^{-itH}u_n'$, $0\le t\le t_n+1$, are states on the ball $B_*$ for $t_*=t_n$, the numbers of the tower that begins with $L$ decrease as required, and Proposition~\ref{fix:virial} holds for $\varepsilon=1/n$. Moreover let the mean over $0\le t\le t_n$ of $[\eta_{c\varepsilon t_n}]_{k_1}(e^{-itH}u_n')$ be at most $C/n$. This is possible by the argument for slow vectors above.
Now take the means over $[0,t_n]$ for the vectors $u'_{n,t}=e^{-itH}u_n'$, and let $n\to\infty$ along an ultrafilter. This replaces the limits in $t_*$ and $j$, also in the word ``mean''. Then \eqref{fix:V} and Lemma~\ref{fix:omega} hold with the same proofs, and Lemma~\ref{fix:omega}(i) reads
\[
 \sum_k\omega_k(g(M_\otimes))=\lim_n\langle u_n,g(M)u_n\rangle=g(m_*) .
\]

\emph{There is no single cluster.} We claim $\omega_1(1)=0$. Let $\varepsilon_1$, $L_*$ and $L'$ be as in the proof of Lemma~\ref{fix:omega}(iv), $L'\ge L_*^3$, and $w_t=S_{L'}V_Iu'_{n,t}$. The part $w_{t,1}$ with one factor is $Yu'_{n,t}$, where $Y$ is the part of $S_{L'}V_I$ in which no step splits. The numbers of its steps are
\[
 \sigma_1=\rho_1>\dots>\sigma_I=\rho_I>\sigma_{I+1}=L' .
\]
So $w_{t,1}$ is a family $(w_\zeta)$, whose index is the full history $\zeta=(z^{(1)},\dots,z^{(I+1)})$ with $z^{(s)}\in\sigma_s\Z^2$, and $w_\zeta$ is a state on a ball of radius $CL'$ about $z^{(I+1)}$. We use the proof of Lemma~\ref{fix:omega}(iv) for this family. There the steps below $L'$ add further indices and their adjoints sum over them again, except for the position $z\in L_*\Z^2$ of the last step $S_{L_*}$. The history $\zeta$ is not touched. So \eqref{fix:Theta} reads
\[
 w_\zeta=\sum_{z\in L_*\Z^2}\varphi_*(H)E_{B(z,C'L_*)}h_{z,\zeta}+e_\zeta,\qquad\sum_{z,\zeta}\|h_{z,\zeta}\|^2\le C ,
\]
and the mean of $\|e_t\|^2=\sum_\zeta\|e_\zeta\|^2$ is at most $C(\varepsilon_1+L_*^{-1})\le2C\varepsilon_1$. We write $w_{t,1}=\Xi h+e_t$. By Lemma~\ref{fix:split}(v) we may take $h_{z,\zeta}=0$ if $|z-z^{(s)}|>C_7\sigma_s$ for some $s\le I+1$, as above.

The adjoint $Y^+$ sums over the full history $\zeta$, the position $z^{(I+1)}$ of the step $S_{L'}$ included, and leaves the position $z$. The numbers $\sigma_1>\dots>\sigma_{I+1}$ satisfy the conditions of Lemma~\ref{fix:adj} for the ball $B_*$, with $n=I+1$ and $\sigma_n=L'\ge L_*^3$. Hence
\[
 Y^+\Xi h=\sum_{z\in L_*\Z^2}\varphi_*(H)E_{B(z,C'L_*)}h_z'+O(L_*^{-1}),\qquad h_z'=\sum_\zeta\prod_{s\le I+1}\varpi_{z^{(s)}}(z)\,h_{z,\zeta},\qquad\sum_z\|h_z'\|^2\le C .
\]
As $\sum_z\varphi_*(H)E_{B(z,C'L_*)}\varphi_*(H)\le C\mathcal T_\rho$ with $\rho=C'L_*+2$, the Cauchy--Schwarz inequality gives the bound below, if we may move $Y$ to the other side. We do this step by step. The vector $u'_{n,t}$ and its images under the first steps of $Y$ are states, and Lemma~\ref{fix:plus}(iii) moves one step $S_\sigma$ after the other to the family on the right side, which need not consist of states. The norms of the products of the adjoints are bounded by Lemma~\ref{fix:plus}(i), and $\|\Xi h\|\le\|w_{t,1}\|+\|e_t\|\le2+\|e_t\|$. So all steps together cost at most $C_N\|\Xi h\|\sum_{s\le I+1}\sigma_s^{-N}\le CL_*^{-1}(1+\|e_t\|)$, however large $I$ is. Hence
\[
 \begin{aligned}
 \|w_{t,1}\|^2=\langle Yu'_{n,t},\Xi h\rangle+\langle w_{t,1},e_t\rangle&\le|\langle u'_{n,t},Y^+\Xi h\rangle|+C\|e_t\|+CL_*^{-1}\\
 &\le C\langle u'_{n,t},\mathcal T_\rho u'_{n,t}\rangle^{1/2}+C\|e_t\|+CL_*^{-1} .
 \end{aligned}
\]
On the fiber at $P$ the evolution multiplies $\phi_n$ by a phase. So for all $t$
\[
 \langle e^{-itH}u_n,\mathcal T_\rho e^{-itH}u_n\rangle=\int|f(P)|^2\langle\phi_n,\mathcal T_\rho(P)\phi_n\rangle\,dP\ \to\ 0\qquad(n\to\infty),
\]
because $\phi_n$ tends weakly to zero and the $\mathcal T_\rho(P)$ are compact and uniformly bounded (Lemma~\ref{lem:fibers}). Therefore $\omega_1^{L'}(1)\le C\varepsilon_1^{1/2}+CL_*^{-1}$ for all large $L'$. Here $\varepsilon_1$ is arbitrary and $L_*$ is as large as we like, so $\omega_1(1)=0$.

\emph{Conclusion.} By the proof of Theorem~\ref{fix:thm} the functional $g\mapsto\omega_k(g(M_\otimes))$ is given by a measure that is carried by the sums of $k$ eigenvalues of $M$. The sum over $k\ge2$ is the point mass at $m_*$. So $m_*$ is a sum of at least two eigenvalues.
\end{proof}

\paragraph{Proof of Theorem~\ref{thm:main}.}
By Theorem~\ref{fix:thm} the hypothesis of Theorem~\ref{vel:complete} holds, so $\Omega_+$ and $\Omega_-$ are onto. Proposition~\ref{vel:HR} and Lemma~\ref{vel:approx}(iv) contain the other properties of these maps. Corollary~\ref{vel:spectrum} excludes singular continuous spectrum. \qed

\section{Pairs of particles below four times the gap}\label{sec:pairs}
This section says more about pairs of particles. First we state what the count of states on a torus gives. This is a second proof of completeness for even states below $4m$ and for all states below $3m$. It is independent of Sections~\ref{sec:clusters} to~\ref{sec:fix}, and it says more about the masses of even particles. Then we show that on these pairs the maps $\Omega_\pm$ of Theorem~\ref{thm:main} are those of Haag and Ruelle. By \cite[Theorem~1.1]{Goel223} it follows that the scattering matrix is not the identity. The mass of a pair is always its total mass.

\subsection{Counting states}\label{count7:sec}
Spin reversal splits the
Hilbert space $\cH$ into an even and an odd part. By \cite[Theorem~1.1]{Goel211} and
\cite[Proposition~2.1]{Goel223} the odd part has finitely many mass shells up to each
mass below $3m$, each of finite multiplicity, and the even part has no mass in
$(0,2m)$. The \emph{multiplicity} of a mass is the dimension of its eigenspace in a fiber of fixed momentum. It is the number of particle species and
spin states with this mass, and it does not depend on the momentum by Lorentz invariance. So it is the multiplicity of Section~\ref{sec:intro}.

Let $\cH_1$ be the closed span of the odd mass shells with mass below $3m$. The
Haag--Ruelle construction of \cite[Proposition~5.4]{Goel211} applies to all of
them (Section~\ref{one:sec:HR}). It gives incoming and outgoing isometries
$\Omega^{\rm HR}_-,\Omega^{\rm HR}_+$ from the symmetric Fock space over $\cH_1$ into $\cH$.

\begin{theorem}\label{one:thm:main}
Let $\cH^+_{<4m}$ be the space of even states with mass in $(0,4m)$ and
$\cH^+_{\rm pp}$ the closed span of the eigenvectors of $M$ in it. Then
\[
 \cH^+_{<4m}=\cH^+_{\rm pp}\oplus\one_{(0,4m)}(M)\,\Omega^{\rm HR}_-\Sym^2\cH_1
          =\cH^+_{\rm pp}\oplus\one_{(0,4m)}(M)\,\Omega^{\rm HR}_+\Sym^2\cH_1 .
\]
The eigenvalues of $M$ in $\cH^+_{<4m}$ lie in $[2m,4m)$ and have finite multiplicity in the sense just defined.
They accumulate at most at $4m$ and at sums of two odd masses. There is no singular
continuous mass spectrum in $\cH^+_{<4m}$.
\end{theorem}

\begin{corollary}\label{one:cor:main}
The theory is asymptotically complete below $3m$. Every state with mass in $(0,3m)$ is the
sum of a superposition of stable one-particle states and a two-particle scattering
state, and the latter may be taken incoming or outgoing. The operator
$(\Omega^{\rm HR}_+)^*\Omega^{\rm HR}_-$ is unitary on the pairs of particles from $\cH_1$ with total mass below $4m$.
\end{corollary}

An eigenvector of the mass operator describes a stable particle. Theorem~\ref{one:thm:main} counts also possible even
ones with mass in $[2m,4m)$. We do not know whether such particles exist. By \cite[Theorem~1.1]{Goel223} the operator
$(\Omega^{\rm HR}_+)^*\Omega^{\rm HR}_-$ is not the identity on pairs of the lightest particle. In the corollary the odd states below $3m$ are covered by
\cite[Proposition~2.1]{Goel223}: they consist of one-particle states. (Completeness below $3m$ is a part of Theorem~\ref{thm:main}; here it follows from the count. In companion work~\cite{PartK}, an independent random-current proof shows that the lightest odd particle of mass $m$ is unique and that no even particle has mass at or below $2m$, so any even particle in Theorem~\ref{one:thm:main} lies in $(2m,4m)$.)

\paragraph{Route of the second proof.}
The proof of Theorem~\ref{one:thm:main} and Corollary~\ref{one:cor:main} is in Appendices~\ref{one:sec:local} to~\ref{one:sec:scatter}. On a spatial torus of side $w$ let $H_w$ be the Hamiltonian obtained from the transfer matrix. The trace
identity of \cite{Goel211,Goel223} compares side $2w$ with side $w$ up to an error that is exponentially small in $w$. Its even
and odd parts show that below $4m$ the number of even states, counted with a smooth cutoff, equals the number of pairs of
odd states up to $O(w^2)$ (Appendix~\ref{one:sec:count}). The main term is of order $w^4$. The error is of the order of what finitely many
additional species of particles would contribute. A continuum of additional states would contribute more.

A count alone cannot see whether the pairs are pairs of particles. A theory whose observables are the neutral
fields of a charged particle has a similar count, but its pairs of opposite charges are not
scattering states of particles in its Hilbert space. Appendix~\ref{one:sec:local} excludes this. Excitations of the
torus below $3m$ that are odd are localized, and the screening estimate of \cite{Therm} shows that localized
functions of the lattice spins are functions of the smeared spin field in the limit.

Products of two separated local functionals create pairs of particles. Their connected part decays with the distance and has a trace norm
of order $w^2$. Together with the count this shows that such products exhaust the even states up to an operator of trace
$O(w^2)$. Appendix~\ref{one:sec:scatter} passes to infinite volume. At fixed total momentum we are left with a
two-body problem with trace class errors.

\paragraph{Counting states in a finite volume.}
L\"uscher expands the energies of two particles in a large periodic box in inverse powers of
its side, with coefficients given by the scattering amplitude \cite{LuscherII}, and shows that
below the inelastic threshold the scattering phases determine the levels
\cite{LuscherTorus}. There the two-particle description is the starting point. Buchholz and
Wichmann \cite{BuchholzWichmann} use a bound on the level density of localized states to derive
a strong form of causal independence. The comparison of partition functions on tori of
circumference $w$ and $2w$ was used in \cite{OpenAIOthree} for the $O(3)$ model and in
\cite{JiangKlausen} for the planar Ising model in a field, in both cases to bound the number of states below the two-particle
threshold. The same is done in two space dimensions in \cite{Goel211}, and in \cite{Goel223} for the odd states below three times the gap. We use the
identity in a different way. For smooth cutoffs of the energy between twice and four times the gap its second-order part is an equality between
the even states and the pairs of odd states, and what is left over is of the order of the area. This
is sharp enough to decide completeness for the even states below $4m$.

\paragraph{Charged pairs and detectors.}
Dybalski and G\'erard \cite{DybalskiGerardB,DybalskiGerardA} construct particle detectors in
local relativistic theories with a lower and an upper mass gap. They show that the ranges of
these detectors span exactly the scattering states of the neutral particles. Completeness in the usual
sense can still fail for two reasons, which they name: pairs of oppositely charged particles
in the vacuum sector, and states with too many local degrees of freedom, as in certain
generalized free fields. Their example for the first is a free field tensored with the even part of
another one. Completeness is thus equivalent to the statement that the detectors miss no state. They leave open
whether this criterion can be verified in concrete interacting models. Kruse \cite{Kruse}
proves convergence of a single detector on the absolutely continuous spectrum below the
three-particle threshold. The second proof does not use detectors. The count
excludes both obstructions directly. It is finite, which rules out the second. For the first,
the trace identity allows pairs only together with the corresponding single states on the torus,
and by Appendix~\ref{one:sec:local} each of these single states is a particle that the local field
creates from the vacuum. Theorem~\ref{one:thm:main} also excludes singular continuous mass
spectrum in its range. A possible even mass shell above $2m$ is orthogonal to the scattering
states of the lighter particles. We count it as a particle.

\subsection{The two constructions agree, and the lightest particles scatter}\label{same7:sec}
For the pairs in Theorem~\ref{one:thm:main} there are two constructions of scattering states: the maps $\Omega_\pm$ of Theorem~\ref{thm:main}, which are limits of products of localized states, and the maps $\Omega^{\rm HR}_\pm$ of Haag and Ruelle, which are limits of products of fields at real times.

\begin{theorem}\label{same7:thm}
Let $\Phi\in\Sym^2\cH_1$ be a state of two free particles whose total mass is below $4m$. Then $\Omega_+\Phi=\Omega^{\rm HR}_+\Phi$ and $\Omega_-\Phi=\Omega^{\rm HR}_-\Phi$.
\end{theorem}

Let $\cH_\sigma\subset\cH_1$ be the closed span of the projections of the vectors $\phi(f)\Omega$, with tests $f$ at positive times, to the eigenspace of $M$ for the eigenvalue $m$. It describes the lightest particle that the spin field creates.

\begin{corollary}[The lightest particles scatter]\label{same7:scatter}
The scattering matrix $S=\Omega_+^*\Omega_-$ of Theorem~\ref{thm:main} is not the identity on $\Sym^2\cH_\sigma$. For every $\varepsilon>0$ and any two nonempty open arcs of directions there are $f,g\in\Sym^2\cH_\sigma$ with
\[
 \langle g,Sf\rangle\ne\langle g,f\rangle ,
\]
with energies in $(2m,2m+\varepsilon)$ and total momenta of length less than $\varepsilon$, such that in the frame of the centre of mass the relative momentum has its direction in the first arc for $f$ and in the second arc for $g$. (The particles are identical, so a direction and its opposite are the same.)
\end{corollary}
\begin{proof}
The claim for a smaller $\varepsilon$ implies the claim for a larger one, so let $\varepsilon\le2m$. By \cite[Theorem~1.1]{Goel223} there are such $f$ and $g$ with $\langle\Omega^{\rm HR}_+g,\Omega^{\rm HR}_-f\rangle\ne\langle g,f\rangle$. (The space $\cH_\sigma$ is called $\mathcal K$ there. The maps there are those of \cite{Goel211}, and they agree with $\Omega^{\rm HR}_\pm$ on $\Sym^2\cH_\sigma$, because the limits depend only on the one-particle vectors, see Section~\ref{one:sec:HR}.) The masses of $f$ and $g$ are at most their energies, so they are below $4m$. By Theorem~\ref{same7:thm} the left side is $\langle\Omega_+g,\Omega_-f\rangle=\langle g,Sf\rangle$.
\end{proof}
If the arcs are disjoint, also after a change of the sign, then $\langle g,f\rangle=0$, and the particles are deflected.

\begin{proof}[Proof of Theorem~\ref{same7:thm}]
Let $2m<b<4m$. We use the notation of Sections~\ref{one:sec:pairmap} and~\ref{one:sec:HR} for this $b$: the shells below $M_*$, where $b-m<M_*<3m$, their space $\cH_1^*$, their energies $\omega_j$, the functionals $O_a$ and $O'_b$, the dressings $D$ and $D'$, the pair map $J$, a cutoff $G$ with support in $(0,b)$, $X=G(H)J$ and the energy $H_0$ of two free particles. (So $D$ is a dressing in this proof, and not a set or a distance.) By Proposition~\ref{one:prop:HR} the limits of $e^{itH}Xe^{-itH_0}$ for $t\to\pm\infty$ on $\Sym^2\cH_1^*$ exist and are equal to $G(H)\Omega^{\rm HR}_\pm$. We show that they are also equal to $G(H)\Omega_\pm$.

\emph{Reduction to packets.} Both sides are bounded, and they vanish on the functions that are supported where one of the two energies is larger than $b-m$. For the first side this is shown in the proof of Proposition~\ref{one:prop:HR}. For the second one use $G(H)\Omega_\pm=\Omega_\pm G(H_0)$. So it suffices to consider a set of vectors that is dense in the functions supported where both energies are less than $b-m$. We take the symmetrizations $\Phi$ of $h_1\otimes h_2$, where $h_i$ is a smooth function of the momentum with compact support in $\{\zeta=1\}$, a set that contains all momenta with $\omega_{(i)}<b-m$, and with values in the space of one mass with the energy function $\omega_{(i)}$, and the velocities of $h_1$ and of $h_2$ lie in disjoint compact sets $V_1$ and $V_2$. (Pairs of momenta with equal velocities have measure zero.)

First let $t\to+\infty$. The limit exists, so we may take integers $t$. Put $h_{i,t}=e^{-it\omega_{(i)}}h_i$, $g_{1,t}=Dh_{1,t}$, $g_{2,t}=D'h_{2,t}$ and
\begin{equation}\label{same7:v}
 v_t=\frac1{\sqrt2}\,G(H)\sum_{a,b}\iint(g_{1,t})_a(x)\,(g_{2,t})_b(y)\,O_a(x)O'_b(y)\Omega\;d^2x\,d^2y .
\end{equation}
Since $G(0)=0$, the mean of $O_a(x)O'_b(y)$, which is subtracted in \eqref{one:eq:pairmap}, does not matter. So $Xe^{-itH_0}\Phi$ is the mean of $v_t$ and of the vector that arises from $v_t$ if $h_1$ and $h_2$ are exchanged. In the notation of Proposition~\ref{vel:HR} $[h_1\otimes h_2]=\sqrt2\,\Phi=[h_2\otimes h_1]$. So it suffices to show for each order of the two packets that
\begin{equation}\label{same7:claim}
 e^{itH}v_t\ \to\ \frac1{\sqrt2}\,G(H)\,\Omega_+(h_1\otimes h_2)=G(H)\,\Omega_+\Phi .
\end{equation}

We work in the space $\mathcal K\supset\cH$ of Section~\ref{sec:limit} and in $\mathcal K^{(2)}\supset\cH\otimes\cH$. Let $F$ be one of the functionals $O_a(x)$, $O'_b(y)$, $O_a(x)O'_b(y)$. It is a polynomial in smears of the field at positive times. All moments of the same polynomial in the smears of $X_R$ are bounded, uniformly in $R$, $x$ and $y$. So this polynomial is a limit in $L^2$, uniformly in $R$, of bounded continuous functions of these smears, and $F\Omega\in\cH$ is represented in $\mathcal K$ by its conditional means given the spins of the row at the time $0$. All bounds below hold on the lattice for large $R$, with constants that do not depend on $R$, $x$ and $y$. So they hold in $\mathcal K$. We call a quantity negligible if it is at most $C_Nt^{-N}$ for every $N$.

\emph{Step 1. The packets.} Choose bounded open sets $Z_1\supset V_1$ and $Z_2\supset V_2$ in the plane with a positive distance. If $x\notin tZ_i$, the gradient $x-t\nabla\omega_{(i)}(p)$ of the phase in the integral for $g_{i,t}(x)$ has a length of at least $c(t+|x|)$ on the support of $h_i$. So integrations by parts give
\begin{equation}\label{same7:packet}
 |g_{i,t}(x)|\le C\ \text{ everywhere,}\qquad |g_{i,t}(x)|\le C_N(t+|x|)^{-N}\ \text{ for }x\notin tZ_i .
\end{equation}
Let $u_1=\int\sum_a(g_{1,t})_a(x)\,O_a(x)\Omega\,d^2x$ and $u_2=\int\sum_b(g_{2,t})_b(y)\,O'_b(y)\Omega\,d^2y$. The functionals are odd. So by Lemma~\ref{one:lem:pins} the scalar products of $O_a(x)\Omega$ and $O_{a'}(x')\Omega$ decay exponentially in $|x-x'|$, and by Young's inequality $\|u_1\|\le C\|g_{1,t}\|_2\le C'\|h_1\|$. In the same way $\|u_2\|\le C'\|h_2\|$. By the choice of the dressings, and since $\zeta=1$ on the supports,
\begin{equation}\label{same7:heavy}
 u_i=h_{i,t}+u_i',\qquad\text{where }u_i'\text{ is odd with masses of at least }M_* .
\end{equation}

\emph{Step 2. The pair is a product.} Let $x\in tZ_1$, $y\in tZ_2$, $F_1=O_a(x)$ and $F_2=O'_b(y)$. For large $R$ these variables depend on spins at positive times only, in a bounded number of patches at a bounded distance from the points $x$ and $y$ of the row at the time $0$. Let $A_1$ and $A_2$ be the unions of the tiles at a distance of at most $\sqrt t$ from $x$ and from $y$. We use Lemma~\ref{lem:pins} twice. In the first case we hold the whole row fixed, and $U$ and $V$ are the sets of the spins in $F_1$ and in $F_2$. Their distance is at least $ct$ for large $t$. This gives
\[
 \big|\E[F_1F_2\mid\text{row}]-\E[F_1\mid\text{row}]\,\E[F_2\mid\text{row}]\big|\le Ce^{-ct}\,\E[|F_1|\mid\text{row}]\,\E[|F_2|\mid\text{row}] .
\]
In the second case we hold the row fixed on $A_i$ only, $U$ is the set of the spins in $F_i$, and $V$ is the rest of the row. Their distance is at least $\sqrt t-C$. This gives
\[
 \big|\E[F_i\mid\text{row}]-E_{A_i}F_i\big|\le Ce^{-c\sqrt t}\,E_{A_i}|F_i| ,
\]
where $E_{A_i}F_i$ is the conditional mean of $F_i$ given the row on $A_i$. The fourth moments of $F_1$ and $F_2$ are bounded, and conditional means do not increase them. So by the Cauchy--Schwarz inequality, in norm,
\begin{equation}\label{same7:pair}
 F_1F_2\Omega=E_{A_1}F_1\cdot E_{A_2}F_2+O(e^{-c\sqrt t}),\qquad F_i\Omega=E_{A_i}F_i+O(e^{-c\sqrt t}) .
\end{equation}
Let $\mathcal D_i$ be the union of the tiles at a distance of at most $\sqrt t$ from $tZ_i$. So $A_i\subset\mathcal D_i$. For large $t$ the sets $\mathcal D_1$ and $\mathcal D_2$ have a distance of at least $ct$, and each of them consists of at most $Ct^2$ tiles. Let $\mathcal J^0_t=\iota^{-1}(E_{\mathcal D_1}\otimes E_{\mathcal D_2})$ be their raw product map. It reads a function of the spins on $\mathcal D_1$ in one factor and of the spins on $\mathcal D_2$ in the other factor as the same function of the spins of one row. By Proposition~\ref{prop:products}(i) its norm is at most two for large $t$. The product in \eqref{same7:pair} is $\mathcal J^0_t(E_{A_1}F_1\otimes E_{A_2}F_2)$. So $F_1F_2\Omega=\mathcal J_t^0(F_1\Omega\otimes F_2\Omega)+O(e^{-c\sqrt t})$. Multiply this by the functions $g_{i,t}$ and integrate over $tZ_1\times tZ_2$, a set of volume $Ct^4$. By \eqref{same7:packet} the integrals of the same expressions over all other points are negligible. We write $\simeq$ for equality up to a negligible error in norm. Hence
\begin{equation}\label{same7:J}
 v_t\simeq\frac1{\sqrt2}\,G(H)\,\mathcal J^0_t(u_1\otimes u_2),\qquad u_1\otimes u_2\simeq(E_{\mathcal D_1}\otimes E_{\mathcal D_2})(u_1\otimes u_2) .
\end{equation}

\emph{Step 3. The energy.} Choose $\theta>0$ smaller than half the distance of $Z_1$ and $Z_2$, and let $\mathcal J_t'$ be the raw product map for the $\frac{\theta t}3$-neighborhoods of $\mathcal D_1$ and $\mathcal D_2$. Proposition~\ref{prop:products}(iii) for the distance $\theta t$ and the function $\mathcal J_t^0(u_1\otimes u_2)$ says that
\[
 G(H)\,\mathcal J^0_t(u_1\otimes u_2)\simeq\mathcal J_t'\,G(H_1+H_2)(u_1\otimes u_2) ,
\]
where $H_i$ is $H$ in the $i$th factor. (For large $t$ the distance of $\mathcal D_1$ and $\mathcal D_2$ is at least $\theta t$. The proposition has the vector $(E_{\mathcal D_1}\otimes E_{\mathcal D_2})(u_1\otimes u_2)$ on the right side. By \eqref{same7:J} we may leave out the projections, because the operators are bounded.) Both $u_i$ are odd, so $H_1\ge m$ and $H_2\ge m$ on them. On the range of $G(H_1+H_2)$ we have $H_1+H_2<b$, and so $H_1,H_2<b-m<M_*$. The energy of $u_i'$ is at least $M_*$. So by \eqref{same7:heavy} only $h_{1,t}\otimes h_{2,t}$ contributes, and
\[
 G(H_1+H_2)(u_1\otimes u_2)=e^{-it(H_1+H_2)}\,w,\qquad w=G(H_1+H_2)(h_1\otimes h_2)\in\cH_{\rm p}\otimes\cH_{\rm p} .
\]
Let $\varphi_E$ be a cutoff of Section~\ref{vel:conv} with a bound $E\ge b$ that is large enough for Lemma~\ref{vel:approx} and the vector $w$, for example $E=3b$ with $y=b$ there. It is one on $[m,E]$. Since $G(0)=0$ and $H\ge m$ on the vectors that are orthogonal to the vacuum, $\varphi_E(H)G(H)=G(H)$. We apply $\varphi_E(H)$ to the last equations and obtain
\begin{equation}\label{same7:energy}
 v_t\simeq\frac1{\sqrt2}\,\varphi_E(H)\,\mathcal J_t'\,e^{-it(H_1+H_2)}\,w .
\end{equation}

\emph{Step 4. The limit.} The energy of $w$ is less than $b$, and the velocities of its factors lie in $V_1$ and $V_2$. So $w$ is adapted to $(Z_1,Z_2)$ in the sense of Lemma~\ref{vel:approx}, and also to the pair of the open $\theta$-neighborhoods $Z_i'$ of the $Z_i$, which have a positive distance. (The lemma is for all adapted vectors of $\cH_{\rm p}\otimes\cH_{\rm p}$, not only for products.) Let $q_t=\operatorname{Op}_t(\bar f)e^{-it(H_1+H_2)}w$ with a symbol $f$ as in part (iii) of the lemma, for two sets with closures in $Z_1$ and $Z_2$. By the proof of the lemma $\|q_t-e^{-it(H_1+H_2)}w\|\to0$, and the $q_t$ are states of a bounded size on the product of two regions in $tZ_1$ and $tZ_2$. For large $t$ both the sets of $\mathcal J_t'$ and the sets $tZ_i'$ contain these regions, and the sets of $\mathcal J'_t$ are contained in the $tZ_i'$. So the projections in the two raw product maps change $q_t$ by exponentially small errors only, and both maps read $q_t$ as the same function of the spins. Let $\mathcal J_{Z'}$ be the product map of Lemma~\ref{vel:approx} for $(Z'_1,Z'_2)$, with the cutoff $\varphi_E$. All these maps have norm at most two. So by \eqref{same7:energy} $v_t=2^{-1/2}\mathcal J_{Z'}q_t+o(1)$, and Lemma~\ref{vel:approx}(ii) gives
\[
 e^{itH}v_t\ \to\ \frac1{\sqrt2}\,\Omega_+w=\frac1{\sqrt2}\,\Omega_+G(H_1+H_2)(h_1\otimes h_2)=\frac1{\sqrt2}\,G(H)\,\Omega_+(h_1\otimes h_2) .
\]
This is \eqref{same7:claim}. By the time reflection in Section~\ref{sec:vel} Lemma~\ref{vel:approx} also holds for $t\to-\infty$, with $\Omega_-$ and the regions $tZ_i$. (The velocities of $\Theta w$ lie in $-V_i\subset-Z_i$, and $|t|(-Z_i)=tZ_i$ for $t<0$.) The other steps do not change, with $|t|$ in the bounds. So $G(H)\Omega^{\rm HR}_\pm=G(H)\Omega_\pm$ on $\Sym^2\cH_1^*$.

\emph{All pairs with a mass below $4m$.} Let $2m<b'<b$, and let $G=1$ on $[2m,b']$. Let $\Phi\in\Sym^2\cH_1$ have energies of at most $b'$. Then each particle has an energy of at most $b'-m<M_*$. So $\Phi\in\Sym^2\cH_1^*$, and since the maps intertwine $H_0$ and $H$, we get $\Omega_\pm\Phi=\Omega^{\rm HR}_\pm\Phi$. Here $b'<4m$ is arbitrary. The set of all $\Phi\in\Sym^2\cH_1$ with this property is a closed subspace. It is invariant under the connected Poincar\'e group, because all four maps intertwine the representations. So it is invariant under the translations and under the spectral projections of the energy and the momentum too. It contains the vectors with energies below $4m$. Every point $(E,P)$ with $0<(E^2-|P|^2)^{1/2}<4m$ is mapped to a point with $E<4m$ by a boost, and countably many images of the open set $\{E<4m\}$ under boosts cover all these points. So the subspace contains every $\Phi$ whose mass is below $4m$.
\end{proof}

\section{Discussion}\label{sec:discussion}

Theorem~\ref{thm:main} shows that every state of the high-temperature zero-field 3D Ising scaling limit is a superposition of scattering states of stable particles, at all energies and with no assumption on bound states or thresholds. Companion papers adapt this cluster-splitting and centre-of-energy method to the 3D Ising model in a magnetic field~\cite{PartEight}, the ordered 3D pure phases below $T_c$~\cite{PartNine}, the magnetic and symmetric planar Ising and $\varphi^4_2$ limits~\cite{PartF,PartN}, and above-critical $\varphi^4_3$~\cite{PartJ}.

The proof also shows its limits. Lemma~\ref{lem:pins} relies on bounded scalar spins and ferromagnetic monotonicity; moreover, while completeness shows that $S$ is unitary, it does not determine which bound states exist or how smooth the scattering amplitudes are. Below we record two conjectures and two open questions left by the proof.

\subsection{Absence of excited stable particles}
In the high-temperature zero-field 3D Ising limit, companion work~\cite{PartK} proves that the lightest odd particle of mass $m$ is unique (spin zero, created by the spin field) and that no even particle has mass at or below $2m$, while~\cite{PartL} shows that slow pairs scatter like hard disks in the mean. In the ordered phase ($\beta>\beta_c$, $h=0$), where the interaction is attractive, Bethe--Salpeter and lattice studies find evidence for a stable bound state below $2m$ that unbinds as $\beta\downarrow\beta_c$~\cite{Caselle2002}. Because the symmetric phase is repulsive, no stable particle above $m$ is expected, neither an isolated odd shell in $(m,3m)$ nor an embedded mass shell above $2m$.

\begin{conjecture}\label{conj:no_bound_states}
In the high-temperature zero-field 3D Ising scaling limit, the particle subspace $\cH_{\rm p}$ equals the unique lightest odd mass shell $\cH_\sigma$ of mass $m$. In particular, $M$ has no eigenvalues strictly above $m$, the even point-spectrum subspace $\cH^+_{\rm pp}$ of Theorem~\ref{one:thm:main} is zero, and $\cH=\Omega_+\Gamma(\cH_\sigma)=\Omega_-\Gamma(\cH_\sigma)$.
\end{conjecture}

\subsection{Global agreement with Haag--Ruelle wave operators}
Theorem~\ref{same7:thm} proves that $\Omega_\pm$ agree with the Haag--Ruelle maps $\Omega^{\rm HR}_\pm$ on pairs of odd particles from $\cH_1$ with total mass below $4m$. Since both constructions yield Poincar\'e-covariant isometries as limits of products of localized packets with disjoint velocities, they should agree on all of $\Gamma(\cH_1)$ at every particle number.

\begin{conjecture}\label{conj:global_HR}
Let $\Omega^{\rm HR}_\pm:\Gamma(\cH_1)\to\cH$ be the Haag--Ruelle wave operators on the symmetric Fock space over all odd mass shells below $3m$ (Section~\ref{count7:sec}). Then $\Omega_+=\Omega^{\rm HR}_+$ and $\Omega_-=\Omega^{\rm HR}_-$ on all of $\Gamma(\cH_1)$.
\end{conjecture}

\subsection{Regularity of the $S$-matrix and inelastic production}
By Theorem~\ref{thm:main} and Corollary~\ref{same7:scatter}, $S=\Omega_+^*\Omega_-$ is unitary on $\Gamma(\cH_{\rm p})$ and nontrivial on pairs of the lightest particle, and~\cite{PartL} gives the logarithmic-mean phase shift of slow pairs.

\begin{openquestion}\label{oq:smatrix}
In the high-temperature zero-field 3D Ising scaling limit, establish pointwise continuity or analyticity of the $2\to 2$ scattering amplitude for lightest-particle pairs below the first inelastic threshold (the strip $2m<M<4m$ under Conjecture~\ref{conj:no_bound_states}), establish $2\to 2$ crossing symmetry in this $2+1$-dimensional theory, and show that inelastic production (such as $2\to 4$ scattering above $4m$) is nontrivial.
\end{openquestion}

\subsection{Continuous-symmetry spin models and broken-symmetry $\varphi^4_3$}
Extending cluster splitting and centre-of-energy propagation beyond scalar Ising and above-critical $\varphi^4$ models faces two concrete obstacles: vector spins break scalar monotone pinned-spin bounds, and symmetry breaking prevents direct high-temperature decoupling.

\begin{openquestion}\label{oq:extensions}
Prove all-energy asymptotic completeness for massive scaling limits of ferromagnetic $\mathrm{O}(N)$ spin models ($N\ge 2$) in $2+1$ dimensions above the critical temperature (once a nontrivial massive scaling limit is constructed), as well as for three-dimensional $\varphi^4$ theory in the massive broken-symmetry regime $\mu<\mu_c(\lambda)$.
\end{openquestion}

\appendix
\section{Finite readings of the field}\label{app:readings}
We prove Lemma~\ref{lem:readings}. For a geometry with one box and one field a weaker form is Lemma~\ref{one:lem:readings}. At the critical point unions of boxes and independent copies are included in \cite[Lemma~15.7]{Huang}. We repeat the structure of the proof of Lemma~\ref{one:lem:readings} and say where the geometry enters.

Fix one member of the family, that is, a field or $n$ independent copies with their geometries. Let $f$ and $g$ be as in the lemma. The precision is $\mathsf t$, the data are $Y$, and $\gamma_{\mathsf t}$ is the law of the noise $\mathsf t^{-1/2}\xi$ alone. For a bounded function $h$ of the spins the measure $\E[h\,;Y\in\cdot\,]$ has a density with respect to $\gamma_{\mathsf t}$. We call it the density of $Y$ weighted by $h$. Let $I$ be a finite lattice layer that separates $\mathcal C'$ from $\mathcal N$, and $J\subset\mathcal C$ one that separates
$\mathcal C'$ from the exterior of $\mathfrak B\cup\mathcal C$, both at positive distances from all these sets. We use three facts. The constant $C\ge1$ depends on the geometry and on the number of copies only.
\begin{enumerate}
\item[(a)] $|\E[f\mid\sigma_I]|\le C\,\E|f|$ and $|\E[g\mid\sigma_J]|\le C\,\E|g|$ for all large $R$.
\item[(b)] For every $\epsilon'>0$ there is $\mathsf t(\epsilon')$ such that $\E|\Cov(f,g\mid Y)|\le\epsilon'\,\E|f|\,\E|g|$ for $\mathsf t\ge\mathsf t(\epsilon')$ and $R\ge R(\mathsf t)$.
\item[(c)] For every $\mathsf t$ there is a compact set $\mathcal Q\subset L^2(\gamma_{\mathsf t})$ that contains, for all $R\ge R(\mathsf t)$, the density of $Y$ weighted by $h$ for every complex function $h$ of the spins with $|h|\le C$.
\end{enumerate}

\paragraph{The lemma follows from (a), (b) and (c).}
\emph{The bound for a given reading.} Normalize $\E|f|=\E|g|=1$. Given $\sigma_I$ the function $f$ is independent of $Y$. So the density $p_f$ of $Y$ weighted by $f$ is the one weighted by $\E[f\mid\sigma_I]$, and by (a) and (c) $p_f\in\mathcal Q$. The density $p$ of $Y$ is in $\mathcal Q$ too. Let $W$ be a reading of precision $\mathsf t$, and let $\Pi$ be the conditional expectation in $L^2(\gamma_{\mathsf t})$ given the
value of the reading. Put $\mathsf e=\E[f\mid Y]$ and $\mathsf e_0=\E[f\mid W]$. Then $\mathsf e\,p=p_f$ and $\mathsf e_0\,\Pi p=\Pi p_f$, and $|\mathsf e|,|\mathsf e_0|\le C$ by (a). Hence
\[
 \E|\mathsf e-\mathsf e_0|=\int|p_f-\mathsf e_0p|\,d\gamma_{\mathsf t}\le\|p_f-\Pi p_f\|_1+\|\mathsf e_0(\Pi p-p)\|_1\le(1+C)\,\sup_{q\in\mathcal Q}\|q-\Pi q\|_2 .
\]
Since $\mathsf e_0$ is a function of $Y$,
\[
 \E[(f-\mathsf e_0)g]=\E\Cov(f,g\mid Y)+\E\big[(\mathsf e-\mathsf e_0)\,\E[g\mid Y]\big],\qquad|\E[g\mid Y]|\le C .
\]
So the left side of \eqref{eq:readings} is at most $\epsilon'+C(1+C)\sup_{q\in\mathcal Q}\|q-\Pi q\|_2$.

\emph{The choice of the reading.} The space $L^2(\gamma_{\mathsf t})$ depends on the collar and on $\mathsf t$ only. So for a finite family with the same collar let $\mathsf t$ be larger than all numbers $\mathsf t(\epsilon/2)$, and let $\mathcal Q$ be the union of the compact sets of the members. Divide the collar into smaller and smaller boxes, each in one of its parts, such that every division refines the one before. Let $\Pi^{(n)}$ be the conditional expectation given the integrals $Y(b)$ over the boxes of the $n$th division. These projections increase
to one strongly, and the convergence is uniform on compact sets. So there is $n$ such that $\|q-\Pi^{(n)}q\|_2$ is as small as we like for all $q\in\mathcal Q$. The set $\Pi^{(n)}\mathcal Q$ is a compact set of square integrable functions of the finitely many independent Gaussian variables $Y(b)$. Divide the line into finer and finer finite partitions into intervals that cover larger and larger bounded sets with small intervals. The conditional expectations given the corresponding readings converge to one strongly on the functions of these variables, so there is a reading $W$ with $\|\Pi^{(n)}q-\Pi\,\Pi^{(n)}q\|_2$ as small as we like for all
$q\in\mathcal Q$. Since $\Pi=\Pi\,\Pi^{(n)}$, we get $C(1+C)\sup_{\mathcal Q}\|q-\Pi q\|_2\le\epsilon/2$. (The noise and its precision are fixed first and the reading afterwards, and the reading is a function of the data $Y$ for which (b) holds.) \qed

\paragraph{Results that we cite.}
In the rest of this appendix the cubes $Q_l$ and $Q_D$ and the numbers $l$, $\ell$ and $D$ are in lattice steps, and the geometry is in units of $R$. A spin is \emph{observed with precision} $\tau$ if the datum is $\sqrt\tau\,\sigma_i$ plus an independent standard Gaussian variable. For a finite set $B$ of sites and an increasing function $f$ of the spins outside of $B$ let $D_Y(f,B)$ be the difference of the conditional means of $f$ for all plus and for all minus on $B$, given the data $Y$ and possibly the values of some spins outside of $B$. Let $Q_l$ be a cube of radius $l$, $U_l$ the sum of the critical pair function over $Q_l(0)$, and $1<p_-<p_+<\frac32$ the exponents
in \eqref{one:eq:scales}, with $U_\ell/U_R\ge c(\ell/R)^{3-p_-}$ for $\ell\le R$. The susceptibility $\chi$ is of the order $U_R$ \cite[Section~2.1]{Goel211}.
\begin{enumerate}
\item[(i)] \cite[(15.2)]{Huang} Further data, and the values of further spins outside of $B$, can only lower the mean of $D_Y(f,B)$.
\item[(ii)] \cite[Lemma~2.4]{Therm} For every $N$ there are $\delta_N>0$ and $C_N$ such that the following holds for the nearest-neighbor model with $\beta<\beta_c$ close to $\beta_c$. Let $1\le b\le D$ and $l\ge1$ be integers, let $Q_b\subset Q_D$ have the same centre, and suppose that for $1\le|i|\le2D$ the pair function at $i$ differs from the critical one by at most $\delta_N|i|^{-3}U_{|i|}$. Let $f$ be a bounded increasing function of finitely many spins outside of $Q_D$, and let all sites of $Q_D\setminus Q_b$ be observed with precision at least $1/U_l$. Then
\[
 \E D_Y(f,Q_b)\le C_N\Big(\frac{\max(l,b)}D\Big)^N\|f\|_\infty .
\]
Magnetic fields and fixed spins outside of $Q_D$ and further data are allowed. By \cite[(2.3)]{Goel211} the hypothesis on the pair function holds if $D\le c_NR$.
\item[(iii)] \cite[(15.22)]{Huang} Let the logarithms of the cross ratios between $\mathcal N$ and $I$, and between $J$ and the finite layer of the sites next to $\mathfrak B\cup\mathcal C$, be at most $b$. (First replace $g$ by its conditional mean given this layer.) There are increasing functions $Z_I$ of the spins on $I$ and $Z_J$ of those on $J$, with values in $[-e^b,e^b]$, such that for all real $f$, $g$ as in the lemma
\[
 |\Cov(f,g\mid Y)|\le e^{2b}\,\E|f|\,\E|g|\,\Cov(Z_I,Z_J\mid Y) .
\]
Here $Z_I=r_+-r_-$, where $r_\pm$ is the density of the conditional law of the spins on $\mathcal N$ given $\sigma_I$ with respect to their law, at the constant configuration $\pm1$. The proof uses the bound for the cross ratios and that the couplings are ferromagnetic and between nearest neighbors, and no other property of the critical point.
\item[(iv)] \cite[Proof of Lemma~15.4]{Huang} Let $F_{R,j}$ be the $j$th moment of the step field as a function on $(\mathcal C')^j$. Suppose that $\|F_{R,j}\|_2^{1/j}\le Cj^{p_+/6}$ for all even $j$ and all large $R$, and that the $F_{R,j}$, for every fixed $j$ and all large $R$, lie in a compact subset of $L^2((\mathcal C')^j)$. Then (c) holds. The same is true for a fixed number of independent copies.
\end{enumerate}

\paragraph{Proof of (a).}
For disjoint sets $U,V$ of spins let $\Gamma(U,V)$ be the largest logarithm of a cross ratio of assignments on $U$ and $V$, over all magnetic fields and all pins at further sites. By \cite[Lemma~14.5]{Huang} it is attained for constant assignments without fields and pins, and it increases with the couplings. By \cite[Corollary~14.10]{Huang} it is at the critical couplings bounded uniformly in $R$, if $U$ has diameter at most $C_1R$ and distance at least $c_1R$ from $V$.
So $\Gamma(\mathcal N,I)\le C$, and the density of the joint law of the spins on $\mathcal N$ and on $I$, with respect to the product of the two laws, is bounded. This is the first claim. For the second one condition first on the finite layer of the sites next to $\mathfrak B\cup\mathcal C$, and argue in the same way with this layer and $J$. For several copies the densities are multiplied.

\paragraph{Proof of (b).}
\emph{Bounded increasing functions.} Let first $f$ and $g$ be bounded and increasing. A site whose cell lies in $\mathcal C'$ is observed with the precision $\mathsf t\,(R^3/S_R)^2R^{-3}=\mathsf t/\chi$, which is of order $\mathsf t/U_R$. Let $\ell=\lceil CR\,\mathsf t^{-1/(3-p_-)}\rceil$. For large $C$ the precision at each site is then at least $1/U_\ell$. Let $D=\lfloor c_1R\rfloor$, where $c_1\le c_4$, with the number $c_N$ of (ii) for $N=4$, is so small that all cubes of radius $D$ about the sites near $\partial\mathfrak B$ lie in $\mathcal C'$. So they have a positive distance from $I$ and $J$. Let first $\mathsf t$ and then $R$ be so large that $\ell\le D$.

Let $\Sigma$ be a lattice surface along $\partial\mathfrak B$, which separates $\mathcal N$ from the exterior. Since $\partial\mathfrak B$ is contained in finitely many rectangles, $\Sigma$ is covered by $k\le C(R/\ell)^2$ patches of radius $\ell$. Reveal the spins on the patches one after the other, given $Y$. At the end $f$ and $g$ are independent. So $\Cov(f,g\mid Y)$ is a sum over the patches of conditional means of products of two increments. Those of $g$ are at most $2\|g\|_\infty$. Since $f$ is increasing, its increment at a patch is at most the difference of its conditional means for all plus and all minus on
the patch. In the mean over the data and the earlier pins we first remove the pins in the cube of radius $D$ about the patch. By (i) this can only raise the mean of the difference. Then we enlarge the patch to a cube of radius $\ell$, which raises it too. Now (ii) with $N=4$ and $l=b=\ell$ bounds the mean by $C(\ell/D)^4\|f\|_\infty$. The data at the sites outside of this cube $Q_D$ are the further data in (ii). The sum is
\[
 \E|\Cov(f,g\mid Y)|\le C\Big(\frac R\ell\Big)^2\Big(\frac\ell{D}\Big)^4\|f\|_\infty\|g\|_\infty\le C\,\mathsf t^{-2/(3-p_-)}\|f\|_\infty\|g\|_\infty .
\]
The geometry enters through the number of patches and through $c_1$ only.

\emph{Integrable functions.} In the covariance given $Y$ we may replace $f$ by $\E[f\mid\sigma_I]$ and $g$ by $\E[g\mid\sigma_J]$. By the proof of (a) the logarithms of the cross ratios between each end and its layer are bounded uniformly in $R$. So (iii) gives functions $Z_I$ and $Z_J$ that are bounded uniformly in $R$ and do not depend on $f$ and $g$. For complex $f$ and $g$ take the real and imaginary parts. Apply the first part to $Z_I$ and $Z_J$. Independent copies of the field form a ferromagnetic Ising model on a disjoint union of lattices, and (i) and (iii) apply to it directly. When a patch of one copy is revealed, condition on the data and the earlier pins of the other copies and take the mean of $f$ over their spins. Since the copies are independent, this gives a bounded increasing function of the spins of this one copy, with the same bound, and (ii) applies to it. Then take the mean over the other copies.

\paragraph{Proof of (c).}
The two hypotheses of (iv) are shown in the last part of the proof of Lemma~\ref{one:lem:readings}, for an arbitrary compact set $\mathcal C'$: by Griffiths' inequality the moments are at most $C^j$ times the critical ones, for which the bound is \cite[(15.9)]{Huang}, and the compactness follows with the transfer operators in the three directions. \qed

\section{No hidden particles on the torus}\label{one:sec:local}

Appendices~\ref{one:sec:local} to~\ref{one:sec:scatter} contain the proof of Theorem~\ref{one:thm:main} and Corollary~\ref{one:cor:main}. They use nothing from Sections~\ref{sec:clusters} to~\ref{sec:fix} and nothing from Appendix~\ref{app:readings}. On the other hand Sections~\ref{sec:local} and~\ref{sec:limit} and Appendix~\ref{app:readings} use a few lemmas that are proved here. Section~\ref{same7:sec} uses the constructions of Appendices~\ref{one:sec:count} and~\ref{one:sec:scatter} and Lemma~\ref{one:lem:pins}.

\paragraph{Letters.} Some letters have another meaning than in the main text. The normalization of the field is $S=S_R$, and $S$ is never the scattering matrix. The side of the torus is $w$. The map $J$ in \eqref{one:eq:pairmap} creates pairs of particles, and $D$ is a part of it. It is not a product map as in Section~\ref{sec:products}, and $X=G(H)J$ is not a field. In Appendix~\ref{one:sec:local} $W$ is a reading and $D$ is also the radius of a cube. In Appendix~\ref{one:sec:scatter} $W_\pm$ are wave operators, and $\mathcal K$ is the multiplicity space of the mass operator, called $\mathfrak h$ in Section~\ref{sec:fibers2}, and not the space of Section~\ref{sec:limit}. The maps of Haag and Ruelle are written $\Omega^{\rm HR}_\pm$.

The trace identity counts all states of the lattice torus. We show that, up to errors $O(e^{-w^\alpha})$ with some $\alpha>0$, its odd
states below any fixed energy less than $3m$ are the particles of the infinite-volume theory and nothing
else. A torus state that no local observable can create from the vacuum, for
example a single hidden charge, would show up here.

\paragraph{Notation.}
The field is zero and $\beta\uparrow\beta_c$. Lengths and times are in units of
$R$ lattice steps, times are multiples of $1/R$. As in \cite[Sec.~4]{Goel211},
$\pi$ is the law of a spatial row, either of the periodic row of integer width $w$
or of the infinite row in the bulk, and $H_{R,w}$ or $H_R$ is the generator of the
reversible row chain on $L^2(\pi)$. We write $H$ for either one when the statement
covers both. The spin flip $\mathsf F$ commutes with $H$, and an odd function satisfies
$\mathsf Ff=-f$. For a set $A$ of sites of the row let $E_A$ be the conditional
expectation in $L^2(\pi)$ given the spins on $A$. It commutes with $\mathsf F$. Put
$E_A^-=E_A(1-\mathsf F)/2$. A \emph{patch} is a set of sites in a cube of radius $1$.
Distances in space and time are in the maximum norm. Momenta carry the Euclidean norm. Constants do not depend on $R$ or $w$.
Fix $0<\gamma<m$. For $R,w$ large the positive energies on the torus are at least
$\gamma$, and those of even states are at least $2\gamma$
(\cite[Lemma 4.4]{Goel211} and \cite[Sec.~2.1]{Goel223}).

\subsection{Mixing with pinned spins}

\begin{lemma}\label{one:lem:pins}
Let $0<\nu<m$. There are $C,R_0,d_0$ such that for $R\ge R_0$ and $d\ge d_0$ the
following holds for the space-time spins in the bulk, and on the infinite cylinder
over the periodic row if $d\le w/3$. Let $U,V,N$ be pairwise disjoint finite sets, where $U$ is covered by $p$ patches and
$V$ has distance at least $d$ from $U$. For all assignments $u,v,n$ on $U,V,N$,
\[
 \left|\log\frac{\Pp(u,v\mid n)}{\Pp(u\mid n)\,\Pp(v\mid n)}\right|\le C\,p\,e^{-\nu d}.
\]
If $V$ or $N$ is infinite, the same bound holds for almost every $n$ and the density of the conditional law of the spins on
$U\cup V$ with respect to the product of its marginals.
\end{lemma}
\begin{proof}
It suffices to bound the logarithms of all cross ratios of $U$ and $V$ given $n$, by
clearing denominators and summing over the second pair of assignments. Change the
assignment on $U$ patch by patch with the other patches pinned. The logarithms add, so
we may take $p=1$. Let $B$ be the inner boundary of the lattice cube of radius
$\lfloor dR\rfloor-1$ about a site $x$ of the patch $U$. The cube embeds in the
cylinder and does not meet $V$. Given the spins on $B$, those in $U$ are independent of
everything outside the cube, and their law with the pins inside the cube is the one in
the bulk. By \cite[Lemma 14.5]{Huang} the logarithm of every cross ratio of $U$
and $B$, for any further pins, is at most its value $\Gamma$ for constant assignments
without pins at zero field. By \cite[Theorem 3.1]{Goel211},
$\Gamma\le Ce^{-\nu d}$. Hence for two assignments $u,u'$ the quotient
$\Pp(u\mid B=b,n)/\Pp(u'\mid B=b,n)$ varies with $b$ by a factor of at most
$e^{\Gamma}$. The law of $U$ given $v,n$ is a mixture over $b$ of these laws. So the
corresponding quotients given $v$ and given $v'$ differ by a factor of at most
$e^{2\Gamma}$. Infinite $V$ and $N$ follow by martingale convergence.
\end{proof}

For the rest of this subsection $a,b,c$ are disjoint sets in one row, $a$ is covered by
$p$ patches, $a$ and $c$ have distance at least $d\ge d_0$, $R\ge R_0$, on the torus $d\le w/3$ and $w$ is large, and
$\epsilon=C_1p\,e^{-\nu d}\le\frac12$ with a large constant $C_1$. There is no condition
on $b$, which may touch both. We write $ab$ for $a\cup b$.

\begin{lemma}\label{one:lem:condexp}
$\|E_{ab}E_{bc}-E_b\|\le\epsilon$ on $L^2(\pi)$.
\end{lemma}
\begin{proof}
For $f$ depending on $ab$ and $g$ on $bc$,
$\langle f,(E_{ab}E_{bc}-E_b)g\rangle=\E\Cov(\bar f,g\mid \sigma_b)$. By
Lemma~\ref{one:lem:pins} the absolute value of this is at most $\epsilon\,\E\big[\E[|f|\mid\sigma_b]\,\E[|g|\mid\sigma_b]\big]\le\epsilon\|f\|_2\|g\|_2$, where $\sigma_b$ stands for the spins on $b$.
\end{proof}

\begin{lemma}[Two separated excitations]\label{one:lem:twoex}
On the torus let $l=\lceil K_0\log w\rceil$ with $K_0$ large, let $T\ge l$ and
$\eta=e^{-\gamma(T-l)}$. Let $h$ be an odd function of the spins on $a\cup b\cup c$ with
$E_{ab}h=0$. Then
\[
 \langle h,e^{-TH}h\rangle\le C(\eta^3+\epsilon)\|h\|^2+\eta\,\|E_{bc}h\|^2 .
\]
\end{lemma}
\begin{proof}
Let $g_T(i,j)$ be the joint density of the rows at times $0$ and $T$ relative to
$\pi\otimes\pi$. By Lemma~\ref{one:lem:pins} for two whole rows, $|g_l-1|\le1$ if $K_0$ is
large. The spectral expansion and Cauchy--Schwarz give
\[
 |g_T(i,j)-1|\le\Big(\sum_{E>0}e^{-TE}|\psi_E(i)|^2\Big)^{1/2}
                \Big(\sum_{E>0}e^{-TE}|\psi_E(j)|^2\Big)^{1/2}\le\eta .
\]
Flip $i$ alone. The part of $g_T$ that is even under this flip contains only the even
eigenfunctions, so without the constant it is at most $\eta^2$.

For a set $A$ in the row let $g_A(i,j)$ be the joint density of the two rows restricted
to $A$. It is the average of $g_T$ over the other spins of both rows under
$\pi\otimes\pi$ given those on $A$. So $u_A=g_A-1$ satisfies $|u_A|\le\eta$, and its
even part under the flip of $i$ is at most $\eta^2$. We claim
\begin{equation}\label{one:eq:gluing}
 g_{abc}=(1+\delta)\frac{g_{ab}\,g_{bc}}{g_b},\qquad |\delta|\le C\epsilon .
\end{equation}
Indeed let $J$ be the joint law of the two rows. Lemma~\ref{one:lem:pins}, applied to the two
copies of $a$ and the two copies of $c$ with both copies of $b$ pinned, shows that
$J_{abc}J_b/(J_{ab}J_{bc})$ lies between $e^{-\epsilon}$ and $e^{\epsilon}$. The same
holds for $\pi$ in each row. Take the quotient. Next, for numbers $x,y,z$ with $z\ne-1$,
\[
 \frac{(1+x)(1+y)}{1+z}=1+x+y-z+\frac{(x-z)(y-z)}{1+z} .
\]
Use this with $x=u_{ab}$, $y=u_{bc}$, $z=u_b$. We may assume $\eta\le\frac12$, since
otherwise the claim is trivial. Then
\[
 g_{abc}=1+u_{ab}+u_{bc}-u_b+r,\qquad |r|\le C(\eta^2+\epsilon),
\]
and the part of $r$ odd under the flip of $i$ is at most $C(\eta^3+\epsilon)$. In fact
$1/(1+z)=1+O(\eta)$, and the odd part of $(x-z)(y-z)$ is a sum of products of an even and an odd factor, of orders $\eta^2$ and $\eta$.

Now integrate $\overline{h(i)}h(j)$ against $g_{abc}$. The terms $1$, $u_{ab}$ and $u_b$
depend on $i$ through its spins on $ab$ only, so they give zero. The term $u_{bc}$ sees
only $E_{bc}h$ in both variables and gives at most $\eta\|E_{bc}h\|^2$. In the last term
only the odd part of $r$ counts, and $\|h\|_{L^1}\le\|h\|$.
\end{proof}

\subsection{Low energy means one excitation}

\begin{proposition}\label{one:prop:tiles}
Let $0<y<3m$ and $N>0$. There is $K$ such that for all large $w$, all large $R$ and
$d=\lceil K\log w\rceil$ the following holds on the torus. For every partition
$A_1,\dots,A_n$ of the row with $n\le w^2$, and every odd $f$ in the spectral subspace of
energies at most $y$,
\[
 \|f\|^2\le(1+w^{-N})\sum_{j=1}^n\|E_{A_j^+}f\|^2 ,
\]
where $A_j^+$ is the closed $d$-neighbourhood of $A_j$ in the row.
\end{proposition}
\begin{proof}
Take $\gamma$ and $\nu$ in $(y/3,m)$. Reveal the sets one after the other. For fixed $j$ put
$a=A_j$, let $b$ and $c$ be the parts of $A_1\cup\dots\cup A_{j-1}$ inside and outside
$A_j^+$, and let $g=E_{abc}f-E_{bc}f$. Since $\E_\pi f=0$, the sum over $j$ of the
$\|g\|^2$ is $\|f\|^2$. Put $h=g-E_{ab}g$. It is odd and $E_{ab}h=0$.
From $E_{bc}g=0$ we get $E_bg=0$. So
$E_{bc}h=-(E_{bc}E_{ab}-E_b)g$ and $\|E_{bc}h\|\le\epsilon\|f\|$ by
Lemma~\ref{one:lem:condexp}. As $h$ is a function of the spins on $abc$,
\[
 \|h\|^2=\langle h,g\rangle=\langle h,f\rangle-\langle E_{bc}h,f\rangle
 \le e^{yT/2}\langle h,e^{-TH}h\rangle^{1/2}\|f\|+\epsilon\|f\|^2 .
\]
By Lemma~\ref{one:lem:twoex} and $\|h\|\le\|f\|$ the right side is at most
$Ce^{yT/2}(\eta^{3/2}+\epsilon^{1/2})\|f\|^2$. Here
$e^{yT/2}\eta^{3/2}=e^{3\gamma l/2}e^{-(3\gamma-y)T/2}$. Choose $T=\lceil K_1\log w\rceil$ with $K_1$ so
large that this is below $w^{-4N-12}$. Since $p\le Cw^2$, we can then choose $K$ so large
that $e^{yT/2}\epsilon^{1/2}$ is below $w^{-4N-12}$ as well. Thus
$\|h\|\le Cw^{-2N-6}\|f\|$. Finally $E_{ab}g=E_{ab}f-E_{ab}E_{bc}f$ differs from
$E_{ab}f-E_bf$ by at most $\epsilon\|f\|$, and
$\|E_{ab}f-E_bf\|\le\|E_{ab}f\|\le\|E_{A_j^+}f\|$. So
$\|g\|\le\|E_{A_j^+}f\|+Cw^{-2N-6}\|f\|$. Square, use $(s+t)^2\le(1+\frac12w^{-N})s^2+(1+2w^N)t^2$, sum over at most $w^2$ values of $j$ and
absorb the last term on the left side.
\end{proof}

The proof uses only that two separated excitations in an odd state cost at least three
gaps, because one of them must be even. Without parity the same proof has $\eta^2$ in place of
$\eta^3$ and works for all $f$ with $\E_\pi f=0$ and $y<2m$. This is enough for Corollary~\ref{one:cor:main}
below $3m$. For separated sets there is a converse without any
energy condition. Let $A_1,A_2,\dots$ be finitely many sets in the bulk row for $R\ge R_0$, each covered by $p$
patches, with distances $d_{ij}\ge d_0$. If
$\epsilon'=\sup_i\sum_{j\ne i}C_1pe^{-\nu d_{ij}}\le1$, then for all $f$ with $\E_\pi f=0$
\begin{equation}\label{one:eq:packing}
 \sum_j\|E_{A_j}f\|^2\le(1+\epsilon')\|f\|^2 .
\end{equation}
Indeed the functions $g_j=E_{A_j}f$ have mean zero, so by Lemma~\ref{one:lem:pins}
$|\langle g_i,g_j\rangle|\le C_1pe^{-\nu d_{ij}}\|g_i\|\|g_j\|$. Hence
$\|\sum g_j\|^2\le(1+\epsilon')\sum\|g_j\|^2$, while
$\sum\|g_j\|^2=\langle\sum g_j,f\rangle\le\|\sum g_j\|\|f\|$.

\subsection{Finite readings in the massive regime}
Sharp lattice rows have no obvious meaning in the scaling limit. We need that a row
influences distant spins only through finitely many smeared field variables. At
criticality this is \cite[Lemma 15.7 and Corollary 15.8]{Huang}. Inside the stability length there is a version in \cite[Lemma~2.6]{Therm}, with a tolerance that depends on $\epsilon$. Our window has the size of the correlation length, so we can use a fixed tolerance only. We give the changes
for the massive regime.

\paragraph{Scales.}
We collect the notation of \cite{Goel211,Therm} that the proof uses. Write $G$ and $G_c$ for the pair
correlations $\E[\sigma_0\sigma_i]$ at $\beta$ and at $\beta_c$. For an integer $r\ge1$ let $Q_r(z)$ be the cube of radius $r$ about the
site $z$ in lattice units, and put
\[
 A_r=r^{-3}\sum_{i\in Q_r(0)}G_c(i),\qquad U_r=r^3A_r,\qquad
 s_r^2=\sum_{i,j\in\Z^3}e^{-(|i|_2^2+|j|_2^2)/r^2}\,G_c(i-j).
\]
By \cite[(1.3), (1.4)]{Therm} there are exponents $1<p_-<p_+<3/2$ with
\begin{equation}\label{one:eq:scales}
 c\Big(\frac vu\Big)^{p_-}\le\frac{A_u}{A_v}\le C\Big(\frac vu\Big)^{p_+}\quad(1\le u\le v),
 \qquad c\,A_{1\vee|i|}\le G_c(i)\le C\,A_{1\vee|i|} .
\end{equation}
As in Section~\ref{sec:local} $\chi=\sum_iG(i)$ and $S=(R^3\chi)^{1/2}$ normalize the field at $\beta$. The number $s_R$ does the same
at $\beta_c$. By \cite[Section~2.1]{Goel211}, $\chi\asymp U_R$ and $S\asymp s_R$, that is, the quotients stay between positive constants.

The \emph{cell} of a site $i$ is the cube of side $1/R$ about $i/R$. The \emph{step field} of $X_R$ is the function on
$\R^3$ that equals $R^3S^{-1}\sigma_i$ on the cell of $i$. Its integral over a union of cells is
$S^{-1}$ times the sum of the spins in them. Let $F_{R,j}(x_1,\dots,x_j)$ be the expectation of the product of its values at
$x_1,\dots,x_j$, and let $F^{\rm crit}_{R,j}$ be the same moment at $\beta_c$ with $s_R$ in place of $S$.

\begin{lemma}\label{one:lem:readings}
Let $\mathcal N\subset\R^3$ be compact, contained in the interior of a box $\mathfrak B$, and let
$\mathcal C$ be a compact neighbourhood of $\partial\mathfrak B$ disjoint from $\mathcal N$. For each
$\epsilon>0$ there is a random variable $W$ with finitely many values, such that for all large $R$ the bound below holds. The variable $W$ is a function of
finitely many real variables. Each of these is the integral of the step field of $X_R$ over one of finitely many disjoint boxes in $\mathcal C$ plus a
nondegenerate Gaussian variable. The Gaussian variables are independent of each other and of the spins. The bound is
\begin{equation}\label{one:eq:readings}
 \big|\E\big[(f-\E[f\mid W])\,g\big]\big|\le\epsilon\,\E|f|\,\E|g|
\end{equation}
for all integrable $f$ that depend on the spins in $\mathcal N$ and all integrable $g$ that depend on the spins
outside $\mathfrak B\cup\mathcal C$. The partition by $W$ can be taken invariant under the spin flip.
\end{lemma}
\begin{proof}
\emph{Stability and cubes.} Lemma~2.4 of \cite{Therm} for the exponent $4$ has a tolerance
$\delta_4>0$. It concerns a cube $Q_D(z)$ without fields and pins, and it needs the condition
$0\le G_c(i)-G(i)\le\delta_4A_{|i|}$ for $1\le|i|\le R'$ with some $R'\ge2D$. This is the condition (1.5) there.
By \cite[(2.3)]{Goel211} there is $c>0$ such that it holds with $R'=\lfloor cR\rfloor$ for all large $R$.
Fix once and for all $c_1\le c/2$, so small that every cube of radius $D=\lfloor c_1R\rfloor$ about a site close to
$\partial\mathfrak B$ lies in $\mathcal C'$, where $\mathcal C'\subset\mathcal C$ is a smaller compact neighbourhood of $\partial\mathfrak B$, a finite union of boxes, that has
positive distance from the complement of $\mathcal C$. These cubes contain no site on which $f$ or $g$ depends, and their
distance from all such sites is at least a constant times $R$.

\emph{Screening for bounded increasing tests.} Observe the step field on $\mathcal C'$ in white noise of precision $t$ and
call the data $Y$. A cell has volume $R^{-3}$. So the data on a whole cell observe its spin with precision
$t(R^3S^{-1})^2R^{-3}=t/\chi$, which is of order $t/U_R$. Put
$\ell=\lceil CRt^{-1/(3-p_-)}\rceil$. By \eqref{one:eq:scales},
$U_\ell/U_R\ge c'(\ell/R)^{3-p_-}$, so for large $C$ the precision of a cell is at least $1/U_\ell$. Let $t$ and then $R$ be
so large that $\ell\le D$. For smaller $t$ the bound \eqref{one:eq:screen} below is trivial.
Let $\Sigma$ be a lattice surface along $\partial\mathfrak B$ that separates the two ends. Partition it into
$k\le C(R/\ell)^2$ patches $\Sigma_i$, each in a cube $Q_\ell(z_i)$ with $z_i\in\Sigma$, and reveal the
spins on them one after the other, given $Y$. At the end $f$ and $g$ are conditionally independent. So
$\Cov(f,g\mid Y)$ is the sum over $i$ of the conditional means of the products of the two increments. Those of $g$ are at most
$2\|g\|_\infty$. The mean absolute increment of $f$ at $\Sigma_i$ is at most the mean of the oscillation $D(f,\Sigma_i)$, the
difference of the conditional means of $f$ for all plus and all minus on $\Sigma_i$, given $Y$ and the
earlier patches. Some of these pins may lie in the cube $Q_D(z_i)$. We remove them first. Given $Y$ and the pins outside of $Q_D(z_i)$, the other spins
form an Ising law in changed fields, and further pins, averaged with their law, can only lower the mean
oscillation \cite[(15.2)]{Huang}, \cite[(3.1)]{Goel211}. So the mean oscillation without the pins in $Q_D(z_i)$ is at least as large. Then enlarge $\Sigma_i$ to $Q_\ell(z_i)$, which raises it again.
Now $Q_D(z_i)$ has no pins, its sites are observed at precision at least $1/U_\ell$, and the
pins outside of this cube and the other readings are admitted. So \cite[(2.3)]{Therm} applies and bounds the mean oscillation by
$C(\ell/D)^4\|f\|_\infty$. Sum over the patches:
\begin{equation}\label{one:eq:screen}
 \E|\Cov(f,g\mid Y)|\le C\,t^{-2/(3-p_-)}\|f\|_\infty\|g\|_\infty ,
\end{equation}
where $C$ depends on the geometry and not on $R$ or $t$, and $R\ge R(t)$.

\emph{Integrable tests.} Let $I$ be a finite lattice layer that separates $\mathcal C'$ from $\mathcal N$, and $J\subset\mathcal C$ one that separates $\mathcal C'$ from the
exterior of $\mathfrak B\cup\mathcal C$, at positive distances from all of these sets. Given the spins on $I$ and $J$, the ends are independent of the spins in
$\mathcal C'$. So in all conditional covariances given $Y$, or given a function of $Y$, we may replace $f$ and $g$ by
$f_I=\E[f\mid\sigma_I]$ and $g_J=\E[g\mid\sigma_J]$. For the unbounded exterior condition first on the finite layer of its sites next to $\mathfrak B\cup\mathcal C$.
The log cross ratios between an end and its layer are bounded uniformly in $R$ by
\cite[Corollary~14.10]{Huang}, whose bounds increase with the couplings. Hence
\begin{equation}\label{one:eq:predict}
 |f_I|\le C\,\E|f|,\qquad |g_J|\le C\,\E|g| .
\end{equation}
Moreover there are increasing functions $Z_I,Z_J$, bounded uniformly in $R$ and independent of $f,g$, such that
$|\Cov(f,g\mid Y)|\le C\,\E|f|\,\E|g|\,\Cov(Z_I,Z_J\mid Y)$. This is the order comparison \cite[(15.22)]{Huang}. It is stated there at
criticality, but it holds for every ferromagnetic Ising law in which the log cross ratios between each end and its layer are bounded: the proof
uses only these bounds and the positive association of the spins, also after conditioning on $Y$. With \eqref{one:eq:screen} for $Z_I,Z_J$ and $t$ large we get
$\E|\Cov(f,g\mid Y)|\le\frac{\epsilon}{2}\E|f|\,\E|g|$.

\emph{Finitely many values.} Normalize $\E|f|=\E|g|=1$. Let $p$ be the density of $Y$ with respect to the noise, and $p_f$ the density
weighted by $f$. It is also the density weighted by $f_I$, and $|f_I|\le C$. Suppose that the densities weighted by functions of the
spins with second moment at most $C^2$ lie in one compact subset of $L^2$ of the noise, for all large $R$. For a finite partition of the
values of $Y$ by integrals over finitely many disjoint boxes in $\mathcal C'$ (so that the noise variables are independent and nondegenerate) let $\Pi$ be the conditional expectation with respect to the noise law, and let $W$ be the bin of $Y$. Put
$\mathsf m=\E[f\mid Y]$ and $\mathsf m_0=\E[f\mid W]$. Then $\mathsf mp=p_f$ and $\mathsf m_0\Pi p=\Pi p_f$, and $|\mathsf m_0|\le C$ by \eqref{one:eq:predict}, so
\[
 \E|\mathsf m-\mathsf m_0|\le\|p_f-\Pi p_f\|_1+C\|p-\Pi p\|_1 .
\]
By compactness this is small for a fine partition, uniformly in $f$ and $R$. Since $\mathsf m_0$ is a function of $Y$,
\[
 \E[(f-\mathsf m_0)g]=\E\Cov(f,g\mid Y)+\E\big[(\mathsf m-\mathsf m_0)\,\E[g\mid Y]\big],
\]
and $|\E[g\mid Y]|\le C$ by \eqref{one:eq:predict}. This proves \eqref{one:eq:readings}. A symmetric choice of boxes and bins makes the
partition flip invariant.

\emph{Compactness.} By the proof of \cite[Lemma 15.4]{Huang} the compactness used here follows
from two properties of the moment kernels $F_{R,j}$ on $(\mathcal C')^j$.
The first is the bound \cite[(15.9)]{Huang}. By Griffiths' inequality
$0\le F_{R,j}\le(s_R/S)^jF^{\rm crit}_{R,j}\le C^jF^{\rm crit}_{R,j}$, so it carries over. The
second is relative compactness in $L^2((\mathcal C')^j)$ for each fixed $j$. The kernels are
bounded in $L^q$ for some $q>2$ by the Gaussian pairings of the critical pair, since that pair is at most
$C|x-y|^{-p_+}$ by \eqref{one:eq:scales} and $2p_+<3$. So we may remove a set of small measure and assume that in each coordinate
direction the $j$ points have mutual distances at least $\kappa>0$. Move one point by a
step of length $\tau<\kappa/8$ in a coordinate direction and write the moment with the
transfer operator $\mathsf T=e^{-H_R/R}\ge0$ of the infinite row, which moves by one lattice step in that direction and has norm one. On each
side the moved point either has a free distance of at least $\kappa$ to the next point or no
further point, and then the vector there is the vacuum, which $\mathsf T$ fixes. So the
difference of the two moments is a sum of at most two terms, one for each side with a free
distance, and each contains a factor $\mathsf T^{\kappa R/4}(1-\mathsf T^{\tau R})$ of norm at
most $C\tau/\kappa$. The normalization of the $j$ spins is the same in both moments. Split it
between the two remaining vectors. After a part of the free distance is left with each of them,
their squared norms are normalized moments at points with distances at least $c\kappa$, by
reflection. These are bounded. Thus the kernels are uniformly Lipschitz up
to the mesh on the remaining set, which gives compactness.
\end{proof}

\subsection{Local traces}
By \cite[Proposition 2.1]{Goel223} the odd continuum space with energies below $3m$ is
\[
 \bigoplus_jL^2(\R^2,d^2q),\qquad
 H=\omega_j(q)=(m_j^2+|q|^2)^{1/2},
\]
restricted to $\omega_j<3m$. Here $j$ runs over the odd shells of mass below $3m$. Each mass is repeated according to its
\emph{multiplicity}, the dimension of its space at a fixed momentum. Only finitely many $j$ reach below a given $y<3m$. A \emph{cutoff} is an element of one of the classes $\mathcal G_A[a,b]$ of Appendix~\ref{one:sec:count}, that is, a Gevrey
function of order two with compact support in $(0,\infty)$. For a
cutoff $\psi\ge0$ with support in $(0,3m)$ put
\[
 \rho(\psi)=\sum_j\int_{\R^2}\psi(\omega_j(q))\frac{d^2q}{(2\pi)^2} .
\]

\begin{proposition}\label{one:prop:localtrace}
Let $\Lambda$ be a square of integer side $r$ in the row of the bulk and $d'\ge d_0$ an
integer with $Cr^2e^{-\nu d'}\le1$. Then
\[
 \limsup_{R\to\infty}\Tr\big(\psi(H_R)E^-_\Lambda\big)
   \le(1+Cr^2e^{-\nu d'})(r+d')^2\rho(\psi) .
\]
\end{proposition}
\begin{proof}
\emph{Passage to the limit.} Fix an integer $s\ge1$, so that there is a lattice row at time $s$ for every $R$, and let $\theta_R=e^{-sH_R}E^-_\Lambda$. Let
$k_R(i,u)$ be the density of the row at time $0$ and the spins on $\Lambda$ at time $s$,
relative to the product. It is bounded by a constant depending on $\Lambda,s$, by
Lemma~\ref{one:lem:pins} or \cite[Corollary 14.10]{Huang}. Take $W$ from
Lemma~\ref{one:lem:readings} for $\mathcal N=\Lambda$ at time $s$ and a collar at times in $(0,2s)$.
In \eqref{one:eq:readings} all functions of first norm one are allowed on both sides, and they determine the supremum of a density. So $k_R$ differs by
at most $\epsilon$ from
\[
 k'_R(i,u)=\sum_x\Pp(W=x\mid i)\,q_x(u),\qquad
 q_x(u)=\frac{\Pp(u\mid W=x)}{\pi(u)}\le C .
\]
The partition is flip invariant, so the corresponding operator commutes with $\mathsf F$. Let $\theta'_R$ be its restriction to odd functions and
$\mathsf P=(1-\mathsf F)/2$. It satisfies
$\|\theta_R-\theta'_R\|_{\rm HS}\le\epsilon$, and both Hilbert--Schmidt norms are bounded.
Hence $\theta_R\theta_R^*$ differs from
\[
 \theta'_R\theta'^*_R=\sum_{x,x'}\langle q_x,q_{x'}\rangle\,
       |\mathsf P\,\Pp(W=x\mid\cdot)\rangle\langle\mathsf P\,\Pp(W=x'\mid\cdot)|
\]
by at most $C\epsilon$ in trace norm. After integration over the noise, $\one\{W=x\}$ is a
bounded Lipschitz function of finitely many integrals of the step field of $X_R$ over boxes at positive times. The integral of the step field against a function
$\eta\in L^2(\R^3)$ has second moment at most $\|\eta\|_2^2$, by Young's inequality and $S^2=R^3\sum_iG(i)$. If $\eta$ is smooth with compact support, the integral differs from
$X_R(\eta)$ by $O(1/R)$ in $L^2$. So we may approximate the indicators of the boxes in $L^2(\R^3)$ by smooth functions with compact support at positive times, with an error in $L^2$ that is small uniformly in $R$. By
\cite[Theorem~2.1]{Goel211}, and by the variance bound (2.2) there for the continuum, the inner products of these vectors with any $e^{-tH_R}$, and
with vectors of local observables, converge to those of the continuum. (If $tR$ is not an integer, replace $t$ by $\lfloor tR\rfloor/R$. For $t>0$ this changes the operator by $O(1/(tR))$ in norm.) Choose a
subsequence along which the finite matrices $\langle q_x,q_{x'}\rangle$ converge, for a
sequence $\epsilon\downarrow0$. The trace norm of a finite combination of such rank-one operators
is a continuous function of the coefficients and of the inner products, since
$\|\sum_{\alpha\beta}a_{\alpha\beta}|v_\alpha\rangle\langle v_\beta|\|_1=\|\mathsf G^{1/2}a\,\mathsf G^{1/2}\|_1$ for the Gram matrix $\mathsf G$ of the $v_\alpha$. So the limits form a
Cauchy sequence in trace norm, and there
is a positive trace class operator $\Xi$ on the odd continuum space with
\begin{equation}\label{one:eq:Xi}
 \lim\Tr(\psi(H_R)E_\Lambda^-)=\lim\Tr(\psi(H_R)e^{2sH_R}\theta_R\theta_R^*)
   =\Tr(\psi(H)e^{2sH}\,\Xi),
\end{equation}
and $\theta_R\theta_R^*$ converges to $\Xi$ between vectors of local observables.

\emph{Translates.} Let $U(x)$ be the spatial translations. For finite
$\mathcal F\subset(r+d')\Z^2$, \eqref{one:eq:packing} bounds the sum of $E^-_{\Lambda+x}$ over
$x\in\mathcal F$ by $1+\epsilon'$ with $\epsilon'=Cr^2e^{-\nu d'}$, since the sum over the
lattice converges. Multiply by $e^{-sH_R}$ on both sides and pass to the limit. Then
\[
 \sum_{x\in\mathcal F}U(x)\,\Xi\,U(x)^*\le(1+\epsilon')e^{-2sH}
\]
on the odd continuum space. Let $\mathcal T=\psi(H)^{1/2}e^{sH}\,\Xi\,e^{sH}\psi(H)^{1/2}$.
This is a positive trace class operator, its trace is the right side of \eqref{one:eq:Xi}, and
the translates of $\mathcal T$ over $\mathcal F$ have sum at most $(1+\epsilon')\psi(H)$.

\emph{Only particles are left.} $\mathcal T$ lives on the odd space below $3m$. Write
$\mathcal T=\sum_n\lambda_n|e_n\rangle\langle e_n|$ with components $e_{n,j}(q)$. Take a test
vector $v$ in the single component $j$, supported in a square of side $2\pi/(r+d')$. By
Parseval's identity on this square,
\[
 \sum_{x\in(r+d')\Z^2}\langle v,U(x)\mathcal TU(x)^*v\rangle
 =\frac{(2\pi)^2}{(r+d')^2}\int|v(q)|^2\sum_n\lambda_n|e_{n,j}(q)|^2\,d^2q .
\]
The left side is at most $(1+\epsilon')\int|v|^2\psi(\omega_j)$. Hence
$\sum_n\lambda_n|e_{n,j}(q)|^2\le(1+\epsilon')(r+d')^2(2\pi)^{-2}\psi(\omega_j(q))$ for almost
every $q$. Integrate over $q$ and sum over $j$ to bound $\Tr\mathcal T$. Every subsequence
has a further one with this bound.
\end{proof}

\subsection{The odd states of the torus}
For a cutoff $\psi$
supported in $(0,3\gamma)$ the trace identity of \cite[(2.3)]{Goel223} gives
\begin{equation}\label{one:eq:odddouble}
 \Tr_{\rm odd}\psi(H_{R,2w})=4\Tr_{\rm odd}\psi(H_{R,w})+O(e^{-w^\alpha})
\end{equation}
with some $\alpha>0$, uniformly in large $R$. In fact, with $e,o$ the even nonvacuum and odd
heat traces at width $w$, the odd trace at width $2w$ is
$4(1+e)^3o+4(1+e)o^3$ up to $O(e^{-cw})$, and all terms but $4o$ live at energies at least
$3\gamma$. Insert the polynomials of Lemma~\ref{one:lem:filter}.

Fix $0<y_1<y_2<y_3<3m$. Let $O_1,\dots,O_{n_1}$ be odd local observables whose one-particle parts
span the odd shells of mass at most $y_3$ at every momentum $|q|\le q_{\max}$, where $q_{\max}>0$ and
$q_{\max}^2\ge y_3^2-m^2$. They exist by Lemma~\ref{one:lem:span}, applied with $b$ so close to $4m$ that $M_*>y_3$. From the present appendix the proof of that lemma uses only Lemma~\ref{one:lem:pins}. For a momentum
$q\in(2\pi/w)\Z^2$ let $O_a(q)\Omega_w$, where $\Omega_w$ is the normalized Perron vector of the torus, be the vector
$w^{-1}\int e^{iq\cdot x}O_a(x)\Omega_w\,d^2x$, where $O_a(x)$ is the translate by $x$ and the integral over the torus is the sum over the mesh with
weight $R^{-2}$. It has momentum $q$. At finite $R$ momenta that differ by an element of $2\pi R\,\Z^2$ are the same. We use only bounded sets of momenta, on which this does not matter for large $R$.

\begin{theorem}\label{one:thm:onebody}
There are $\alpha>0$ and $C$ such that for all large dyadic $w$ and then
all $R\ge R(w)$ the following holds.
\begin{enumerate}[label=(\roman*)]
\item For a cutoff $\psi$ with support in $(0,y_2)$, with $\alpha$, $C$ and $R(w)$ depending only on the
class of $\psi$,
\[
 \Big|\Tr_{\rm odd}\psi(H_{R,w})-\sum_{q\in(2\pi/w)\Z^2}\sum_j\psi(\omega_j(q))\Big|
   \le Ce^{-w^\alpha},
\]
and the double sum equals $w^2\rho(\psi)$ up to the same error.
\item Let $\psi_1$ be a cutoff with support in $(0,y_3)$ that is one on $[\gamma,y_2]$. Every
normalized odd eigenvector of $H_{R,w}$ with energy at most $y_1$ and momentum $q$ has
distance at most $Ce^{-w^\alpha}$ from the span of
$\psi_1(H_{R,w})O_a(q)\Omega_w$, $a=1,\dots,n_1$. Here the constants may also depend on $\psi_1$ and on the $O_a$.
\end{enumerate}
\end{theorem}
\begin{proof}
All statements about $\gamma$ hold for every $\gamma<m$. So we may increase $\gamma$ until $3\gamma>y_2$.

\emph{Upper bound, first with a rough error.} Let $\psi\ge0$. Take $w=2^k$,
$r=2^{\lfloor k/2\rfloor}$, $d$ from Proposition~\ref{one:prop:tiles} for $N=1$ and $d'=d$, with
$K$ also large enough for Proposition~\ref{one:prop:localtrace}. Cut the torus into $(w/r)^2$
squares $A_j$ of side $r$. Proposition~\ref{one:prop:tiles} gives
\[
 \Tr_{\rm odd}\psi(H_{R,w})\le(1+w^{-1})\sum_j\Tr\big(\psi(H_{R,w})E^-_{A_j^+}\big).
\]
Replace $\psi$ by its polynomial in $e^{-H}$ from Lemma~\ref{one:lem:filter}, with degrees between
$l$ and $\sqrt w$ and coefficient sum at most $C^{\sqrt w}$. The error is at most
$\epsilon_w\Tr(e^{-lH}E_{A_j^+})\le2\epsilon_w$, where $\epsilon_w$ is the constant $C^le^{-c\sqrt N}$ in Lemma~\ref{one:lem:filter}, because the joint density of the spins on
$A_j^+$ at times $0$ and $l$ is at most $2$ by Lemma~\ref{one:lem:pins}. The remaining local traces involve the two rows on $A_j^+$ at times at
most $\sqrt w$. By the proof of \cite[Lemma 4.2]{Goel211} the densities of these spins on the
cylinder and in the bulk have quotient $1+O(e^{-cw})$. So each local trace agrees with
$\Tr(\psi(H_R)E^-_\Lambda)$ in the bulk up to $O(e^{-w^\alpha})$, for a square $\Lambda$ of
side $r+2d$. Proposition~\ref{one:prop:localtrace} yields
\[
 \limsup_{R\to\infty}w^{-2}\Tr_{\rm odd}\psi(H_{R,w})\le(1+o(1))\rho(\psi)\qquad(w\to\infty).
\]

\emph{The error improves itself.} Iterate \eqref{one:eq:odddouble} from $w$ to $2^kw$ and divide by
$(2^kw)^2$. This changes $w^{-2}\Tr_{\rm odd}\psi(H_{R,w})$ by at most $Ce^{-w^\alpha}$,
uniformly in $k$ and $R$. Let first $R$ and then $k$ tend to infinity. Therefore
\begin{equation}\label{one:eq:upper}
 \limsup_{R\to\infty}\Tr_{\rm odd}\psi(H_{R,w})\le w^2\rho(\psi)+Cw^2e^{-w^\alpha} .
\end{equation}
The function $\psi\circ\omega_j$ is a Gevrey function of $q$ with compact support, so its
Fourier transform decays like $e^{-c|x|^{1/2}}$. By Poisson summation $w^2\rho(\psi)$ is the
double sum in (i) up to $O(e^{-w^\alpha})$, after decreasing $\alpha$.

\emph{Lower bound at each momentum.} Fix $|q|\le q_{\max}$ on the momentum lattice. The matrix
$\langle O_a(q)\Omega_w,\phi(H_{R,w})O_b(q)\Omega_w\rangle$, for a cutoff $\phi$ supported in
$(0,y_3)$, is a sum over the torus of local correlations that decay exponentially. With
Lemma~\ref{one:lem:filter} and the comparison with the bulk it converges, as $R\to\infty$, up to
$O(e^{-w^\alpha})$ to the bulk matrix at momentum $q$. This is
$\sum_j\phi(\omega_j(q))\,\overline{M_{ja}(q)}M_{jb}(q)$, where $M(q)$ is $2\pi$ times the matrix of
one-particle components in the shells of mass at most $y_3$. By assumption $M(q)$ has full row rank. It is continuous in $q$, so it has a right
inverse $D(q)$ that is bounded uniformly in $|q|\le q_{\max}$. Combine the $O_a$ with
its columns to vectors $\varphi_j=\sum_a\psi_1(H_{R,w})D_{aj}(q)O_a(q)\Omega_w$ for the shells with
$\omega_j(q)\le y_2$. Then for a cutoff $\psi$ supported in $(0,y_2)$, for $R\ge R(w)$,
\[
 \langle\varphi_i,\varphi_j\rangle=\delta_{ij}+O(e^{-w^\alpha}),\qquad
 \langle\varphi_i,\psi(H_{R,w})\varphi_j\rangle=\delta_{ij}\psi(\omega_j(q))+O(e^{-w^\alpha}).
\]
Let $\Pi_q$ be the projection on the span of the $\varphi_j$, and $\Pi_q=0$ for all other momenta of the torus. There no shell has energy below $y_3$. It follows for $\psi\ge0$ that
\begin{equation}\label{one:eq:lower}
 \Tr\big(\Pi_q\psi(H_{R,w})\Pi_q\big)\ge\sum_j\psi(\omega_j(q))-Ce^{-w^\alpha} .
\end{equation}

\emph{Conclusion.} The projections $\Pi_q$ for different $q$ are orthogonal and reduce to
the momentum spaces. Summing \eqref{one:eq:lower} over the $O(w^2)$ momenta and comparing with
\eqref{one:eq:upper} proves (i) for $\psi\ge0$, with a smaller $\alpha$. It also gives
\[
 \sum_q\Tr_{{\rm odd},q}\big((1-\Pi_q)\psi(H_{R,w})(1-\Pi_q)\big)
  \le Ce^{-w^\alpha},
\]
because $\Tr\psi=\Tr\Pi\psi\Pi+\Tr(1-\Pi)\psi(1-\Pi)$. Choose $\psi$ with
$\psi=1$ on $[\gamma,y_1]$. An odd eigenvector $f$ with energy at most $y_1$ and momentum
$q$ satisfies $|f\rangle\langle f|\le\psi(H_{R,w})$. Hence
$\|(1-\Pi_q)f\|^2=\Tr\big((1-\Pi_q)|f\rangle\langle f|(1-\Pi_q)\big)\le Ce^{-w^\alpha}$.
This is (ii). A real cutoff is a difference of two nonnegative ones in a common class.

\emph{Uniformity.} The constants in Lemma~\ref{one:lem:filter}, in \eqref{one:eq:odddouble}, in the Poisson
summation and in \eqref{one:eq:lower} depend only on the class of $\psi$. The limits $R\to\infty$ are taken at
fixed $w$. There the class is compact in the supremum norm, and at most $Cw^2$ odd states and
shells at lattice momenta have energy below $y_2$. So a finite net of cutoffs gives one $R(w)$ for the whole class.
\end{proof}

In this sense, below every fixed energy $y<3m$ and up to errors $O(e^{-w^\alpha})$, the odd states of the torus are the particles of the
infinite-volume theory, each with its own multiplicity.

\section{Counting even states by pairs of particles}\label{one:sec:count}

We compare two numbers on a large spatial torus. The first is the number of
even states below an energy $b<4m$, counted with a smooth cutoff and taken from the trace identity of
\cite{Goel211,Goel223}. The second is the number of pairs of particles, counted in the same way. Both
are at most of order $w^4$ on a torus of side $w$. We show that they differ by
$O(w^2)$, and that products of two local functionals exhaust the even states up
to an operator of trace $O(w^2)$. The size of the error matters, since one
additional species of particle contributes a multiple of $w^2$.

We keep the notation of Appendix~\ref{one:sec:local}. The number $w$ runs through
powers of two. The constants $C,c>0$ may change from line to line and never depend on
$R,w$. We call a quantity \emph{negligible} if it is at most $C\exp(-w^{c})$ for
large $w$ and $R\ge R(w)$. A function of positions is
\emph{rapidly decreasing} in a distance $d$ if it is at most $C_k(1+d)^{-k}$ for every $k$.

\subsection{Polynomials in the transfer matrix}
For $0<a<b$ and $A\ge1$ let $\mathcal G_A[a,b]$ be the set of smooth real functions
$F$ with support in $[a,b]$ and $|F^{(k)}|\le A^{k+1}(k!)^2$ for all $k$. A
cutoff is an element of one of these classes. They contain
smooth approximations of indicators, and products of cutoffs are cutoffs.

\begin{lemma}\label{one:lem:filter}
Given $A,a,b$ there are $C,c$ such that for every $F\in\mathcal G_A[a,b]$ and
all integers $l,N\ge1$ there is a polynomial $q(x)=\sum_{k=l}^{l+N}c_kx^k$ with
\[
 |q(e^{-E})-F(E)|\le C^{\,l}e^{-c\sqrt N}e^{-lE}\quad(E\ge0),
 \qquad \sum_k|c_k|\le C^{\,l+N}.
\]
In particular let $l=\lceil K_0\log w\rceil$ and $N=\lfloor\sqrt w\rfloor-l$. Then the
first factor $C^{\,l}e^{-c\sqrt N}$ is negligible and the degrees are at most $\sqrt w$.
\end{lemma}
\begin{proof}
Put $\Phi(x)=x^{-l}F(-\log x)$ for $0<x\le1$ and $\Phi(0)=0$. On the support
$|\partial^kx^{-l}|\le k!\,2^{l+k}e^{b(l+k)}$, so
$|\Phi^{(k)}|\le C^{l}A_1^{k+1}(k!)^2$. A bound of the same type holds for
$g(\theta)=\Phi(\frac12(1+\cos\theta))$. Integrate by parts $k$ times to bound
its $n$th cosine coefficient by $2C^{l}A_1^{k+1}(k!)^2n^{-k}$. With $k$ a small
multiple of $\sqrt n$ this is at most $C^{l}e^{-c\sqrt n}$, with new constants. Truncate the
expansion of $\Phi$ in the polynomials $T_n(2x-1)$ after $n=N$ and multiply by
$x^l$. The absolute values of the coefficients of $T_n(2x-1)$ add up to
$T_n(3)\le6^n$.
\end{proof}

\subsection{The count}
For integers $t\ge l$ let
\[
 e_w(t)=\sum_{\text{even},\,E>0}e^{-tE},\qquad
 o_w(t)=\sum_{\text{odd}}e^{-tE}
\]
be sums over the eigenvalues of $H_{R,w}$ with multiplicity. For large $R,w$ we
have \cite[(2.1)]{Goel223}
\begin{equation}\label{one:eq:cntshort}
 e_w(t)+o_w(t)+e_{2w}(t)+o_{2w}(t)\le e^{-ct}\qquad(t\ge l).
\end{equation}
The trace identity \cite[(2.3)]{Goel223}, without and with a spin flip, reads
\begin{equation}\label{one:eq:cnttwist}
 1+e_{2w}(t)\pm o_{2w}(t)=\big(1+e_w(t)\pm o_w(t)\big)^4+O(e^{-cw})
 \qquad(l\le t\le w,\ t\in\N).
\end{equation}
For a cutoff $F$ write $e_w[F]$ and $o_w[F]$ for the sums of $F(E)$ over the
same eigenvalues, and $\Pi_w[F]$ for the sum of $F(E+E')$ over all ordered
pairs of odd eigenvalues.

\begin{proposition}\label{one:prop:count}
Let $F$ be a cutoff with support in $(0,4m)$. For large $R,w$
\[
 \big|e_w[F]-\tfrac12\Pi_w[F]\big|\le C_Fw^2 .
\]
\end{proposition}
\begin{proof}
Write $e,o$ for $e_w(t),o_w(t)$ and $e',o'$ for $e_{2w}(t),o_{2w}(t)$. The even
and odd parts of \eqref{one:eq:cnttwist} are, up to $O(e^{-cw})$,
\[
 1+e'=(1+e)^4+6(1+e)^2o^2+o^4,\qquad o'=4(1+e)^3o+4(1+e)o^3 .
\]
Put $s_w(t)=e_w(t)-\frac12o_w(t)^2$. Then
\begin{equation}\label{one:eq:cntrec}
\begin{aligned}
 s_{2w}(t)-4s_w(t)
 ={}&6e^2+4e^3+e^4+12eo^2+6e^2o^2+o^4\\
   &-8\big((1+e)^6-1\big)o^2-16(1+e)^4o^4-8(1+e)^2o^6+O(e^{-cw}).
\end{aligned}
\end{equation}
The multiples of $o^2$ alone cancel, because $6-8=-2$. Every monomial $e^io^j$ on the
right has $2i+j\ge4$. Choose $\gamma<m$ with $\supp F\subset(0,4\gamma)$. The
monomial is the Laplace transform at $t$ of a positive measure on energies of at
least $(2i+j)\gamma\ge4\gamma$, and by \eqref{one:eq:cntshort} its value at $t=l$ is
at most one.

Take $q$ from Lemma~\ref{one:lem:filter} with the choice of $l,N$ made there, and
apply the linear map $x^t\mapsto$ \eqref{one:eq:cntrec} to $q$. The error
$O(e^{-cw})$ contributes at most $C^{\sqrt w}e^{-cw}$, which is negligible. On
energies above $4\gamma$ the value $q(e^{-E})$ is negligible times $e^{-lE}$, so each
monomial contributes a negligible amount. By \eqref{one:eq:cntshort} the
replacement of $q$ by $F$ on the left side is negligible too. Thus
$s_{2w}[F]-4s_w[F]$ is negligible for $s_w[F]=e_w[F]-\frac12\Pi_w[F]$. Iterate from a
fixed width $w_0$. There the number of states below a fixed energy is bounded
uniformly in $R$ by \eqref{one:eq:cntshort}. All inputs of this proof hold for $R\ge R_0$ and $w\ge w_0$ with $R_0$ independent of $w$, so the same is true of the result.
\end{proof}

Fix $b$ with $2m<b<4m$ for the rest of the appendices. By \cite[Proposition~2.1]{Goel223} the odd
masses below $3m$ can accumulate only at $3m$, so we can fix $M_*\in(b-m,3m)$
such that no odd mass lies in $[M_*-\varepsilon_*,M_*]$ for some $\varepsilon_*>0$. The
\emph{shells} are from now on the odd mass shells below $M_*$, with energies
$\omega_1,\dots,\omega_n$ listed with multiplicity. All other odd states have
mass at least $M_*$. We call them \emph{heavy}. If two odd states have total
energy at most $b$, then both energies are at most $b-m$. So neither is heavy, and both
momenta lie in a fixed ball $|p|\le p_*$.

\begin{corollary}\label{one:cor:evencount}
Let $F$ be a cutoff with support in $(0,b)$. For large $w$ and $R\ge R(w)$
\[
 \Big|e_w[F]-\frac12\sum_{p,q\in(2\pi/w)\Z^2}\ \sum_{j,k=1}^n
    F\big(\omega_j(p)+\omega_k(q)\big)\Big|\le C_Fw^2 .
\]
\end{corollary}
\begin{proof}
Choose $\gamma<m$ with $b-\gamma<M_*$ and $b<4\gamma$, and a function
$\theta$ of Gevrey order two that is zero below $\gamma/2$ and one above $\gamma$. For
$E'\ge\gamma$ the functions $E\mapsto\theta(E)F(E+E')$ lie in one class
$\mathcal G_A[\gamma/2,b-\gamma]$. Theorem~\ref{one:thm:onebody}(i) applies to each of them.
Its error is uniform on the class. In fact the constants in its proof depend only on the class, and for
fixed $w$ one $R(w)$ suffices, because the class is compact in the supremum norm and the number
of odd states below $b-\gamma$ is at most $Cw^2$, by Theorem~\ref{one:thm:onebody}(i) for one fixed cutoff that is at least one on $[\gamma,b-\gamma]$. Sum over the odd eigenvalues
$E'\le b-\gamma$. This replaces one of the two odd states by the shells, with a
negligible error. Exchange the sums and repeat this for the other one. Now use
Proposition~\ref{one:prop:count}.
\end{proof}

\subsection{Local functionals see every shell at every momentum}
Let $\mathfrak P$ be the complex span of the odd products
$\phi(f_1)\cdots\phi(f_k)$, where the real smooth tests $f_i$ have compact
supports in disjoint time slabs in $\{\tau>0\}$. For $A\in\mathfrak P$ let $A(x)$ be its translate
by $x\in\R^2$ and $A\Omega$ its vector. These vectors are dense in the odd
subspace. Indeed the vectors of products of smeared fields with tests in disjoint time slabs in $\{\tau>0\}$ span a dense subspace of $\cH$ \cite[Sec.~5.1]{Goel211}. Spin reversal multiplies a product of $k$ fields by $(-1)^k$. So the projection to the odd vectors keeps the products with an odd number of factors and maps the others to zero. The moments are continuous in the tests, so products with tests from a countable dense set suffice. We use the same letters for the lattice
functionals with $X_R$ in place of $\phi$. All their moments are bounded
uniformly in $R$ and also on the torus for large $w$, by the bulk bounds
and the proof of \cite[Lemma~4.2]{Goel211}, which bounds the quotient of the laws on a box by $1+O(e^{-cw})$.

Identify the space of the shells with $L^2(\R^2,d^2p;\C^n)$, where translations by
$x$ act as $e^{-ip\cdot x}$ and $H$ as the diagonal matrix of the
$\omega_j(p)$. By the classification of the representations of positive mass we
can choose this so that the generator of boosts in the direction of a unit vector $u\in\R^2$ is
\begin{equation}\label{one:eq:boost}
 K_u=i\big(\omega\,\partial_u+\tfrac12(\partial_u\omega)\big)+S_u(p)
\end{equation}
with real diagonal matrices $\omega$ and $S_u(p)$, where $S_u$ is smooth in $p$. The spin part $S_u$ can be made diagonal also for equal masses, because the little group $SO(2)$ is abelian. Let
$\Phi_A(p)\in\C^n$ be the component of $A\Omega$ in the shells.

\begin{lemma}\label{one:lem:span}
For $A\in\mathfrak P$ the function $\Phi_A$ is smooth. For every
$p_1<\infty$ there are $O_1,\dots,O_N\in\mathfrak P$ such that
$\Phi_{O_1}(p),\dots,\Phi_{O_N}(p)$ span $\C^n$ at every $p$ with $|p|\le p_1$.
\end{lemma}
\begin{proof}
\emph{Boosts.} The vector $\Psi(z)=\phi(z_1)\cdots\phi(z_k)\Omega$ is analytic in
the tube of the reconstruction theorem, and $U(\Lambda)\Psi(z)=\Psi(\Lambda z)$ there
for real Lorentz transformations \cite{OSI,OSII}. Differentiate at ordered
Euclidean points and integrate against the tests. So $A\Omega$ is in the
domain of $K_u$, and $K_uA\Omega$ is a constant of modulus one times
$(L_uA)\Omega$. Here $L_u$ is the derivation that acts on each test as the
generator of rotations in the plane of $\tau$ and $u$. Since
$L_uA\in\mathfrak P$, this can be repeated. Thus $\Phi_A$ is in the domain of all
products of the $K_u$, and it is smooth.

\emph{Analytic Gram matrices.} Fix one mass among the shells and a momentum $p_0$. There is $r>0$
such that for real $p$ with $|p-p_0|<r$ the value $e^{-E}$ at this mass lies in a compact
interval $I_1$, and the values $e^{-E}$ for the rest of the odd spectrum at
momentum $p$ lie in a compact set $I_0\subset[0,1]$ disjoint from $I_1$, a union of
at most two intervals. In this step and the next one $\Phi_A$ is the component at this mass only. We claim that
$\langle\Phi_A,\Phi_B\rangle$ is real analytic along every line in the ball
$|p-p_0|<r$. For integers $k\ge0$ let
\[
 g_k(p)=\int_{\R^2}e^{ip\cdot x}\langle A\Omega,e^{-kH}B(x)\Omega\rangle\,d^2x .
\]
By Lemma~\ref{one:lem:pins} the integrand is at most $Ce^{-c|x|}$ with constants independent of $k$.
So the $g_k$ are analytic and uniformly bounded in a complex neighborhood
$|\operatorname{Im}p|<c'$. By the Bernstein--Walsh theorem there are polynomials
$q_D$ of degree $D$ that approximate the indicator of $I_1$ on $I_0\cup I_1$
with error $Ce^{-cD}$ and whose coefficients have absolute sum at most $C^D$. The corresponding
combinations $f_D$ of the $g_k$ are bounded by $C^{D}$ in the complex
neighborhood. On the real ball they converge to
$(2\pi)^2\langle\Phi_A,\Phi_B\rangle$ with error $Ce^{-cD}$. Indeed the spectral measures at fixed
momentum are positive for $A=B$, their total masses are the values of $g_0$ and hence
bounded, and Cauchy--Schwarz covers $A\ne B$. By the two
constants theorem on a line, $f_{D+1}-f_D$ is still exponentially small in a
thinner complex neighborhood of each point. This proves the claim.

\emph{Full rank for one mass.} Let $n_1$ be its multiplicity. Suppose that the
vectors $\Phi_A(p_0)$, $A\in\mathfrak P$, do not span $\C^{n_1}$. Since a countable
set of vectors $A\Omega$ is dense in the odd subspace, the $\Phi_A(p)$ do span at almost every $p$. Choose
$p_1$ with $0<|p_1-p_0|<r$ and $A_1,\dots,A_{n_1}\in\mathfrak P$ such that the
$\Phi_{A_i}(p_1)$ are independent. Let $u$ be the direction of $p_1-p_0$ and
\[
 \widetilde\Phi_A(s)=\omega^{1/2}
  \exp\Big(-i\int_0^s\frac{S_u}{\omega}\,ds'\Big)\Phi_A(p_0+su).
\]
By \eqref{one:eq:boost}, $\widetilde\Phi_{L_uA}$ is a constant of modulus one times
$\omega\,\partial_s\widetilde\Phi_A$. Take $v\ne0$ orthogonal to all
$\widetilde\Phi_A(0)$ and apply this to $L_u^kA$ for all $k$. Then all derivatives
of $\langle v,\widetilde\Phi_A(s)\rangle$ vanish at $s=0$. Hence the determinant
of the vectors $\widetilde\Phi_{A_i}(s)$ vanishes to infinite order there. Its squared
modulus is $\omega^{n_1}$ times the Gram determinant of the
$\Phi_{A_i}(p_0+su)$, which is real analytic for $|s|<r$. So it is zero for
$|s|<r$, contrary to the choice of $p_1$.

\emph{All masses together.} The energies of different masses at $p_0$ are
different. Euclidean time translation by $t\ge0$ maps $\mathfrak P$ to itself and
multiplies the component of mass $\mu$ by $e^{-t\omega_\mu(p_0)}$. Linear
combinations over finitely many $t$ isolate each component, so the full vectors
$\Phi_A(p_0)$ span $\C^n$. By continuity finitely many functionals suffice near
$p_0$, and by compactness on the whole ball.
\end{proof}

\subsection{Connected functions of two pairs}
Let $A,B,A',B'\in\mathfrak P$, and write $[A(x)B(y)]^\circ$ for the product minus its
mean. In the bulk or on the torus let $\mu^{AA'}(dE;x,x')$ be the complex spectral
measure of $H$ between $A(x)\Omega$ and $A'(x')\Omega$. For bounded $F$ on
$(0,\infty)$ define the \emph{free part} and the \emph{connected part}
\begin{align*}
 \mathcal K_F&=\iint F(E+E')\big\{\mu^{AA'}(dE;x,x')\,\mu^{BB'}(dE';y,y')
      +\mu^{AB'}(dE;x,y')\,\mu^{BA'}(dE';y,x')\big\},\\
 \mathcal U_F&=\big\langle[A(x)B(y)]^\circ\Omega,\,F(H)\,
      [A'(x')B'(y')]^\circ\Omega\big\rangle-\mathcal K_F .
\end{align*}

\begin{lemma}\label{one:lem:connected}
Let $F$ be a cutoff with support in $(0,4m)$ and let $\delta$ be the diameter of the four points $x,y,x',y'$ in
$\R^2$ or on the torus. Then $|\mathcal U_F|\le Ce^{-c\sqrt\delta}$ in the
bulk, and on the torus for large $R,w$. The same bound holds for all derivatives in the
positions, in the bulk.
\end{lemma}
\begin{proof}
First let $F(E)=e^{-tE}$ with an integer $t\ge0$. By the Markov property and
reversibility
\[
 \mathcal U_F=\E[a_1a_2a_3a_4]-\E[a_1a_2]\E[a_3a_4]
     -\E[a_1a_3]\E[a_2a_4]-\E[a_1a_4]\E[a_2a_3].
\]
Here $a_1,a_2$ are the complex conjugates of the time reflections of $A(x),B(y)$, and
$a_3,a_4$ are $A'(x'),B'(y')$ translated by the time $t$. The four points split into two
nonempty groups with mutual distance at least $\delta/3$. Otherwise steps shorter than
$\delta/3$ would join any two of them, and at most three steps are needed. If $X,Y$ are products
of the $a_i$ over the two groups, Lemma~\ref{one:lem:pins} gives
\begin{equation}\label{one:eq:cntcov}
 |\E XY-\E X\,\E Y|\le Ce^{-c\delta}\,\E|X|\,\E|Y|
\end{equation}
once $\delta$ exceeds a constant. On the torus $\delta\le w$, so Lemma~\ref{one:lem:pins} may be used with the smaller of the distance of the groups and $w/3$, which is at least $\delta/3$. Each $a_i$ is odd. If one group is a
single point, every term of $\mathcal U_F$ contains a mean of an odd
functional of this point times a functional of the other group, and
\eqref{one:eq:cntcov} bounds it. If both groups are pairs, the pairing that respects them
cancels against the fourth moment up to \eqref{one:eq:cntcov}. In the other two pairings
all means connect the two groups and are small. So
$|\mathcal U_F|\le Ce^{-c\delta}$, uniformly in $t$. For bounded $\delta$ use the moment bounds.

For a cutoff $F$ and $\delta\ge1/\epsilon$ take the polynomial of Lemma~\ref{one:lem:filter} with $l=1$ and
$N=\lceil\epsilon\delta\rceil$. For smaller $\delta$ the moment bounds suffice. Its monomials contribute at most
$C^{1+N}e^{-c\delta}$. The remainder is at most $Ce^{-c\sqrt N}e^{-E}$ and
contributes at most $C'e^{-c\sqrt N}$ to both parts of $\mathcal U_F$, because
the spectral measures have bounded total variation. Take $\epsilon$ small. Derivatives in the
positions act on the tests, and $\mathfrak P$ contains the resulting
functionals.
\end{proof}

\subsection{The pair map}\label{one:sec:pairmap}
Take $O_1,\dots,O_N$ from Lemma~\ref{one:lem:span} for $p_1=p_*+1$. After a common time
translation they are supported at times in $(c_0,2c_0)$ for some $c_0>0$. Let
$O_a'$ be $O_a$ translated by the time $2c_0$. A product $O_a(x)O'_b(y)$ then has
its two factors in disjoint time slabs. Let $\Phi(p)$ be the $n\times N$ matrix with
columns $\Phi_{O_a}(p)$. Choose a smooth function $\zeta$ with values in $[0,1]$ that is one for
$|p|\le p_*$ and zero for $|p|\ge p_*+1$, and put
\[
 \Delta=\zeta\,\Phi^*(\Phi\Phi^*)^{-1},\qquad
 \Delta'=\Delta\,e^{2c_0\omega}.
\]
They are defined to be zero for $|p|>p_*+1$. These $N\times n$ matrices are smooth in $p$ with compact support. The \emph{dressing} is the bounded map from
$L^2(\R^2,d^2p;\C^n)$ to $L^2(\R^2,d^2x;\C^N)$,
\[
 (Dh)(x)=(2\pi)^{-2}\int e^{ip\cdot x}\Delta(p)h(p)\,d^2p ,
\]
and $D'$ is defined in the same way with $\Delta'$. The component of $\int\sum_a(Dh)_a(x)O_a(x)\Omega\,d^2x$ in the shells
is $\zeta h$, since $\Phi\Delta=\zeta$. The same holds for $D'$ and
$O'_a$. The \emph{pair map} is
\begin{equation}\label{one:eq:pairmap}
 Jh=\frac1{\sqrt2}\sum_{a,b=1}^N\iint(D\otimes D'\,h)_{ab}(x,y)\,
      [O_a(x)O'_b(y)]^\circ\Omega\;d^2x\,d^2y
\end{equation}
for $h$ in the symmetric square of $L^2(\R^2,d^2p;\C^n)$. For smooth $h$ of compact support the integral converges, since $D\otimes D'h$ is rapidly decreasing. By the next proposition $J$ is bounded on these $h$, and it is extended by continuity. Let $H_0$ be
multiplication by $\omega_j(p)+\omega_k(q)$ on this space.

On the torus the momenta run through $(2\pi/w)\Z^2$. Let $\mathfrak L_w$ be the
space of $\C^n$-valued functions on the set $\mathbb P_w$ of those with
$|p|\le p_*+1$, with the sum over $\mathbb P_w$ as inner product, and put
$(D_wh)(x)=(2\pi w)^{-1}\sum_pe^{ip\cdot x}\Delta(p)h(p)$. The points $x$ run through
the mesh, and integrals over $x$ stand for sums with weight $R^{-2}$. Define $D'_w$, the pair map $J_w$ and the free energy
$H_{0,w}$ on the symmetric square of $\mathfrak L_w$ accordingly.

\begin{proposition}\label{one:prop:pairmap}
The map $J$ is bounded. For a cutoff $F$ with support in $(0,b)$
\[
 J^*F(H)J=F(H_0)+U_F .
\]
Here $U_F$ is the compression to symmetric functions of
$\frac12(D\otimes D')^*\,\mathcal U_F\,(D\otimes D')$, and $\mathcal U_F$ satisfies the bounds of
Lemma~\ref{one:lem:connected}. Its momentum space kernel $U_F(P;k,k')$ at total momentum $P$ is smooth and
has compact support. On the torus, for large $w$ and $R\ge R(w)$, the trace norm satisfies
\[
 \big\|J_w^*F(H_{R,w})J_w-F(H_{0,w})\big\|_1\le C_Fw^2 .
\]
\end{proposition}
\begin{proof}
\emph{Connected part on the torus.} An operator with kernel $\mathcal U(X,X')$ between points
$X=(x,y)$ and $X'=(x',y')$ is the integral of
$\mathcal U(X,X')\,|X\rangle\langle X'|$. We have
\[
 \|D_w^*|x,a\rangle\|^2=(2\pi w)^{-2}\sum_{p\in\mathbb P_w}|\Delta(p)^*e_a|^2\le C,
\]
and likewise for $D'_w$. So the trace norm of the connected part is at most
\begin{equation}\label{one:eq:traceL1}
 C\sum\int|\mathcal U_F(x,y;x',y')|\,d^2x\,d^2y\,d^2x'\,d^2y'
 \le C\int e^{-c\sqrt\delta}\le C'w^2,
\end{equation}
with integrals over the torus and the sum over the four indices.

\emph{Free part in the bulk.} Let $\nu^p_{ab}(dE)$ be the spectral measure of $H$ between $O_a\Omega$ and $O_b\Omega$ in the fiber of momentum $p$, normalized such that for almost every $p$ and all integers $t\ge0$
\[
 \int e^{-tE}\,\nu^p_{ab}(dE)=\int e^{ip\cdot x}\langle O_a\Omega,e^{-tH}O_b(x)\Omega\rangle\,d^2x .
\]
The right side is analytic in $p$ by Lemma~\ref{one:lem:pins}. For $a=b$ the measure is positive, and its total mass is the right side for $t=0$, hence bounded. By Cauchy--Schwarz the total variation of all $\nu^p_{ab}$ is bounded. The tests in $O_a$ live at times
of at least $c_0$. So $O_a\Omega$ is $e^{-(c_0/2)H}$ applied to a vector of the same kind, and also $\int e^{c_0E}\,\nu^p_{aa}(dE)$ is bounded. No mass escapes to infinity. Polynomials in $e^{-E}$ are dense in the continuous functions that vanish at infinity. Hence $\nu^p_{ab}$ extends to all $p$, continuously
in the weak sense for bounded continuous functions of $E$. By translation invariance
\[
 \nu^p_{ab}(dE)
 =(2\pi)^2\Big\{\sum_j\overline{\Phi_{ja}(p)}\,\Phi_{jb}(p)\,
   \delta_{\omega_j(p)}(dE)+\rho^p_{ab}(dE)\Big\}
\]
for almost every $p$, where $\rho^p$ belongs to heavy states and lives on energies of at least
$M_*$. By continuity, also of the $\Phi_{ja}$ and $\omega_j$, the formula and this support property hold for all $p$. The formulas for $O'_a$ and for the mixed pairs $O_a,O'_b$
follow by time translation. In momentum space $\mathcal K_F$ is the integral of $F(E+E')$ against the products of these measures. Apply the dressing. A
contribution of a heavy state has total energy at least $M_*+m>b$ and is removed by
$F$. What remains is $\zeta(p)^2\zeta(q)^2F(\omega_j(p)+\omega_k(q))$, once for the direct
term and once, with the two particles exchanged, for the other term. On the support of $F$ the
cutoffs $\zeta$ are one. On symmetric functions the two terms are equal, and the factor
$\frac12$ gives $F(H_0)$.

With $F=1$ the same formula bounds the free part of $J^*J$, since the total variations are
bounded. The connected part of $J^*J$ is bounded because its kernel decays exponentially
in the relative positions. So $J$ is bounded. The kernel of $U_F$ in momentum space is, after removal
of the delta function of the total momentum, the Fourier transform of $\mathcal U_F$ in the
relative positions, multiplied by $\Delta,\Delta'$ and their adjoints. Hence it is smooth
with compact support.

\emph{Free part on the torus.} It is diagonal in the momenta. For integers
$0\le t\le1+\sqrt w$ put
\[
 g^w_t(p)=\int e^{ip\cdot x}
   \langle O_a\Omega_{R,w},e^{-tH_{R,w}}O_b(x)\Omega_{R,w}\rangle\,d^2x ,
\]
where $\Omega_{R,w}$ is the Perron vector and the integral is over the torus, and let $g_t(p)$ be its bulk counterpart. For $|x|_\infty\le w/4$ the
densities of the spins involved on the cylinder and in the bulk have the quotient
$1+O(e^{-cw})$, by the proof of \cite[Lemma~4.2]{Goel211}, and the bulk moments
converge as $R\to\infty$, uniformly in these $x$ \cite[Theorem~2.1]{Goel211}. In the limit the integrand has a gradient that is bounded uniformly in $t$ and $p\in\mathbb P_w$, because derivatives act on the tests. So the sum over the mesh differs from the integral by $O(w^2/R)$. The remaining $x$ contribute
$O(e^{-cw})$ in both cases, by Lemma~\ref{one:lem:pins}. Hence
$|g^w_t(p)-g_t(p)|\le Ce^{-cw}$ for $R\ge R(w)$, uniformly in these $t$ and in
$p\in\mathbb P_w$. The same holds for all pairs from the functionals $O_a,O'_b$. On the torus the $O'_b$ are treated as further elements of $\mathfrak P$, and the relation by time translation is used in the limit only. Take the polynomial of Lemma~\ref{one:lem:filter} with $l=1$ and
$N=\lfloor\sqrt w\rfloor$. In its monomials we replace the products
$g^w_t(p)g^w_t(q)$ by the bulk ones at a cost of $C^{1+N}e^{-cw}$. The remainder
costs $Ce^{-cw^{1/4}}$, because the spectral measures at fixed momentum,
weighted with $e^{-E}$, have bounded total variation. So each diagonal block of the free part differs
from $F(\omega_j(p)+\omega_k(q))$ by a negligible amount. There are $O(w^4)$
blocks of bounded size.
\end{proof}

\subsection{The products exhaust the even states}
\begin{theorem}\label{one:thm:exhaust}
Let $G,F_3$ be cutoffs with supports in $(0,b)$ and values in $[0,1]$, with $G=1$ on the
support of $F_3$. Put $X_w=G(H_{R,w})J_w$. For large $w$ and $R\ge R(w)$
\[
 \Tr\Big(F_3(H_{R,w})\,\big|1-X_wX_w^*\big|\,F_3(H_{R,w})\Big)\le Cw^2 ,
\]
where the trace is over the even states orthogonal to the vacuum.
\end{theorem}
\begin{proof}
Proposition~\ref{one:prop:pairmap} for $G^2$ gives $X_w^*X_w=G^2(H_{0,w})+U$ with
$\|U\|_1\le Cw^2$. Since $G^2\le1$, we have $X_w^*X_w-1\le U$. Take the trace over the positive spectral subspace of $X_w^*X_w-1$. So the positive part of
$X_w^*X_w-1$ has trace at most $\|U\|_1$. The positive part of $X_wX_w^*-1$
has the same trace. The same proposition for $F_3^2=F_3^2G^2$ gives
\[
 \Tr F_3^2(H_{R,w})X_wX_w^*=\Tr J_w^*F_3^2(H_{R,w})J_w
 =\Tr F_3^2(H_{0,w})+O(w^2).
\]
The last trace is over symmetric functions. It equals
\[
 \frac12\sum_{p,q}\sum_{j,k}F_3^2\big(\omega_j(p)+\omega_k(q)\big)
 +\frac12\sum_p\sum_jF_3^2\big(2\omega_j(p)\big),
\]
and the second sum is $O(w^2)$. By Corollary~\ref{one:cor:evencount} the first sum is
$\Tr F_3^2(H_{R,w})$ up to $O(w^2)$. Hence
$\Tr F_3(1-X_wX_w^*)F_3=O(w^2)$. Finally
$|1-X_wX_w^*|=(1-X_wX_w^*)+2(X_wX_w^*-1)_+$ and $F_3\le1$.
\end{proof}

\subsection{Comparison with infinite volume}
An \emph{even local functional} is an even bounded Lipschitz function of finitely many
smears with compact support at positive times, minus its mean in the law under consideration, in the bulk or on the torus. The same convention holds for $[\,\cdot\,]^\circ$. Let $v(z)$ be its translate by $z\in\R^2$. On the
lattice $z$ is rounded to the mesh. In the limit this rounding changes $v(z)\Omega$ by $O(1/R)$ in norm, uniformly in $z$, since $v$ is a Lipschitz function of smears.

\begin{proposition}\label{one:prop:localpair}
Let $v,v'$ be even local functionals and $F$ a cutoff with support in $(0,b)$. In the bulk, and on
the torus for large $R,w$,
\[
 \big|\big\langle[O_a(x)O'_b(y)]^\circ\Omega,F(H)\,v\,\Omega\big\rangle\big|
 \le C_ve^{-c\sqrt{\max(|x|,|y|)}} .
\]
For $z,z'\in[-w/8,w/8]^2$ the matrix elements of $F(H)$ and of $F(H)JJ^*F(H)$
between $v(z)\Omega$ and $v'(z')\Omega$ differ from those on the torus by at most
$C_kw^{-k}$ for every $k$, if $w$ is large and $R\ge R(w)$. The constants depend on $v,v'$ and not on $z,z'$.
\end{proposition}
\begin{proof}
For $F(E)=e^{-tE}$ the pairing is a covariance of three functionals at
the positions $0,x,y$. Two groups of these points have distance at least
$\frac12\max(|x|,|y|)$. If $0$ is alone, Lemma~\ref{one:lem:pins} bounds the
covariance. If $x$ or $y$ is alone, the functional there is odd, so its mean is zero, and
Lemma~\ref{one:lem:pins} applies again. The mean of $v$ is zero. This gives the bound
$Ce^{-c\max(|x|,|y|)}$ uniformly in $t$. Pass to cutoffs as in the proof of
Lemma~\ref{one:lem:connected}.

The matrix elements of $F(H)$ are treated like the free part on the torus in Proposition~\ref{one:prop:pairmap}: all
functionals and their time translates by at most $\sqrt w$ lift to a box with
spans at most $2w/3$. This gives a negligible error. For the second operator let
$\kappa_{ab}(x,y)$ be the pairing of the first claim with $v(z)$ in place of $v$, and $\kappa'$ the one with
$v'(z')$. The matrix element is
\[
 \tfrac12\big\langle(D\otimes D')^*\kappa,\,\mathsf S\,(D\otimes D')^*\kappa'\big\rangle ,
\]
where $\mathsf S$ is the projection on symmetric functions. Hence it is the integral of
$\overline{\kappa}\,\kappa'$ against kernels of convolution, products of the Fourier
transforms of $\Delta\Delta^*$, $\Delta'\Delta'^*$ and $\Delta\Delta'^*$. These are rapidly
decreasing functions of the relative positions, because $\Delta,\Delta'$ are smooth with compact support. By Poisson
summation the kernels on the torus are their periodic sums. The functions $\kappa,\kappa'$ are
negligible unless $x,y$ lie within $w/16$ of $z$, or of $z'$. For these positions
$\kappa$ on the torus differs from $\kappa$ in the bulk by a negligible amount
if $R\ge R(w)$, by the argument just given. This includes the means that are subtracted, by the proof of \cite[Lemma~4.2]{Goel211}. By translation invariance on the mesh $\kappa$ depends on $x-z,y-z$ only, so $R(w)$ does not depend on $z$. In the limit $\kappa$ and $\kappa'$ have
bounded derivatives in $x,y$, because these act on the smooth tests in $O_a$ and $O'_b$. The lattice functions converge to them uniformly for the positions considered. So the sums over the mesh converge to the integrals. The remaining error comes from the periodic sums and from relative positions
of order $w$. It is at most $C_kw^{-k}$.
\end{proof}

Nothing in this appendix uses a small coupling or a sign of the interaction. The
even states that the products do not exhaust are limited to a bounded number per unit
area. Even particles with masses in $[2m,4m)$ would be among them.

\section{Infinite volume and scattering}\label{one:sec:scatter}

Fix $b<4m$ and the pair map $J$ of Section~\ref{one:sec:pairmap}. It is built from the finitely many odd shells below
$M_*$, where $b-m<M_*<3m$. Let $\cH_1^*\subset\cH_1$ be the space of these shells and $\omega$ the energy on it. So $J$ acts on
$\Sym^2\cH_1^*$ and $H_0$ is the free pair energy. The \emph{thresholds} are the finitely many sums below $b$ of two odd masses. Let
$G,F_3$ be cutoffs with supports in $(0,b)$ and values in $[0,1]$, with $G=1$ on $\supp F_3$. Put $F=G^2$ and $X=G(H)J$. All operators act on the even
subspace orthogonal to the vacuum.

\subsection{Fibers}\label{one:sec:fibers}
Everything commutes with spatial translations. We decompose over the total
momentum $P\in\R^2$ and write $A(P)$ for the fibers of an operator $A$.
In $(\Sym^2\cH_1^*)(P)$ a vector is a function of the relative momentum $k$,
with particle momenta $P/2\pm k$. On the channel of masses $m_i,m_j$ the
operator $H_0(P)$ is multiplication by
$\lambda_{ij}(P,k)=(m_i^2+|P/2+k|^2)^{1/2}+(m_j^2+|P/2-k|^2)^{1/2}$.
Its gradient in $k$ is the difference of the two velocities. It vanishes at
one point only, a nondegenerate minimum with value
$((m_i+m_j)^2+|P|^2)^{1/2}$. In particular $H_0(P)$ is purely absolutely
continuous.

By Proposition~\ref{one:prop:pairmap}, $J^*\varphi(H)J=\varphi(H_0)+U_\varphi$ for every cutoff $\varphi$ with support in $(0,b)$. The fiber $U_\varphi(P)$ has a kernel $U_\varphi(P;k,k')$ that is smooth in all variables and has
compact support in $k,k'$. In particular $U_\varphi(P)$
is trace class with trace norm bounded on bounded sets of $P$. Moreover
\begin{equation}\label{one:eq:almostiso}
 X^*X=F(H_0)+U_F\le 1+U_F ,\qquad F=G^2 .
\end{equation}

By the proof of \cite[Lemma~5.2]{Goel211}, which works on every compact interval of positive masses, the part of the representation with mass in such an
interval is $L^2(\R^2,dP;\mathcal K)$, where the mass operator $M$
acts on $\mathcal K$ alone and $H(P)=(M^2+|P|^2)^{1/2}$.

A Poincar\'e invariant subspace of this part is determined by its fibers at almost every $P$ in any given ball $B$. Indeed let $\mathcal V_1,\mathcal V_2$ be two such subspaces whose fibers agree for almost every $P\in B$, and let $\mathcal W$ be the orthogonal
complement of $\mathcal V_1\cap\mathcal V_2$ in $\mathcal V_1$. It is Poincar\'e invariant. Since $\one_B(\mathbf P)\mathcal V_1=\one_B(\mathbf P)\mathcal V_2$ lies in $\mathcal V_1\cap\mathcal V_2$, we have $\one_B(\mathbf P)\mathcal W=0$. So the joint spectral
measure of $(H,\mathbf P)$ on $\mathcal W$ vanishes on the set of all $(E,P)$ with $P\in B$, and by invariance on the images of this set under all Lorentz transformations. Every point $(E,P)$ with $E>|P|$ has a boosted image with momentum in the interior of $B$. So the interiors of the
images cover all these points, and countably many of them suffice. Hence $\mathcal W=0$ and $\mathcal V_1\subset\mathcal V_2$. In the same way $\mathcal V_2\subset\mathcal V_1$.

\subsection{Finite trace per unit area}\label{one:sec:trace}
\begin{proposition}\label{one:prop:traceclass}
The fibers $B(P)$ of $B=F_3(H)(1-XX^*)F_3(H)$ are trace class for almost
every $P$, and $\int\|B(P)\|_1\,dP<\infty$.
\end{proposition}
\begin{proof}
$B(P)=0$ for $|P|>b$. Since $F_3G=F_3$, we have $B=F_3^2(H)-F_3(H)JJ^*F_3(H)$. First consider the negative part. Since $X$ and $X^*$
have the same singular values, \eqref{one:eq:almostiso} gives
$\Tr(XX^*-1)_+(P)=\Tr(X^*X-1)_+(P)\le\|U_F(P)\|_1$. As
$B\ge-F_3(XX^*-1)_+F_3$, this bounds the trace of $B(P)_-$.

For the positive part suppose $\int\Tr B(P)_+\,dP>\kappa$. Then there are $n$
and measurable fields $e_1,\dots,e_n$, orthonormal or zero at each $P$, with
values in the positive spectral subspace of $B(P)$ and
$\sum_i\int\langle e_i,Be_i\rangle dP>\kappa$. Take the lattice
$\Lambda=a\Z^2$ with $a=\pi/(2b)$. The ball $|P|\le b$ lies in one cell of the dual
lattice. Put $v_i=(a/2\pi)\int^\oplus e_i(P)\,dP$. The Gram matrix of the
translates $\{U(x)v_i:x\in\Lambda,\,i\le n\}$ is a compression of a projection.
So the map $\Xi$ with these columns satisfies $\Xi^*\Xi\le1$, and per lattice
point the columns contribute
$\sum_i\langle v_i,Bv_i\rangle>(a/2\pi)^2\kappa$.

Given $\eta>0$, approximate each $v_i$ within $\eta$ by an even local functional as in
Proposition~\ref{one:prop:localpair}. On the torus its mean is taken in the law of the torus. Use the $N=n(w/(4a)+O(1))^2$ translates in
$[-w/8,w/8]^2$. As in \cite[(5.2)]{Goel211}, and since the Hilbert--Schmidt norm of $\Xi$ on these columns is at most $N^{1/2}$, replacing the columns changes
$\Xi^*T\Xi$ by at most $3\eta N$ in trace norm for every contraction $T$ and
$\eta\le1$. Put the approximating columns on the torus of dyadic side $w$ at a finite scale $R$ and call the map
$\Xi_w$. The entries of the Gram matrix $\Xi_w^*\Xi_w$ converge to those in infinite volume up to $C_\eta e^{-cw}$ as
$R\to\infty$, by the proof of \cite[Lemma~4.2]{Goel211} and by \cite[Theorem~2.1]{Goel211}, and, with $B_w=F_3(H_{R,w})(1-X_wX_w^*)F_3(H_{R,w})$, the entries of $\Xi_w^*B_w\Xi_w$ converge to the corresponding entries for $B$ in infinite volume up to $C_\eta w^{-5}$, by Proposition~\ref{one:prop:localpair}. Here $R$ is chosen after $w$, $\eta$ and $n$, so large that all $N^2$ entries have these errors and Theorem~\ref{one:thm:exhaust} holds. Both total errors are at most $N^2C_\eta w^{-5}=o(1)$. Let
$B'_w=F_3(1-X_wX_w^*)_+F_3$. Then $B_w\le B_w'\le1$, and $\Tr B'_w\le Cw^2$ by Theorem~\ref{one:thm:exhaust} if $R$ is large. So
\[
 \Tr\Xi_w^*B_w\Xi_w\le\Tr B'_w+\Tr(\Xi_w^*\Xi_w-1)_+
 \le Cw^2+3\eta N+o(1).
\]
Here we used $\Tr\Xi_w^*B'_w\Xi_w=\Tr (B'_w)^{1/2}\Xi_w\Xi_w^*(B_w')^{1/2}$ and that
$\|(A+E-1)_+\|_1\le\|E\|_1$ if $A\le1$. Altogether
\[
 (w/4a)^2(a/2\pi)^2\kappa\le Cw^2+(3+3\|B\|)\eta N+o(w^2).
\]
Divide by $w^2$, let $w\to\infty$ and then $\eta\to0$ with $n$ fixed. This
bounds $\kappa$ by a constant that depends only on $C$.
\end{proof}

\subsection{The commutator}\label{one:sec:commutator}
\begin{lemma}\label{one:lem:commutator}
Put $\mathsf C=HX-XH_0$. For almost every $P$ there are vectors $c_k(P)$ in the fiber of the
physical space, smooth in $k$ in norm and of compact support, with
$\mathsf C(P)f=\int c_k(P)f(k)\,dk$. The norms of all derivatives are bounded for
$|P|\le b$. In particular $\mathsf C(P)$ is trace class.
\end{lemma}
Here $k$ includes the finite channel and spin indices of $(\Sym^2\cH_1^*)(P)$.
\begin{proof}
The functions $E^jF(E)$, $j=0,1,2$, are cutoffs with support in $(0,b)$. Write $U_j$ for the
operator $U_\varphi$ with $\varphi(E)=E^jF(E)$. Since $X=G(H)J$ and $F=G^2$,
\begin{align*}
 \mathsf C^*\mathsf C&=J^*H^2F(H)J-J^*HF(H)J\,H_0-H_0\,J^*HF(H)J+H_0\,J^*F(H)J\,H_0\\
     &=U_2-U_1H_0-H_0U_1+H_0U_0H_0 ,
\end{align*}
because the four free terms are $\pm H_0^2F(H_0)$ and cancel. The momentum cutoff in $J$ makes all products
with $H_0$ bounded. By Section~\ref{one:sec:fibers} the operator $\mathsf C(P)^*\mathsf C(P)$ has a smooth kernel $\kappa_P(k,k')$ of compact support,
with derivatives bounded for $|P|\le b$. We regard it as a kernel on all of $L^2$ in $k$ and the channels, by composing $\mathsf C(P)$ with the projection on symmetric functions. It is of positive type, so
$\kappa_P(k,k')=\langle c_k,c_{k'}\rangle$ with $c_k$ the limits of $\mathsf C(P)$, composed with this projection, applied to approximate delta functions at $k$. The $c_k$ have the symmetry of $\Sym^2\cH_1^*$. The limits
exist in norm, also after differentiation, since all scalar products converge. This gives the first assertions.

Let $\chi$ be a smooth function of compact support that equals one on the support of $c_k$. Then
\[
 \mathsf C(P)f=\int\big((1-\Delta_k)c_k\big)\,\big((1-\Delta_k)^{-1}f\big)(k)\,dk .
\]
The operator $f\mapsto\int((1-\Delta_k)c_k)f(k)\,dk$ is Hilbert--Schmidt, and one may insert $\chi$ in it. So is
$\chi(k)(1-\Delta_k)^{-1}$, because $(1+|y|^2)^{-1}$ is square integrable in two dimensions. Hence $\mathsf C(P)$ is trace class.
\end{proof}

\subsection{The absolutely continuous part}\label{one:sec:ac}
\begin{proposition}\label{one:prop:ac}
Let $\mathsf J$ be a compact set of energies on which $F_3=1$. For almost every $P$ the
limits
\[
 W_\pm(P)=\operatorname*{s-lim}_{t\to\pm\infty}e^{itH(P)}X(P)e^{-itH_0(P)}
\]
exist, and both map $\one_{\mathsf J}(H_0(P))(\Sym^2\cH_1^*)(P)$ isometrically onto the
absolutely continuous subspace of $H(P)$ with energies in $\mathsf J$.
\end{proposition}
\begin{proof}
$\mathsf C(P)$ is trace class and $H_0(P)$ is absolutely continuous. Pearson's theorem
\cite{Pearson}, \cite[Theorem XI.7]{RS3}, applied on the direct sum of the two spaces, gives the limits. Applied to
$X^*H-H_0X^*=\mathsf C^*$ it also gives the limit of $e^{itH_0}X^*e^{-itH}$ on
the absolutely continuous subspace of $H(P)$. By \eqref{one:eq:almostiso}
\[
 \|Xe^{-itH_0}f\|^2=\langle f,F(H_0)f\rangle+
 \langle e^{-itH_0}f,U_Fe^{-itH_0}f\rangle\longrightarrow\|f\|^2
\]
for $f$ with energies in $\mathsf J$, since $U_F(P)$ is compact. The intertwining
relation puts the range into the absolutely continuous subspace.

For the converse let $\xi$ be a vector in that subspace with energies in $\mathsf J$ and
$\xi_t=e^{-itH}\xi$. Then $\xi_t\to0$ weakly and $F_3\xi_t=\xi_t$. Since
$B(P)$ is compact,
$\|\xi\|^2-\|X^*\xi_t\|^2=\langle\xi_t,B\xi_t\rangle\to0$. Hence
\[
 \|\xi_t-XX^*\xi_t\|^2\le\|\xi\|^2-2\|X^*\xi_t\|^2+\|X^*\xi_t\|^2
 +\langle X^*\xi_t,U_FX^*\xi_t\rangle\longrightarrow0,
\]
because $X^*\xi_t\to0$ weakly as well. Let $f$ be the limit of $e^{itH_0}X^*\xi_t$ as $t\to\pm\infty$. By intertwining
$f$ has energies in $\mathsf J$, and $\|\xi-e^{itH}Xe^{-itH_0}f\|\to0$. So $\xi=W_\pm f$.
\end{proof}

\subsection{The remaining spectrum}\label{one:sec:singular}
\begin{proposition}\label{one:prop:singular}
On masses below $b'<b$ the singular part of the mass operator in the even
sector is a sum of mass shells of finite multiplicity. Their masses can
accumulate only at thresholds. There is no singular continuous mass spectrum.
\end{proposition}
\begin{proof}
Let $E_s$ project on the singular subspace of $M$. It acts on $\mathcal K$. Let
$K\subset[2m,b']$ be a compact interval without thresholds and $E_K=\one_K(M)$. Choose
$\rho>0$ so small and the cutoffs such that $F_3=1$ at the energies
$(\mu^2+|P|^2)^{1/2}$, $\mu\in K$, $|P|\le\rho$. We show that
$Q=X^*E_sE_K$ satisfies
\begin{equation}\label{one:eq:Qhs}
 \operatorname*{ess\,sup}_{|P|\le\rho}\|Q(P)\|_{\rm HS}<\infty .
\end{equation}
Then Proposition~\ref{one:prop:traceclass} and
\[
 \Tr E_sE_K(P)=\Tr E_sE_KB(P)E_sE_K+\|Q(P)\|_{\rm HS}^2
\]
show that the left side is integrable over $|P|\le\rho$. It is the dimension of
$E_sE_K\mathcal K$, independent of $P$, so it is finite. This proves the
proposition on $K$. The thresholds are finitely many points. A singular continuous measure does not charge them, and
the multiplicity of an eigenvalue at a threshold is bounded at the end of the proof.

Fix $P$ such that Proposition~\ref{one:prop:traceclass} and Lemma~\ref{one:lem:commutator} apply, omit it from the notation and identify $E_sE_K\cH(P)$ with
$L^2(d\nu;\ell^2)$, where $\nu$ is a singular measure on the compact
interval $K'$ of energies and $H$ is multiplication by $E$. If necessary the values lie in subspaces of
$\ell^2$ depending on $E$. For a vector $c$ in the fiber let $c(E)$ be the value at $E$ of its projection $E_sE_Kc$. So $\int|c(E)|^2d\nu(E)\le\|c\|^2$. From $X^*H-H_0X^*=\mathsf C^*$ we get
\begin{equation}\label{one:eq:Qeq}
 QH-H_0Q=\mathsf C^*E_sE_K,\qquad (\mathsf C^*\xi)(k)=\langle c_k,\xi\rangle .
\end{equation}

\emph{Off shell.} Let $I\subset K'$ be an interval. On relative momenta with $\lambda(k)$ at
positive distance from $I$,
\begin{equation}\label{one:eq:offshell}
 (Q\xi)(k)=\int_I\frac{\langle c_k(E),\xi(E)\rangle}{E-\lambda(k)}\,d\nu(E)
 \qquad(\xi\in\one_I(H)E_sE_K\cH).
\end{equation}
Indeed the right side solves \eqref{one:eq:Qeq} there. The difference of two solutions intertwines
$H$ on $I$ with $H_0$ on a disjoint closed set of energies, so it vanishes.

\emph{On shell.} Near $K'$ use, on each channel with threshold below $K$, the coordinates
$(\lambda,\theta)$ with $\lambda=\lambda_{ij}(k)$ and an angle $\theta$. They are smooth with bounded Jacobians,
since $K$ contains no threshold. For a smooth function $g(\theta)$ let $c_\lambda$ be the integral over $\theta$ of
$c_k$ against $g$ and the square root of the Jacobian. This is a smooth curve in $\cH(P)$, and by
Cauchy--Schwarz the pairing of $Q\xi$ with $g$ has square integral in $\lambda$ at most $C\|\xi\|^2$. Let $I$ be the part in $K'$ of an interval of length
$\epsilon$ with center $\lambda_0\in K'$, with $\epsilon$ so small that $[\lambda_0,\lambda_0+2\epsilon]$ stays in the range of these coordinates, and put $\xi=\one_I(H)E_sE_Kc_{\lambda_0}$. For
$\lambda\in[\lambda_0+\epsilon,\lambda_0+2\epsilon]$ the values $E-\lambda$ on $I$ have one sign and size between
$\epsilon/2$ and $5\epsilon/2$. Replacing $c_\lambda$ by $c_{\lambda_0}$ in \eqref{one:eq:offshell} costs at most
$(2/\epsilon)\cdot2\epsilon\,C\|\xi\|$. Hence the pairing is at least
$2\|\xi\|^2/(5\epsilon)-C\|\xi\|$ in absolute value on an interval of length $\epsilon$, and
\[
 \sqrt\epsilon\,\Big(\frac{2\|\xi\|^2}{5\epsilon}-C\|\xi\|\Big)\le C\|\xi\|,
 \qquad\text{so}\qquad \int_I|c_{\lambda_0}(E)|^2d\nu(E)=\|\xi\|^2\le C\epsilon .
\]
The curve is continuously differentiable with values in $L^2(d\nu;\ell^2)$. So for $\nu$-almost every $E$ the function
$\lambda\mapsto c_\lambda(E)$ has an absolutely continuous version with square integrable derivative. This defines
$c_E(E)$, and
\[
 \int_I|c_E(E)-c_{\lambda_0}(E)|^2d\nu(E)\le
 \epsilon\int_I\!d\lambda\int_I|\partial_\lambda c_\lambda(E)|^2d\nu(E)\le C\epsilon^2 .
\]
Thus the measure $|c_E(E)|^2d\nu(E)$ on $K'$ gives mass at most $C\epsilon$ to each
small interval of length $\epsilon$ with center in $K'$. Every set of Lebesgue measure zero in $K'$ can be covered by such intervals with arbitrarily small total length. It is absolutely continuous with respect to Lebesgue measure
and also with respect to the singular measure $\nu$. So it is zero, and $c_E(E)=0$ for
$\nu$-almost every $E$. Letting $g$ run through an orthonormal basis of
smooth functions of $\theta$, we obtain $c_{(E,\theta)}(E)=0$ for almost all $(E,\theta)$.

\emph{Hilbert--Schmidt bound.} Define an operator $Q'$ by the kernel
$c_k(E)/(E-\lambda(k))$. Hardy's inequality on both sides of the zero $\lambda=E$ gives, near $K'$,
\[
 \iint\!d\theta\,d\nu(E)\int\frac{|c_{(\lambda,\theta)}(E)|^2}{(\lambda-E)^2}\,d\lambda
 \le C\int\!d\theta\int\!\big(\|\partial_\lambda c_{(\lambda,\theta)}\|^2+\|c_{(\lambda,\theta)}\|^2\big)d\lambda<\infty .
\]
Here the integrals over $\nu$ on the right side are at most the squared norms in $\cH(P)$, whatever the multiplicity of $H$ is.
At all other relative momenta $|\lambda(k)-E|$ is bounded below. So $Q'$ is Hilbert--Schmidt, uniformly for
$|P|\le\rho$ by Lemma~\ref{one:lem:commutator}. It solves \eqref{one:eq:Qeq}. The difference $Q-Q'$ is bounded and intertwines a
singular with an absolutely continuous operator. The spectral measure of $(Q-Q')\xi$ is absolutely continuous with respect to $\nu$ and to
Lebesgue measure, hence zero. Thus $Q=Q'$, which proves \eqref{one:eq:Qhs}.

\emph{At a threshold.} It remains to bound the multiplicity of an eigenvalue $\mu_0$ of $M$ that is a threshold. Choose $\rho>0$ and the cutoffs
such that $F_3=1$ near the energies $E_0(P)=(\mu_0^2+|P|^2)^{1/2}$ for $|P|\le\rho$, and fix $P$ in this ball with $B(P)$ trace class for which Lemma~\ref{one:lem:commutator} applies. Let
$\mathcal N$ be the eigenspace in the fiber, with projection $E_{\mathcal N}$, and put
$Q_{\mathcal N}=X^*E_{\mathcal N}$. As in \eqref{one:eq:Qeq}, for $\xi\in\mathcal N$
\[
 (Q_{\mathcal N}\xi)(k)=\frac{\langle c_k,\xi\rangle}{E_0-\lambda(k)}\quad\text{almost everywhere,}
\]
and this is square integrable. On a channel with threshold $\mu_0$ we have $|\lambda(k)-E_0|\asymp|k-k_0|^2$ near the minimum $k_0$. Neither
$|k|^{-4}$ nor $|k|^{-2}$ is integrable at zero in two dimensions.
So $\langle c_{k},\xi\rangle$ and its gradient vanish at $k_0$ for every $\xi\in\mathcal N$, and by smoothness in norm
$\|E_{\mathcal N}c_k\|\le C|k-k_0|^2$. On the other channels square integrability gives $\langle c_k,\xi\rangle=0$ where $\lambda(k)=E_0$, and Hardy's inequality
applies to $E_{\mathcal N}c_k$ as before. So $Q_{\mathcal N}$ is Hilbert--Schmidt. Since
$E_{\mathcal N}=E_{\mathcal N}B(P)E_{\mathcal N}+Q_{\mathcal N}^*Q_{\mathcal N}$, the dimension of $\mathcal N$ is finite.
\end{proof}

\subsection{The wave operators are those of Haag and Ruelle}\label{one:sec:HR}
We first extend \cite[Proposition~5.4]{Goel211} from shells below $2m$ to all odd shells below $3m$. Use odd polynomials $B$ in
that construction. The proof there uses the mass range in three places. First, the momentum transfer of
$B_t$ must meet the spectrum of $B\Omega$ only on the chosen shell. For odd $B$ only the odd spectrum matters, and there the shells below $3m$ are isolated. Second, the vectors
$B_t\Omega$ must be dense in the shell. They are, since the odd parts of local polynomials applied to $\Omega$ are dense in the odd space. Third, one needs the pair identity
\cite[(5.4)]{Goel211}, that $B_{i,t}^*B_{j,t}\Omega$ is a multiple of $\Omega$. This vector is even, and its transfer $k-l$ is a difference of two transfers near odd
shells below $3m$. Here $k\cdot l=k^0l^0-\mathbf k\cdot\mathbf l$ and $k^2=k\cdot k$. For future timelike $k,l$ one has $k\cdot l\ge\sqrt{k^2}\sqrt{l^2}$. So $(k-l)^2\le(\sqrt{k^2}-\sqrt{l^2})^2<(2m)^2$ for transfers sufficiently close to the shells. An even vector orthogonal to $\Omega$ has mass at least $2m$, so only the vacuum remains. So the common mass interval in that proof may have any length less than $2m$.
All other steps, in particular the rapid decay of commutators for disjoint velocities and the proof of Poincar\'e covariance, use only the shapes of the shells. We write
$\Omega^{\rm HR}_\pm$ for the resulting Poincar\'e covariant isometries from the symmetric Fock space over the space $\cH_1$ of all odd shells below $3m$. On the shells below $2m$ they are the maps of \cite{Goel211}, since the limits depend only on the one-particle vectors $B_{i,t}\Omega$ and not on the choice of the operators. Indeed, if $\tilde B_{1,t}\Omega=B_{1,t}\Omega$, then $(B_{1,t}-\tilde B_{1,t})B_{2,t}\Omega$ is equal to $B_{2,t}(B_{1,t}-\tilde B_{1,t})\Omega=0$ up to $O_N(|t|^{-N})$, because the velocities are disjoint.

\paragraph{Groups of fields.}
Write $\tilde\phi(k)$, $k=(e,p)$, for the Fourier transform of the Wightman field, normalized to add energy $e$ and momentum $p$. Let two groups of $r_1$ and $r_2$ fields be
given, where $r_1$ and $r_2$ are odd, with total transfers $K_i=(E_i,P_i)$. For a Schwartz function $\mathcal M$ of all transfers put
\[
 \Phi_{12}(\mathcal M)=\int\mathcal M(k)\,\tilde\phi(k_1)\cdots\tilde\phi(k_{r_1})\,
     \tilde\phi(k_{r_1+1})\cdots\tilde\phi(k_{r_1+r_2})\,\Omega\,dk ,
\]
and let $\Phi_{21}(\mathcal M)$ be the same with the second group on the left of the first. Both norms are bounded by a fixed Schwartz seminorm
of $\mathcal M$, since the squared norms are values of tempered Wightman distributions. Let $\omega_1,\omega_2$ be the energy functions of two odd shells and
\[
 \mathcal M_t(k)=\mathcal M(k)\,e^{it(E_1-\omega_1(P_1))+it(E_2-\omega_2(P_2))} .
\]

\begin{lemma}\label{one:lem:swap}
Suppose $\mathcal M$ vanishes unless $P_i$ lies in a compact set $S_i$, and the velocity sets $V_i=\nabla\omega_i(S_i)$ are
disjoint. Then $\|\Phi_{12}(\mathcal M_t)-\Phi_{21}(\mathcal M_t)\|=O_N(|t|^{-N})$ for every $N$.
\end{lemma}
\begin{proof}
In position space use a common translation $z_i\in\R^3$ for each group and differences $\zeta$ within the groups. The Fourier phase of $\mathcal M_t$ is stationary in $K_1,K_2$
only if $z_i\in t(1,V_i)$. Away from the $\varepsilon|t|$-neighborhoods of these sets, and for $|\zeta|\ge\varepsilon|t|$, repeated
integration by parts bounds the test function by $C_N(1+|t|+|z|+|\zeta|)^{-N}$, with all derivatives. After a smooth cutoff on the scale $|t|$ this part has Schwartz seminorms
$O_N(|t|^{-N})$, and so have its contributions to $\Phi_{12}$ and $\Phi_{21}$. On the rest every point of the first group and every point of the
second have time difference at most $C\varepsilon|t|$ and spatial distance at least $(\operatorname{dist}(V_1,V_2)-C\varepsilon)|t|$. For small $\varepsilon$ they are spacelike separated, and the
two groups commute by locality.
\end{proof}

This lemma lets us use the spectrum on either group. In $\Phi_{12}$ the second group acts on the vacuum, in $\Phi_{21}$ the first one does. In both cases it consists of an odd number of fields, so
it creates only odd states.

\begin{proposition}\label{one:prop:HR}
On $\Sym^2\cH_1^*$ one has $W_\pm=G(H)\Omega^{\rm HR}_\pm$, with upper sign for $t\to+\infty$. In particular $W_\pm=\Omega^{\rm HR}_\pm$ on vectors with energies where $G=1$.
\end{proposition}
\begin{proof}
Here $W_\pm$ is the strong limit of $e^{itH}Xe^{-itH_0}$. By dominated convergence it exists and has the fibers $W_\pm(P)$. We compute it on a dense set.
Both sides are bounded and linear, and both vanish on functions supported where a one-particle energy exceeds $b-m$. For $W_\pm$ this follows from
$\|Xe^{-itH_0}f\|^2\to\langle f,F(H_0)f\rangle$. So we may take momenta where the cutoff $\zeta$ in the dressing is one, and the symmetrization of $h_1\otimes h_2$, where $h_i$ is a packet on the shell of a single mass with energy function $\omega_i$, with values in the multiplicity space of this mass, with smooth momentum
profile of compact support $S_i$, the velocity sets are disjoint, and $h_i=B_{i,t}\Omega$ for some Haag--Ruelle operators as above with the same velocity sets. Such vectors do have smooth momentum profiles:
the generators of boosts act on the Schwartz tests in $B_{i,t}$, so the boost argument in the proof of Lemma~\ref{one:lem:span} applies. They span a dense set.

\emph{The multiplier.} In this proof we use the formula \eqref{one:eq:pairmap} for $J$ also on $h_1\otimes h_2$ and on $h_2\otimes h_1$ separately. Their mean is the symmetrization. The functionals $O_a$ are sums of products of smears in disjoint time slabs, and all fields of the second factor $O'_b$ of a
pair lie at larger times than those of the first. So the pair is a sum of terms with fields at times $0<\tau_1<\dots<\tau_n$, with fixed positive lower bounds on $\tau_1$ and on all differences. The fields of the first factor come first. By
the reconstruction theorem such a vector is an integral over the times of products of fields at time zero, smeared in space, with a factor $e^{-(\tau_l-\tau_{l-1})H}$, $\tau_0=0$, in front of the $l$th field. Let $\theta$ be smooth, equal to one on $[-\frac12,\infty)$ and to zero on
$(-\infty,-1]$. Since $H\ge0$, each factor is $\psi_\tau(H)$ with the Schwartz function $\psi_\tau(s)=e^{-\tau s}\theta(s)$, that is, an integral of $e^{iuH}$ against a Schwartz function of $u$. So the vector is $\Phi_{12}$ with the Schwartz multiplier
\[
 \int\prod_l\theta(s_l)\,e^{-(\tau_l-\tau_{l-1})s_l}\,(\cdots)\,d\tau,\qquad s_l=e_l+e_{l+1}+\dots+e_n ,
\]
where the dots stand for the transforms of the tests in space at the times $\tau_l$. Here $s_l$ is an energy of the theory. The packet and the dressing are smooth functions of $P_1,P_2$. The operator $e^{itH}$ multiplies by
$e^{it(E_1+E_2)}$, and $G(H)$ by $G(E_1+E_2)$. Since $G(0)=0$, the vacuum part drops out. Hence
\[
 e^{itH}Xe^{-itH_0}(h_1\otimes h_2)=2^{-1/2}\,\Phi_{12}(\mathcal M_t)
\]
with a finite sum of Schwartz functions $\mathcal M$ as in Lemma~\ref{one:lem:swap}.

\emph{Reduction to the shells.} We write $\simeq$ for equality up to $O_N(|t|^{-N})$ in norm. In $\Phi_{12}$ the second group acts on the vacuum, and $E_2$ is the energy of an odd state. Choose $\delta\in(0,m)$ with $b-m+\delta<M_*$ and a smooth function $\chi_1$ that is one on $[m-\frac\delta2,\infty)$ and zero on $(-\infty,m-\delta]$. So we may first multiply $\mathcal M$ by $\chi_1(E_2)$. After this $E_2\ge m-\delta$ on the support of $\mathcal M$, also when the groups are exchanged. The part of $\mathcal M$ with the factor
$1-\chi_1(E_1)$ vanishes in $\Phi_{21}$, so it is $\simeq0$ in $\Phi_{12}$, and we may multiply $\mathcal M$ by $\chi_1(E_1)$ too. Because $E_1+E_2<b$ on the support of $G$, only transfers
$E_i\le b-m+\delta<M_*$ remain. So only the shells of $\cH_1^*$ matter. Let $\mu_1<\dots<\mu_s$ be their distinct masses. Shells of different masses are disjoint. Take smooth functions $\theta_j(E,P)$, $j\le s$, with disjoint supports, equal to one near the shell of mass $\mu_j$ over the relevant compact set of momenta. All species of this mass are kept together. The part of $\mathcal M$ where
$1-\sum_j\theta_j(K_2)$ enters vanishes in $\Phi_{12}$, and the corresponding part for $K_1$ vanishes in $\Phi_{21}$. So $\mathcal M$ may be multiplied by $\theta_i(K_1)\theta_j(K_2)$ and summed over $i,j$.

Next we separate the two groups. For the fields of the first group $s_l=s'_l+E_2$, where $s'_l$ is the partial sum within that group. Since $E_2$ is bounded and positive on the support, replacing $\theta(s'_l+E_2)$ by $\theta(s'_l)$ keeps the
multiplier in the Schwartz class. In $\Phi_{21}$ the first group acts on the vacuum, $s'_l\ge0$, and both factors are one. So the replacement is $\simeq0$ in $\Phi_{12}$. What remains is
\[
 \Phi_{12}(\mathcal M_t)\simeq G(H)\sum_{i,j}\mathfrak A^i_{1,t}\,\mathfrak A^j_{2,t}\,\Omega ,
\]
where $\mathfrak A^i_{1,t}$ and $\mathfrak A^j_{2,t}$ are smeared products of the fields of one group each, including the sum over the functionals $O_a$ with the dressing of $h_1$ or $h_2$, and with transfers near the shells of masses $\mu_i$ and $\mu_j$. By the choice
of the dressing, the component of the created vector in $\cH_1^*$ is $h_1$, before the phase is applied. It lies on a single mass shell. So $\mathfrak A^i_{1,t}\Omega$ is $h_1$ if $\mu_i$ is the mass of $h_1$ and zero otherwise, for all $t$. In the first case the phase is one on the shell. The same holds for the second group with its own dressing. The terms with a wrong mass $\mu_j$ vanish, those with a wrong mass $\mu_i$ are $\simeq0$ after exchanging the groups.

\emph{Comparison.} Let $\mathfrak A_{1,t},\mathfrak A_{2,t}$ be the two remaining operators. Then
$(\mathfrak A_{2,t}-B_{2,t})\Omega=0$, and Lemma~\ref{one:lem:swap} for the pair $\mathfrak A_{1,t}-B_{1,t}$ and $\mathfrak A_{2,t}$ gives
\[
 \mathfrak A_{1,t}\mathfrak A_{2,t}\Omega-B_{1,t}B_{2,t}\Omega
 =(\mathfrak A_{1,t}-B_{1,t})\mathfrak A_{2,t}\Omega\simeq\mathfrak A_{2,t}(\mathfrak A_{1,t}-B_{1,t})\Omega=0 .
\]
Here the $B_{i,t}$ are finite sums of smeared products of an odd number of fields with the same phases, so the lemma applies. By the Haag--Ruelle construction $B_{1,t}B_{2,t}\Omega$ converges to $\Omega^{\rm HR}_\pm$ applied to $2^{1/2}$ times the
symmetrization of $h_1\otimes h_2$. The factor $2^{-1/2}$ in $J$ cancels this normalization. The other order of the two packets has the same limit. So the limit of $e^{itH}Xe^{-itH_0}$ on the symmetrized packet is $G(H)\Omega^{\rm HR}_\pm$ applied to it. If the packet has energies where
$G=1$, then $G(H)\Omega^{\rm HR}_\pm=\Omega^{\rm HR}_\pm G(H_0)=\Omega^{\rm HR}_\pm$ on it.
\end{proof}

\subsection{Proof of Theorem~\ref{one:thm:main} and Corollary~\ref{one:cor:main}}\label{one:sec:proofmain}
Let $2m<b'<4m$. Choose $b\in(b',4m)$ and the pair map $J$ for this $b$. For small $\rho>0$ there are cutoffs with $F_3=G=1$ at all energies $(\mu^2+|P|^2)^{1/2}$
with $2m\le\mu\le b'$ and $|P|\le\rho$. A pair of odd particles with total mass below $b$ has both masses below $b-m<M_*$, so $\Sym^2\cH_1^*$ contains all pairs from $\cH_1$ with total mass
below $b'$. The absolutely continuous part of the even sector with masses below $b'$ and the range of
$\Omega^{\rm HR}_\pm$ on these pairs are both Poincar\'e invariant. By Propositions~\ref{one:prop:ac} and \ref{one:prop:HR} their fibers agree for almost every
$P$ with $|P|\le\rho$. By Section~\ref{one:sec:fibers} they are equal. Proposition~\ref{one:prop:singular} describes the orthogonal complement as a sum of mass shells. The number $b'<4m$ is arbitrary, and the maps $\Omega^{\rm HR}_\pm$ do not depend on $b$. This proves the assertion on the
even sector. The odd sector below $3m$ consists of mass shells by \cite[Proposition~2.1]{Goel223}. Finally $\Omega^{\rm HR}_+$ and $\Omega^{\rm HR}_-$ are isometric, and on the pairs from $\cH_1$ with total mass below $4m$ they have the same range. So $(\Omega^{\rm HR}_+)^*\Omega^{\rm HR}_-$ is unitary on these pairs, as Corollary~\ref{one:cor:main} says. \qed

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}